\documentclass[12pt,reqno]{amsart}
\usepackage{pifont}
\usepackage{mathrsfs}
\usepackage{geometry}
\usepackage{titletoc}
\usepackage{stix2}

\usepackage{amsmath}
\usepackage{amssymb} 
\usepackage{enumitem} 
\usepackage{mathtools} 
\usepackage[table]{xcolor} 
\usepackage[all]{xy} 
\usepackage{tikz} 
\usepackage{tikz-cd}
\usepackage{indentfirst} 
\usepackage{babel} 
\usepackage{setspace} 

\usepackage[colorlinks,linkcolor=red,anchorcolor=green,citecolor=blue]{hyperref} 
\hypersetup{linktocpage = true} 

\usepackage{rotating} 

\usepackage{ytableau} 
\usepackage{longtable} 
\newcolumntype{M}[1]{>{\centering\arraybackslash}m{#1}} 

\usepackage{fancyhdr}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem{notation}[thm]{Notation}

\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\newtheorem{remark}[thm]{Remark}

\newcommand{\btheorem}{\begin{thm}}
    \newcommand{\etheorem}{\end{thm}}
\newcommand{\bproposition}{\begin{prop}}
    \newcommand{\eproposition}{\end{prop}}
\newcommand{\bdefinition}{\begin{defn}}
    \newcommand{\edefinition}{\end{defn}}
\newcommand{\bcorollary}{\begin{cor}}
    \newcommand{\ecorollary}{\end{cor}}
\newcommand{\bproof}{\begin{proof}}
    \newcommand{\eproof}{\end{proof}}
\newcommand{\bremark}{\begin{remark}}
    \newcommand{\eremark}{\end{remark}}
\newcommand{\eexample}{\end{example}}
\newcommand{\bexample}{\begin{example}}

\newcommand{\elemma}{\end{lemma}}
\newcommand{\blemma}{\begin{lemma}}

\newcommand{\bnotation}{\begin{notation}}
	\newcommand{\enotation}{\end{notation}}

\newcommand{\sq}{\sqrt{-1}}

\renewcommand{\bar}{\overline}

\renewcommand{\phi}{\varphi}

\newcommand{\beq}{\begin{equation}}
\newcommand{\eeq}{\end{equation}}
\newcommand{\ee}{\end{eqnarray*}}
\newcommand{\be}{\begin{eqnarray*}}

\newcommand{\bd}{\begin{enumerate}}
    \newcommand{\ed}{\end{enumerate}}

\renewcommand{\tilde}{\widetilde}

\newcommand{\B}{{\mathbb B}}
\newcommand{\C}{{\mathbb C}}

\newcommand{\F}{{\mathbb F}}

\newcommand{\R}{{\mathbb R}}

\newcommand{\HBSC}{\operatorname{HBSC}}
\newcommand{\bpartial}{\bar{\partial}}

\setlist[itemize]{leftmargin=*}
\setlist[enumerate]{leftmargin=*}

\numberwithin{equation}{section} 

\makeatletter

\usepackage{fancyhdr}
\renewcommand{\le}{\leqslant}
\renewcommand{\leq}{\leqslant}
\renewcommand{\ge}{\geqslant}
\renewcommand{\geq}{\geqslant}
\newcommand{\vone}{\vskip 1\baselineskip}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\kh}{\hspace*{\fill}}

\title{A note on complete noncompact K\"{a}hler manifolds with nonnegative holomorphic bisectional curvature}

\author{Anrui Wang}

\address{Anrui Wang, Qiuzhen College, Tsinghua University, Beijing, 100084, China}
\email{war25@mails.tsinghua.edu.cn}

\begin{document}

\begin{abstract}

\kh

We study the structure of complete noncompact K\"ahler manifolds $(M^n,\omega)$ with nonnegative holomorphic bisectional curvature.
We prove that $M$ is the total space of a holomorphic fiber bundle with compact fiber $K$ and base $B$.
The universal cover of $B$ is biholomorphic to $\C^\ell$, where $\ell=n-\dim_{\C}K\geq1$.
The fiber $K$ is a point or is biholomorphic to a simply connected compact Hermitian symmetric space.
If $M$ is simply connected, it splits holomorphically and isometrically as $(K,\omega_K)\times(\C^\ell,\eta)$, where $\omega_K$ need not be locally symmetric and $\eta$ need not be flat.

Suppose that at some point $p\in M$ the holomorphic bisectional curvature is strictly positive for every pair of nonzero vectors in $T_p^{1,0}M$.
Then $M$ is biholomorphic to $\C^n$, without any assumption on its fundamental group.
This extends the uniformization theorem announced by OpenAI~\cite{OpenAI26} from positive to quasi-positive holomorphic bisectional curvature.

\end{abstract}

\maketitle
    \setcounter{tocdepth}{2}

{\small{    \begin{spacing}{1.1} \tableofcontents %
            \dottedcontents{section}[1.8cm]{}{3em}{5pt} %
             \dottedcontents{subsection}[2.5cm]{}{3em}{5pt}
\end{spacing} }}

\section{Introduction}\label{section1}

Throughout this note, all complete manifolds are assumed to be connected, and $n\geq1$ denotes the complex dimension of the manifold under consideration.

\subsection{Overview and background}

\kh

We study complete noncompact K\"ahler manifolds with nonnegative holomorphic bisectional curvature ($\HBSC$).
Our main results are a splitting theorem in the simply connected case (Theorem~\ref{A}), a holomorphic fiber bundle theorem in the general case (Theorem~\ref{C}), and uniformization in the quasi-positive case (Corollary~\ref{B} and Theorem~\ref{D}).

We use the K\"ahler--Ricci flow to reduce the uniformization problem to the case of strictly positive holomorphic bisectional curvature.
To construct this flow on a complete noncompact K\"ahler manifold $(X,g)$ with $\HBSC(\omega_g)\geq0$, we assume that $X$ also admits a smooth strictly plurisubharmonic function $\psi$ with
\[
    \psi(x)\leq C_\psi(1+d_g(o,x))\qquad(\forall x\in X)
\]
for some $o\in X$ and $C_\psi>0$.
Ni and Tam construct $\psi$ with bounded gradient in the initial metric on the noncompact factor $S$ of their splitting and, in the quasi-positive case, on $M$ itself. Integration along minimizing geodesics gives the required upper bound.

\subsubsection{The Ni--Tam splitting theorem}

\kh

We use the following results of Ni and Tam~\cite[Theorem~4.2 and Remark~4.1(a), (c)]{NiTam03}.
The description of the compact factor up to biholomorphism follows from Mok's theorem~\cite[Main Theorem]{Mok88}.

\btheorem\label{Ni-Tam-simply-connected}
Let $(M,\omega)$ be a simply connected complete noncompact K\"ahler manifold with $\HBSC(\omega)\geq0$.
Then there exists a holomorphic isometry
$\Phi\colon (M,\omega)\to (K,\omega_K)\times(S,\omega_g)$ with
\begin{align}
    \omega=\Phi^*\bigl(\operatorname{pr}_K^*\omega_K+
    \operatorname{pr}_S^*\omega_g\bigr).
    \label{eq:nitam-initial-product}
\end{align}
The factor $K$ is either a point or a complex manifold biholomorphic to a simply connected compact Hermitian symmetric space.
The factor $S$ is noncompact and simply connected.
Both $\omega_K$ and $\omega_g$ are complete and have nonnegative holomorphic bisectional curvature.
Moreover, $S$ admits a smooth strictly plurisubharmonic (real) function whose gradient is bounded in the Riemannian metric $G$ associated with $\omega_g$.
\etheorem

\btheorem\label{Ni-Tam-general}
Let $(M,\omega)$ be a complete noncompact K\"ahler manifold with $\HBSC(\omega)\ge0$.
If the holomorphic bisectional curvature is strictly positive at some point, then $M$ admits a smooth strictly plurisubharmonic function whose gradient is bounded in the Riemannian metric associated with $\omega$.
\etheorem

\bremark We call the holomorphic bisectional curvature \textbf{quasi-positive} if it is nonnegative everywhere and there exists a point $p\in M$ at which it is strictly positive for every pair of nonzero vectors in $T_p^{1,0}M$.
\eremark

\subsubsection{Uniformization under positive bisectional curvature}

\kh

OpenAI's preprint~\cite[Theorem~1.1]{OpenAI26} announces the following solution to Yau's uniformization conjecture.

\btheorem\label{positive-uniformization}
Let $(M^n,\omega)$ be a complete noncompact K\"ahler manifold with pointwise strictly positive holomorphic bisectional curvature. Then $M$ is biholomorphic to $\C^n$.
\etheorem

In Theorem~\ref{flow} we adapt the flow construction of \cite[Sections~2--6 and~7.1]{OpenAI26} to the case $\HBSC(\omega_g)\geq0$ under the stated hypothesis on $\psi$.
The construction proceeds in three steps.

(1) On each domain of an exhaustion of $X$, we make a conformal change near the boundary to obtain a complete Hermitian metric. On each fixed compact subset of $X$, these metrics eventually agree with $g$.

(2) Uniform local estimates on each finite time interval give a subsequence of the corresponding Chern--Ricci flows that converges smoothly on compact subsets of $X\times[0,\infty)$ to a K\"ahler--Ricci flow $h_t$ with $h_0=g$.

(3) A comparison argument using holomorphic discs shows that the function
\[
    (x,\xi,w)\longmapsto |\xi|^2_{h^*_{e^{w+\bar w}}}
\]
is plurisubharmonic on $T^{*(1,0)}X\times\C$, where $h_t^*$ is the dual metric and $w$ is the complex logarithmic time variable.
The spatial Levi form gives $\HBSC(\omega_t)\geq0$ for the K\"ahler form $\omega_t$ of $h_t$. The space-time curvature inequalities yield the differential Harnack estimates used to prove completeness for $t>0$.

\newpage

\subsection{Our results in the simply connected case}

\btheorem\label{A} Suppose $(M^n,\omega)$ is a \textbf{simply connected} complete noncompact K\"{a}hler manifold such that $\HBSC(\omega)\ge 0$ everywhere on $M$. Then we have
\begin{align}
	(M,\omega)\cong (K,\omega_K)\times(\C^{\ell},\eta)
\end{align}
biholomorphically and isometrically, where \(K\) is either a point or a complex manifold biholomorphic to a simply connected compact Hermitian symmetric space, and $\ell=n-\dim_{\C}K\ge 1$ is some positive integer. The factor metrics $\omega_K$ and $\eta$ are complete K\"ahler metrics with nonnegative holomorphic bisectional curvature, i.e. $\HBSC(\omega_K)\ge 0$ on $K$ and $\HBSC(\eta)\ge 0$ on $\C^{\ell}$.
\etheorem

\bremark The symmetric space description of $K$ concerns its biholomorphic type. The induced metric $\omega_K$ need not be locally symmetric. The metric $\eta$ on $\C^{\ell}$ need not be flat.
\eremark

\bremark\label{uniqueness}
The fixed complex structure of $M$ determines $K$ up to biholomorphism.
Indeed, for any $p\in M$, the smooth plurisubharmonic hull
\[
    \widehat{\{p\}}=\{x\in M\mid v(x)\leq v(p)
    \text{ for every }v\in\operatorname{PSH}^{\infty}(M,\R)\}
\]
is precisely the $K$-slice through $p$ in Theorem~\ref{A}. Here $\operatorname{PSH}^{\infty}(M,\R)$ denotes the set of all smooth (real-valued) plurisubharmonic functions on $M$.
\eremark

If $\dim_{\C}K>0$, the bisectional curvature vanishes at every point on pairs of nonzero vectors tangent to different factors $K$ and $\C^{\ell}$.
Thus quasi-positivity of $\HBSC$ forces $K$ to be a point, giving the following corollary.

\bcorollary\label{B} Let $M^n$ be a simply connected complete noncompact K\"ahler manifold with quasi-positive holomorphic bisectional curvature. Then $M$ is biholomorphic to $\C^{n}$.
\ecorollary

\subsection{Our results in the general case}

\btheorem\label{C} Suppose $(M^n,\omega)$ is a complete noncompact K\"{a}hler manifold such that $\HBSC(\omega)\ge 0$ everywhere on $M$. Then there is a holomorphic fiber bundle
\begin{align}
	K\rightarrow M\overset{p}{\rightarrow}B
\end{align}
with the following properties.

(1) $K$ is either a point or a complex manifold biholomorphic to a simply connected compact Hermitian symmetric space.

(2) $B$ is a connected noncompact complex manifold.

(3) The map $p$ is proper and induces an isomorphism $p_*\colon\pi_1(M)\cong\pi_1(B)$.

(4) The universal cover $\widetilde{B}$ of $B$ is biholomorphic to $\C^{\ell}$, where $\ell=n-\dim_{\C}K\ge 1$.

(5) $B$ is a finite-dimensional $K(\pi_1(M),1)$ space of real dimension $2\ell$, and $\pi_1(M)$ is torsion-free.

(6) The manifolds $K$ and $B$ admit complete K\"ahler metrics with respective K\"ahler forms $\omega_K$ and $\omega_B$ satisfying $\HBSC(\omega_K)\geq0$ and $\HBSC(\omega_B)\geq0$.
For these K\"ahler forms, every $b\in B$ has an open neighborhood $U$ admitting a holomorphic local trivialization $\Phi_U\colon K\times U\to p^{-1}(U)$ with
\begin{align}
	p\circ \Phi_U =\operatorname{pr}_U,\quad \Phi_U^{*}(\omega|_{p^{-1}(U)})= \operatorname{pr}_{K}^{*}\omega_K+\operatorname{pr}_{U}^{*}(\omega_{B}|_U).
\end{align}
\etheorem

\vone

The next result extends Theorem~\ref{positive-uniformization} to quasi-positive holomorphic bisectional curvature and removes the simple connectivity assumption from Corollary~\ref{B}.

\btheorem\label{D} Let $(M^n,\omega)$ be a complete noncompact K\"ahler manifold with quasi-positive holomorphic bisectional curvature. Then $M$ is biholomorphic to $\C^{n}$.
\etheorem

\subsection{Notation and conventions}

\kh

Let $X^n$ be a complex manifold with a fixed complex structure $J$. We denote by \(X_{\mathbb R}\) its underlying smooth manifold and by \(T_{\mathbb R}X\) its real tangent bundle. 

In local holomorphic coordinates \((z^i)\), we write
\[
    \partial_i=\frac{\partial}{\partial z^i},\qquad
    \partial_{\bar j}=\frac{\partial}{\partial\bar z^j}.
\]
Note that at each point $x$ in this chart, the vectors $\{\partial_i|_x\}$ and $\{\partial_{\bar j}|_x\}$ form bases of $T_x^{1,0}X$ and $T_x^{0,1}X$, respectively.
We sum over repeated upper and lower indices and use the same notation for real tensors and their complexifications.

\subsubsection{Metrics}

\kh

$\bullet$ For $v\in T_{\C}X=T^{1,0}X\oplus T^{0,1}X$, write $v=v^{1,0}+v^{0,1}$, where
\[
    v^{1,0}=\tfrac12(v-\sq Jv),\qquad
    v^{0,1}=\tfrac12(v+\sq Jv).
\]

$\bullet$ We take a Hermitian metric $g$ on $T^{1,0}X$ to be complex linear in its first argument.
The associated $J$-invariant Riemannian metric $G$ and fundamental form $\omega_g$ satisfy
\[
    G(a,b)=2\operatorname{Re}g(a^{1,0},b^{1,0}),\qquad
    \omega_g(a,b)=G(Ja,b)
\]
for real tangent vectors $a,b$ at the same point.
For the $\C$-bilinear extension of $G$, we have
\[
    g_{i\bar j}=g(\partial_i,\partial_j)=G(\partial_i,\partial_{\bar j}),
    \qquad \omega_g=\sq g_{i\bar j}\,dz^i\wedge d\bar z^j.
\]

$\bullet$ We call $g$ \textbf{K\"ahler} if $d\omega_g=0$.

$\bullet$ For the Levi--Civita connection $\nabla^G$, our $(1,3)$ and $(0,4)$ curvature tensors are
\begin{align*}
    \operatorname{Rm}_G(a,b)c
    &=\nabla_a^G\nabla_b^G c-\nabla_b^G\nabla_a^G c-\nabla_{[a,b]}^G c,\\
    \mathcal R_G(a,b,c,d)&=\langle\operatorname{Rm}_G(a,b)c,d\rangle_G
\end{align*}
for real vector fields $a,b,c,d$. We omit the subscript $G$ when the metric is clear.

\subsubsection{Holomorphic bisectional curvature}

\kh

Suppose $g$ is \textbf{K\"ahler}. Then the complexified Levi--Civita connection restricts to the Chern connection on $T^{1,0}X$.
With the inverse metric convention $\sum_j g^{i\bar j}g_{k\bar j}=\delta^i_k$, the Chern curvature components are
\begin{align*}
    R_{i\bar j k\bar\ell}
    &=\mathcal R_G(\partial_i,\partial_{\bar j},\partial_k,\partial_{\bar\ell})\\
    &=-\partial_i\partial_{\bar j}g_{k\bar\ell}
      +g^{p\bar q}\cdot \partial_i g_{k\bar q}\cdot\partial_{\bar j}g_{p\bar\ell}.
\end{align*}
The \textbf{Chern--Ricci form} is
\[
    \Ric(\omega_g)=-\sq\partial\bpartial\log\det(g_{k\bar\ell})
    =\sq R_{i\bar j}\,dz^i\wedge d\bar z^j,
\]
where $R_{i\bar j}=g^{k\bar\ell}R_{i\bar j k\bar\ell}
=g^{k\bar\ell}R_{k\bar\ell i\bar j}$.

\bdefinition For $x\in X$ and nonzero $V,W\in T_x^{1,0}X$, the \textbf{holomorphic bisectional curvature} of $g$ in the directions $V$ and $W$ is defined by
\begin{align}
    \HBSC_g(V,W)
    =\frac{\mathcal R_G(V,\bar V,W,\bar W)}{g(V,V)\,g(W,W)}
    =\frac{R_{i\bar j k\bar\ell}\,V^i\overline{V^j}\,W^k\overline{W^\ell}}
           {|V|_g^2\,|W|_g^2}.
\end{align}
It depends only on the complex lines spanned by $V$ and $W$.
We write $\HBSC(\omega_g)\geq0$ if $\HBSC_g(V,W)\geq0$ for every such pair at every point, and similarly for strict positivity.

For nonzero real tangent vectors $a,b\in T_{\R,x}X$, we have 
\[
    \HBSC_g(a^{1,0},b^{1,0})
    =\frac{\mathcal R_G(a,Ja,Jb,b)}{|a|_G^2\,|b|_G^2}.
\]
Indeed, $|a|_G^2=2|a^{1,0}|_g^2$ and
$\mathcal R_G(a,Ja,Jb,b)=4\mathcal R_G(a^{1,0},\overline{a^{1,0}},b^{1,0},\overline{b^{1,0}})$.
\edefinition

\bremark Taking the trace in the last two indices gives $\Ric(\omega_g)\geq0$ whenever $\HBSC(\omega_g)\geq0$.
\eremark

\bremark In general, for an arbitrary Hermitian metric $h$, the first and second Chern--Ricci forms are obtained by tracing the Chern curvature over the last and first pairs of indices, respectively.
The \textbf{Chern--Ricci flow} uses the first form,
\[
    \Ric(\omega_h)=-\sq\partial\bpartial\log\det(h_{k\bar\ell}).
\]
\eremark

\subsubsection{Traces}

Let $g$ be a \textbf{Hermitian metric} on $X$.

\bnotation For a $(1,1)$-form $A=\sq A_{i\bar j}\,dz^i\wedge d\bar z^j$, its \textbf{trace} with respect to $g$ is
\[
    \operatorname{tr}_{\omega_g}A=g^{i\bar j}A_{i\bar j}.
\]
The form $A$ is real if and only if $(A_{i\bar j})$ is Hermitian, in which case its trace is real.
\enotation

\bnotation The complex Laplacian on smooth functions is
\[
    \Delta_g^{\C}f=\operatorname{tr}_{\omega_g}(\sq\partial\bpartial f)
    =g^{i\bar j}\partial_i\partial_{\bar j}f.
\]
If $g$ is K\"ahler, then $\Delta_g^{\C}=\tfrac12\Delta_G$, where $\Delta_G=\operatorname{div}_G\nabla^G$.
\enotation

\bremark For a K\"ahler metric $g$, the complex scalar curvature of $\omega_g$ satisfies
\[
    R_{\omega_g}=\operatorname{tr}_{\omega_g}\Ric(\omega_g)=\tfrac12 R_G,
\]
where $R_G=\operatorname{tr}_G\Ric_G$ is the real scalar curvature of the Riemannian metric $G$.
\eremark

\subsection{Structure of this note}

\kh

Section~\ref{section2} constructs the complete long-time flow of Theorem~\ref{flow} and proves uniqueness in the class specified in Proposition~\ref{kahler--Ricci-flow-uniqueness}.

In Section~\ref{section3} we prove that at each positive time parallel transport preserves the set of pairs of nonzero vectors with zero holomorphic bisectional curvature.
On $S$, the strictly plurisubharmonic function $\psi$ excludes positive-dimensional compact de Rham factors.
On each irreducible nonflat factor, this invariance and the full unitary holonomy group imply strict positivity of the holomorphic bisectional curvature.

In Section~\ref{section4} we obtain a biholomorphism $S\to\C^\ell$ by applying Theorem~\ref{positive-uniformization} to each nonflat factor and taking the identity on the flat factor.
Transporting the initial metric of $S$ by this map gives the isometric splitting in Theorem~\ref{A}.
In general, the deck group acts separately on the factors of the universal cover $K\times S$.
Its action on $S$ is free and properly discontinuous, so projection onto $S$ descends to the bundle in Theorem~\ref{C}.

In the quasi-positive case we run the flow on $M$ using the weight from Theorem~\ref{Ni-Tam-general}.
For all sufficiently small $t>0$, strict positivity persists at the given point and hence holds everywhere by parallel transport of pairs with zero bisectional curvature.
Theorem~\ref{positive-uniformization} then gives Theorem~\ref{D}, since the flow preserves the complex structure.

\section{Construction of the K\"ahler--Ricci flow $h_t$}\label{section2}

Throughout this section, we make the following assumptions.

(1) $(X,g)$ is a complete noncompact K\"ahler manifold of complex dimension $n\geq1$ with $\HBSC(\omega_g)\geq0$.

(2) Fix $o\in X$ and set $r(x)=d_g(o,x)$, where $d_g$ is the length distance of the Riemannian metric $G$ associated with $g$. For each radius $R>0$, write $B_g(o,R)=\{x\in X:r(x)<R\}$. We use $dV_g=\omega_g^n/n!$ for the volume measure of $G$.

(3) We fix $\psi\in C^\infty(X,\R)$ and $C_\psi>0$ such that
\begin{align}
    \sq\partial\bpartial\psi>0,\qquad \psi(x)\leq C_\psi(1+r(x))\quad (x\in X).
\end{align}
We do not require $\psi$ to be an exhaustion or to have bounded gradient.

For an evolving K\"ahler metric $h_t$ on $X$, we write $\omega_t=\omega_{h_t}$ and denote the associated Riemannian metric by $G_t$.
The superscript in $R^h_{i\bar j k\bar\ell}$ and $R^h_{i\bar j}$ specifies the metric $h$ used to compute the Chern curvature and Ricci components.
We write $R_{\omega_g}$ for the initial complex scalar curvature and $R_t=R_{\omega_t}=\operatorname{tr}_{\omega_t}\Ric(\omega_t)=\tfrac12 R_{G_t}$ for the complex scalar curvature at time $t$. Its time derivative is denoted by $\partial_t R_t$.

\subsection{The desired K\"ahler--Ricci flow}

\kh

The main goal of this section is to prove the following technical result.

\btheorem\label{flow}
Under the above assumptions, there exists a K\"ahler--Ricci flow $h_t$ on the fixed complex manifold $X$, defined for all $t\geq0$ and smooth up to $t=0$, with the following properties.

(1) The K\"ahler metric $h_t$ is complete for every $t\geq0$.

(2) The forms $\omega_t$ satisfy the \textbf{K\"ahler--Ricci flow equation}
\begin{align}
    \omega_0=\omega_g,\qquad \partial_t\omega_t=-\Ric(\omega_t)\quad (t\geq0).
\end{align}
Time derivatives at $t=0$ are taken from the right.

(3) We have $0<\omega_t\leq\omega_g$ and $\HBSC(\omega_t)\geq0$ for every $t\geq0$.

(4) The logarithmic volume loss $\rho(x,t)=\log\bigl(\omega_g^n(x)/\omega_t^n(x)\bigr)$ satisfies $\rho(\cdot,0)=0$ and
\begin{align}
    \partial_t\rho=-\operatorname{tr}_{\omega_t}(\partial_t\omega_t)
    =R_t\geq0\qquad\text{on }X\times[0,\infty).
\end{align}
In particular, $\rho\geq0$.

(5) For each $x\in X$, there is a constant $C_x>0$, independent of $t$, such that
\begin{align}
    \rho(x,t)\leq C_x(1+t)\qquad (t\geq0).
\end{align}

(6) For each finite $T>0$, there is a constant $C_T>0$ such that for every radius $R\geq1$,
\begin{align}
    \sup_{0\leq t\leq T}\frac{1}{\operatorname{Vol}_g B_g(o,R)}
    \int_{B_g(o,R)}\rho(x,t)\,dV_g(x)\leq C_T R.
\end{align}
The ball and the volume measure refer to the initial metric $g$. The constant $C_T$ is independent of $R$ and $t\in[0,T]$.

Fix $u$ and $C_u$ as in Lemma~\ref{exhaustion}.
For $p\in X$, choose a section $\sigma_p$ with $\sigma_p(p)\ne0$ and a growth constant $C_{\sigma_p}$ as in Lemma~\ref{canonical-sections}.
In (5), $C_x$ can be chosen in terms of $n,C_u,u(x),C_{\sigma_x}$ and $\bigl|\log|\sigma_x(x)|_g^2\bigr|$.
In (6), $C_T$ can be chosen in terms of $n,T,C_u,C_{\sigma_o}$ and the constant $C_{\mathrm{log}}$ of Lemma~\ref{ball-average-estimates} for the single section $\sigma_o$.
See Step~4 of the proof of Proposition~\ref{crf-local-limit}.
\etheorem

\subsection{General discussion}

\kh

(1) In \cite[Proposition~2.1(i) and Section~2.1]{OpenAI26}, the Busemann function of a unit-speed geodesic ray $\gamma$ from $o$ is taken with the sign
\[
    b_\gamma(x)=\lim_{s\to\infty}\bigl(s-d_g(x,\gamma(s))\bigr).
\]
Strictly positive holomorphic bisectional curvature gives $\sq\partial\bpartial b_\gamma\geq c_U\omega_g$ as currents on each relatively compact open set $U\Subset X$, with $c_U>0$ depending on $U$ and $g$.
Since $b_\gamma\leq r$, Richberg approximation with error less than one gives a smooth strictly plurisubharmonic function bounded above by $1+r$.
In Theorem~\ref{flow}, we assume $\HBSC(\omega_g)\geq0$ and take a smooth strictly plurisubharmonic $\psi$ with $\psi\leq C_\psi(1+r)$ as part of the initial data.

In our applications, Ni and Tam supply $\psi$ on the noncompact factor $X=S$ in Theorem~\ref{Ni-Tam-simply-connected} and on $X=M$ in the quasi-positive case of Theorem~\ref{Ni-Tam-general}.
In both cases $A_\psi=\sup_X|d\psi|_G<\infty$. Integration along a minimizing $G$-geodesic gives $\psi(x)\leq\psi(o)+A_\psi r(x)$, so we may take $C_\psi=\max\{1,|\psi(o)|,A_\psi\}$.
In the splitting, the identification of $K$ with a compact Hermitian symmetric space concerns its biholomorphic type. The induced metric on $K$ need not be symmetric.

(2) Both constructions take a local smooth limit of Chern--Ricci flows starting from complete Hermitian approximations. See Proposition~\ref{crf-local-limit} and \cite[Theorem~3.1]{OpenAI26}.
Let $L>u(o)$ tend to infinity through the regular values chosen in Lemma~\ref{complete-hermitian-approximations}. On the component $\Omega_L^o$ of $\{u<L\}$ containing $o$, let $\kappa_{L,t}$ solve the Chern--Ricci flow with $\kappa_{L,0}=\alpha_L=e^{f_L}\omega_g$.
For each finite $T>0$ and all sufficiently large $L$ in this sequence, \eqref{eq:crf-approximate-upper} gives
\[
    P_L=\log\frac{\kappa_{L,t}^n}{\alpha_L^n},\qquad
    \partial_tP_L\leq K_0L^{-2}\quad\text{on }\Omega_L^o\times[0,T],
\]
where $K_0=n^2C_{f,2}$ depends only on $n$, $C_u$ and the cutoff $\vartheta_{\mathrm{conf}}$ in \eqref{eq:hermitian-approximation}.

Fix a compact set $K'\subset X$. By Lemma~\ref{canonical-sections}, we can cover $K'$ by finitely many relatively compact coordinate balls, each with a global canonical section nonvanishing on its closure.
For large $L$, $\alpha_L=\omega_g$ on these balls. Applying \eqref{eq:crf-eigenvalue-estimate} with the corresponding section barriers gives
\[
    m_{K',T}\omega_g\leq\kappa_{L,t}\leq e^{M_{K',T}/L}\omega_g
    \qquad\text{on }K'\times[0,T].
\]
Here $m_{K',T},M_{K',T}>0$ depend on the fixed data, $K'$, $T$ and the chosen cover and barriers, but are independent of $L$.
Thus the local smooth limit $\omega_t$ in Proposition~\ref{crf-local-limit} satisfies $0<\omega_t\leq\omega_g$.
Along the same subsequence, $P_L\to-\rho$ locally smoothly. Since $\partial_t P_L\leq K_0L^{-2}$, we obtain $\partial_t\rho=R_t\geq0$.
The section barriers yield (5) and (6) of Theorem~\ref{flow}. For (6), we first let $L\to\infty$, then choose $\varepsilon$ in \eqref{eq:crf-limit-pointwise-barrier} for each radius $R\geq1$ and apply Lemma~\ref{ball-average-estimates} to the fixed section $\sigma_o$.
Nonnegative bisectional curvature and completeness at positive times remain to be proved.

(3) In the $L^2$ interpolation argument, a sufficiently large multiple of $\sq\partial\bpartial\psi$ absorbs the negative Levi terms of the cutoff logarithms on their compact transition regions.
The linear upper bound for $\psi$, the mean value inequality and volume comparison then give \eqref{eq:canonical-pointwise-growth} for the canonical sections.

For the Hodge heat equation, $\HBSC(\omega_g)\geq0$ makes the curvature reaction nonnegative on null directions of a semipositive $(1,1)$-form.
The same curvature assumption suffices for the largest eigenvalue estimate in Lemma~\ref{chern--Ricci-a-priori}.
Indeed, choose $g$-normal holomorphic coordinates in which $\kappa_{L,t}$ is diagonal at the point in question, with entries $\lambda_1\geq\cdots\geq\lambda_n>0$.
The Rayleigh quotient in the first coordinate direction is a smooth lower support for the largest eigenvalue relative to $\alpha_L$, with contact value $e^{-f_L}\lambda_1$. The logarithmic estimate for this quotient contains the curvature term
\[
    -\sum_{i=1}^n\lambda_i^{-1}R^g_{i\bar i1\bar1}\leq0.
\]
See Lemmas~\ref{exhaustion}, \ref{canonical-sections} and~\ref{chern--Ricci-a-priori}.

(4) Griffiths semipositivity of $(T^{1,0}X,g)$ gives plurisubharmonicity of the initial squared cotangent norm.
For holomorphic discs smooth up to the boundary, with uniformly bounded $\omega_g$-area and boundary in a fixed compact set, the compactness argument also uses completeness of $g$ and an injective holomorphic immersion obtained by weighted interpolation.
Disc comparison and scalar comparison for the limiting flow then give joint plurisubharmonicity of
\[
    (x,\xi,w)\longmapsto|\xi|_{h_{e^{w+\bar w}}^*}^2
    \quad\text{on }T^{*(1,0)}X\times\C.
\]
Equivalently, the pullback of $T^{1,0}X$ to $X\times\C$ with metric $h_t$, $t=e^{w+\bar w}$, is Griffiths semipositive.
Its spatial curvature block gives $\HBSC(\omega_t)\geq0$ for $t>0$. The $w$-direction gives the matrix Harnack inequality \eqref{eq:flow-harnack-matrix}. Taking the fiber trace of the curvature in the base direction $V+t^{-1}\partial_w$, $V\in T_x^{1,0}X$, gives the scalar inequality \eqref{eq:flow-harnack-scalar}.

For $0<t<s$, join $x,y\in X$ by piecewise smooth paths on $[t,s]$ of constant $G_t$-speed, with lengths tending to the $G_t$-distance $d_{h_t}(x,y)$.
An integrating factor along these paths gives \eqref{eq:flow-harnack-integrated} without division by the scalar curvature or any completeness assumption on $h_t$.
Together with the bound for $\rho(o,t)$ in Proposition~\ref{crf-local-limit}, the Harnack inequalities give \eqref{eq:flow-harnack-growth}.
The index form gives \eqref{eq:flow-exit-radius}. For fixed $t>0$, the $G_t$-distance from $o$ to $X\setminus B_g(o,R)$ tends to infinity with the radius $R$. Thus every closed $G_t$-ball centered at $o$ is contained in a compact closed $G$-ball, and Hopf--Rinow gives completeness.
See Propositions~\ref{cotangent-comparison}, \ref{flow-harnack} and~\ref{flow-positive-time-completeness} and \cite[Sections~4--6 and Proposition~7.1]{OpenAI26}.

(5) In \cite[Proposition~7.1]{OpenAI26}, strict positivity of the initial Ricci form persists for small positive times on each fixed compact set by local smooth convergence to the initial metric.
The matrix Harnack inequality propagates this positivity and gives power-law contraction there.

More generally, suppose that on a compact set $D\subset X$ we have $t_0\Ric(\omega_{t_0})\geq a_D\omega_{t_0}$ for some $t_0>0$ and $a_D>0$.
By Proposition~\ref{flow-harnack}, $t\Ric(\omega_t)\geq a_D\omega_t$ on $D$ for every $t\geq t_0$.
Integrating $\partial_t\omega_t\leq-(a_D/t)\omega_t$ gives
\[
    \omega_t\leq(t/t_0)^{-a_D}\omega_{t_0}\qquad\text{on }D,\quad t\geq t_0.
\]
In general, $\Ric(\omega_t)\geq0$ gives $\omega_s\leq\omega_t$ for $s\geq t\geq0$.
For example, the Euclidean metric on $\C^n$ admits the weight $\psi(z)=\sqrt{1+|z|^2}$, and the stationary flow has $\Ric(\omega_t)=0$.

\subsection{Initial estimates}
\subsubsection{A smooth exhaustion function $u$}

\blemma\label{exhaustion}
There exist a smooth exhaustion function $u\colon X\to[1,\infty)$ and a constant $C_u\geq 1$ with the following properties.

(1) $C_u^{-1}(1+r)\leq u\leq C_u(1+r)$ on $X$.

(2) $|\partial u|_g\leq C_u$ on $X$.

(3) The Levi form of $u$ satisfies
\begin{align*}
    -\frac{C_u}{u}\omega_g\leq \sq\partial\bpartial u\leq \frac{C_u}{u}\omega_g.
\end{align*}

Here $C_u$ can be chosen to depend only on $n$ once the scalar cutoff functions in the proof have been fixed. The same constant can be chosen so that
\begin{align*}
    -C_u\omega_g\leq \sq\partial\bpartial u^2\leq C_u\omega_g .
\end{align*}
Moreover, let $\chi\in C^\infty(\R,\R)$ be fixed and assume that $\chi'$ and $\chi''$ are supported in $[a_0,a_1]\subset(0,\infty)$. For every $L\geq1$, the function $\chi_L=\chi(u/L)$ satisfies
\begin{align*}
    |\partial\chi_L|_g\leq \frac{C_\chi}{L},
    \qquad
    -\frac{C_\chi}{L^2}\omega_g
    \leq\sq\partial\bpartial\chi_L
    \leq\frac{C_\chi}{L^2}\omega_g ,
\end{align*}
where $C_\chi$ depends only on $C_u$, $a_0$, $\|\chi'\|_\infty$, and $\|\chi''\|_\infty$.
\elemma

\bproof
Recall that $G$ is the real metric associated with $g$. For real tangent vectors $v$ and smooth real functions $f$, our conventions give
\[
    |v|_G^2=2g(v^{1,0},v^{1,0}),\qquad
    |df|_G^2=2|\partial f|_g^2,\qquad
    \Delta_g^{\mathbb C}f=\tfrac12\Delta_G f,
\]
where $\Delta_G=\operatorname{div}_G\nabla^G$. All estimates in the statement are uniform in $x$, $o$, and $L$.

\textbf{Step 1.} Radial cutoffs.\par\nopagebreak[3]

(1) Fix a smooth nondecreasing function $\eta\colon[0,\infty)\to[0,1]$ such that $\eta=0$ on $[0,1]$ and $\eta=1$ on $[4,\infty)$. For $L\geq1$ set
\begin{align*}
    c_L(x)=\eta\bigl(r(x)^2/L^2\bigr).
\end{align*}

(2) For $s\geq0$, the derivative of $s\mapsto\eta(s^2/L^2)$ is $2sL^{-2}\eta'(s^2/L^2)$ and vanishes outside $[L,2L]$. Since $r$ is $1$-Lipschitz, it follows that
\begin{align}
    \operatorname{Lip}_g(c_L)\leq \frac{4\|\eta'\|_\infty}{L}.
    \label{eq:exhaustion-lipschitz}
\end{align}

\textbf{Step 2.} The Levi upper bound for the radial cutoffs.\par\nopagebreak[3]

(3) We show that $\sq\partial\bpartial c_L$ is bounded above by a constant times $L^{-2}\omega_g$ in the sense of currents, including at the cut locus of $o$. Fix $x\in X$, choose a constant-speed minimizing $G$-geodesic $\gamma\colon[0,1]\to X$ from $o$ to $x$, and let $P_s$ denote parallel transport from $x$ to $\gamma(s)$ along this geodesic. For $w\in T_{\R,x}X$ sufficiently small put
\begin{align*}
    \gamma_w(s)=\exp_{\gamma(s)}(sP_sw),\qquad
    E(\exp_x w)=\int_0^1|\dot\gamma_w(s)|_G^2\,ds .
\end{align*}
Here all exponential maps and parallel transports are those of $G$. The map $\exp_x$ is a diffeomorphism on a neighborhood of $0$ in $T_{\R,x}X$, so $E$ is smooth near $x$. Each path $\gamma_w$ joins $o$ to $\exp_x w$. By Cauchy--Schwarz, its squared length does not exceed its energy, and hence $r^2\leq E$ near $x$ with equality at $x$.

(4) The first variation gives $dE(x)(v)=2\langle\dot\gamma(1),v\rangle_G$, so $|dE(x)|_G=2r(x)$. To compute the real Hessian in a direction $v\in T_{\R,x}X$, use the variation $\gamma_{\tau v}$. Its variational field is $sP_sv$ and its endpoints have zero acceleration as functions of $\tau$. Write $\operatorname{Hess}_G E=(\nabla^G)^2E$. With our sign convention, $\mathcal R_G(a,b,b,a)$ is the numerator of the real sectional curvature. The second variation of energy, applied in the directions $v$ and $Jv$, gives
\begin{align*}
    &\operatorname{Hess}_G E(v,v)+\operatorname{Hess}_G E(Jv,Jv)\\
    &\quad =4|v|_G^2-
    2\int_0^1 s^2
    \bigl[\mathcal R_G(P_sv,\dot\gamma,\dot\gamma,P_sv)
    +\mathcal R_G(JP_sv,\dot\gamma,\dot\gamma,JP_sv)\bigr]\,ds .
\end{align*}
Indeed, $\nabla^G_{\dot\gamma}(sP_sv)=P_sv$, and $J$ is parallel. With the same curvature convention the first Bianchi identity and the K\"ahler symmetries give
\begin{align*}
    \mathcal R_G(a,b,b,a)+\mathcal R_G(Ja,b,b,Ja)
    &=\mathcal R_G(a,Ja,Jb,b)\\
    &=4\mathcal R_G(a^{1,0},\overline{a^{1,0}},
                 b^{1,0},\overline{b^{1,0}}),
\end{align*}
where the last expression uses the complexification of $\mathcal R_G$. Thus the integrand in brackets is nonnegative by $\HBSC(\omega_g)\geq0$. Since the K\"ahler connection has no mixed Christoffel symbols, for $V=v^{1,0}$ we have at $x$
\[
    (\partial\bpartial E)(V,\bar V)
    =\tfrac14\bigl(\operatorname{Hess}_G E(v,v)+\operatorname{Hess}_G E(Jv,Jv)\bigr)
    \leq |v|_G^2=2g(V,V).
\]
It follows that $\sq\partial\bpartial E(x)\leq2\omega_g(x)$.

(5) The function $\eta(E/L^2)$ is a smooth upper support for $c_L$ at $x$. Its Levi form at $x$ is
\begin{align*}
    \frac{\eta'(E/L^2)}{L^2}\sq\partial\bpartial E+
    \frac{\eta''(E/L^2)}{L^4}\sq\partial E\wedge\bpartial E.
\end{align*}
Where the second term can be nonzero, $L\leq r(x)\leq2L$, so $|\partial E(x)|_g^2=2r(x)^2\leq8L^2$. Since $\sq\partial E\wedge\bpartial E\leq|\partial E|_g^2\omega_g$ and $\eta'\geq0$, the Levi form of the upper support at $x$ is bounded above by $A_\eta L^{-2}\omega_g$, with $A_\eta=2\|\eta'\|_\infty+8\|\eta''\|_\infty$.

(6) Let $\varphi$ be a smooth local potential for $\omega_g$. At each $x$ the function $A_\eta L^{-2}\varphi-c_L$ has the smooth lower support $A_\eta L^{-2}\varphi-\eta(E/L^2)$ with nonnegative Levi form at $x$. For a holomorphic disc $F\colon\Delta\to X$ in this neighborhood, put $v_\Delta=(A_\eta L^{-2}\varphi-c_L)\circ F$. Pulling back the lower supports gives a smooth lower support for $v_\Delta$ with nonnegative Laplacian at each point of contact. Every smooth upper test for $v_\Delta$ has nonnegative Laplacian there, since its difference with the lower support has a local minimum.
To see harmonic comparison, suppose that a harmonic function $h$ on a relatively compact subdisc with center $\zeta_0$ and radius $R$ is continuous up to the boundary and dominates $v_\Delta$ there. If $v_\Delta>h$ somewhere inside, then for small $\delta>0$ the maximum $m$ of $v_\Delta-h_\delta$ on the closed subdisc is positive, where $h_\delta=h+\delta(R^2-|\zeta-\zeta_0|^2)$. At an interior maximum, $h_\delta+m$ is an upper test with Laplacian $-4\delta$, a contradiction. Thus $v_\Delta$ is subharmonic, so $A_\eta L^{-2}\varphi-c_L$ is plurisubharmonic. This proves $\sq\partial\bpartial c_L\leq A_\eta L^{-2}\omega_g$ as currents.

\textbf{Step 3.} Positivity of the Hodge heat operator.\par\nopagebreak[3]

(7) Let $\Delta_{\mathrm H}=dd^*+d^*d$ be the nonnegative Hodge Laplacian of $G$ on differential forms. The heat semigroup $e^{-b\Delta_{\mathrm H}/2}$ preserves bidegree by the K\"ahler identities. Denote its restriction to functions by $H_b=e^{b\Delta_g^{\mathbb C}}$ and its restriction to real $(1,1)$-forms by $\mathcal H_b$. We use the following properties for every smooth compactly supported semipositive real $(1,1)$-form $B$ and every $b>0$.
\begin{align}
    \mathcal H_b B\geq0,\qquad
    \operatorname{tr}_{\omega_g}(\mathcal H_b B)
    =H_b(\operatorname{tr}_{\omega_g} B).
    \label{eq:exhaustion-hodge}
\end{align}
We give the argument for the Hodge heat equation used in \cite[Lemma~2.2]{OpenAI26}. For a real $(1,1)$-form $A$ and a vector $V$ of type $(1,0)$, write $A[V]=-\sq A(V,\bar V)$ for the value of its Hermitian quadratic form.

(8) Choose an exhaustion by smoothly bounded domains $D_j\Subset D_{j+1}\Subset X$. For $j$ large enough that $\operatorname{supp}B\subset D_j$, let $A_j$ solve $(\partial_b+\tfrac12\Delta_{\mathrm H})A_j=0$ on $D_j$ with initial value $B$ and zero Dirichlet data for all components. The initial data vanish near the boundary, and projection onto type $(1,1)$ preserves the zero boundary condition.
Write $-\tfrac12\Delta_{\mathrm H}A=\tfrac12\operatorname{tr}_G(\nabla^G)^2A+\mathcal Q_g(A)$, where the trace is taken over the two real covariant derivative indices. In a $g$-unitary frame $(e_i)$ diagonalizing $A$ at a point, with eigenvalues $\lambda_i$, the Weitzenb\"ock formula gives
\begin{align*}
    \mathcal Q_g(A)[e_i]
    &=\sum_{\alpha=1}^n R^g_{i\bar i\alpha\bar\alpha}\lambda_\alpha
      -R^g_{i\bar i}\lambda_i
     =\sum_{\alpha=1}^n R^g_{i\bar i\alpha\bar\alpha}
           (\lambda_\alpha-\lambda_i).
\end{align*}
Here we have combined the two Ricci terms in \cite[equation~(2.1)]{NiTam03}, each of which gives $-\tfrac12 R^g_{i\bar i}\lambda_i$ for fixed $i$. If $A\geq0$ and $\lambda_i=0$, then every summand on the right is nonnegative by $\HBSC(\omega_g)\geq0$.
On any finite interval of heat times $[0,b_*]$, perturb the solution to $A_{j,\delta}=A_j+\delta e^b\omega_g$ with $\delta>0$. Since $\omega_g$ is parallel,
\begin{align*}
    \left(\partial_b+\tfrac12\Delta_{\mathrm H}\right)A_{j,\delta}
    =\delta e^b\omega_g .
\end{align*}
The form $A_{j,\delta}$ is positive definite initially and on the lateral boundary. At a first loss of positive definiteness it is semipositive and has an interior unit null vector $e_1$. Extend $e_1$ to a time-independent local $(1,0)$ vector field $V$ with $\nabla^G V=0$ at the contact point. There $A_{j,\delta}[V]$ has nonpositive time derivative and nonnegative spatial Laplacian. Terms involving second derivatives of $V$ vanish because $e_1$ lies in the kernel of $A_{j,\delta}$. Hence at contact
\[
    0\geq(\partial_b-\Delta_g^{\mathbb C})(A_{j,\delta}[V])
      =\mathcal Q_g(A_{j,\delta})[e_1]+\delta e^b>0,
\]
a contradiction. Letting $\delta\downarrow0$ gives $A_j\geq0$. Contraction with $\omega_g$ commutes with the Hodge Laplacian by the K\"ahler identities, so the trace solves the scalar heat equation with initial value $\operatorname{tr}_{\omega_g}B$ and zero boundary values.

(9) To pass to $X$, use the closed quadratic form of the nonnegative Hodge Laplacian
\begin{align*}
    q(B)=\|dB\|_{L^2}^2+\|d^*B\|_{L^2}^2.
\end{align*}
Here $B$ is a real $(1,1)$-form. Each norm uses $G$ and $dV_g$ in the corresponding degree. By completeness, the form domain is the closure of smooth compactly supported forms in the norm $(\|B\|_{L^2}^2+q(B))^{1/2}$. On $D_j$ the Weitzenb\"ock formula gives
\[
    \big|q(B)-\|\nabla^G B\|_{L^2}^2\big|
        \leq C_{D_j}\|B\|_{L^2}^2
\]
for forms compactly supported there, where $C_{D_j}$ depends only on $n$ and $\sup_{\overline{D_j}}|\mathcal R_G|_G$. Thus the form norm and the $H^1$ norm are equivalent on these forms. Their closure is $H^1_0(D_j)$, the form domain for zero Dirichlet data on all components. By zero extension these spaces are nested closed subspaces of the global form domain, and their union is dense since every compact set lies in some $D_j$.

Write $E_j$ for zero extension on $L^2$, $E_j^*$ for restriction, and $\Delta_{\mathrm H,j}^{\mathrm D}$ for the nonnegative Dirichlet Hodge Laplacian on $D_j$. For any real $L^2$ $(1,1)$-form $B_0$, the zero extension of $(I+\Delta_{\mathrm H,j}^{\mathrm D})^{-1}E_j^*B_0$ is the orthogonal projection of $(I+\Delta_{\mathrm H})^{-1}B_0$ onto $E_jH^1_0(D_j)$ in the form norm. Indeed, the two resolvent equations have the same variational identity against tests in this subspace. These projections converge in the form norm by density, so
\[
 \mathsf{S}_j=E_j(I+\Delta_{\mathrm H,j}^{\mathrm D})^{-1}E_j^*
    \longrightarrow \mathsf{S}=(I+\Delta_{\mathrm H})^{-1}
 \quad\text{strongly on }L^2.
\]
The zero-extended resolvents $\mathsf{S}_j$ and the global resolvent $\mathsf{S}$ are nonnegative self-adjoint contractions. For $b>0$ define $m_b(0)=0$ and $m_b(s)=\exp[-b(s^{-1}-1)/2]$ for $0<s\leq1$. Since $\mathsf{S}_j$ vanishes on the orthogonal complement of the range of $E_j$, the spectral theorem gives
\[
 m_b(\mathsf{S}_j)=E_j e^{-b \Delta_{\mathrm H,j}^{\mathrm D}/2}E_j^*,\qquad
 m_b(\mathsf{S})=e^{-b\Delta_{\mathrm H}/2}.
\]
Approximate the continuous function $m_b$ uniformly on $[0,1]$ by polynomials. For each polynomial, strong convergence follows by multiplication, using $\|\mathsf{S}_j\|\leq1$. The approximation error in operator norm is uniform in $j$, which proves strong convergence of the zero-extended heat operators. The same argument applies in degree zero, where $\Delta_{\mathrm H}=-\Delta_G$. Extending by zero commutes with taking the trace, so the zero-extended domain solutions have traces equal to the zero extensions of the scalar Dirichlet solutions. The cone of semipositive forms is closed in $L^2$ and the trace is a bounded map on $L^2$, so both assertions in \eqref{eq:exhaustion-hodge} pass to the limit. Smoothness at positive heat times gives the stated pointwise conclusions.

\textbf{Step 4.} Heat regularization of the current inequality.\par\nopagebreak[3]

(10) Suppose a real Lipschitz function $f$ equals a constant $c$ outside a compact set and $\sq\partial\bpartial f\leq A_0\omega_g$ as currents, with $A_0\geq0$. Since $G$ is complete with nonnegative Ricci curvature, the scalar heat kernel conserves mass. Thus its action on bounded functions gives $H_b f=c+H_b(f-c)$, with $f-c\in L^2$.
For $f_0\in C_c^\infty(X,\R)$ we have
\[
    \sq\partial\bpartial H_b f_0=\mathcal H_b(\sq\partial\bpartial f_0).
\]
Indeed, on the complete manifold $X$ the $L^2$ Hodge heat semigroup commutes with $d$ on the domain of $d$ in each degree. For $f_0$ and $\bpartial f_0$, both smooth and compactly supported, projection onto types $(0,1)$ and $(1,1)$ gives, respectively,
\[
    \bpartial H_b f_0=e^{-b\Delta_{\mathrm H}/2}\bpartial f_0,\qquad
    \partial(e^{-b\Delta_{\mathrm H}/2}\bpartial f_0)
       =e^{-b\Delta_{\mathrm H}/2}\partial\bpartial f_0.
\]
No commutation of $d$ with the Dirichlet heat operators in Step~3 is required.

(11) Fix $b>0$ and a smooth compactly supported semipositive real $(1,1)$-form $B$. Let $\star_G$ be the Hodge star of $G$ and let $\zeta\in C_c^\infty(X,[0,1])$ equal one on a neighborhood of $\operatorname{supp}(f-c)$. With brackets denoting the action of a current on a test form, we claim
\begin{align}
    \big\langle \sq\partial\bpartial H_b(f-c),\star_G B\big\rangle
    &=\big\langle \sq\partial\bpartial(f-c),\zeta\,\star_G(\mathcal H_b B)\big\rangle
    \nonumber\\
    &\leq A_0\int_X\operatorname{tr}_{\omega_g} B\,dV_g .
    \label{eq:exhaustion-heat-order}
\end{align}
Approximate $f-c$ in $L^2$ by smooth real functions compactly supported in $\operatorname{int}\{\zeta=1\}$. For each approximant, (10) and self-adjointness of $\mathcal H_b$ give the equality, since $\zeta=1$ on the support of its Levi form. Both test forms are smooth and compactly supported, so we can move the derivatives onto them and pass to the limit by $L^2$ continuity of $H_b$.
For $A\geq0$ of type $(1,1)$, diagonalization shows that $\star_G A$ is strongly semipositive and $\omega_g\wedge\star_G A=(\operatorname{tr}_{\omega_g}A)dV_g$. By \eqref{eq:exhaustion-hodge}, testing the current bound against $\zeta\,\star_G(\mathcal H_b B)$ thus gives the upper bound
\[
   A_0\int_X\zeta H_b(\operatorname{tr}_{\omega_g}B)\,dV_g
      \leq A_0\int_X\operatorname{tr}_{\omega_g}B\,dV_g
\]
by symmetry and conservation of mass. Taking $B=\sq\xi\wedge\bar\xi$ in \eqref{eq:exhaustion-heat-order} for arbitrary compactly supported smooth $(1,0)$-forms $\xi$ gives $\sq\partial\bpartial H_b f\leq A_0\omega_g$ pointwise by smoothness. Since $c_L=1$ outside $\overline{B_g(o,2L)}$, we obtain
\begin{align}
    \sq\partial\bpartial H_bc_L\leq \frac{A_\eta}{L^2}\omega_g
    \qquad (L\geq1,\ b>0).
    \label{eq:exhaustion-smoothed-upper}
\end{align}

\textbf{Step 5.} Uniform approximation by the heat operator.\par\nopagebreak[3]

(12) For heat time $b>0$, let $H_b(x,y)$ denote the kernel of $H_b$ with respect to $dV_g$. The Li--Yau heat kernel bound~\cite[Corollary~3.1]{LiYau86} and Bishop--Gromov volume comparison give
\begin{align*}
    H_b(x,y)\leq
    \frac{C_{\mathrm{heat},n}}{\operatorname{Vol}_g B_g(x,\sqrt b)}
    \exp\bigl(-c_{\mathrm{heat},n} d_g(x,y)^2/b\bigr),
\end{align*}
and
\begin{align*}
	\int_X d_g(x,y) H_b(x,y)\,dV_g(y)\leq M_{n,1}\sqrt b .
\end{align*}
The constants in these bounds depend only on $n$. For the second inequality, integrate the first on $B_g(x,\sqrt b)$ and on the annuli with inner and outer radii $2^j\sqrt b$ and $2^{j+1}\sqrt b$, $j\geq0$. Relative to the volume in the denominator, the volume factor on the $j$th annulus is at most $2^{2n(j+1)}$, while its Gaussian factor is at most $e^{-c_{\mathrm{heat},n}4^j}$. The extra factor $2^{j+1}\sqrt b$ from distance thus gives a summable bound. The real heat time is $b/2$. Bishop--Gromov comparison absorbs the resulting fixed change of radius into the constants.

(13) For a parameter $\varepsilon>0$, set $\widetilde c_L=H_{\varepsilon L^2}c_L$. Positivity, conservation of mass, and \eqref{eq:exhaustion-lipschitz} give
\begin{align}
    0\leq \widetilde c_L\leq 1,\qquad
    |\widetilde c_L(x)-c_L(x)|
    &\leq \frac{4\|\eta'\|_\infty}{L}
        \int_X d_g(x,y)H_{\varepsilon L^2}(x,y)\,dV_g(y)
      \leq C_{n,\eta}\sqrt{\varepsilon}.
    \label{eq:exhaustion-heat-error}
\end{align}
Here $C_{n,\eta}=4\|\eta'\|_\infty M_{n,1}$. Fix $\varepsilon=1/(64(1+C_{n,\eta})^2)$, so that $C_{n,\eta}\sqrt{\varepsilon}<1/8$. This fixes the heat scale for all $L$.

\textbf{Step 6.} Two-sided Levi and gradient bounds.\par\nopagebreak[3]

(14) We derive the lower Levi bound and obtain smooth cutoffs which are constant off the desired annuli. Put $W_L(\cdot,b)=H_b c_L$. The functions $1+W_L$ and $2-W_L$ are positive solutions of the scalar heat equation and take values in $[1,2]$. For either solution $U$, with spatial derivatives taken at fixed $b$, the Li--Yau differential estimate~\cite[Theorem~1.3(i)]{LiYau86} has the form
\begin{align*}
    \tfrac12|\nabla^G\log U|_G^2-\partial_b\log U\leq n/b,\qquad b>0.
\end{align*}
The real heat time is $b/2$. To justify the estimate without assuming smoothness of $c_L$, start at heat time $0<b_0<b$ with right-hand side $n/(b-b_0)$ and let $b_0\downarrow0$. Dropping the squared gradient gives $\partial_b\log U\geq-n/b$. The two choices of $U$ give $-n(1+W_L)/b\leq\partial_b W_L\leq n(2-W_L)/b$, hence $|\partial_b W_L|\leq2n/b$. Substitution gives
\[
    |\partial W_L|_g^2
    =\tfrac12 U^2|\nabla^G\log U|_G^2
    \leq nU^2/b+U\partial_b U\leq 8n/b .
\]
Set $C_{n,\varepsilon}=\max\{2n/\varepsilon,\sqrt{8n/\varepsilon}\}$. Evaluating the estimates at $b=\varepsilon L^2$ and using $\partial_b W_L=\Delta_g^{\mathbb C} W_L$ and $\widetilde c_L=W_L(\cdot,\varepsilon L^2)$ gives
\begin{align*}
    |\Delta_g^{\mathbb C} \widetilde c_L|\leq C_{n,\varepsilon} L^{-2},
    \qquad
    |\partial \widetilde c_L|_g\leq C_{n,\varepsilon}L^{-1}.
\end{align*}

(15) By \eqref{eq:exhaustion-smoothed-upper}, every eigenvalue of $\sq\partial\bpartial \widetilde c_L$ relative to $\omega_g$ is at most $A_\eta L^{-2}$. The sum of these eigenvalues is $\Delta_g^{\mathbb C}\widetilde c_L\geq-C_{n,\varepsilon}L^{-2}$. Subtracting the upper bounds for the other $n-1$ eigenvalues gives a lower bound for each eigenvalue. Thus, with $C_{\mathrm{Levi}}=\max\{A_\eta,C_{n,\varepsilon}+(n-1)A_\eta\}$, we have
\begin{align*}
    -C_{\mathrm{Levi}} L^{-2}\omega_g\leq\sq\partial\bpartial \widetilde c_L\leq C_{\mathrm{Levi}} L^{-2}\omega_g .
\end{align*}

(16) Choose a fixed smooth nondecreasing function $\theta\colon\R\to[0,1]$ with $\theta=0$ on $(-\infty,1/4]$ and $\theta=1$ on $[3/4,\infty)$. Put $v_L=\theta(\widetilde c_L)$. By \eqref{eq:exhaustion-heat-error}, $\widetilde c_L<1/4$ at every point with $r\leq L$ and $\widetilde c_L>3/4$ at every point with $r\geq2L$. Consequently $v_L$ is identically zero on $\{r\leq L\}$ and identically one on $\{r\geq2L\}$. It is locally constant at the boundary points of these sets as well, by the strict inequalities and continuity of $\widetilde c_L$. Since
\begin{align*}
    \sq\partial\bpartial v_L
    =\theta'(\widetilde c_L)\sq\partial\bpartial \widetilde c_L
      +\theta''(\widetilde c_L)\sq\partial \widetilde c_L\wedge\bpartial \widetilde c_L,
\end{align*}
we have
\begin{align}
    |\partial v_L|_g\leq C_v/L,\qquad
    -C_v L^{-2}\omega_g\leq\sq\partial\bpartial v_L\leq C_v L^{-2}\omega_g .
    \label{eq:exhaustion-annuli}
\end{align}
The constant $C_v$ depends only on $n$ and the fixed choices of $\eta$, $\varepsilon$, and $\theta$.

\textbf{Step 7.} The dyadic sum and its estimates.\par\nopagebreak[3]

(17) Define the exhaustion by the dyadic sum
\begin{align*}
    u(x)=1+\sum_{j=0}^{\infty}2^j v_{2^j}(x).
\end{align*}
This sum is locally finite, since $v_{2^j}$ vanishes wherever $r\leq2^j$. We have $1\leq u(x)\leq1+\sum_{j\geq0,\,2^j<r(x)}2^j\leq1+2r(x)$. If $r(x)\geq2$, choose $j\geq0$ with $r(x)/4<2^j\leq r(x)/2$. Then $v_{2^j}(x)=1$ and $u(x)\geq1+r(x)/4$. Together with $u\geq1$, this proves the two-sided growth bound for $u$. The sublevel sets of $u$ are contained in bounded $G$-balls. Their closures are compact by completeness, which proves that $u$ is an exhaustion. This is the dyadic heat smoothing construction used in the uniformization preprint~\cite[Proposition~2.1(iv) and Section~2.3]{OpenAI26}.

(18) At a given point only scales with $2^j<r(x)<2^{j+1}$ can contribute to the derivatives of $u$. There is at most one such scale. If $L=2^j$ is that scale, then $1+r(x)\leq3L$ since $L\geq1$. Thus \eqref{eq:exhaustion-annuli} gives $|\partial u|_g\leq C_v$ and
\begin{align*}
    -\frac{3C_v}{1+r}\omega_g
    \leq\sq\partial\bpartial u
    \leq\frac{3C_v}{1+r}\omega_g.
\end{align*}
By $u\leq1+2r$, we have $(1+r)^{-1}\leq2/u$. This proves the gradient and Levi bounds with any $C_u\geq\max\{4,6C_v\}$, which also suffices for the growth bound.

(19) Finally, $\sq\partial\bpartial u^2=2u\sq\partial\bpartial u+2\sq\partial u\wedge\bpartial u$, so (18) bounds the absolute values of the eigenvalues of $\sq\partial\bpartial u^2$ relative to $\omega_g$ by $12C_v+2C_v^2$. We may thus take $C_u=\max\{4,12C_v+2C_v^2\}$ throughout the lemma. For $\chi_L$ the formulas are
\begin{align*}
    \partial\chi_L&=L^{-1}\chi'(u/L)\partial u,\\
    \sq\partial\bpartial\chi_L
    &=L^{-1}\chi'(u/L)\sq\partial\bpartial u
      +L^{-2}\chi''(u/L)\sq\partial u\wedge\bpartial u .
\end{align*}
On the support of $\chi'(u/L)$ we have $u\geq a_0 L$, so the first term in the second line is bounded in absolute value by $C_u\|\chi'\|_\infty a_0^{-1} L^{-2}\omega_g$. The second term is bounded by $C_u^2\|\chi''\|_\infty L^{-2}\omega_g$. Thus both cutoff estimates hold with
\[
    C_\chi=C_u\max\{1,a_0^{-1}\}\|\chi'\|_\infty+C_u^2\|\chi''\|_\infty .
\]
\eproof

\subsubsection{Holomorphic sections $\sigma$ of the canonical bundle}

\blemma\label{canonical-sections}
Let $K_X=\bigwedge^n T^{*(1,0)}X$ be the canonical bundle, equipped with the Hermitian norm $|\cdot|_g$ induced by $g$. Under the standing assumptions of this section, for each point $p\in X$ there exist $\sigma\in H^0(X,K_X)$ and constants $a_p>0$ and $C_\sigma>0$ with the following properties.

(1) $\sigma(p)\ne 0$.

(2) The weighted integral
\begin{align}
    I_\sigma=\int_X |\sigma|_g^2 e^{-a_p\psi}\,\frac{\omega_g^n}{n!}
    \label{eq:canonical-weighted-integral}
\end{align}
is finite.

(3) For all $x\in X$,
\begin{align}
    \log|\sigma(x)|_g^2\leq C_\sigma(1+r(x)).
    \label{eq:canonical-pointwise-growth}
\end{align}
We set $\log|\sigma|_g^2=-\infty$ at the zeros of $\sigma$.

(4) As currents on $X$,
\begin{align}
    \sq\partial\bpartial\log|\sigma|_g^2
    &=2\pi[\operatorname{div}(\sigma)]+\Ric(\omega_g)
    \geq \Ric(\omega_g).
    \label{eq:canonical-poincare-lelong}
\end{align}
Here $[\operatorname{div}(\sigma)]$ is the current of integration over the zero divisor, counted with multiplicity.

The constant $a_p$ can be chosen using only $n$, the local coordinates and cutoff at $p$, the metric $g$ on the transition region of the cutoff, and a positive lower bound there for the Levi form of $\psi$ relative to $\omega_g$. The constant $C_\sigma$ can be chosen in terms of $n$, $a_p$, $C_\psi$, $I_\sigma$, and $\operatorname{Vol}_g B_g(o,1)$.
\elemma

\bproof
Write $dV_g=\omega_g^n/n!$. We use weighted holomorphic interpolation as in \cite[Proposition~2.1(iii) and Section~2.1]{OpenAI26}.

\textbf{Step 1.} Local interpolation data.\par\nopagebreak[3]

(1) Choose a relatively compact holomorphic coordinate ball $U$ centered at $p$, with coordinates $z=(z^1,\ldots,z^n)$ satisfying $z(p)=0$ and $|z|<1/2$ on $U$.

(2) Take $\chi_p\in C_c^\infty(U,[0,1])$ equal to one on a neighborhood of $p$. Let $\tau=dz^1\wedge\cdots\wedge dz^n$ and extend $s_0=\chi_p\tau$ by zero to a smooth section of $K_X$ on $X$. Then $\beta=\bpartial s_0$ is a smooth $\bpartial$-closed $(n,1)$-form with compact support disjoint from a neighborhood of $p$. If $v$ solves $\bpartial v=\beta$ and vanishes at $p$, then $\sigma=s_0-v$ satisfies $\sigma(p)=\tau(p)\ne0$.

\textbf{Step 2.} A uniform weighted solution.\par\nopagebreak[3]

(3) For $0<\delta<1/2$ and a constant $a_p>0$ to be fixed below, set
\begin{align*}
    \Phi_\delta=a_p\psi+n\chi_p\log(|z|^2+\delta^2),
\end{align*}
where the second term is extended by zero outside $U$. Let $A_p=\operatorname{supp}d\chi_p\Subset U\setminus\{p\}$. It contains $\operatorname{supp}\beta$ and the supports of all second derivatives of $\chi_p$. On this compact set $|z|$ is bounded away from zero, so the logarithm and its first two derivatives are bounded uniformly in $\delta$. The term $n\chi_p\sq\partial\bpartial\log(|z|^2+\delta^2)$ is semipositive. All other terms in the Levi form of $n\chi_p\log(|z|^2+\delta^2)$ are supported in $A_p$ by the product rule. Thus there exists a constant $M_p\geq0$, depending only on $n$, the coordinate and cutoff data, and $g$ on $A_p$, such that
\begin{align*}
    \sq\partial\bpartial\bigl(n\chi_p\log(|z|^2+\delta^2)\bigr)
        \geq -M_p\omega_g \qquad\text{on }A_p
\end{align*}
for all $0<\delta<1/2$, while the same Levi form is semipositive on $X\setminus A_p$. Since $\psi$ is smooth and strictly plurisubharmonic, there exists $\lambda_p>0$ such that $\sq\partial\bpartial\psi\geq\lambda_p\omega_g$ on $A_p$. Fix $a_p=(1+M_p)/\lambda_p$, independently of $\delta$. Then $\Phi_\delta$ is smooth and strictly plurisubharmonic on $X$, and
\begin{align*}
    \sq\partial\bpartial\Phi_\delta\geq\omega_g
        \qquad\text{on }A_p\supset\operatorname{supp}\beta .
\end{align*}

(4) We verify the hypotheses of the $L^2$ estimate of H\"ormander type in \cite[Theorem~4.1]{Demailly82} on $(X,\omega_g)$ for the trivial line bundle with Hermitian metric $e^{-\Phi_\delta}$.
Let $\Lambda_{\omega_g}=\sq g^{i\bar j}I_i\circ I_{\bar j}$ be the adjoint of exterior multiplication by $\omega_g$, where $I_i$ and $I_{\bar j}$ denote contraction with $\partial_i$ and $\partial_{\bar j}$, respectively. Set
\begin{align*}
	B_\delta=[(\sq\partial\bpartial\Phi_\delta)\wedge\cdot,\Lambda_{\omega_g}]
\end{align*}
on $(n,1)$-forms. In a $g$-unitary coframe $(\theta^i)$ diagonalizing $\sq\partial\bpartial\Phi_\delta$ with eigenvalues $\nu_i$ relative to $\omega_g$, the form $\theta^1\wedge\cdots\wedge\theta^n\wedge\bar\theta^j$ has $B_\delta$-eigenvalue $\nu_j$. Indeed, exterior multiplication by the Levi form kills this basis element, and after applying $\Lambda_{\omega_g}$ only the $j$th summand of the Levi form contributes. Thus $B_\delta>0$ on $X$ and $B_\delta\geq\operatorname{Id}$ on $\operatorname{supp}\beta$. On this support $e^{-\Phi_\delta}$ is bounded above independently of $\delta$. This suffices for uniform bounds on the weighted squared norm of $\beta$ and the inverse-curvature integral below. Since $g$ is complete, the estimate gives an $(n,0)$-form $v_\delta$ solving $\bpartial v_\delta=\beta$ in distributions and satisfying
\begin{align}
    \int_X |v_\delta|_g^2 e^{-\Phi_\delta}\,dV_g
    &\leq \int_X \langle B_\delta^{-1}\beta,\beta\rangle_g
                 e^{-\Phi_\delta}\,dV_g
    \leq E_p .
    \label{eq:canonical-uniform-correction}
\end{align}
Indeed, the right-hand integrand is bounded by $|\beta|_g^2 e^{-\Phi_\delta}$ on its compact support. Write $d_p=\min_{A_p}|z|>0$ and $m_p=\min_{A_p}\psi$. Since $0<|z|^2+\delta^2<1$ and $0\leq\chi_p\leq1$, on $A_p$ we have $e^{-\Phi_\delta}\leq e^{-a_p m_p}d_p^{-2n}$. We may therefore take
\begin{align*}
    E_p=e^{-a_p m_p}d_p^{-2n}\int_{A_p}|\beta|_g^2\,dV_g,
\end{align*}
which is independent of $\delta$.

\textbf{Step 3.} Removal of the regularization.\par\nopagebreak[3]

(5) On $U$ we have $|z|^2+\delta^2<1$, so $\Phi_\delta\leq a_p\psi$ on $X$. It follows from \eqref{eq:canonical-uniform-correction} that the family $v_\delta$ is bounded in $L^2(X,K_X;e^{-a_p\psi}dV_g)$. Along a sequence $\delta_j\downarrow0$, pass to a weakly convergent subsequence, still denoted by $v_{\delta_j}$, with limit $v$ in this space. On every compact subset $e^{-a_p\psi}$ is bounded above and bounded away from zero. Consequently the weak convergence implies distributional convergence locally, and $\bpartial v=\beta$.

(6) Put $\Phi=a_p\psi+n\chi_p\log|z|^2$, with the logarithmic term extended by zero outside $U$. For fixed $m$ and $j\geq m$ we have
\[
    e^{-a_p\psi}\leq e^{-\Phi_{\delta_m}}\leq e^{-\Phi_{\delta_j}},
    \qquad e^{-\Phi_{\delta_m}}\leq\delta_m^{-2n}e^{-a_p\psi}.
\]
Thus $e^{-a_p\psi}$ and $e^{-\Phi_{\delta_m}}$ define equivalent $L^2$ norms for fixed $m$. Hence the subsequence in (5) converges weakly to $v$ also for the weight $e^{-\Phi_{\delta_m}}$. For this weight the squared norm of $v_{\delta_j}$ is at most $E_p$ for all $j\geq m$ by \eqref{eq:canonical-uniform-correction}. Weak lower semicontinuity gives
\begin{align*}
    \int_X |v|_g^2 e^{-\Phi_{\delta_m}}\,dV_g\leq E_p .
\end{align*}
Since $e^{-\Phi_{\delta_m}}\uparrow e^{-\Phi}$ almost everywhere, monotone convergence yields
\begin{align*}
    \int_X |v|_g^2 e^{-\Phi}\,dV_g\leq E_p .
\end{align*}

(7) On a smaller coordinate ball about $p$ where $\chi_p=1$ and $\beta=0$, the distributional equation implies $v=f_v(z)\tau$ for a holomorphic function $f_v$. The factor $|\tau|_g^2e^{-a_p\psi}dV_g$ is a smooth positive density, bounded below by a positive multiple of the Euclidean volume measure $d\lambda$ on a sufficiently small closed coordinate ball. Thus for some $\epsilon>0$ we obtain
\begin{align*}
    \int_{|z|<\epsilon}|f_v(z)|^2|z|^{-2n}\,d\lambda(z)<\infty .
\end{align*}
If $f_v(0)\ne0$, then after decreasing $\epsilon$ we have $|f_v(z)|\geq |f_v(0)|/2$ on this ball, whereas the radial integral $\int_0^\epsilon s^{2n-1}s^{-2n}\,ds$ diverges at zero. Hence $v(p)=0$. The $(n,0)$-form $\sigma=s_0-v$ is distributionally $\bpartial$-closed and therefore has a holomorphic representative on $X$. It satisfies $\sigma(p)=\tau(p)\ne0$. For $I_\sigma$ in \eqref{eq:canonical-weighted-integral} we have
\begin{align*}
    I_\sigma\leq 2\int_X |s_0|_g^2 e^{-a_p\psi}\,dV_g+2E_p<\infty ,
\end{align*}
since $s_0$ has compact support and $e^{-a_p\psi}\leq e^{-\Phi}$ almost everywhere.

\textbf{Step 4.} Currents and the squared norm.\par\nopagebreak[3]

(8) In any holomorphic coordinates, write $\sigma=f\,dz^1\wedge\cdots\wedge dz^n$. By the induced metric on $K_X$,
\begin{align*}
    \log|\sigma|_g^2=\log|f|^2-\log\det(g_{i\bar j}).
\end{align*}

(9) On a connected coordinate neighborhood $f$ is not identically zero, since $X$ is connected and $\sigma(p)\ne0$. Thus $\log|f|^2$ is locally integrable. With the convention $\Ric(\omega_g)=-\sq\partial\bpartial\log\det(g_{i\bar j})$, the Poincar\'e--Lelong formula $\sq\partial\bpartial\log|f|^2=2\pi[\operatorname{div}(f)]$ gives \eqref{eq:canonical-poincare-lelong}.

(10) Since $\Ric(\omega_g)\geq0$, the smooth term in (8) is plurisubharmonic. The same holds for $\log|f|^2$ with value $-\infty$ at the zeros of $f$. Thus $w=\log|\sigma|_g^2$ is plurisubharmonic on $X$. Away from the zeros of $\sigma$ we have
\begin{align*}
    \sq\partial\bpartial|\sigma|_g^2
    =e^w\bigl(\sq\partial\bpartial w+\sq\partial w\wedge\bpartial w\bigr)
    \geq0 .
\end{align*}
This inequality extends by continuity across the zero set since $|\sigma|_g^2$ is smooth and $\sigma$ is nonzero on a dense open set. In particular $|\sigma|_g^2$ is a nonnegative subharmonic function for the real Riemannian metric associated with $\omega_g$.

\textbf{Step 5.} Pointwise growth.\par\nopagebreak[3]

(11) The real metric $G$ is complete with nonnegative Ricci curvature. Apply the Li--Schoen mean value inequality \cite[Theorem~2.1]{LiSchoen84} with exponent one to $|\sigma|_g^2$ on the unit ball about $x$. With a constant $C_{\mathrm{mv}}(n)$ depending only on the dimension, we obtain
\begin{align*}
    |\sigma(x)|_g^2
    &\leq \frac{C_{\mathrm{mv}}(n)}{\operatorname{Vol}_g B_g(x,1)}
             \int_{B_g(x,1)} |\sigma(y)|_g^2\,dV_g(y)\\
    &\leq \frac{C_{\mathrm{mv}}(n)e^{a_p C_\psi(2+r(x))} I_\sigma}
                {\operatorname{Vol}_g B_g(x,1)} .
\end{align*}
In the second inequality we used $\psi(y)\leq C_\psi(1+r(y))\leq C_\psi(2+r(x))$ for $y\in B_g(x,1)$.

(12) By Bishop--Gromov comparison and the inclusion $B_g(o,1)\subset B_g(x,1+r(x))$,
\begin{align*}
    \operatorname{Vol}_g B_g(x,1)
    &\geq (1+r(x))^{-2n}\operatorname{Vol}_g B_g(x,1+r(x))\\
    &\geq (1+r(x))^{-2n}\operatorname{Vol}_g B_g(o,1).
\end{align*}
Set
\begin{align*}
    A_\sigma=\max\left\{1,\frac{C_{\mathrm{mv}}(n)I_\sigma}
                                 {\operatorname{Vol}_g B_g(o,1)}\right\}.
\end{align*}
We obtain $|\sigma(x)|_g^2\leq A_\sigma e^{a_p C_\psi(2+r(x))}(1+r(x))^{2n}$. Taking logarithms and using $\log(1+r(x))\leq r(x)$ proves \eqref{eq:canonical-pointwise-growth} with, for instance, $C_\sigma=\log A_\sigma+2a_p C_\psi+2n$. This constant is independent of $x$.
\eproof

\subsubsection{Ball-average estimates}

\blemma\label{ball-average-estimates}
Choose $\sigma\in H^0(X,K_X)$ as in Lemma~\ref{canonical-sections} with $p=o$, so that $\sigma(o)\ne0$. Write
\begin{align*}
    w=\log|\sigma|_g^2,\qquad
    R_{\omega_g}=\operatorname{tr}_{\omega_g}\Ric(\omega_g),\qquad
    dV_g=\frac{\omega_g^n}{n!}.
\end{align*}
There exist constants $C_{\mathrm{log}}$ and $C_{\mathrm{scal}}$ such that for every radius $L\geq1$ the following estimates hold.

(1) The average of $|w|$ satisfies
\begin{align}
    \frac{1}{\operatorname{Vol}_g B_g(o,L)}
    \int_{B_g(o,L)} |w|\,dV_g
    \leq C_{\mathrm{log}}L .
    \label{eq:ball-average-log-norm}
\end{align}

(2) The average of the initial complex scalar curvature satisfies
\begin{align}
    \frac{1}{\operatorname{Vol}_g B_g(o,L)}
    \int_{B_g(o,L)} R_{\omega_g}\,dV_g
    \leq \frac{C_{\mathrm{scal}}}{L}.
    \label{eq:ball-average-scalar-curvature}
\end{align}
The constant $C_{\mathrm{log}}$ depends only on $n$, $C_\sigma$, and $|w(o)|$. The constant $C_{\mathrm{scal}}$ can be chosen in terms of $n$, $C_{\mathrm{log}}$, $C_u$, and the fixed cutoff profile used in the proof. Both constants are independent of $L$.
\elemma

\bproof
Use the initial metric and the heat-time normalization from Lemma~\ref{exhaustion}. In particular,
$\Delta_g^{\mathbb C}=\operatorname{tr}_{\omega_g}\sq\partial\bpartial$.

\textbf{Step 1.} Subharmonic regularization.\par\nopagebreak[3]

(1) By Lemma~\ref{canonical-sections}, $w$ is locally integrable, $w(o)$ is finite, and $w\leq C_\sigma(1+r)$ on $X$. The inequality $\HBSC(\omega_g)\geq0$ implies $\Ric(\omega_g)\geq0$ and $R_{\omega_g}\geq0$. Equation~\eqref{eq:canonical-poincare-lelong} gives
\begin{align*}
    \sq\partial\bpartial w-\Ric(\omega_g)
      =2\pi[\operatorname{div}(\sigma)]\geq0
\end{align*}
as currents. In particular $w$ is plurisubharmonic.

(2) For an integer $m\geq1$ set $w_m=\log(|\sigma|_g^2+e^{-m})$. On the complement of the zeros of $\sigma$ we have $w_m=F_m(w)$ with $F_m(s)=\log(e^s+e^{-m})$. Since $F_m'\geq0$ and $F_m''\geq0$, the identity
\begin{align*}
    \sq\partial\bpartial w_m
    =F_m'(w)\sq\partial\bpartial w
      +F_m''(w)\sq\partial w\wedge\bpartial w
\end{align*}
shows that its left-hand side is semipositive there. This inequality extends to all of $X$ by the smoothness of $w_m$ and the density of the complement of the zero set. Thus $\Delta_g^{\mathbb C}w_m\geq0$. Writing $w_m^\pm=\max\{\pm w_m,0\}$ and similarly for $w^\pm$, we have
\begin{align*}
    w_m\geq-m,\qquad
    w_m\downarrow w,\qquad
    w_m^+\leq w^++\log 2\leq C_+(1+r),
    \qquad C_+=C_\sigma+\log 2.
\end{align*}
Indeed, $\log(e^s+e^{-m})\leq\max\{s,0\}+\log 2$ off the zero set, and $w_m=-m$ on the zero set. In particular $|w_m|\leq m+C_+(1+r)$.

\textbf{Step 2.} Heat solution and initial trace.\par\nopagebreak[3]

(3) Let $H_b(x,y)$ be the heat kernel of $\Delta_g^{\mathbb C}$ with respect to $dV_g$. As in Lemma~\ref{exhaustion}, it has mass one. By the Li--Yau estimates \cite[Corollary~3.1 and Theorem~4.1]{LiYau86}, there exist positive constants $k_n,K_n$ depending only on $n$ such that
\begin{align}
    \frac{k_n\,\exp\!\bigl(-K_n d_g(x,y)^2/b\bigr)}
         {\operatorname{Vol}_g B_g(x,\sqrt b)}
    &\leq H_b(x,y)
    \leq
    \frac{K_n\,\exp\!\bigl(-k_n d_g(x,y)^2/b\bigr)}
         {\operatorname{Vol}_g B_g(x,\sqrt b)}
    \qquad (b>0).
    \label{eq:ball-average-gaussian-bounds}
\end{align}
The constant change of scale from the real heat time $b/2$ to $b$ is absorbed in $k_n$ and $K_n$ by Bishop--Gromov comparison. To pass from a symmetric two-ball volume factor to the displayed form, the ratio of the volumes of the two balls of radius $\sqrt b$ centered at $x$ and $y$, in either order, is at most $(1+d_g(x,y)/\sqrt b)^{2n}$. This follows from ball inclusion and volume comparison. Such factors can be absorbed by changing the Gaussian constants.

(4) For $j=1,2$ there are constants $M_{n,j}$ depending only on $n$ and $j$ such that
\begin{align}
    \int_X d_g(x,y)^j H_b(x,y)\,dV_g(y)\leq M_{n,j}b^{j/2}.
    \label{eq:ball-average-heat-moments}
\end{align}
The case $j=1$ is the first moment estimate in Step~5 of the proof of Lemma~\ref{exhaustion}. For $j=2$, decompose $X$ into the annuli $\ell\sqrt b\leq d_g(x,y)<(\ell+1)\sqrt b$, $\ell=0,1,\ldots$. Their volumes are at most $(\ell+1)^{2n}\operatorname{Vol}_g B_g(x,\sqrt b)$ by Bishop--Gromov comparison. Thus \eqref{eq:ball-average-gaussian-bounds} gives the second moment bound with
$M_{n,2}=K_n\sum_{\ell=0}^{\infty}(\ell+1)^{2n+2}e^{-k_n\ell^2}<\infty$.

(5) The bounds on $w_m$ and the first moment bound in \eqref{eq:ball-average-heat-moments} show that the integral
$(H_b w_m)(x)=\int_X H_b(x,y)w_m(y)\,dV_g(y)$ converges absolutely. We verify that this is a heat solution with initial value $w_m$. Fix $m$ and set $w_{m,N}=\min\{w_m,N\}$ for $N\geq1$. For a nonempty compact set $K\subset X$ write $r_K=\sup_{x\in K}r(x)$. If $x\in K$ and $w_m(y)>N$, then
\begin{align*}
    N<C_+\bigl(1+r_K+d_g(x,y)\bigr).
\end{align*}
In particular $d_g(x,y)>D_{N,K}:=N/C_+-1-r_K$, which is positive for large $N$. The difference $w_m-w_{m,N}$ vanishes off $\{w_m>N\}$ and is bounded there by $C_+(1+r_K+d_g(x,y))$. For $D_{N,K}>0$ and $x\in K$, the second moment gives
\begin{align*}
    0\leq (H_b w_m)(x)-(H_b w_{m,N})(x)
    &\leq C_+ M_{n,2} b
      \left(\frac{1+r_K}{D_{N,K}^2}+\frac{1}{D_{N,K}}\right).
\end{align*}
Indeed, for $d=d_g(x,y)>D_{N,K}$ we have $1\leq d^2/D_{N,K}^2$ and $d\leq d^2/D_{N,K}$. Thus the convergence as $N\to\infty$ is uniform on $K\times(0,b_*]$ for each $0<b_*<\infty$.
For fixed $m,N$, multiply $w_{m,N}$ by cutoffs in $[0,1]$ equal to one on $B_g(o,j)$ and vanishing outside $B_g(o,2j)$. These $L^2$ data give heat solutions differing from $H_b w_{m,N}$ on $K\times(0,b_*]$ by at most $\max\{m,N\}M_{n,2}b_* /(j-r_K)^2$ for $j>r_K$, by the second moment. Both limits, first $j\to\infty$ and then $N\to\infty$, are locally uniform. Hence $H_b w_m$ solves the heat equation in distributions and is smooth for $b>0$ by interior regularity.

(6) Let $\mu_{m,K}$ be a modulus of continuity of $w_m$ on the closed $1$-neighborhood of $K$, compact by completeness. For $x\in K$, conservation of mass expresses $(H_b w_m)(x)-w_m(x)$ as the integral of $w_m(y)-w_m(x)$ against the heat kernel. For $0<\delta\leq1$ the absolute difference is at most $\mu_{m,K}(\delta)$ on $B_g(x,\delta)$. Outside this ball we use
\begin{align*}
    |w_m(y)-w_m(x)|\leq C_{m,K,\sigma}\bigl(1+d_g(x,y)\bigr),
\end{align*}
where we may take $C_{m,K,\sigma}=2m+2C_+(1+r_K)$. Applying the second moment on that region yields
\begin{align*}
    \sup_{x\in K}|(H_b w_m)(x)-w_m(x)|
    \leq\mu_{m,K}(\delta)+C_{m,K,\sigma}M_{n,2}b
            \bigl(\delta^{-2}+\delta^{-1}\bigr).
\end{align*}
First let $b\downarrow0$ and then let $\delta\downarrow0$. Thus, setting $H_0 w_m=w_m$ gives a continuous extension to $b=0$, with convergence uniform on compact sets for fixed $m$. We also have $H_bw_m\geq-m$ by positivity and conservation of mass.

\textbf{Step 3.} Comparison with the initial function.\par\nopagebreak[3]

(7) We prove $w_m(o)\leq (H_b w_m)(o)$ for all $b>0$. By Lemma~\ref{exhaustion}, the choice $A_u=nC_u$ gives $\Delta_g^{\mathbb C}u^2\leq A_u$ on $X$. Fix $\varepsilon>0$ and a finite heat time $b_*>0$. The function $H_bw_m+\varepsilon(u^2+A_u b)$ is a supersolution on $X\times(0,b_*]$, since
\begin{align*}
    (\partial_b-\Delta_g^{\mathbb C})
    \bigl(H_bw_m+\varepsilon(u^2+A_u b)\bigr)
    =\varepsilon\bigl(A_u-\Delta_g^{\mathbb C}u^2\bigr)\geq0 .
\end{align*}

(8) The time-independent $w_m$ is a subsolution. By Sard's theorem choose a regular value $S>u(o)$ of $u$ sufficiently large that
\begin{align*}
    \varepsilon S^2-m\geq C_+C_u S .
\end{align*}
Let $\Omega$ be the component of $\{u<S\}$ containing $o$. It has compact closure and smooth boundary contained in $\{u=S\}$. On the initial face the supersolution has value $w_m+\varepsilon u^2$ by Step~2. On the lateral boundary it is at least $-m+\varepsilon S^2$, while $w_m\leq C_+(1+r)\leq C_+C_u S$ there. The parabolic maximum principle on $\Omega\times[0,b_*]$ gives
\begin{align*}
    w_m(o)\leq (H_b w_m)(o)+\varepsilon(u(o)^2+A_u b)
    \qquad (0\leq b\leq b_*).
\end{align*}
The estimate at $o$ is independent of $S$. Let $\varepsilon\downarrow0$ with $m$ and $b_*$ fixed. Since $b_*$ is arbitrary, this proves the comparison.

\textbf{Step 4.} The logarithmic norm average.\par\nopagebreak[3]

(9) For a radius $L\geq1$ take $b=L^2$ in the comparison. The first moment and the upper bound for $w_m^+$ give
\begin{align*}
    (H_{L^2}w_m^+)(o)&\leq C_+\bigl(1+M_{n,1}L\bigr),\\
    (H_{L^2}w_m^-)(o)
       &=(H_{L^2}w_m^+)(o)-(H_{L^2}w_m)(o)\\
       &\leq C_+\bigl(1+M_{n,1}L\bigr)+|w(o)| .
\end{align*}
In the last line we used $(H_{L^2}w_m)(o)\geq w_m(o)\geq w(o)$. By \eqref{eq:ball-average-gaussian-bounds}, on $B_g(o,L)$ we have
\begin{align*}
    H_{L^2}(o,y)
       &\geq\frac{\kappa_n}{\operatorname{Vol}_g B_g(o,L)},
       \qquad \kappa_n=k_n e^{-K_n}>0 .
\end{align*}

(10) Integrating the kernel lower bound against $w_m^-\geq0$ on the ball gives
\[
    \frac{1}{\operatorname{Vol}_g B_g(o,L)}
       \int_{B_g(o,L)} w_m^-\,dV_g
    \leq \kappa_n^{-1}(H_{L^2}w_m^-)(o)
    \leq \kappa_n^{-1}\bigl(C_+(1+M_{n,1})+|w(o)|\bigr)L .
\]
For fixed $L$, monotone convergence gives the same bound for $w^-$ since $w_m^-\uparrow w^-$. On this ball $w^+\leq C_\sigma(1+L)\leq2C_\sigma L$. Adding the two bounds proves \eqref{eq:ball-average-log-norm} with
\begin{align*}
    C_{\mathrm{log}}
      =2C_\sigma+\kappa_n^{-1}\bigl(C_+(1+M_{n,1})+|w(o)|\bigr).
\end{align*}
This proves the logarithmic norm estimate by the heat comparison used in \cite[Proposition~2.1(v) and Section~2.3]{OpenAI26}.

\textbf{Step 5.} The initial scalar curvature average.\par\nopagebreak[3]

(11) Fix a smooth scalar cutoff $\vartheta$ with $0\leq\vartheta\leq1$, $\vartheta=1$ on $(-\infty,2C_u]$, and $\vartheta=0$ on $[4C_u,\infty)$. For each radius $L\geq1$ put $\chi_L=\vartheta(u/L)$ and $c_u=4C_u^2$. If $r(x)<L$, then $u(x)\leq C_u(1+L)\leq2C_u L$, so $\chi_L=1$ on $B_g(o,L)$. On the support of $\chi_L$ we have $u\leq4C_u L$, hence $r\leq4C_u^2 L-1$. Thus $\operatorname{supp}\chi_L\subset B_g(o,c_uL)$ and $\chi_L$ has compact support. The cutoff estimate in Lemma~\ref{exhaustion}, applied with $\chi=\vartheta$ and $[a_0,a_1]=[2C_u,4C_u]$, gives
\begin{align*}
    |\Delta_g^{\mathbb C}\chi_L|\leq nC_\vartheta L^{-2},
\end{align*}
where $C_\vartheta$ depends only on $C_u$ and the specified profile $\vartheta$.

(12) Test the positive current $\sq\partial\bpartial w-\Ric(\omega_g)$ against the smooth compactly supported strongly semipositive form $\chi_L\omega_g^{n-1}/(n-1)!$. The identity
$\alpha\wedge\omega_g^{n-1}/(n-1)!=(\operatorname{tr}_{\omega_g}\alpha)dV_g$
for a real $(1,1)$-form $\alpha$ gives
\begin{align*}
    \left\langle\sq\partial\bpartial w,
        \frac{\chi_L\omega_g^{n-1}}{(n-1)!}\right\rangle
    =\int_X w\,\Delta_g^{\mathbb C}\chi_L\,dV_g .
\end{align*}
Here the brackets denote the action of a current on a test form of complementary degree. Indeed, by $d\omega_g=0$,
\[
    \sq\partial\bpartial\left(\frac{\chi_L\omega_g^{n-1}}{(n-1)!}\right)
        =\frac{\sq\partial\bpartial\chi_L\wedge\omega_g^{n-1}}{(n-1)!}
        =(\Delta_g^{\mathbb C}\chi_L)\,dV_g .
\]
Thus the displayed pairing follows directly from the definition of distributional derivatives, including across the zero divisor. Applying the trace identity to $\Ric(\omega_g)$ yields
\begin{align*}
    \int_{B_g(o,L)}R_{\omega_g}\,dV_g
    &\leq\int_X \chi_L R_{\omega_g}\,dV_g
     \leq\int_X w\,\Delta_g^{\mathbb C}\chi_L\,dV_g\\
    &\leq nC_\vartheta L^{-2}
          \int_{B_g(o,c_uL)}|w|\,dV_g\\
    &\leq\frac{nC_\vartheta C_{\mathrm{log}}c_u}{L}
              \operatorname{Vol}_g B_g(o,c_uL).
\end{align*}
Here the first inequality uses $R_{\omega_g}\geq0$ and $\chi_L=1$ on $B_g(o,L)$. All pairings with $w$ are defined by its local integrability.

(13) Finally,
$\operatorname{Vol}_g B_g(o,c_uL)\leq c_u^{2n}\operatorname{Vol}_g B_g(o,L)$
by Bishop--Gromov comparison. Dividing by $\operatorname{Vol}_g B_g(o,L)$ proves \eqref{eq:ball-average-scalar-curvature} with $C_{\mathrm{scal}}=nC_\vartheta C_{\mathrm{log}}c_u^{2n+1}$.
\eproof

\subsubsection{A global smooth barrier $\Xi$}

\kh

The barrier enters the maximum principle through a comparison quantity formed from the K\"ahler--Ricci flow potential and its time derivative. We first construct $\Xi$ with a Levi lower bound by the initial Ricci form, then modify it by a quadratic term in the exhaustion function.

\blemma\label{global-smooth-barrier}
Fix $u$ and $C_u$ as in Lemma~\ref{exhaustion}. There exists $\Xi\in C^\infty(X,\R)$ with the following properties.

(1) On $X$,
\begin{align}
    \sq\partial\bpartial\Xi\geq\Ric(\omega_g),\qquad
    \Xi(x)\leq 1+r(x)^{3/2}.
    \label{eq:barrier-xi}
\end{align}

(2) For each $\varepsilon>0$, set
\begin{align}
    A_\varepsilon
       &=\max\left\{0,\sup_X\left(\Xi-\frac{\varepsilon}{2}u^2\right)\right\},
       \nonumber\\
    \phi_\varepsilon&=\Xi-\varepsilon u^2-A_\varepsilon.
    \label{eq:barrier-phi}
\end{align}
Then $A_\varepsilon$ is finite and $0\leq A_\varepsilon\leq
27C_{\Xi,u}^{\,4}/(32\varepsilon^3)$, where $C_{\Xi,u}=C_u^{3/2}$. Moreover,
\begin{align}
    \phi_\varepsilon&\leq-\frac{\varepsilon}{2}u^2,\qquad
    \sq\partial\bpartial\phi_\varepsilon
        \geq\Ric(\omega_g)-\varepsilon C_u\omega_g .
    \label{eq:barrier-phi-bounds}
\end{align}

(3) If $D>0$ and $0<\varepsilon\leq(2DC_u)^{-1}$, then
\begin{align}
    \omega_g-D\Ric(\omega_g)+D\sq\partial\bpartial\phi_\varepsilon
    \geq \tfrac12\omega_g .
    \label{eq:barrier-background-positivity}
\end{align}

(4) Suppose that $\omega_t$ is a smooth K\"ahler--Ricci flow on $X\times[0,T]$ with $T>0$ and $\omega_0=\omega_g$. Fix $D$ as in (3) and suppress it in the notation for $Q_\varepsilon$. For $0<\varepsilon\leq(2DC_u)^{-1}$, write
\begin{align*}
    P(x,t)=\log\frac{\omega_t^n(x)}{\omega_g^n(x)},\qquad
    U(x,t)=\int_0^t P(x,s)\,ds,\qquad
    Q_\varepsilon=(D-t)P+U-D\phi_\varepsilon+nt.
\end{align*}
Thus $P=-\rho$ with the volume-loss convention of Theorem~\ref{flow}. Let $\mathscr L_t=\partial_t-\operatorname{tr}_{\omega_t}\sq\partial\bpartial$. We have the following evolution inequality for $0<t\leq T$, with the indicated initial value.
\begin{align}
    \mathscr L_t Q_\varepsilon
    &=\operatorname{tr}_{\omega_t}
      \bigl(\omega_g-D\Ric(\omega_g)+D\sq\partial\bpartial\phi_\varepsilon\bigr)
      \geq\tfrac12\operatorname{tr}_{\omega_t}\omega_g,
      \nonumber\\
    Q_\varepsilon(\cdot,0)&=-D\phi_\varepsilon\geq0.
    \label{eq:barrier-comparison-evolution}
\end{align}
The estimates in \eqref{eq:barrier-comparison-evolution} hold pointwise for any such flow, with no restriction relating $D$ to $T$. In Step~5 of the proof of Proposition~\ref{crf-local-limit}, we take $D=2(T+1)$ and obtain $Q_\varepsilon\geq0$ for the chosen parameters by comparison on the approximating domains and passage to the limit.
\elemma

\bproof
\textbf{Step 1.} A positive sum of squared section norms.\par\nopagebreak[3]

(1) We construct a smooth positive sum of squared norms of canonical sections, following \cite[Proposition~2.1(iii)]{OpenAI26}. By Lemma~\ref{canonical-sections}, the nonvanishing loci of sections with the growth bound \eqref{eq:canonical-pointwise-growth} cover $X$. For each positive integer $m$, take a finite subcover of $\overline{B_g(o,m)}$, which is compact by completeness. Enumerate the resulting sections as $(\sigma_j)_{j\geq1}$, allowing repetitions. They have no common zero. For $q_j=|\sigma_j|_g^2$, the bound \eqref{eq:canonical-pointwise-growth} gives
\begin{align*}
    0\leq q_j(x)\leq \exp\bigl(C_{\sigma_j}(1+r(x))\bigr).
\end{align*}
Choose
\begin{align*}
    B_j=\max\left\{0,\sup_{s\geq0}
      \bigl(C_{\sigma_j}(1+s)-1-s^{3/2}\bigr)\right\}.
\end{align*}
This is finite because the expression inside the supremum tends to $-\infty$ as $s\to\infty$. Thus $q_j(x)\leq e^{B_j}\exp(1+r(x)^{3/2})$.

(2) Using the real metric $G$ from Lemma~\ref{exhaustion}, let
\begin{align*}
    M_j=\sum_{k=0}^{j}\sup_{\overline{B_g(o,j)}}|(\nabla^G)^k q_j|_G,
    \qquad \mu_j=\frac{2^{-j}}{1+e^{B_j}+M_j}.
\end{align*}
Here $B_j$ depends only on $C_{\sigma_j}$, while $M_j$ is finite by smoothness of $q_j$ and compactness of the indicated ball. For any compact $K\subset X$ and derivative order $k$, we have $K\subset\overline{B_g(o,j)}$ and $k\leq j$ for all sufficiently large $j$. Hence $|(\nabla^G)^k(\mu_j q_j)|_G\leq2^{-j}$ on $K$ for those $j$. On each compact subset of a coordinate chart, coordinate derivatives of order at most $k$ are bounded by a fixed multiple of the sum of the norms of covariant derivatives of orders $0,\ldots,k$. This multiple depends on $k$, the chart, the compact subset, and $g$, independently of $j$. The geometric series bound therefore shows that
\begin{align*}
    F=\sum_{j=1}^\infty \mu_j q_j
\end{align*}
converges in $C^\infty_{\mathrm{loc}}(X)$. Since every $\mu_j>0$ and the sections have no common zero, $F>0$. Also $\mu_j e^{B_j}\leq2^{-j}$, so
\begin{align*}
    F(x)\leq \exp(1+r(x)^{3/2})\sum_{j=1}^\infty 2^{-j}
    =\exp(1+r(x)^{3/2}).
\end{align*}
Consequently $\Xi=\log F$ is smooth and satisfies the upper bound in \eqref{eq:barrier-xi}.

\textbf{Step 2.} The Levi lower bound.\par\nopagebreak[3]

(3) We compute the Levi form of $\Xi$. In holomorphic coordinates write $\sigma_j=f_j\,dz^1\wedge\cdots\wedge dz^n$. Put
\begin{align*}
    S_N=\sum_{j=1}^N \mu_j|f_j|^2,\qquad
    S=\det(g_{i\bar j})F .
\end{align*}
By the induced metric on $K_X$, the functions $S_N$ converge to $S$ in $C^\infty_{\mathrm{loc}}$ in this chart. At each point $x$ in the chart, there is an index $j_0$ with $f_{j_0}(x)\ne0$. In a neighborhood of $x$ we have
$S_N(y)\geq\mu_{j_0}|f_{j_0}(y)|^2\geq\mu_{j_0}|f_{j_0}(x)|^2/4$ for all $N\geq j_0$, by continuity of $f_{j_0}$.

(4) For $N\geq j_0$ and any $(1,0)$ tangent vector $Z$ based in that neighborhood, differentiation gives
\begin{align*}
    (\partial\bpartial\log S_N)(Z,\bar Z)
    &=
    \frac{S_N\sum_{j=1}^N \mu_j|Zf_j|^2
      -\left|\sum_{j=1}^N \mu_j\overline{f_j}\,Zf_j\right|^2}{S_N^2}
      \geq0
\end{align*}
by Cauchy--Schwarz. Since $S_N\to S$ smoothly on compact subsets and $S_N$ has a uniform positive lower bound here for $N\geq j_0$, $\log S_N\to\log S$ in $C^\infty_{\mathrm{loc}}$ on this neighborhood.

(5) Passing to the limit and using $\Xi=\log S-\log\det(g_{i\bar j})$ gives
\begin{align*}
    \sq\partial\bpartial\Xi
    =\sq\partial\bpartial\log S+\Ric(\omega_g)
    \geq \Ric(\omega_g).
\end{align*}
As the point $x$ was arbitrary, this holds globally.

\textbf{Step 3.} The quadratic correction.\par\nopagebreak[3]

(6) Since $1+r^{3/2}\leq(1+r)^{3/2}$ and $1+r\leq C_u u$, we have $\Xi\leq C_{\Xi,u}u^{3/2}$. Setting $s=\sqrt{u}$ gives
\begin{align*}
    \Xi-\frac{\varepsilon}{2}u^2
    \leq C_{\Xi,u}s^3-\frac{\varepsilon}{2}s^4 .
\end{align*}
The maximum of the polynomial on $s\geq0$ occurs at $s=3C_{\Xi,u}/(2\varepsilon)$ and equals $27C_{\Xi,u}^{\,4}/(32\varepsilon^3)$. This bounds the spatial constant $A_\varepsilon$.

(7) By \eqref{eq:barrier-phi}, $\Xi-\varepsilon u^2/2\leq A_\varepsilon$, which gives $\phi_\varepsilon\leq-\varepsilon u^2/2$. The bound
$\sq\partial\bpartial u^2\leq C_u\omega_g$ from Lemma~\ref{exhaustion} gives the Levi inequality in \eqref{eq:barrier-phi-bounds}. In particular
\begin{align*}
    \omega_g-D\Ric(\omega_g)+D\sq\partial\bpartial\phi_\varepsilon
    \geq(1-D\varepsilon C_u)\omega_g,
\end{align*}
which proves \eqref{eq:barrier-background-positivity} under the specified restriction on $\varepsilon$.

\textbf{Step 4.} The parabolic comparison identity.\par\nopagebreak[3]

(8) The comparison identity follows from the flow equation as in the potential estimates of \cite[Sections~3.2--3.3]{OpenAI26}. For the flow in the statement of the lemma, differentiating the logarithm of the volume ratio and using the local formula for the Ricci form give
\begin{align*}
    \partial_tP&=-\operatorname{tr}_{\omega_t}\Ric(\omega_t),\\
    \sq\partial\bpartial P&=\Ric(\omega_g)-\Ric(\omega_t).
\end{align*}
Since $\partial_t\omega_t=-\Ric(\omega_t)$, integration of the second identity in time gives
\begin{align*}
    \omega_t=\omega_g-t\Ric(\omega_g)+\sq\partial\bpartial U.
\end{align*}

(9) Taking traces in the last two form identities and using $\partial_t U=P$ gives
\begin{align*}
    \mathscr L_t P&=-\operatorname{tr}_{\omega_t}\Ric(\omega_g),\\
    \mathscr L_t U&=P-n+\operatorname{tr}_{\omega_t}
                         \bigl(\omega_g-t\Ric(\omega_g)\bigr).
\end{align*}

(10) By the product rule, $\mathscr L_t((D-t)P)=(D-t)\mathscr L_tP-P$. The remaining terms are $\mathscr L_t(-D\phi_\varepsilon)=D\operatorname{tr}_{\omega_t}\sq\partial\bpartial\phi_\varepsilon$ and $\mathscr L_t(nt)=n$. Adding these identities to the formula for $\mathscr L_t U$ cancels the terms $-P$ and $P$, as well as $-n$ and $n$. The two Ricci coefficients add to $-(D-t)-t=-D$. This gives the equality for $\mathscr L_t Q_\varepsilon$ in \eqref{eq:barrier-comparison-evolution}, and \eqref{eq:barrier-background-positivity} gives its lower bound. At $t=0$ both $P$ and $U$ vanish, so $Q_\varepsilon(\cdot,0)=-D\phi_\varepsilon\geq0$ by \eqref{eq:barrier-phi-bounds}.
\eproof

\subsection{Hermitian approximations and construction of the desired flow $h_t$}

\kh

We construct complete Hermitian forms on the regular sublevel sets $\{u<L\}$ and use them as initial data for the Chern--Ricci flow. For each finite $T>0$ and all sufficiently large levels $L$, global estimates on the component containing $o$ give continuation up to time $T$. On compact subsets of $X$ we then obtain estimates independent of $L$ and pass to a smooth K\"ahler--Ricci flow.

\subsubsection{Complete Hermitian approximations}

\blemma\label{complete-hermitian-approximations}
Fix $u$ and $C_u$ as in Lemma~\ref{exhaustion}. There exists a strictly increasing sequence $(L_j)_{j\geq1}$ of regular values of $u$, with $L_1>u(o)$ and $L_j\to\infty$. Throughout this subsection $L$ denotes a level $L_j$, and $L\to\infty$ means $j\to\infty$. In particular $L>u(o)\geq1$. For each such $L$, set $\Omega_L=\{u<L\}$ and denote its component containing $o$ by $\Omega_L^o$. Fix a smooth nondecreasing function $\vartheta_{\mathrm{conf}}\colon[0,1)\to[0,1]$ which is zero on $[0,1/2]$ and one on $[3/4,1)$. Define
\begin{align}
    F(s)&=-2\vartheta_{\mathrm{conf}}(s)\log(1-s),\qquad
    s_L=1-u/L\quad\text{on }X,\nonumber\\
    f_L&=F(u/L)=F(1-s_L),\qquad \alpha_L=e^{f_L}\omega_g
    \quad\text{on }\Omega_L .
    \label{eq:hermitian-approximation}
\end{align}
Then the following properties hold.

(1) The sets $\Omega_L$ have compact closure and smooth boundary, and the components $\Omega_L^o$ increase to $X$. Every fixed compact subset of $X$ lies in $\Omega_L^o$ for all sufficiently large $L$ in the sequence. The form $\alpha_L$ is positive definite, satisfies $\alpha_L\geq\omega_g$, and agrees with $\omega_g$ on $\{u\leq L/2\}$. On $\{0<s_L\leq1/4\}$ we have $\alpha_L=s_L^{-2}\omega_g$.

(2) The Hermitian metric associated with $\alpha_L$ is complete on each component of $\Omega_L$. The function $f_L$ tends to $+\infty$ as a point of $\Omega_L$ approaches its boundary.

(3) On $\Omega_L$ the following estimates hold with constants $C_{f,1},C_{f,2},C_{\exp}$ depending only on $C_u$ and $\vartheta_{\mathrm{conf}}$, independently of $L$.
\begin{align}
    |\partial f_L|_{\alpha_L}&\leq C_{f,1}L^{-1},\nonumber\\
    -C_{f,2}L^{-2}\alpha_L
    &\leq\sq\partial\bpartial f_L\leq C_{f,2}L^{-2}\alpha_L,\nonumber\\
    \bigl|e^{-f_L}\sq\partial\bpartial(e^{f_L})\bigr|_{\alpha_L,\mathrm{op}}
    &\leq C_{\exp}L^{-2}.
    \label{eq:hermitian-conformal-estimates}
\end{align}
For a real $(1,1)$-form $\beta$, $|\beta|_{\alpha_L,\mathrm{op}}$ is the largest absolute value of its eigenvalues relative to $\alpha_L$. The Chern--Ricci form satisfies
\begin{align}
    \Ric(\alpha_L)&=\Ric(\omega_g)-n\sq\partial\bpartial f_L,\nonumber\\
    \Ric(\alpha_L)&\geq-nC_{f,2}L^{-2}\alpha_L.
    \label{eq:hermitian-chern--Ricci}
\end{align}

(4) For each fixed $L$, the metric associated with $\alpha_L$ has bounded geometry of every order in holomorphic coordinates. More precisely, each $x\in\Omega_L$ admits a holomorphic embedding $\Phi_{L,x}\colon B_{\C^n}(0,1)\to\Omega_L$ with $\Phi_{L,x}(0)=x$. With $\omega_{\mathrm{Euc}}=\sq\sum_i d\zeta^i\wedge d\bar\zeta^i$, these maps satisfy
\begin{align}
    \Lambda_L^{-1}\omega_{\mathrm{Euc}}
    \leq\Phi_{L,x}^*\alpha_L\leq\Lambda_L\omega_{\mathrm{Euc}}.
    \label{eq:hermitian-bounded-geometry}
\end{align}
For every integer $k\geq0$ the real coordinate derivatives of the coefficients of $\Phi_{L,x}^*\alpha_L$ up to order $k$ are bounded by a constant $A_{L,k}$ on $B_{\C^n}(0,1)$. Here $\Lambda_L\geq1$ and $A_{L,k}$ are independent of the center $x$. They may depend on $L$, the fixed data $g,u,\vartheta_{\mathrm{conf}}$, and the finite coordinate cover chosen for $L$. The derivative bound may also depend on $k$.
\elemma

\bproof
\textbf{Step 1.} Regular sublevels.\par\nopagebreak[3]

(1) By Lemma~\ref{exhaustion}, $u$ is unbounded on the noncompact manifold $X$. Its image is an interval since $X$ is connected. Sard's theorem therefore gives a strictly increasing sequence of regular values $L>u(o)$ tending to infinity. The closed sublevel $\{u\leq L\}$ is compact by properness. At each point of $\{u=L\}$ the differential of $u$ is nonzero, so this level is a smooth hypersurface and is approached from $\{u<L\}$. Thus $\overline{\Omega_L}=\{u\leq L\}$ and $\partial\Omega_L=\{u=L\}$.

(2) If $L<L^\prime$, then $\Omega_L^o$ is a connected subset of $\Omega_{L^\prime}$ containing $o$, so $\Omega_L^o\subset\Omega_{L^\prime}^o$. For a fixed compact set $K\subset X$, choose a radius $R>0$ such that $K\subset\overline{B_g(o,R)}$. Every point of this closed ball can be joined to $o$ by a minimizing $G$-geodesic contained in the ball, where $G$ is the real metric associated with $\omega_g$. Once $L>\max_{\overline{B_g(o,R)}}u$, the entire ball belongs to $\Omega_L^o$. The assertions about $\alpha_L$ in (1) follow from $F\geq0$, from $F=0$ on $[0,1/2]$, and from $F(s)=-2\log(1-s)$ on $[3/4,1)$. In particular $L>2\max_{\overline{B_g(o,R)}}u$ ensures that $\alpha_L=\omega_g$ near $K$. The formula near the boundary also gives the divergence of $f_L$ in (2). For each finite $b\geq0$, the sublevel $\{f_L\leq b\}$ has $s_L\geq\min\{1/4,e^{-b/2}\}$, so it is compact in $\Omega_L$. Its intersection with each component is compact as well, since the component is closed in $\Omega_L$. This is the conformal approximation used in \cite[Section~3.1]{OpenAI26}.

\textbf{Step 2.} Completeness of the approximations.\par\nopagebreak[3]

(3) Let $G_{\alpha_L}=e^{f_L}G$ be the real metric associated with $\alpha_L$. To control approach to the boundary, let $K_F\geq1$ bound the following functions on $[0,1)$.
\begin{align*}
    \frac{e^{-F(s)/2}}{1-s},\qquad e^{-F(s)/2}|F'(s)|,\qquad
    e^{-F(s)}|F'(s)|,\qquad e^{-F(s)}|F''(s)|.
\end{align*}
Such a constant depends only on $\vartheta_{\mathrm{conf}}$. All four functions are bounded on $[0,3/4]$ by smoothness. On $[3/4,1)$, we have $e^{-F(s)/2}=1-s$, $F'(s)=2/(1-s)$, and $F''(s)=2/(1-s)^2$, so the four functions there are $1$, $2$, $2(1-s)$, and $2$, respectively.

(4) By the conformal change of the norm of a real covector,
\begin{align*}
    |d(-\log s_L)|_{G_{\alpha_L}}
    &=\frac{e^{-F(u/L)/2}}{L(1-u/L)}|du|_G
      \leq \frac{\sqrt{2}C_u K_F}{L}.
\end{align*}
Here $|du|_G=\sqrt{2}|\partial u|_g$. Integration along piecewise smooth curves shows that $-\log s_L$ is Lipschitz for the intrinsic $G_{\alpha_L}$ distance on each component.

(5) Let $(x_j)$ be a Cauchy sequence for that distance in one component. Since $G_{\alpha_L}\geq G$, the sequence is also Cauchy for the ambient distance $d_g$ and converges to some $x\in\overline{\Omega_L}$. The Lipschitz bound implies that $-\log s_L(x_j)$ is bounded, so $s_L(x)>0$ by continuity and $x\in\Omega_L$. A small holomorphic coordinate ball about $x$ with compact closure in $\Omega_L$ contains all sufficiently large $x_j$. This ball is connected, so $x$ belongs to the same component. The ball has convex coordinate image, and $G_{\alpha_L}$ is bounded above there by a multiple of the Euclidean metric. Thus the straight segments from $x_j$ to $x$ in coordinates have $G_{\alpha_L}$-lengths tending to zero. This proves completeness.

\textbf{Step 3.} Uniform estimates for the conformal factor.\par\nopagebreak[3]

(6) When passing from $g$ to the Hermitian metric of $\alpha_L$, the norm of a $(1,0)$-form is multiplied by $e^{-f_L/2}$ and the operator norm of a real $(1,1)$-form by $e^{-f_L}$. The chain rule gives
\begin{align*}
    \partial f_L&=\frac{F'(u/L)}{L}\partial u,\\
    \sq\partial\bpartial f_L
    &=\frac{F'(u/L)}{L}\sq\partial\bpartial u
       +\frac{F''(u/L)}{L^2}\sq\partial u\wedge\bpartial u.
\end{align*}
Where $F'(u/L)\ne0$ we have $u>L/2$. Lemma~\ref{exhaustion} therefore bounds the operator norm relative to $\omega_g$ of $\sq\partial\bpartial u$ by $2C_u/L$ there. Also $\bigl|\sq\partial u\wedge\bpartial u\bigr|_{\omega_g,\mathrm{op}}=|\partial u|_g^2\leq C_u^2$. The bounds defining $K_F$ now give the first two inequalities of \eqref{eq:hermitian-conformal-estimates} with $C_{f,1}=K_FC_u$ and $C_{f,2}=K_F(2C_u+C_u^2)$.

(7) Finally,
\begin{align*}
    e^{-f_L}\sq\partial\bpartial(e^{f_L})
    =\sq\partial\bpartial f_L+\sq\partial f_L\wedge\bpartial f_L,
\end{align*}
so we may take $C_{\exp}=C_{f,2}+C_{f,1}^2$.

(8) The determinant of the coefficient matrix of $\alpha_L$ is $e^{nf_L}\det(g_{i\bar j})$. Applying $-\sq\partial\bpartial\log$ to that determinant gives the first identity in \eqref{eq:hermitian-chern--Ricci}. The lower bound follows from $\Ric(\omega_g)\geq0$ and the upper Levi bound for $f_L$.

\textbf{Step 4.} Uniform holomorphic coordinates for a fixed level.\par\nopagebreak[3]

(9) We construct the uniform holomorphic coordinates for each fixed $L$. Choose finitely many holomorphic charts $(U_a,z_a)$ and open sets $U_a'\Subset U_a''\Subset U_a$ such that the $U_a'$ cover $\overline{\Omega_L}$. There is a common coordinate radius $r_L>0$ such that for every $x\in U_a'$ the Euclidean ball of radius $r_L$ centered at $z_a(x)$ lies in $z_a(U_a'')$. On the finitely many compact sets $\overline{U_a''}$ the coefficient matrices of $\omega_g$ in these charts have a common positive lower eigenvalue bound and a common finite upper bound. All their coordinate derivatives, and all coordinate derivatives of $s_L$, are bounded there. These bounds may depend on $L$, the coordinate cover, the background data and the derivative order. Let $A_{\nabla,L}$ be an upper bound for the Euclidean norm of the real coordinate gradient of $s_L$ on these sets. Set $\lambda_L=\min\{r_L/2,1/(2+2A_{\nabla,L})\}$, so $\lambda_L A_{\nabla,L}\leq1/2$.

(10) First consider $x$ with $0<s_L(x)<1/8$ and choose a chart $z=z_a$ with $x\in U_a'$. Put $s_x=s_L(x)$ and define
\begin{align*}
    \Phi_{L,x}(\zeta)=z^{-1}\bigl(z(x)+\lambda_Ls_x\zeta\bigr),
    \qquad |\zeta|<1.
\end{align*}
Integration of the coordinate gradient of $s_L$ on the straight segment from $z(x)$ to $z(x)+\lambda_Ls_x\zeta$ gives
\begin{align*}
    \tfrac12s_x\leq s_L(\Phi_{L,x}(\zeta))
    \leq \tfrac32s_x<\tfrac14 .
\end{align*}
Thus the image lies in $\Omega_L$ where $\alpha_L=s_L^{-2}\omega_g$. Since the image is connected and contains $x$, it lies in the component of $x$. With $q_x(\zeta)=s_L(\Phi_{L,x}(\zeta))/s_x$, the coefficient matrix is
\begin{align*}
    (\Phi_{L,x}^*\alpha_L)_{i\bar j}(\zeta)
       =\lambda_L^2q_x(\zeta)^{-2}
          g_{i\bar j}\bigl(z(x)+\lambda_Ls_x\zeta\bigr).
\end{align*}
The bound $1/2\leq q_x\leq3/2$ gives the two-sided estimate \eqref{eq:hermitian-bounded-geometry} uniformly in such centers $x$.

(11) For every real multi-index $\mu$ with $|\mu|\geq1$, the chain rule gives
\begin{align*}
    \sup_{|\zeta|<1}|D_\zeta^\mu q_x|
    \leq \lambda_L^{|\mu|} s_x^{|\mu|-1}
            \sup_{\overline{U_a''}}|D_z^\mu s_L|.
\end{align*}
Thus for each fixed $L$ and each derivative order, the derivatives of $q_x$ are uniformly bounded in $x$. Since $q_x\geq1/2$, the chain rule gives uniform upper bounds for the absolute values of the derivatives of $q_x^{-2}$ as well. Derivatives of the coefficient matrix of $\omega_g$ composed with this affine change of coordinates gain the factors $(\lambda_Ls_x)^{|\mu|}$ by the chain rule. The product rule now gives the required bounds on the derivatives of the pullback coefficients.

(12) The remaining centers lie in the compact set $\{u\leq 7L/8\}=\{s_L\geq1/8\}$. Cover it by finitely many coordinate balls $V_a\Subset W_a\Subset\{s_L>1/16\}$, with holomorphic coordinates defined near $\overline W_a$. Choose $r'_L>0$ so that each center in a smaller chart has a Euclidean coordinate ball of radius $r'_L$ contained in the larger chart. For $x\in V_a$ and the coordinates $z$ on $W_a$, take $\Phi_{L,x}(\zeta)=z^{-1}(z(x)+r'_L\zeta)$. Since $\alpha_L$ is smooth and positive definite on the finitely many compact sets $\overline W_a$, these maps have uniform ellipticity and derivative bounds for fixed $L$. Combining the two families of charts proves (4). In particular the coordinate bounds through order three give the uniform $C^{2,\gamma}$ bounds on the unit ball for every $0<\gamma<1$, as used in the definition of bounded geometry in \cite[Definition~2.1]{LeeTam20}.
\eproof

\subsubsection{Short-time existence and a priori estimates for the Chern--Ricci flow}

\kh

Fix $L$ and work on $\Omega_L^o$ from Lemma~\ref{complete-hermitian-approximations}. Write $\alpha=\alpha_L$ and $f=f_L$. For a Chern--Ricci flow $\partial_t\kappa_t=-\Ric(\kappa_t)$ with $\kappa_0=\alpha$, put
\begin{align*}
    P=\log\frac{\kappa_t^n}{\alpha^n},\qquad U(x,t)=\int_0^t P(x,s)\,ds,
    \qquad
    \mathscr L_\kappa v=\partial_t v-\operatorname{tr}_{\kappa_t}
                         (\sq\partial\bpartial v).
\end{align*}
Here $\Ric$ denotes the first Chern--Ricci form. In this subsubsection we write $\kappa_t,P,U$ for $\kappa_{L,t},P_L,U_L$, respectively. The subscript $t$ in $\kappa_{L,t}$ specifies the time, and $\partial_t$ denotes time differentiation.

Let $k=(k_{i\bar j})$ be the coefficient matrix of $\kappa_t$. Write $(k^{-1})_{ji}$ for the entry in row $j$, column $i$ of its ordinary inverse. By the convention of Section~\ref{section1},
\[
    \sum_j k_{\ell\bar j}k^{i\bar j}
    =\delta^i_\ell
    =\sum_j k_{\ell\bar j}(k^{-1})_{ji}.
\]
Thus $k^{i\bar j}=(k^{-1})_{ji}$, and for $\beta=\sq\beta_{i\bar j}\,dz^i\wedge d\bar z^j$ we have
\[
    \operatorname{tr}_{\kappa_t}\beta
    =\sum_{i,j} k^{i\bar j}\beta_{i\bar j}
    =\operatorname{tr}\bigl(k^{-1}(\beta_{i\bar j})\bigr).
\]

\blemma\label{chern--Ricci-a-priori}
For each fixed $L$ there exist a time $\tau_L^{\rm loc}>0$ and a smooth Chern--Ricci flow $\kappa_t$ on $\Omega_L^o\times[0,\tau_L^{\rm loc}]$ with $\kappa_0=\alpha$. The forms $\kappa_t$ are uniformly equivalent to $\alpha$ on this cylinder. With $P$ and $U$ as above, the flow satisfies
\begin{align}
    \kappa_t&=\alpha-t\Ric(\alpha)+\sq\partial\bpartial U,\nonumber\\
    \partial_t U&=P,\qquad U(\cdot,0)=P(\cdot,0)=0 .
    \label{eq:crf-approximate-potential}
\end{align}
Fix $D>0$. The following estimates apply to any smooth solution starting at $\alpha$ on $\Omega_L^o\times[0,\tau]$ with $0<\tau\leq D/2$, provided that $c_\tau\alpha\leq\kappa_t\leq C_\tau\alpha$ there for some constants $0<c_\tau\leq C_\tau<\infty$. The bounds below are independent of $c_\tau,C_\tau$ and of the endpoint $\tau$.

(1) With $K_0=n^2 C_{f,2}$ from \eqref{eq:hermitian-conformal-estimates}, we have
\begin{align}
    \partial_t P\leq K_0 L^{-2},\qquad P\leq K_0 t L^{-2},\qquad
    U\leq \frac{K_0t^2}{2L^2}.
    \label{eq:crf-approximate-upper}
\end{align}

(2) Let $Z$ be either empty or the zero set in $\Omega_L^o$ of a nonzero holomorphic canonical section. Let $\phi\leq0$ be smooth and time independent on $\Omega_L^o\setminus Z$, with $\phi(x)\to-\infty$ as $x$ approaches any point of $Z$. We call $\phi$ admissible for $D$ if on $\Omega_L^o\setminus Z$
\begin{align}
    \alpha-D\Ric(\alpha)+D\sq\partial\bpartial\phi\geq\tfrac12\alpha.
    \label{eq:crf-admissible-barrier}
\end{align}
For any such $\phi$, the quantity $Q_\phi=(D-t)P+U-D\phi+nt$ satisfies on $(\Omega_L^o\setminus Z)\times[0,\tau]$
\begin{align}
    P\geq 2\phi-C_D,\qquad 0\leq Q_\phi\leq C_D-D\phi .
    \label{eq:crf-Q-P-bounds}
\end{align}
Here $C_D$ depends only on $D,n,K_0$. If $L>2K_*$, where $K_*=2C_{\exp}+2C_{f,2}+12C_{f,1}^2$ is independent of $D$ and $\phi$, we also have on the same set
\begin{align}
    e^{P-(n-1)J_L(Q_\phi)}\alpha
    \leq\kappa_t\leq e^{J_L(Q_\phi)}\alpha,\qquad
    J_L(s)=s/L+\log(1+s/L),\quad s\geq0.
    \label{eq:crf-eigenvalue-estimate}
\end{align}

(3) We use the following two barriers under the parameter restrictions given below.
\begin{align}
    \phi_L&=\Xi-\max_{\overline{\Omega_L}}\Xi,\nonumber\\
    \phi_{\sigma,\varepsilon,L}
      &=b_\sigma-n f_L-\varepsilon u^2-A_{\sigma,\varepsilon},\qquad
      b_\sigma=\log|\sigma|_g^2,\qquad
      A_{\sigma,\varepsilon}=\frac{(C_\sigma C_u)^2}{4\varepsilon}.
    \label{eq:crf-two-barriers}
\end{align}
The first is admissible if $nD C_{f,2}/L^2\leq 1/2$. The second is admissible on $\Omega_L^o\cap\{\sigma\ne0\}$ for any section from Lemma~\ref{canonical-sections} and $0<\varepsilon\leq(2DC_u)^{-1}$. In particular, if $L>2K_*$ and $L^2\geq2nD C_{f,2}$, the first choice gives on $\Omega_L^o\times[0,\tau]$
\begin{align}
    c_{L,D}\alpha_L\leq\kappa_t\leq C_{L,D}\alpha_L,\qquad
    |U|+|P|\leq C_{L,D}.
    \label{eq:crf-fixed-L-bounds}
\end{align}
Here $c_{L,D}$ and $C_{L,D}$ may be chosen in terms of $n,L,D,K_0$ and $\operatorname{osc}_{\overline{\Omega_L}}\Xi$.
For the second barrier, fix $\sigma,\varepsilon$ as above. For a compact set $K\subset\{\sigma\ne0\}$, take $L>2K_*$ large enough that $K\subset\Omega_L^o$ and $f_L=0$ on $K$. Then on $K\times[0,\tau]$ we have
\[
    c_{K,D,\sigma,\varepsilon}\omega_g\leq\kappa_t
      \leq e^{C_{K,D,\sigma,\varepsilon}/L}\omega_g,\qquad
    |U|+|P|\leq C_{K,D,\sigma,\varepsilon}.
\]
These positive constants depend only on $n,D,K_0,\varepsilon,A_{\sigma,\varepsilon}$ and the bounds for $|b_\sigma|$ and $u$ on $K$. In particular they are independent of $L,\tau,c_\tau,C_\tau$.
\elemma

\bproof
\textbf{Step 1.} Short-time existence and the normalized potential.\par\nopagebreak[3]

(1) Fix $L$. The metric of $\alpha_L$ is complete and has bounded geometry of every order in the uniform holomorphic charts of Lemma~\ref{complete-hermitian-approximations}. The component $\Omega_L^o$ is noncompact since it is open and proper in the connected manifold $X$. These are the hypotheses of \cite[Lemma~2.1]{LeeTam20}. We give the short-time construction in these charts to specify the initial bounds used below.

\textit{(a) The linear problem.} Fix $0<\gamma<1$. For $0<s\leq1$, let $\|\cdot\|_{\gamma;s}$ and $\|\cdot\|_{2+\gamma;s}$ be the suprema of the parabolic $C^{\gamma,\gamma/2}$ and $C^{2+\gamma,1+\gamma/2}$ norms, respectively, in the unit charts over $[0,s]$. We use the Banach spaces of real functions with finite norms.

The norms on the concentric half balls are equivalent to these norms, uniformly in $s$. Indeed, for any point of a unit chart take a second chart centered at its image. A segment of Euclidean length less than $1/(4\Lambda_L)$ in the first ball starting at that point lifts to the half ball in the second chart. By \eqref{eq:hermitian-bounded-geometry} the lifted length is at most $\Lambda_L$ times the original length, so the lift cannot reach the boundary of the half ball. For the coordinate changes, the same metric comparison bounds the first derivatives. The transformation law for the Levi--Civita connection of $G_{\alpha_L}$ bounds the second derivatives in terms of the first derivatives and the Christoffel symbols in the two charts. Differentiating this identity once gives a third derivative bound from the same chart estimates. Thus the chain rule controls differences at nearby points, and supremum bounds control the remaining difference quotients.

With zero initial data the operator
\[
 \mathcal P_\alpha=\partial_t-\Delta_\alpha^{\C},\qquad
 \Delta_\alpha^{\C}v=\operatorname{tr}_{\alpha}(\sq\partial\bpartial v)
\]
has a solution operator $\mathcal G_\alpha$ satisfying
\[
 \|\mathcal G_\alpha H\|_{2+\gamma;s}
     \leq C_{\rm lin}\|H\|_{\gamma;s}.
\]
Here $C_{\rm lin}$ depends on $n,\gamma$ and the fixed chart bounds for $\alpha$, uniformly for $0<s\leq1$. To see this, extend the source $H$ constantly in time from $s$ to $1$. Choose a smooth exhaustion $\mathcal D_m\Subset\mathcal D_{m+1}$ of $\Omega_L^o$ by relatively compact domains. For $m\geq2$ take $\eta_m\in C_c^\infty(\mathcal D_m)$ with $0\leq\eta_m\leq1$ and $\eta_m=1$ on $\mathcal D_{m-1}$. Solve $\mathcal P_\alpha V_m=\eta_m H$ on $\mathcal D_m\times[0,1]$ with zero initial and lateral data. The source vanishes near the lateral boundary, so the data are compatible at $t=0$. The maximum principle gives $|V_m|\leq t\|H\|_\infty$.

For each fixed center, the image of the closed coordinate ball of radius $3/4$ lies in $\mathcal D_{m-1}$ for all sufficiently large $m$. There the source is exactly $H$. Hence interior and initial-value Schauder estimates on the ball of radius $1/2$ are uniform in the center and in all such $m$, independently of the derivatives of $\eta_m$. A diagonal subsequence converges locally in $C^{2+\gamma^\prime,1+\gamma^\prime/2}$ for every $0<\gamma^\prime<\gamma$ to a solution of $\mathcal P_\alpha V=H$ with zero initial data. The estimates pass to the limit at exponent $\gamma$ by taking each difference quotient separately. The half-ball norm equivalence gives the asserted global bound. For uniqueness of bounded solutions, apply the maximum principle to the two signs of the difference minus $\delta(f_L+B t)$, with $B>1+\sup|\Delta_\alpha^{\C}f_L|$, and let $\delta\downarrow0$. This also justifies restriction to $[0,s]$.

\textit{(b) The contraction.} In each chart let $a(t)$ be the coefficient matrix of $\alpha-t\Ric(\alpha)$, with the spatial variable suppressed, and set $a_0=a(0)$. Write $V_{i\bar j}=\partial_i\partial_{\bar j}V$. Put
\[
 \mathcal Z(V)=a_0^{-1/2}\bigl(a(t)+(V_{i\bar j})-a_0\bigr)a_0^{-1/2},
 \qquad \mathcal N(\mathcal Z)=\log\det(I+\mathcal Z)-\operatorname{tr}\mathcal Z .
\]
The matrix $\mathcal Z(V)$ is similar to $a_0^{-1}(a(t)+(V_{i\bar j})-a_0)$, which transforms by similarity under a change of chart. Thus $\mathcal N(\mathcal Z(V))$ is a global scalar function wherever $I+\mathcal Z(V)>0$. Consider the map
\[
 V\longmapsto\mathcal G_\alpha
 \bigl(-t\operatorname{tr}_{\alpha}\Ric(\alpha)+\mathcal N(\mathcal Z(V))\bigr)
\]
on the closed ball $\{V: V(\cdot,0)=0,\ \|V\|_{2+\gamma;s}\leq r_{\rm fp}\}$, where $r_{\rm fp}>0$. For a family of chart matrices, $\|\cdot\|_{\gamma;s}$ denotes the supremum of the entrywise parabolic H\"older norms over the charts. For $V,W$ in this ball we have
\[
 \|\mathcal Z(V)\|_{\gamma;s}\le C_{\mathcal Z}(r_{\rm fp}+s^{1-\gamma/2}),\qquad
 \|\mathcal Z(V)-\mathcal Z(W)\|_{\gamma;s}\le C_{\mathcal Z}\|V-W\|_{2+\gamma;s}.
\]
The time factor follows from the $\gamma/2$-H\"older seminorm of $t$ on $[0,s]$. For $r_{\rm fp}+s^{1-\gamma/2}$ sufficiently small the matrices stay in the operator norm ball of radius $1/2$. Since $D\mathcal N(0)=0$ and $D^2\mathcal N$ is bounded there, $\|D\mathcal N(\mathcal Z)\|_{\gamma;s}\leq c_n\|\mathcal Z\|_{\gamma;s}$ for every Hermitian matrix field $\mathcal Z$ in this ball, with $c_n$ depending only on $n$. Apply this estimate along the segment from $\mathcal Z(V)$ to $\mathcal Z(W)$. The integral mean value formula and the H\"older product inequality therefore bound the Lipschitz constant of the map by $C_{\rm nl}(r_{\rm fp}+s^{1-\gamma/2})$ and, since $\mathcal N(0)=0$, the norm of its value at zero by $C_{\rm nl}s^{1-\gamma/2}$. Both $C_{\mathcal Z}$ and $C_{\rm nl}$ depend only on $n,\gamma$ and the fixed background bounds, including $C_{\rm lin}$. Choose $r_{\rm fp}$ small and then $s$ small so that $\|\mathcal Z(V)\|_{\mathrm{op}}\leq1/2$, the Lipschitz constant is at most $1/2$, and the image of zero has norm at most $r_{\rm fp}/2$. The map is then a contraction of the ball into itself.

\textit{(c) The initial estimates.} Since $\operatorname{tr}\mathcal Z(U)=\Delta_\alpha^{\C}U-t\operatorname{tr}_{\alpha}\Ric(\alpha)$, the fixed point $U$ satisfies
\[
 \partial_t U=\log\det(I+\mathcal Z(U))=\log\frac{(\alpha-t\Ric(\alpha)+\sq\partial\bpartial U)^n}{\alpha^n}.
\]
Let $\kappa_t=\alpha-t\Ric(\alpha)+\sq\partial\bpartial U$, with coefficient matrix $k=a(t)+(U_{i\bar j})$. Since $k=a_0^{1/2}(I+\mathcal Z(U))a_0^{1/2}$, we have $\alpha/2\leq\kappa_t\leq3\alpha/2$.

Fix a coordinate unit vector $e$ in the real coordinates $x$ of the chart. For $0<|\delta|<1/4$ write $D_{\delta,e}V(x,t)=(V(x+\delta e,t)-V(x,t))/\delta$ and put
\[
 A_{\delta,e}(x,t)=\int_0^1\bigl((1-\theta)k(x,t)+\theta k(x+\delta e,t)\bigr)^{-1}\,d\theta .
\]
Integrating the derivative of $\log\det$ along this segment gives, for $v=D_{\delta,e} U$,
\[
 \partial_t v-\operatorname{tr}\bigl(A_{\delta,e}(v_{i\bar j})\bigr)
 =\operatorname{tr}\bigl(A_{\delta,e}\,D_{\delta,e}a(t)\bigr)-D_{\delta,e}\log\det a_0 .
\]
For $|x|<1/2$ both points lie in the ball of radius $3/4$. By \eqref{eq:hermitian-bounded-geometry} and $\alpha/2\leq\kappa_t\leq3\alpha/2$, inversion and averaging give
\[
    \frac{2}{3\Lambda_L}I\leq A_{\delta,e}\leq 2\Lambda_L I .
\]
Thus for fixed $L$ the equation is uniformly parabolic, independently of $\delta$, $e$ and the chart center. Ellipticity and the fixed point bound control the $C^{\gamma,\gamma/2}$ norm of $A_{\delta,e}$. The right-hand side is uniformly bounded in the same norm since each background difference quotient is an average of first derivatives. We have $v(\cdot,0)=0$ and $\|v\|_\infty\leq\|D_xU\|_\infty$. Initial and interior Schauder estimates therefore bound $v$ in $C^{2+\gamma,1+\gamma/2}$ on the ball of radius $1/4$ over $[0,s]$ with the same uniformity. Passing to the limit as $\delta\to0$ gives one more spatial derivative. Iteration and the equation give smoothness up to $t=0$ and bounds of each order at this fixed $L$. Finally, $\kappa_0=\alpha$ and $\partial_t\kappa_t=-\Ric(\alpha)+\sq\partial\bpartial(\partial_t U)=-\Ric(\kappa_t)$. This gives the required flow with $\tau_L^{\rm loc}=s$.

(2) For any smooth flow with the same initial form, the definition of $P$ gives
\begin{align*}
    \sq\partial\bpartial P&=\Ric(\alpha)-\Ric(\kappa_t).
\end{align*}
Integrating the flow equation gives \eqref{eq:crf-approximate-potential}.

(3) We will apply the maximum principle to $\partial_t P$ on any interval $[0,\tau]$ in the statement. Write $c_\tau\alpha\leq\kappa_t\leq C_\tau\alpha$ there. We already have
\[
 |P|\leq n\max\{|\log c_\tau|,|\log C_\tau|\},\qquad
 |U|\leq\tau\sup|P|.
\]
We apply the local estimate proved in Step~1 of Proposition~\ref{crf-local-limit} below. Its only inputs are the scalar equation in (1), the two metric bounds, the displayed bound for $U$, and the initial chart bounds. In particular it uses none of Steps~2--4 of this proof. Applied in the fixed-$L$ charts, it gives $\sup_{\Omega_L^o\times[0,\tau]}|\partial_t P|<\infty$ since $\partial_t P=\partial_t^2 U$. This preliminary bound may depend on $L,\tau,c_\tau,C_\tau$ and the background data. We use it only to localize the maximum in Step~2.

\textbf{Step 2.} Upper bounds for the potential and its time derivatives.\par\nopagebreak[3]

(4) The evolution of the volume form gives $\partial_t P=-\operatorname{tr}_{\kappa_t}\Ric(\kappa_t)$, so
\begin{align}
    \mathscr L_\kappa P&=-\operatorname{tr}_{\kappa_t}\Ric(\alpha),
    \nonumber\\
    \mathscr L_\kappa(\partial_t P)&=-|\Ric(\kappa_t)|^2_{\kappa_t}\leq0.
    \label{eq:crf-P-evolution}
\end{align}
For the second identity, $\partial_t\Ric(\kappa_t)=-\sq\partial\bpartial(\partial_t P)$. Let $\mathsf R_\kappa$ be the coefficient matrix of $\Ric(\kappa_t)$. Then $\partial_t(k^{-1})=k^{-1}\mathsf R_\kappa k^{-1}$. Thus differentiating the negative trace gives the complex Laplacian of $\partial_t P$ minus $|\Ric(\kappa_t)|_{\kappa_t}^2=\operatorname{tr}((k^{-1}\mathsf R_\kappa)^2)$, the sum of the squared Chern--Ricci eigenvalues. The initial Chern--Ricci bound in \eqref{eq:hermitian-chern--Ricci} gives $(\partial_t P)(\cdot,0)\leq n^2C_{f,2}/L^2$.

(5) By \eqref{eq:hermitian-conformal-estimates} and $\kappa_t\geq c_\tau\alpha$ we have $|\operatorname{tr}_{\kappa_t}\sq\partial\bpartial f|\leq nC_{f,2}/(c_\tau L^2)$. Take $B=1+nC_{f,2}/(c_\tau L^2)$. For $\delta>0$, the function
\begin{align*}
    \partial_t P-K_0 L^{-2}-\delta(f+Bt)
\end{align*}
is nonpositive at $t=0$, has $\mathscr L_\kappa$ at most $-\delta$, and tends uniformly to $-\infty$ at the boundary because $\partial_t P$ is bounded. If positive somewhere, it has a positive maximum at an interior spatial point and a positive time, where its spatial Laplacian is nonpositive and its time derivative is nonnegative, taken from the left at $\tau$ if necessary. This contradicts its strict differential inequality. Send $\delta\downarrow0$, then integrate from the zero initial values of $P$ and $U$ to obtain \eqref{eq:crf-approximate-upper}. The constant $B$ disappears in this limit.

\textbf{Step 3.} Lower bounds from the barriers.\par\nopagebreak[3]

(6) Taking the trace of \eqref{eq:crf-approximate-potential} gives $\mathscr L_\kappa U=P-n+\operatorname{tr}_{\kappa_t}(\alpha-t\Ric(\alpha))$. Using \eqref{eq:crf-P-evolution} in the evolution of $Q_\phi$ gives
\begin{align}
    \mathscr L_\kappa Q_\phi
      &=\operatorname{tr}_{\kappa_t}
             (\alpha-D\Ric(\alpha)+D\sq\partial\bpartial\phi)
         \geq \tfrac12\operatorname{tr}_{\kappa_t}\alpha,\nonumber\\
    Q_\phi(\cdot,0)&=-D\phi\geq0 .
    \label{eq:crf-Q-evolution}
\end{align}

(7) The function $Q_\phi$ is bounded below because $P,U$ are bounded and $\phi\leq0$. Apply the minimum principle to $Q_\phi+\delta(f+Bt)$ with the same $B$ as in Step~2. The function has strictly positive $\mathscr L_\kappa$ and tends to $+\infty$ at the boundary. If $Z\ne\varnothing$, it also tends to $+\infty$ near each point of $Z$, uniformly in time, by the hypothesis on $\phi$. A negative value would therefore give a negative minimum off $Z$ at a positive time, contradicting the differential inequality. Sending $\delta\downarrow0$ proves $Q_\phi\geq0$. Because $D-t\geq D/2$ and $L\geq1$, \eqref{eq:crf-approximate-upper} and $\phi\leq0$ imply
\begin{align*}
    P&\geq \frac{D\phi-U-nt}{D-t}
         \geq 2\phi-\bigl(n+K_0D/4\bigr),\\
    Q_\phi&\leq 5K_0D^2/8+nD/2-D\phi.
\end{align*}
Taking $C_D=\max\{n+K_0D/4,5K_0D^2/8+nD/2\}$ gives \eqref{eq:crf-Q-P-bounds}.

(8) For the bounded choice $\phi_L$ in \eqref{eq:crf-two-barriers}, Lemma~\ref{global-smooth-barrier} and \eqref{eq:hermitian-chern--Ricci} give
\begin{align*}
    \alpha-D\Ric(\alpha)+D\sq\partial\bpartial\phi_L
       &\geq \alpha+nD\sq\partial\bpartial f
        \geq (1-nDC_{f,2}L^{-2})\alpha .
\end{align*}

(9) For the second choice, $b_\sigma\leq C_\sigma C_u u$ by \eqref{eq:canonical-pointwise-growth}. Completing the square yields $b_\sigma-\varepsilon u^2\leq A_{\sigma,\varepsilon}$. Thus $\phi_{\sigma,\varepsilon,L}\leq0$ since $f_L\geq0$. It tends to $-\infty$ at each point of $Z=\{\sigma=0\}\cap\Omega_L^o$, since the other terms are smooth there. On $\{\sigma\ne0\}$ we have $\sq\partial\bpartial b_\sigma=\Ric(\omega_g)$ by \eqref{eq:canonical-poincare-lelong}, and hence
\begin{align*}
    \alpha-D\Ric(\alpha)+D\sq\partial\bpartial\phi_{\sigma,\varepsilon,L}
       &=\alpha-D\varepsilon\sq\partial\bpartial u^2
        \geq(1-D\varepsilon C_u)\alpha .
\end{align*}
Here the term $-nf_L$ in the barrier cancels the contribution of the conformal change to $\Ric(\alpha)$, and the lower bound uses $\alpha\geq\omega_g$. Both choices satisfy \eqref{eq:crf-admissible-barrier} under the stated restrictions on $D$, $L$, and $\varepsilon$.

\textbf{Step 4.} Two-sided metric estimates.\par\nopagebreak[3]

(10) We prove \eqref{eq:crf-eigenvalue-estimate} using the largest eigenvalue $\Lambda_{\max}$ of $\kappa_t$ relative to $\alpha$. At a fixed point and time take holomorphic normal coordinates for $g$ and diagonalize $k$ there by a unitary change of coordinates. At the center write $k_{i\bar i}=\lambda_i$, with $\lambda_1\geq\cdots\geq\lambda_n>0$. These are eigenvalues relative to $\omega_g$, so $\Lambda_{\max}=e^{-f}\lambda_1$. Define smooth local functions $q=k_{1\bar1}$, $E=e^f$, and $\Lambda_{\mathrm{dir}}=q/(E g_{1\bar1})$, using the same fixed coordinate direction nearby. The Rayleigh quotient gives $\Lambda_{\mathrm{dir}}\leq\Lambda_{\max}$ with equality at the chosen point. In the following pointwise calculation assume $\Lambda_{\mathrm{dir}}\geq1$, so $q\geq E$ at that point.

(11) The form $\kappa_t-\alpha$ is closed by \eqref{eq:crf-approximate-potential}. For $b_{i\bar j}=k_{i\bar j}-E g_{i\bar j}$, closedness gives $\partial_1 b_{i\bar j}=\partial_i b_{1\bar j}$ and its conjugate. Hence $\partial_1\partial_{\bar1}b_{i\bar i}=\partial_i\partial_{\bar i}b_{1\bar1}$ for each $i$. The same identity holds for $g$. Since its first derivatives vanish at the center, we obtain there, with $E_{i\bar j}=\partial_i\partial_{\bar j}E$,
\begin{align*}
    \partial_1\partial_{\bar1} k_{i\bar i}
       -\partial_i\partial_{\bar i}k_{1\bar1}
       &=E_{1\bar1}-E_{i\bar i}.
\end{align*}
Since $\partial_tq=\partial_1\partial_{\bar1}\log\det k$ and $\partial_{\bar1} k=(\partial_1 k)^*$, differentiating the log determinant and using the preceding identity gives
\begin{align*}
    \mathscr L_\kappa q
    =\sum_i\lambda_i^{-1}(E_{1\bar1}-E_{i\bar i})
        -\sum_{i,j}\frac{|\partial_1 k_{i\bar j}|^2}{\lambda_i\lambda_j}.
\end{align*}
In $\mathscr L_\kappa\log \Lambda_{\mathrm{dir}}$ the first sum, divided by $q$, is bounded above by $2C_{\exp}L^{-2}\operatorname{tr}_{\kappa_t}\alpha$. Indeed, each $|E_{i\bar i}|\leq C_{\exp}L^{-2}E^2$ by \eqref{eq:hermitian-conformal-estimates} and $q\geq E$. The contribution of $-f$ is at most $C_{f,2}L^{-2}\operatorname{tr}_{\kappa_t}\alpha$. The contribution of $-\log g_{1\bar1}$ is
$\sum_i\lambda_i^{-1}\partial_i\partial_{\bar i}\log g_{1\bar1}
=-\sum_i\lambda_i^{-1}R^g_{i\bar i1\bar1}\leq0$, where $R^g_{i\bar j k\bar\ell}$ are the Chern curvature components of $(T^{1,0}X,g)$. The inequality uses $\HBSC(\omega_g)\geq0$. Thus
\begin{align*}
    \mathscr L_\kappa\log \Lambda_{\mathrm{dir}}
    &\leq-\frac{1}{q}\sum_{i,j}
              \frac{|\partial_1 k_{i\bar j}|^2}{\lambda_i\lambda_j}
          +|\partial\log q|_{\kappa_t}^2\\
    &\qquad +(2C_{\exp}+C_{f,2})L^{-2}
                    \operatorname{tr}_{\kappa_t}\alpha .
\end{align*}

(12) The first-derivative symmetry of $\kappa_t-\alpha$ gives $\partial_1 k_{i\bar1}=\partial_i q-E f_i$ for $i\ne1$, where $f_i=\partial_i f$. For $i=1$ it is $\partial_1 k_{1\bar1}=\partial_1q$. Put $\vartheta_{\mathrm{dir}}=\Lambda_{\mathrm{dir}}^{-1}\sum_{i\ne1}f_i dz^i$. Since $q=\lambda_1$ and $E/q=\Lambda_{\mathrm{dir}}^{-1}$ at the center, the terms with $j=1$ give
\[
    -\frac1q\sum_i\frac{|\partial_1 k_{i\bar1}|^2}{\lambda_i\lambda_1}
    =-|\partial\log q-\vartheta_{\mathrm{dir}}|_{\kappa_t}^2 .
\]
The terms with $j\ne1$ are nonpositive. At the center $\partial\log q=\partial\log \Lambda_{\mathrm{dir}}+\partial f$ and $|\vartheta_{\mathrm{dir}}|_{\kappa_t}\leq \Lambda_{\mathrm{dir}}^{-1}|\partial f|_{\kappa_t}$. The difference of the two gradient squares is therefore at most
\begin{align*}
    2\Lambda_{\mathrm{dir}}^{-1}|\partial f|_{\kappa_t}|\partial\log \Lambda_{\mathrm{dir}}|_{\kappa_t}
          +2|\partial f|_{\kappa_t}^2.
\end{align*}
By \eqref{eq:hermitian-conformal-estimates},
$\sq\partial f\wedge\bpartial f\leq C_{f,1}^2 L^{-2}\alpha$, which after tracing bounds $|\partial f|_{\kappa_t}^2$. We have proved
\begin{align*}
    \mathscr L_\kappa\log \Lambda_{\mathrm{dir}}
    &\leq K_{\log} L^{-2}\operatorname{tr}_{\kappa_t}\alpha
       +2\Lambda_{\mathrm{dir}}^{-1}|\partial f|_{\kappa_t}|\partial\log \Lambda_{\mathrm{dir}}|_{\kappa_t},
       \qquad K_{\log}=2C_{\exp}+C_{f,2}+2C_{f,1}^2 .
\end{align*}

(13) Write $Q=Q_\phi$. For $0<\delta\leq1$, consider $\log\Lambda_{\max}-J_L(Q)-\delta f$. Its initial value is nonpositive. Uniform equivalence bounds $\Lambda_{\max}$ above on the time interval, so the function tends to $-\infty$ uniformly as one approaches the boundary. If $Z\ne\varnothing$, then $Q\to+\infty$ near each point of $Z$ uniformly in time by (7) and the hypothesis on $\phi$. Thus the test function tends to $-\infty$ there as well. If positive somewhere, this continuous function attains a positive maximum at $(x_*,t_*)\in(\Omega_L^o\setminus Z)\times(0,\tau]$. With coordinates fixed as in (10), the smooth function $\log\Lambda_{\mathrm{dir}}-J_L(Q)-\delta f$ has a local maximum there, since $\Lambda_{\mathrm{dir}}\leq\Lambda_{\max}$ with equality at $(x_*,t_*)$. We differentiate only this smooth function, using the left time derivative if $t_*=\tau$. At the maximum,
\begin{align*}
    \Lambda_{\mathrm{dir}}\geq e^{Q/L}(1+Q/L),\qquad
    \partial\log \Lambda_{\mathrm{dir}}=J_L'(Q)\partial Q+\delta\partial f .
\end{align*}
Here $L^{-1}\leq J_L'(Q)\leq2L^{-1}$ and $J_L''(Q)=-L^{-2}/(1+Q/L)^2$. The chain rule, \eqref{eq:crf-Q-evolution}, and the estimate for $\log \Lambda_{\mathrm{dir}}$ yield
\begin{align*}
    0\leq\mathscr L_\kappa(\log \Lambda_{\mathrm{dir}}-J_L(Q)-\delta f)
    &\leq \bigl((K_{\log}+C_{f,2}+2C_{f,1}^2)L^{-2}-1/(2L)\bigr)
                  \operatorname{tr}_{\kappa_t}\alpha\\
    &\quad+2\Lambda_{\mathrm{dir}}^{-1}J_L'(Q)|\partial f|_{\kappa_t}|\partial Q|_{\kappa_t}
                  +J_L''(Q)|\partial Q|_{\kappa_t}^2.
\end{align*}
The terms containing $\delta$ are bounded by
$\delta|\operatorname{tr}_{\kappa_t}\sq\partial\bpartial f|+2\delta \Lambda_{\mathrm{dir}}^{-1}|\partial f|_{\kappa_t}^2$, which accounts for their two contributions in the first line.

(14) By Young's inequality the middle term is bounded by
\begin{align*}
    \tfrac12(-J_L''(Q))|\partial Q|_{\kappa_t}^2+
    2\frac{\Lambda_{\mathrm{dir}}^{-2}(J_L'(Q))^2}{-J_L''(Q)}|\partial f|_{\kappa_t}^2 .
\end{align*}
Indeed, setting $y=Q/L\geq0$ at the maximum gives
\[
    \frac{\Lambda_{\mathrm{dir}}^{-2}(J_L'(Q))^2}{-J_L''(Q)}
     =\Lambda_{\mathrm{dir}}^{-2}(2+y)^2
     \leq e^{-2y}\left(\frac{2+y}{1+y}\right)^2\leq4 .
\]
Thus the last two terms in (13) together are at most $8C_{f,1}^2 L^{-2}\operatorname{tr}_{\kappa_t}\alpha$. The resulting upper bound at the maximum is
\begin{align*}
    (K_*L^{-2}-1/(2L))\operatorname{tr}_{\kappa_t}\alpha,\qquad
    K_*=2C_{\exp}+2C_{f,2}+12C_{f,1}^2.
\end{align*}
This is strictly negative for $L>2K_*$, contradicting the nonnegative value of the parabolic operator at the maximum. Letting $\delta\downarrow0$ proves the upper bound in \eqref{eq:crf-eigenvalue-estimate}. The lower bound follows because the product of all relative eigenvalues is $e^P$ and each other eigenvalue is at most $e^{J_L(Q)}$.

(15) Fix an admissible $\phi$ and a spatial set on which $-\phi\leq M$. Put $B_{D,M}=C_D+DM$ and $A_{D,M}=2M+C_D+K_0D/2$. By \eqref{eq:crf-approximate-upper} and \eqref{eq:crf-Q-P-bounds}, $0\leq Q_\phi\leq B_{D,M}$, $|P|\leq A_{D,M}$ and $|U|\leq(D/2)A_{D,M}$. Since $J_L(s)\leq2s/L$ for $s\geq0$, for $L>2K_*$ we have
\[
    e^{-A_{D,M}-2(n-1)B_{D,M}/L}\alpha
       \leq\kappa_t\leq e^{2B_{D,M}/L}\alpha .
\]
If $L^2\geq2nDC_{f,2}$, apply this estimate to $\phi_L$ with $M=\operatorname{osc}_{\overline{\Omega_L}}\Xi$ to obtain \eqref{eq:crf-fixed-L-bounds}. For $\phi_{\sigma,\varepsilon,L}$, fix $0<\varepsilon\leq(2DC_u)^{-1}$ and a compact set $K\subset\{\sigma\ne0\}$. Take $L$ large enough that $K\subset\Omega_L^o$ and $f_L=0$ there. Then $M=\sup_K|b_\sigma|+\varepsilon\sup_K u^2+A_{\sigma,\varepsilon}$ is independent of $L$, and $\alpha=\omega_g$ on $K$. Since $L\geq1$, we may take $c_{K,D,\sigma,\varepsilon}=e^{-A_{D,M}-2(n-1)B_{D,M}}$ and $C_{K,D,\sigma,\varepsilon}=\max\{2B_{D,M},(1+D/2)A_{D,M}\}$. This proves the uniform estimates, following the comparisons in \cite[Sections~3.2--3.3]{OpenAI26}.
\eproof

\subsubsection{Continuation and the local smooth limit}

\kh

Restore the subscript $L$ on $\kappa_{L,t}$, $U_L$, and $P_L$. Uniform estimates on the entire domain at a fixed $L$ allow the flow to continue. The estimates on compact subsets of $X$ are uniform as $L$ tends to infinity.

\bproposition\label{crf-local-limit}
Under the standing assumptions of this section, the approximating flows and their limit have the following properties.

(1) Fix $T>0$ and take any level $L=L_j$ satisfying $L>2K_*$ and $L^2\geq4nTC_{f,2}$, with $K_*$ as in Lemma~\ref{chern--Ricci-a-priori}. The Chern--Ricci flow from $\alpha_L$ exists on $\Omega_L^o\times[0,T]$ and is uniformly equivalent to $\alpha_L$ there. It is unique among smooth solutions from $\alpha_L$ that are uniformly equivalent to $\alpha_L$ on this cylinder. On this interval it has bounded geometry of every order in the charts of Lemma~\ref{complete-hermitian-approximations} restricted to smaller balls. The global equivalence and derivative bounds may depend on both $L$ and $T$.

(2) Along a single subsequence of levels $L\to\infty$, the triples $(U_L,P_L,\kappa_{L,t})$ converge smoothly on compact subsets of $X\times[0,\infty)$, including at the initial time, to $(U,P,\omega_t)$. The limiting forms $\omega_t$ define a K\"ahler--Ricci flow $h_t$ smooth up to $t=0$ and satisfy
\begin{align}
    \omega_t&=\omega_g-t\Ric(\omega_g)+\sq\partial\bpartial U,\nonumber\\
    P&=\partial_t U=\log(\omega_t^n/\omega_g^n),\qquad
    U(\cdot,0)=P(\cdot,0)=0,\nonumber\\
    \omega_0&=\omega_g,\qquad
    \partial_t\omega_t=-\Ric(\omega_t),\qquad 0<\omega_t\leq\omega_g .
    \label{eq:crf-limit-equation}
\end{align}
In particular $\rho=-P\geq0$, $U\leq0$, and
$\partial_t\rho=\operatorname{tr}_{\omega_t}\Ric(\omega_t)\geq0$.

(3) For each $x\in X$ there is $C_x>0$ independent of $t$ such that $\rho(x,t)\leq C_x(1+t)$ for all $t\geq0$. For every finite $T>0$ there is a constant $C_T>0$, independent of the radius $R$ and of $t\in[0,T]$, such that
\begin{align}
    \sup_{0\leq t\leq T}\frac{1}{\operatorname{Vol}_g B_g(o,R)}
          \int_{B_g(o,R)}\rho(x,t)\,\frac{\omega_g^n}{n!}
             \leq C_T R \qquad (R\geq1).
    \label{eq:crf-limit-volume-average}
\end{align}

(4) For each finite $T>0$ there exist a smooth function $Q$ on $X\times[0,T]$ and a constant $c_T>0$ such that
\begin{align}
    Q\geq c_T(1+r^2),\qquad
    \bigl(\partial_t-\operatorname{tr}_{\omega_t}\sq\partial\bpartial\bigr)Q
         \geq c_T\operatorname{tr}_{\omega_t}\omega_g .
    \label{eq:crf-limit-smooth-barrier}
\end{align}
\eproposition

\bproof
\textbf{Step 1.} Local parabolic regularity.\par\nopagebreak[3]

(1) We first prove a local estimate for any smooth solution of \eqref{eq:crf-approximate-potential} with $P_L=\log(\kappa_{L,t}^n/\alpha_L^n)$ on a coordinate ball times $[0,\tau]$, where $0<\tau\leq T_0<\infty$. Assume two-sided metric bounds, a bound for $|U_L|$, and bounds for the initial coefficients and their derivatives on the ball. Suppressing the spatial variable, let $a_L(t)$ be the Hermitian matrix of $\alpha_L-t\Ric(\alpha_L)$, $k_L$ the matrix of $\kappa_{L,t}$, and $a_{L,0}=a_L(0)$. We require positive lower bounds for $k_L$ and $a_{L,0}$, although $a_L(t)$ may be indefinite. All coordinate derivatives of $a_L(t)$ are controlled by those of $\alpha_L$, its positive lower bound, and $T_0$, since $\Ric(\alpha_L)=-\sq\partial\bpartial\log\det a_{L,0}$.

(2) For a matrix $M$, let $M^{\mathsf T}$ and $M^*=\overline M^{\mathsf T}$ denote its transpose and conjugate transpose, respectively. We use the coefficient convention $h(w,w)=w^{\mathsf T}H\overline w$. For $w\in\C^n$ let $\mathbf v\in\R^{2n}$ be the column with blocks $\operatorname{Re}w$ and $\operatorname{Im}w$. For a Hermitian matrix $H$ put
\[
 \iota(H)=
 \begin{pmatrix}
  \operatorname{Re}H&\operatorname{Im}H\\
  -\operatorname{Im}H&\operatorname{Re}H
 \end{pmatrix},
 \qquad J_0=\begin{pmatrix}0&-I\\ I&0\end{pmatrix}.
\]
The matrix $\iota(H)$ is the real matrix of the complex-linear map $H^{\mathsf T}$. In particular
\[
 \mathbf v^{\mathsf T}\iota(H)\mathbf v=w^{\mathsf T}H\overline w,\qquad
 \det_{\R}\iota(H)=|\det_{\C}H^{\mathsf T}|^2=(\det_{\C}H)^2.
\]
For real symmetric $M$ and positive definite real symmetric $B$ of size $2n$, set
\begin{align*}
    \mathcal T(M)&=\tfrac14(M+J_0^{\mathsf T}MJ_0),\qquad
    S_L=\iota(a_L(t)),\qquad
    \mathcal F(B)=\tfrac12\log\det_{\R} B .
\end{align*}
Write $x=(\operatorname{Re}z,\operatorname{Im}z)$ and let $D_x^2$ denote the real spatial Hessian. Restrict $U_L$ to the complex line $\zeta\mapsto z+\zeta w$. Taking one quarter of its real Laplacian in $\zeta$ gives
\begin{align*}
    \sum_{i,j}(U_L)_{i\bar j}w^i\overline{w^j}
       =\tfrac14\bigl(D_x^2U_L(\mathbf v,\mathbf v)+D_x^2U_L(J_0\mathbf v,J_0\mathbf v)\bigr).
\end{align*}
Thus $\iota(k_L)=S_L+\mathcal T(D_x^2U_L)$ and the scalar flow equation reads
\begin{align}
    \partial_t U_L-\mathcal F\bigl(S_L+\mathcal T(D_x^2U_L)\bigr)
       =-\log\det_{\C}a_{L,0}.
    \label{eq:crf-real-hessian}
\end{align}

(3) Choose $0<\lambda<\Lambda$ so that the compact convex set $\{\lambda I\leq B\leq\Lambda I\}$ contains both $\iota(k_L)$ and $\iota(a_{L,0})$ throughout the cylinder. Here $\Lambda$ is a coordinate upper bound, independent of the point and time. The function $\mathcal F$ is smooth, concave, and uniformly elliptic there. For comparison with Chu's theorem, one may extend $\mathcal F$ to all real symmetric matrices by $B\mapsto\operatorname{tr}\eta(B)$, using a smooth real function $\eta$ equal to $\tfrac12\log$ on a neighborhood of $[\lambda,\Lambda]$ and the spectral functional calculus. The extension agrees with the original operator near this set. The map $\mathcal T$ is linear and, for $M\geq0$, it satisfies $\mathcal T(M)\geq0$ and
$\|M\|_{\mathrm{op}}/4\leq\|\mathcal T(M)\|_{\mathrm{op}}\leq\|M\|_{\mathrm{op}}/2$.
The background and right-hand side are uniformly H\"older continuous in space and time by the coefficient bounds for $\alpha_L$.

(4) To apply the interior estimate through $t=0$, write
$p_{L,1}(x)=(\partial_t P_L)(x,0)=-\operatorname{tr}_{\alpha_L}\Ric(\alpha_L)(x)$.
Let $\widetilde U=U_L$ for $t\geq0$ and extend it to $-1\leq t<0$ by
$\widetilde U(x,t)=U_-(x,t):=t^2p_{L,1}(x)/2$. Extend $S_L$ on that interval by
$\iota(a_{L,0})-\mathcal T(D_x^2U_-)$ and the right-hand side of
\eqref{eq:crf-real-hessian} by $tp_{L,1}-\log\det_{\C}a_{L,0}$. The extended equation holds for negative time since the matrix in $\mathcal F$ is exactly $\iota(a_{L,0})$. At $t=0$ the background and right-hand side match their original values and are locally Lipschitz in time with controlled norms. Both pieces of the extended potential and their first time derivatives vanish identically in space at $t=0$. Hence all their spatial derivatives match there. The flow equation gives $(\partial_t^2 U_L)(\cdot,0)=p_{L,1}$, which agrees with $\partial_t^2 U_-$. Thus $\widetilde U$ is $C^2$ across the initial face. The coefficient bounds of the extensions depend only on the initial coordinate data. Only the argument of $\mathcal F$ is required to lie in the compact convex set in (3), which it does on the whole extended cylinder.

(5) We need a parabolic H\"older bound with some positive exponent for $D_x^2U_L$ and $\partial_tU_L$ on smaller cylinders. Compare \cite[Theorem~5.1]{Chu16}. We give the argument for the operator in \eqref{eq:crf-real-hessian}, including the dependence of the bound at the initial face.

\textit{(a) Scalar inequalities.} On the extended cylinder write $\partial_t\widetilde U=\log\det k+f_*$, where $k=a+(\widetilde U_{i\bar j})$ equals $k_L$ for $t\geq0$ and $a_{L,0}$ for $t<0$. For $t\geq0$ take $a=a_L(t)$ and $f_*=-\log\det a_{L,0}$. For $t<0$ use $a=a_{L,0}-((U_-)_{i\bar j})$ and $f_*=tp_{L,1}-\log\det a_{L,0}$. The spatial derivatives through order two and the one-sided time derivatives of $a,f_*$ are controlled by $T_0$, the lower bound for $a_{L,0}$ and the coordinate bounds for $a_{L,0}$ through order six. These bounds also give a common Lipschitz bound across $t=0$ since $a,f_*$ are continuous there. Put
\[
 \mathcal L_k v=\partial_t v-\operatorname{tr}(k^{-1}(v_{i\bar j})),
 \qquad w_0=-\partial_t\widetilde U,\qquad w_\xi=\widetilde U_{\xi\bar\xi}
\]
for a constant Euclidean unit vector $\xi\in\C^n$. Here $\partial_\xi=\sum_i\xi^i\partial_i$, $\partial_{\bar\xi}=\overline{\partial_\xi}$, and $\widetilde U_{\xi\bar\xi}=\partial_\xi\partial_{\bar\xi}\widetilde U$. Derivatives of matrices are taken entrywise.

For a real test function $v$, differentiate $\log\det_{\C}k=\frac12\log\det_{\R}\iota(k)$ in the direction $(v_{i\bar j})$. By (2), $\iota((v_{i\bar j}))=\mathcal T(D_x^2v)$, so
\[
    \operatorname{tr}\bigl(k^{-1}(v_{i\bar j})\bigr)
    =\tfrac12\operatorname{tr}_{\R}\bigl(\iota(k^{-1})\mathcal T(D_x^2v)\bigr)
    =\tfrac14\operatorname{tr}_{\R}\bigl(\iota(k^{-1})D_x^2v\bigr),
\]
since $\iota(k)^{-1}=\iota(k^{-1})$ commutes with $J_0$. Thus the real coefficient matrix of the spatial trace has eigenvalues in $[1/(4\Lambda),1/(4\lambda)]$. The bounds for $k,a,f_*$ give uniform bounds for $w_0,w_\xi$, independent of $\xi$. Differentiation on either side of $t=0$ gives
\begin{align*}
 \mathcal L_k w_0
    &=-\operatorname{tr}(k^{-1}\partial_t a)-\partial_t f_*,\\
 \mathcal L_k w_\xi
    &=\operatorname{tr}(k^{-1}\partial_\xi\partial_{\bar\xi} a)+\partial_\xi\partial_{\bar\xi}f_*
      -\operatorname{tr}(k^{-1}(\partial_\xi k) k^{-1}(\partial_{\bar\xi}k)).
\end{align*}
The last trace equals $\|k^{-1/2}(\partial_\xi k)k^{-1/2}\|_{\mathrm{HS}}^2$ since $\partial_{\bar\xi}k=(\partial_\xi k)^*$. Hence $\mathcal L_k w_0\leq C_0$ and $\mathcal L_k w_\xi\leq C_0$, where $C_0>0$ depends only on $n,\lambda,\Lambda$ and the indicated derivative bounds for $a,f_*$. The functions $w_0,w_\xi$ and their first and second spatial derivatives match at zero by (4). Their time derivatives have the same one-sided limits $-p_{L,1}$ and $0$, respectively. Thus both scalar inequalities hold across $t=0$ by continuity of the left-hand sides.

\textit{(b) Fixed directions.} For any two space-time points $\mathfrak p,\mathfrak q$ in the cylinder, $\log\det k(\mathfrak q)-\log\det k(\mathfrak p)$ is the trace pairing of $k(\mathfrak q)-k(\mathfrak p)$ with
\[
 A(\mathfrak p,\mathfrak q)=\int_0^1\big((1-\sigma)k(\mathfrak p)+\sigma k(\mathfrak q)\big)^{-1}\,d\sigma .
\]
We have $\Lambda^{-1}I\leq A\leq\lambda^{-1}I$. There are fixed unit vectors $\xi_1,\ldots,\xi_m$ such that for every pair $\mathfrak p,\mathfrak q$ one can choose coefficients $c_\nu=c_\nu(\mathfrak p,\mathfrak q)$ with
\[
 A=\sum_{\nu=1}^m c_\nu\,\overline{\xi_\nu}\xi_\nu^{\mathsf T},
 \qquad 0<c_*\leq c_\nu\leq c^*.
\]
Here $m$, the directions and the bounds depend only on $n,\lambda,\Lambda$. Indeed, normalize the entire compact set $\{\Lambda^{-1}I\leq A\leq\lambda^{-1}I\}$ by dividing each matrix by its trace. In the trace-one hyperplane enclose each such point in the interior of a small simplex of positive definite matrices and decompose its vertices spectrally. A finite subcover supplies rank-one projections whose convex hull contains the normalized set in its relative interior. Denote these projections by $\Pi_\nu=\overline{\xi_\nu}\xi_\nu^{\mathsf T}$. By compactness there is a single $0<\delta<1/m$ such that $(A/\operatorname{tr}A-\delta\sum_\nu\Pi_\nu)/(1-m\delta)$ remains in this convex hull for every $A$. A convex representation of this matrix gives $\delta n/\Lambda\leq c_\nu\leq n/\lambda$ after restoring the trace. The projections span the Hermitian matrices over $\R$ since their affine hull is the trace-one hyperplane. For $n=1$ the single projection $I$ suffices.

Set $w_\nu=w_{\xi_\nu}$ and $c_0=1$. Since $\operatorname{tr}(\overline{\xi}\xi^{\mathsf T}(\widetilde U_{i\bar j}))=\widetilde U_{\xi\bar\xi}$, for any $\mathfrak p,\mathfrak q$ in a backward cylinder $\mathcal Q_r=B_r(x_0)\times(t_0-r^2,t_0]$ contained in the extended cylinder, with Euclidean spatial radius $0<r\leq1$, we obtain
\[
 \left|\sum_{\nu=0}^m c_\nu(\mathfrak p,\mathfrak q)(w_\nu(\mathfrak q)-w_\nu(\mathfrak p))\right|
 \leq C_1 r.
\]
The error comes from the differences of $a$ and $f_*$, so $C_1$ uses only their Lipschitz bounds and $n,\lambda,\Lambda$. More explicitly, subtracting the two equations for $\partial_t\widetilde U$ gives
\[
 \sum_{\nu=0}^m c_\nu(\mathfrak p,\mathfrak q)\big(w_\nu(\mathfrak q)-w_\nu(\mathfrak p)\big)
 =-\operatorname{tr}\big(A(\mathfrak p,\mathfrak q)(a(\mathfrak q)-a(\mathfrak p))\big)-f_*(\mathfrak q)+f_*(\mathfrak p).
\]
We decrease $c_*$ and increase $c^*$ if necessary so that $c_*\leq c_0=1\leq c^*$.

\textit{(c) Decay of oscillation.} Put $M_\nu=\sup_{\mathcal Q_r}w_\nu$ and $v_\nu=M_\nu-w_\nu$. Then $v_\nu\geq0$ and $\mathcal L_k v_\nu\geq-C_0$. Apply the Krylov--Safonov weak Harnack inequality for uniformly parabolic operators in nondivergence form. In $\mathcal Q_r$ take $\mathcal Q^-=B_{\theta r}(x_0)\times(t_0-3r^2/4,t_0-r^2/2]$ and $\mathcal Q^+=\mathcal Q_{\theta r}$ with $0<\theta<1/2$. For $\theta$ sufficiently small it gives
\[
 \left(\frac{1}{|\mathcal Q^-|}\int_{\mathcal Q^-}v_\nu^{p_*}\,dx\,dt\right)^{1/p_*}
 \le C_2\bigl(\inf_{\mathcal Q^+}v_\nu+C_0r^2\bigr).
\]
The relative sizes, $\theta\in(0,1/2)$, $p_*>0$ and $C_2$ depend only on dimension and ellipticity. Values at the top time follow by continuity. For $\mathfrak p\in \mathcal Q^+$, $\mathfrak q\in \mathcal Q^-$, part (b) and nonnegativity give, for $0\leq i\leq m$,
\[
 c_* v_i(\mathfrak p)\leq\sum_{\nu=0}^m c_\nu(\mathfrak p,\mathfrak q)v_\nu(\mathfrak p)
 \leq c^*\sum_{\nu=0}^m v_\nu(\mathfrak q)+C_1 r.
\]
Thus $v_i(\mathfrak p)\leq C_3(\sum_\nu v_\nu(\mathfrak q)+r)$ with $C_3=(c^*+C_1)/c_*$. We take the normalized $L^{p_*}$ mean in $\mathfrak q$ and sum over $i$ to obtain
\[
 \sum_i\sup_{\mathcal Q^+}v_i\le C_4\left(\sum_\nu\inf_{\mathcal Q^+}v_\nu+r\right).
\]
For $p_*<1$ one uses $(\sum b_\nu)^{p_*}\leq\sum b_\nu^{p_*}$ for $b_\nu\ge0$ and the fixed finite number of terms. Write $\Omega(r)=\sum_\nu\operatorname{osc}_{\mathcal Q_r} w_\nu$. The left-hand side of the last inequality dominates $\Omega(\theta r)$, as each $v_i$ is nonnegative. Since $\sum_\nu\inf_{\mathcal Q^+}v_\nu\leq\Omega(r)-\Omega(\theta r)$, it follows that
\[
 \Omega(\theta r)\leq \frac{C_4}{1+C_4}\Omega(r)+C_4r .
\]
Here $C_4$ depends only on $m,p_*,C_0,C_2,C_3$, since $r\leq1$ and the sum has $m+1$ terms. Put $\lambda_*=C_4/(1+C_4)$ and choose $0<\gamma_*<1$ with $\lambda_*<\theta^{\gamma_*}$. For $r_j=\theta^j r_0$ with $0<r_0\leq1$ and $\mathcal Q_{r_0}$ contained in the extended cylinder, we have
\[
 \frac{\Omega(r_{j+1})}{r_{j+1}^{\gamma_*}}
 \leq \lambda_*\theta^{-\gamma_*}\frac{\Omega(r_j)}{r_j^{\gamma_*}}
       + C_4\theta^{-\gamma_*}r_0^{1-\gamma_*}.
\]
The coefficient of the first term is strictly less than one. Summing the geometric series and using monotonicity of $\Omega$ between successive radii gives $\Omega(r)\leq C_5 r^{\gamma_*}$ for $0<r\leq r_0$. Here $C_5$ depends on $r_0,\theta,\gamma_*,C_4$ and the uniform bounds for the $w_\nu$.

Fix concentric balls $B'\Subset B''$ with $\overline{B''}$ contained in the original coordinate ball. Take $r_0$ to be the smaller of $1/2$ and half the distance from $B''$ to the boundary of that ball. For every $(x_0,t_0)\in B''\times[-1/2,\tau]$ the cylinder $\mathcal Q_{r_0}$ lies in the extended domain since $t_0-r_0^2\geq-3/4$. Thus the same oscillation estimate holds at all these centers. For two distinct points $(x,t),(y,s)$ in $B''\times[-1/2,\tau]$ put
\[
    d_{\rm par}=|x-y|+|t-s|^{1/2}.
\]
If $d_{\rm par}<r_0/2$, the backward cylinder of radius $2d_{\rm par}$ with top center at the later point (either point if $t=s$) contains both. Hence $|w_\nu(x,t)-w_\nu(y,s)|\leq C_5(2d_{\rm par})^{\gamma_*}$. For $d_{\rm par}\geq r_0/2$ use the supremum bounds.

The spanning property in (b) expresses each $\widetilde U_{i\bar j}$ as a fixed linear combination of the $w_\nu$ for $\nu\geq1$. Also $\partial_t\widetilde U=-w_0$. Thus the right-hand side of
\[
 \partial_t\widetilde U-\tfrac14\Delta_{\R^{2n}}\widetilde U=-w_0-\sum_{i=1}^n\widetilde U_{i\bar i}
\]
is uniformly $C^{\gamma_*,\gamma_*/2}$ on $B''\times[-1/2,\tau]$. The interior Schauder estimate for this constant-coefficient equation bounds $D_x^2U_L$ in the same norm on $B'\times[0,\tau]$, including $t=0$. The constant depends only on $n,T_0,\lambda,\Lambda$, the initial coefficient bounds in (a), the two spatial margins, and $\|U_L\|_\infty$. Here $\|\widetilde U\|_\infty$ for negative times is controlled by $\|p_{L,1}\|_\infty/2$. In particular the estimate is uniform in $0<\tau\leq T_0$.

(6) For higher regularity, work at $t\geq0$ and put $D_\ell=\partial/\partial x^\ell$ for $1\leq\ell\leq2n$. Differentiating the scalar equation in this real direction gives
\begin{align*}
    (\partial_t-\Delta_{\kappa_{L,t}}^{\C})(D_\ell U_L)
    =\operatorname{tr}(k_L^{-1}D_\ell a_L(t))
      -D_\ell\log\det_{\C} a_{L,0},
    \qquad
    \Delta_{\kappa_{L,t}}^{\C}v
       =\operatorname{tr}_{\kappa_{L,t}}(\sq\partial\bpartial v).
\end{align*}
The leading coefficients are uniformly elliptic and parabolically H\"older continuous. On a smaller ball, Taylor expansion with a fixed spatial increment bounds $D_xU_L$ in terms of the supremum norms of $U_L$ and $D_x^2U_L$ and the distance to the boundary. This gives the required supremum bound for the first differentiated equation. Each further spatial differentiation preserves the leading operator. At differentiation order $d\geq1$, the source terms involve spatial derivatives of $a_L(t)$ and $\log\det a_{L,0}$ through order $d$ and at most $d-1$ spatial derivatives of $k_L$. Their H\"older norms are therefore controlled by the preceding estimates. Apply interior and initial-value Schauder estimates on successively smaller balls. The differentiated initial data vanish. This yields all spatial derivatives, with constants depending on the smaller balls, the order, the ellipticity and potential bounds, and the corresponding initial coefficient bounds. The scalar equation then controls the time derivatives and mixed derivatives recursively. In particular, once we control four spatial derivatives of $U_L$, the matrices $k_L$ have bounded second spatial derivatives. Thus $\partial_t P_L=-\operatorname{tr}_{\kappa_{L,t}}\Ric(\kappa_{L,t})$ is bounded, as required in Lemma~\ref{chern--Ricci-a-priori}. For a fixed time bound $T_0$, all estimates are uniform in $\tau\leq T_0$ and retain any uniformity of the inputs in the center or in $L$.

\textbf{Step 2.} Uniqueness and continuation at a fixed level.\par\nopagebreak[3]

(7) Fix $L$ and suppress this index in the two flows and their potentials. Let $\kappa_t^{(1)}$ and $\kappa_t^{(2)}$ be two smooth flows from $\alpha_L$, both uniformly equivalent to $\alpha_L$ on $\Omega_L^o\times[0,\tau]$. Normalize their potentials by \eqref{eq:crf-approximate-potential}. Then $V=U^{(1)}-U^{(2)}$ satisfies
\begin{align*}
    \partial_t V=\mathcal A_t V,\qquad
    \mathcal A_t V=\int_0^1
         \operatorname{tr}_{(1-\theta)\kappa_t^{(2)}+\theta\kappa_t^{(1)}}
            (\sq\partial\bpartial V)\,d\theta.
\end{align*}
This follows by differentiating the log determinant on the line segment of positive matrices. The convex combinations have common upper and lower bounds relative to $\alpha_L$, uniformly in $\theta$. The metric equivalences bound $P^{(1)},P^{(2)}$, so $V$ is bounded there by integration. Choose $B=1+\sup|\mathcal A_t f_L|$, with the supremum over $\Omega_L^o$ and $[0,\tau]$. It is finite by \eqref{eq:hermitian-conformal-estimates} and the two metric equivalences. The functions $\pm V-\delta(f_L+Bt)$ for $\delta>0$ have nonpositive initial value, tend to $-\infty$ at the boundary, and have $\partial_t-\mathcal A_t$ strictly negative. The maximum principle and $\delta\downarrow0$ give $V=0$, hence $\kappa_t^{(1)}=\kappa_t^{(2)}$ by \eqref{eq:crf-approximate-potential}.

(8) By short-time existence and (7), the flows from $\alpha_L$ that are uniformly equivalent to $\alpha_L$ on each closed time subinterval agree on overlaps. They define a maximal flow in this class on $[0,t_L^*)$. Fix $D>0$. Assume $L>2K_*$ and $L^2\geq2nDC_{f,2}$. If $t_L^*\leq D/2$, the bounds in \eqref{eq:crf-fixed-L-bounds} hold on every $[0,\tau]$ with $\tau<t_L^*$, with the same constants for all such $\tau$.

(9) Apply Step~1 in the charts of Lemma~\ref{complete-hermitian-approximations}. The background bounds depend on $L,D$ and the derivative order, and the metric and potential bounds are uniform up to $t_L^*$. Thus, with $T_0=D/2$ in Step~1, all mixed derivatives of the metric coefficients are uniformly bounded in the smaller charts for $t_L^*/2\leq t<t_L^*$, with constants independent of the right endpoint of the subinterval used to obtain the estimates. Integrating a bound for each spatial derivative of $\partial_t\kappa_{L,t}$ proves that the corresponding spatial derivative of $\kappa_{L,t}$ has a uniform limit on the smaller charts as $t\uparrow t_L^*$. These limits define a smooth form $\kappa_{L,t_L^*}$. It remains uniformly equivalent to $\alpha_L$ and is complete with bounded geometry of every order by the same charts.

(10) The limiting form satisfies the hypotheses of \cite[Lemma~2.1]{LeeTam20}. Restart the flow from this form at $t_L^*$ using Step~1 of Lemma~\ref{chern--Ricci-a-priori}. Indeed, rescaling the smaller charts in (9) to unit balls gives uniform chart bounds for the new initial form. The same proper function $f_L$ has bounded complex Laplacian with respect to this form by metric equivalence and \eqref{eq:hermitian-conformal-estimates}. All spatial derivatives agree at the joining time by (9). The Chern--Ricci equation expresses each time derivative recursively using the metric and its spatial derivatives, so the time and mixed derivatives agree as well. The joined flow stays uniformly equivalent to $\alpha_L$ on the resulting closed time intervals. This contradicts maximality and proves $t_L^*>D/2$. Taking $D=2T$ gives existence on $[0,T]$, with bounded geometry on the stated interval by Step~1.

\textbf{Step 3.} Local compactness and the limiting flow.\par\nopagebreak[3]

(11) Fix a compact set $K\subset X$ and a finite $T>0$. Take $D=2(T+1)$ and $0<\varepsilon\leq(2DC_u)^{-1}$, fixed independently of $L$. By Lemma~\ref{canonical-sections} and compactness, choose finitely many pairs of holomorphic coordinate balls $V_j\Subset W_j$ and sections $\sigma_j$ such that the $V_j$ cover $K$ and $W_j\Subset\{\sigma_j\ne0\}$. For all sufficiently large $L$, (10) gives existence with metric equivalence on $[0,T+1]$. Also, all $\overline W_j$ lie in $\Omega_L^o$ and $\alpha_L=\omega_g$, $f_L=0$ near them. The section barriers of Lemma~\ref{chern--Ricci-a-priori} give uniform bounds for $P_L,U_L$ on $\overline W_j\times[0,T+1]$. They also give
\begin{align*}
    m_{K,T}\,\omega_g\leq\kappa_{L,t}
      \leq e^{M_{K,T}/L}\omega_g
\end{align*}
there, for positive constants $m_{K,T}$ and $M_{K,T}$ depending on the finite cover and sections, $T,\varepsilon$, and the fixed data, independently of $L$. The background on each $W_j$ is exactly $\omega_g-t\Ric(\omega_g)$. Step~1 gives bounds for derivatives of all orders on $V_j\times[0,T]$, uniform in $L$ and including the initial face.

(12) Choose a compact exhaustion $K_m\subset\operatorname{int}K_{m+1}$ of $X$. For each $m$, discard the finitely many levels for which (11) does not yet apply to $K_m\times[0,m]$. The derivative bounds on a neighborhood of $K_m$ give successively nested subsequences converging in $C^\infty$ on these cylinders by the Arzel\`a--Ascoli theorem. The diagonal subsequence gives a single smooth limit $(U,P,\omega_t)$ on $X\times[0,\infty)$, including the initial face. The uniform lower bounds ensure positivity of $\omega_t$, and the factors $e^{M_{K,T}/L}$ tend to one. Passing to the limit in \eqref{eq:crf-approximate-potential} and in the flow equation gives \eqref{eq:crf-limit-equation}. The potential formula makes $\omega_t$ closed, since $\omega_g$ and $\Ric(\omega_g)$ are closed. Since $K_0$ is independent of $L$, \eqref{eq:crf-approximate-upper} gives $P\leq0$ and $\partial_tP\leq0$ in the limit. We have $U\leq0$ by integrating $P$, and $\partial_t\rho=-\partial_tP=\operatorname{tr}_{\omega_t}\Ric(\omega_t)$.

\textbf{Step 4.} Estimates for the limiting volume loss.\par\nopagebreak[3]

(13) Fix $D>0$, a section $\sigma$ from Lemma~\ref{canonical-sections}, and $0<\varepsilon\leq(2DC_u)^{-1}$. For every compact $K\subset\{\sigma\ne0\}$ and all sufficiently large $L$, we have $K\subset\Omega_L^o$ and $f_L=0$ on $K$. By (10) and Lemma~\ref{chern--Ricci-a-priori}, $(D-t)P_L+U_L-D\phi_{\sigma,\varepsilon,L}+nt\geq0$ on $K\times[0,D/2]$. The subsequence in (12) works for each such fixed choice. We choose $\varepsilon$ in terms of the observation time or the ball radius only after passing to the limit. Since $K$ is arbitrary, the limiting inequality holds throughout $\{\sigma\ne0\}$.
\begin{align*}
   0&\leq (D-t)P+U-D\phi_{\sigma,\varepsilon}+nt,\qquad
   0\leq t\leq D/2,\\
   \phi_{\sigma,\varepsilon}&=b_\sigma-\varepsilon u^2-A_{\sigma,\varepsilon}.
\end{align*}
Since $P=-\rho$, $U\leq0$, and $\phi_{\sigma,\varepsilon}\leq0$, we have $(D-t)\rho\leq-D\phi_{\sigma,\varepsilon}+nt$. Using $D-t\geq D/2$ and $t\leq D/2$ gives
\begin{align}
   \rho(x,t)&\leq
   2\bigl(-b_\sigma(x)+\varepsilon u(x)^2+A_{\sigma,\varepsilon}+n\bigr)
         \quad (x\in\{\sigma\ne0\},\ 0\leq t\leq D/2).
    \label{eq:crf-limit-pointwise-barrier}
\end{align}

(14) Fix $x\in X$ and a section $\sigma=\sigma_x$ with $\sigma(x)\ne0$ as in Lemma~\ref{canonical-sections}. For each $t\geq0$, take $D=2(t+1)$ and $\varepsilon=(2DC_u)^{-1}$ in \eqref{eq:crf-limit-pointwise-barrier}. Then $A_{\sigma,\varepsilon}=C_\sigma^2 C_u^3(1+t)$ by \eqref{eq:crf-two-barriers}, while $\varepsilon u(x)^2\leq u(x)^2/(4C_u)$. This gives $\rho(x,t)\leq C_x(1+t)$ with $C_x$ depending only on $n,C_u,u(x),C_\sigma$ and $|b_\sigma(x)|$.

(15) Fix $T>0$, set $D=2(T+1)$ and choose a single section $\sigma=\sigma_o$ with $\sigma(o)\ne0$ as in Lemma~\ref{canonical-sections}. For each radius $R\geq1$, take $\varepsilon=(2DC_u R)^{-1}\leq(2DC_u)^{-1}$. On $B_g(o,R)$ we have $u\leq C_u(1+R)\leq2C_u R$, so
\begin{align*}
    \varepsilon u(x)^2\leq (2C_u/D)R,\qquad
    A_{\sigma,\varepsilon}=\tfrac12D C_\sigma^2C_u^3 R .
\end{align*}
The zero set of $\sigma$ is a proper analytic set and has zero $dV_g$ measure. We can therefore integrate \eqref{eq:crf-limit-pointwise-barrier} over the ball and apply \eqref{eq:ball-average-log-norm} to $|b_\sigma|$. For instance,
$C_T=2(C_{\mathrm{log}}+2C_u/D+D C_\sigma^2 C_u^3/2+n)$
suffices in \eqref{eq:crf-limit-volume-average}. Here $C_{\mathrm{log}}$ and $C_\sigma$ refer to $\sigma_o$. Thus $C_T$ is independent of the radius $R$ and of $t\in[0,T]$.

\textbf{Step 5.} A global supersolution with quadratic growth.\par\nopagebreak[3]

(16) For a fixed $T$ take $D=2(T+1)$ and fix $\varepsilon=(2DC_u)^{-1}$. Use the global smooth barrier $\phi_\varepsilon$ of Lemma~\ref{global-smooth-barrier}. The function $\phi_\varepsilon-n f_L$ is nonpositive and satisfies \eqref{eq:crf-admissible-barrier} by \eqref{eq:hermitian-chern--Ricci} and \eqref{eq:barrier-phi-bounds}, since
\begin{align*}
    \alpha_L-D\Ric(\alpha_L)
         +D\sq\partial\bpartial(\phi_\varepsilon-nf_L)
      &=\alpha_L-D\Ric(\omega_g)+D\sq\partial\bpartial\phi_\varepsilon\\
      &\geq\alpha_L-D\varepsilon C_u\omega_g
      \geq\tfrac12\alpha_L .
\end{align*}
The same holds with $\varepsilon/2$.

(17) For both parameters, use the comparison in Lemma~\ref{chern--Ricci-a-priori} and pass to the limit, where $f_L=0$ eventually on every fixed compact set. On $[0,T]$ this gives $Q_\varepsilon,Q_{\varepsilon/2}\geq0$ with $Q_\varepsilon$ defined as in Lemma~\ref{global-smooth-barrier}. Moreover,
\begin{align*}
    Q_\varepsilon-Q_{\varepsilon/2}
      &=\tfrac12 D\varepsilon u^2+D(A_\varepsilon-A_{\varepsilon/2}).
\end{align*}
Set $Q=Q_\varepsilon+1+D\max\{0,A_{\varepsilon/2}-A_\varepsilon\}$. This gives $Q\geq1+\tfrac12D\varepsilon u^2$, and the added constant leaves the differential inequality in \eqref{eq:barrier-comparison-evolution} unchanged. Since $u^2\geq C_u^{-2}(1+r)^2\geq C_u^{-2}(1+r^2)$, \eqref{eq:crf-limit-smooth-barrier} holds with
$c_T=\min\{1/2,D\varepsilon/(2C_u^2)\}$. This completes the proof.
\eproof

\subsection{Summary}

\kh

(1) Heat regularization and a dyadic sum give a smooth exhaustion $u$
comparable to $1+r$. Its bounded gradient and two-sided Levi bound
of order $u^{-1}$ relative to $\omega_g$ control the cutoffs built
from $u$ and the Levi form of $u^2$.
Independently, weighted $L^2$ interpolation using $\psi$ gives, for
each $p\in X$, a section $\sigma_p\in H^0(X,K_X)$ with $\sigma_p(p)\ne0$.
The function $\log|\sigma_p|_g^2$ has a linear upper bound in $r$, and
its Levi form dominates $\Ric(\omega_g)$ in the sense of currents.
See Lemmas~\ref{exhaustion} and~\ref{canonical-sections}.

(2) Fix the section $\sigma_o$ at the base point. For every radius
$R\geq1$, heat comparison bounds the average of
$\bigl|\log|\sigma_o|_g^2\bigr|$ over $B_g(o,R)$ by $C_{\mathrm{log}}R$.
We test the current inequality in (1) against
$\chi_R\omega_g^{n-1}/(n-1)!$, where $\chi_R$ is the cutoff built
from $u$. The logarithmic norm estimate on a larger ball and volume
comparison then bound the average of $R_{\omega_g}$ on $B_g(o,R)$
by $C_{\mathrm{scal}}/R$. Both averages use $dV_g$.
The smooth barrier $\Xi$ is the logarithm of a weighted sum of
squared norms of canonical sections with no common zero. It satisfies
$\sq\partial\bpartial\Xi\geq\Ric(\omega_g)$ and $\Xi\leq1+r^{3/2}$.
The Levi bound for $u^2$ controls the quadratic correction in
$\phi_\varepsilon=\Xi-\varepsilon u^2-A_\varepsilon$.
See Lemmas~\ref{ball-average-estimates} and~\ref{global-smooth-barrier}.

(3) For the regular levels $L=L_j$ of Lemma~\ref{complete-hermitian-approximations},
the estimates for $u$ control $\partial f_L$ and
$\sq\partial\bpartial f_L$ relative to the complete Hermitian form
$\alpha_L=e^{f_L}\omega_g$. At fixed $L$, bounded
geometry gives a short-time Chern--Ricci flow $\kappa_{L,t}$ on the
component $\Omega_L^o$ of $\{u<L\}$ containing $o$.
On any interval $[0,\tau]$ where $\kappa_{L,t}$ is uniformly
equivalent to $\alpha_L$, local parabolic estimates give a preliminary
bound for $\partial_t P_L$, where $P_L=\log(\kappa_{L,t}^n/\alpha_L^n)$.
The maximum principle then gives $\partial_t P_L\leq K_0L^{-2}$
independently of the equivalence constants.
Fix $T>0$ and set $D=2(T+1)$. For all sufficiently large $L$, the
barrier $\phi_L=\Xi-\max_{\overline{\Omega_L}}\Xi$ gives global bounds
on $\Omega_L^o$ that may depend on $L$ and allow continuation to $T+1$.
For each $p$ in a fixed compact set $K\subset X$, first choose
$\sigma_p$ as in (1) and then coordinate balls $p\in V_p\Subset W_p$ with
$\overline{W_p}$ compact in $\{\sigma_p\ne0\}$. Finitely many $V_p$
cover $K$. For large $L$, the selected $\overline{W_p}$ lie in
$\Omega_L^o$ and $\alpha_L=\omega_g$ there. With
$\varepsilon=(2DC_u)^{-1}$, the section barriers give
\[
   m_{K,T}\omega_g\leq\kappa_{L,t}\leq e^{M_{K,T}/L}\omega_g
   \qquad\text{on each }\overline{W_p}\times[0,T+1].
\]
The positive constants depend only on the fixed data, $T$ and the
chosen cover and sections. The same barriers bound $|P_L|+|U_L|$,
where $U_L=\int_0^t P_L(\cdot,s)\,ds$. Local parabolic estimates on
the smaller balls now give bounds of every order on $K\times[0,T]$,
uniformly in $L$.
See Lemma~\ref{chern--Ricci-a-priori} and Proposition~\ref{crf-local-limit}.

(4) A diagonal subsequence of $(U_L,P_L,\kappa_{L,t})$ converges
smoothly on compact subsets of $X\times[0,\infty)$ to $(U,P,\omega_t)$.
Since $m_{K,T}>0$ and $e^{M_{K,T}/L}\to1$, (3) gives $0<\omega_t\leq\omega_g$.
The potential formula $\omega_t=\omega_g-t\Ric(\omega_g)+\sq\partial\bpartial U$
in \eqref{eq:crf-limit-equation} gives $d\omega_t=0$. Thus the limiting
forms define a K\"ahler--Ricci flow $h_t$ with
\[
    \omega_0=\omega_g,\qquad
    \partial_t\omega_t=-\Ric(\omega_t),\qquad
    P=\partial_t U=\log\frac{\omega_t^n}{\omega_g^n} .
\]
For the volume loss $\rho=-P$, the flow equation gives
$\partial_t\rho=R_t$, and the bound $\partial_t P_L\leq K_0L^{-2}$
gives $R_t\geq0$ in the limit. In \eqref{eq:crf-limit-pointwise-barrier}
we may now choose $D$ and $\varepsilon$ according to the time or the
ball radius. The section $\sigma_x$ gives $\rho(x,t)\leq C_x(1+t)$,
while $\sigma_o$ and the logarithmic norm estimate in (2) give
\eqref{eq:crf-limit-volume-average}.
For $T,D,\varepsilon$ as in (3), comparison with
$\phi_\varepsilon-nf_L$ and $\phi_{\varepsilon/2}-nf_L$
yields, after passage to the limit and addition of a constant, the
supersolution $Q$ in \eqref{eq:crf-limit-smooth-barrier} on $X\times[0,T]$.

(5) Nonnegative bisectional curvature and completeness at positive
times remain to be proved. In the next subsection, the ball-average
bounds for $R_{\omega_g}$ and $\rho$ give \eqref{eq:cotangent-trace-average}
for $\operatorname{tr}_{\omega_g}(\omega_g-\omega_t)$.
We use the heat evolution of this trace to construct the weight in
Lemma~\ref{cotangent-scalar-comparison}. The supersolutions
$Q/j+\rho_j$, with $\rho_j$ from that lemma, localize the holomorphic
disc comparison. The determinant inequality
\eqref{eq:cotangent-det-comparison} and scalar comparison then identify
the disc envelope with the squared cotangent norm. It follows that
$(x,\xi,w)\mapsto|\xi|_{h_{e^{w+\bar w}}^*}^2$ is plurisubharmonic on
$T^{*(1,0)}X\times\C$. This implies $\HBSC(\omega_t)\geq0$ and the
matrix and scalar Harnack inequalities. The scalar inequality and
the bound for $\rho(o,t)$ give a uniform bound for $R_t(o)$.
The integrated Harnack inequality then gives \eqref{eq:flow-harnack-growth}.
Using this estimate in the index form argument yields
\eqref{eq:flow-exit-radius}. Thus $d_{h_t}(o,X\setminus B_g(o,R))$
tends to infinity as $R\to\infty$ for each $t>0$, proving completeness.
See Propositions~\ref{cotangent-comparison}, \ref{flow-harnack},
and~\ref{flow-positive-time-completeness}.

\subsection{Nonnegativity of bisectional curvature and completeness of $\omega_t$}

\kh

We use the joint plurisubharmonicity of the squared cotangent norm in space and logarithmic time. The comparison below uses the initial metric for heat regularization and compactness of discs. The evolved forms are those of Proposition~\ref{crf-local-limit}. For them we use local smooth bounds, the volume loss estimates, and the supersolution \(Q\).

\subsubsection{Cotangent norm comparison and curvature nonnegativity}

Let \(Y=T^{*(1,0)}X\) with projection \(\pi:Y\to X\), and set
\[
 N(y,t)=|\xi|_{h_t^*}^2\qquad (y=(x,\xi)\in Y).
\]
Here \(h_t^*\) is the Hermitian dual of \(h_t\).

\bproposition\label{cotangent-comparison}
The flow in Proposition~\ref{crf-local-limit} has the following properties.

(1) The function \((y,w)\mapsto N(y,e^{w+\bar w})\) is plurisubharmonic on \(Y\times\C\). Equivalently, the pullback of \(T^{1,0}X\) to \(X\times\C\), with fiber metric \(h_{e^{w+\bar w}}\), is Griffiths semipositive.

(2) For every \(t\geq0\), \(\HBSC(\omega_t)\geq0\) and \(\Ric(\omega_t)\geq0\). In particular \(\omega_s\leq\omega_t\) for \(s\geq t\geq0\).
\eproposition

We first prove two scalar comparisons for the operator
\[
 \mathscr L=\partial_t-\Delta_t,\qquad
 \Delta_t v=\Delta_{h_t}^{\C}v=\operatorname{tr}_{\omega_t}(\sq\partial\bpartial v).
\]
Write \(dV_t=\omega_t^n/n!\) and \(F_t=\operatorname{tr}_{\omega_t}\Ric(\omega_g)\geq0\). Since \(\sq\partial\bpartial\rho=\Ric(\omega_t)-\Ric(\omega_g)\) and \(\partial_t\rho=R_t\), tracing with \(\omega_t\) and differentiating the volume form give
\begin{align}
 \mathscr L\rho=F_t,\qquad
 \partial_t dV_t=-R_t\,dV_t,\qquad
 \rho(\cdot,0)=0 .
 \label{eq:cotangent-rho-equation}
\end{align}

\blemma\label{cotangent-scalar-comparison}
Fix \(T>0\).

(1) On \(X\times[0,T]\), \(\rho\) is the least nonnegative solution of \(\mathscr L z=F_t\), \(z(\cdot,0)=0\), among solutions that are classical for \(t>0\) and continuous up to \(t=0\). There exist functions \(\rho_j\in C^\infty(X\times[0,T])\), \(j\geq1\), such that
\begin{align}
 0\leq\rho_j\leq\rho,\qquad
 \mathscr L\rho_j\geq0,\qquad
 \rho_j\geq\rho-M_{j,T},\nonumber\\
 \rho_j\downarrow0\ \text{locally uniformly on }X\times[0,T],
 \label{eq:cotangent-tail-solutions}
\end{align}
where each \(M_{j,T}\) is independent of \(x,t\).

(2) If \(v_0\) is upper semicontinuous on \(X\times[0,T)\), \(0\leq v_0\leq\rho\), and every smooth function \(\phi\) touching \(v_0\) from above at a point of \(X\times(0,T)\) satisfies
\begin{align}
 \partial_t\phi\leq e^{-v_0}\Delta_t\phi+(1-e^{-v_0})R_t
 \label{eq:cotangent-viscosity-scalar}
\end{align}
at the contact point, then \(v_0=0\).
\elemma

\bproof
\textbf{Step 1.} The trace estimate and the Hodge heat identity.\par\nopagebreak[3]

(1) Let \(\eta_t=\omega_g-\omega_t\) and \(a_t=\operatorname{tr}_{\omega_g}\eta_t\). By \eqref{eq:crf-limit-equation}, \(0\leq\eta_t\leq\omega_g\), \(d\eta_t=0\), and \(a_t=tR_{\omega_g}-\Delta_g^{\C}U\). For each radius \(L\geq1\), use the cutoff from the proof of Lemma~\ref{ball-average-estimates} which is one on \(B_g(o,L)\), supported in \(B_g(o,c_uL)\), and has complex Laplacian bounded in absolute value by \(A_{\mathrm{cut}}L^{-2}\) with \(A_{\mathrm{cut}}=nC_\vartheta\) and \(c_u=4C_u^2\) as in Step~5 of that proof. Integration by parts gives
\[
 \int_{B_g(o,L)} a_t\,dV_g
 \leq t\int_{B_g(o,c_uL)}R_{\omega_g}\,dV_g+
      \frac{A_{\mathrm{cut}}}{L^2}\int_{B_g(o,c_uL)}|U|\,dV_g .
\]
Since \(|U|=\int_0^t\rho(\cdot,s)\,ds\), the two ball estimates and Bishop--Gromov comparison yield the following bound. In terms of \(C_{\mathrm{scal}}\) from Lemma~\ref{ball-average-estimates} and \(C_T\) from \eqref{eq:crf-limit-volume-average}, set
\[
 A_{\mathrm{tr},T}=c_u^{2n}\left(C_{\mathrm{scal}}/c_u+A_{\mathrm{cut}}c_u C_T\right).
\]
With this choice we have
\begin{align}
 \frac{1}{\operatorname{Vol}_g B_g(o,L)}
       \int_{B_g(o,L)}a_t\,dV_g\leq A_{\mathrm{tr},T} t/L
       \qquad(L\geq1,\ 0\leq t\leq T).
 \label{eq:cotangent-trace-average}
\end{align}

(2) Use the heat operators \(H_b,\mathcal H_b\) of Lemma~\ref{exhaustion}. For any smooth closed real \((1,1)\)-form \(0\leq B\leq\omega_g\), define \(\mathcal H_b B\) by the cutoff limit in (3). For \(b>0\) we claim that
\begin{align}
 0\leq\mathcal H_bB\leq\omega_g,\qquad
 \operatorname{tr}_{\omega_g}\mathcal H_bB=H_b\operatorname{tr}_{\omega_g}B,\qquad
 \mathcal H_bB=B+\sq\partial\bpartial\int_0^b H_c\operatorname{tr}_{\omega_g}B\,dc .
 \label{eq:cotangent-hodge}
\end{align}

(3) Choose $0\leq\chi_L\leq1$ as in (1), with $|d\chi_L|_G\leq C_{\rm cut}/L$ and $C_{\rm cut}=\sqrt{2}C_u\|\vartheta'\|_\infty$. For compactly supported functions the K\"ahler identities give $[\Delta_{\rm H},\omega_g\wedge\,\cdot\,]=0$. Equivalently, since $\omega_g$ is parallel and harmonic, the map $a\mapsto a\omega_g$ intertwines the scalar and form heat equations. Uniqueness in $L^2$ and \eqref{eq:exhaustion-hodge} applied to $\chi_L B$ and $\chi_L(\omega_g-B)$ give
\[
 0\leq\mathcal H_b(\chi_L B)
   \leq\mathcal H_b(\chi_L\omega_g)
   =(H_b\chi_L)\omega_g\leq\omega_g .
\]
The last step uses positivity and $H_b1=1$. Thus the matrix bound holds already for compactly supported initial data.

To take the limit, let $\mathbf 1_E$ denote restriction to a measurable set $E$ followed by zero extension. The de Rham heat operator satisfies
\[
 \|\mathbf 1_E e^{-b\Delta_{\rm H}/2}\mathbf 1_F\|_{2\to2}
 \le C_{\rm off}\exp(-c_{\rm off}\,d_g(E,F)^2/b)
\]
with absolute constants $C_{\rm off},c_{\rm off}>0$. In the Gaussian Fourier representation of $\exp[-b(d+d^*)^2/2]$ the wave operators have norm at most one, and finite propagation leaves only the Gaussian tail beyond $d_g(E,F)$. For each radius $R>0$, the $L^2$ norm of $B$ on the annulus $\{R\leq r<2R\}$ is at most $C_{\mathrm{ann},n}R^n$ by $0\leq B\leq\omega_g$ and volume comparison. For a fixed compact set $K\subset X$, take $L>2\sup_K r+1$. Each annulus with $R\geq L$ is then at distance at least $R/2$ from $K$. For fixed $b_{\max}>0$ and $0<b\leq b_{\max}$ the $L^2(K)$ norm of the tail is bounded by
\[
 C_{\rm off}C_{\mathrm{ann},n}\sum_{R=2^j L,\ j\geq0}
 R^n\exp\!\left(-\frac{c_{\rm off} R^2}{4b_{\max}}\right),
\]
where $C_{\mathrm{ann},n}$ depends only on $n$. This proves local $L^2$ convergence, independent of the cutoffs, and local parabolic estimates give smooth convergence for $b>0$. Passing to the limit gives the order and the trace in \eqref{eq:cotangent-hodge}. In particular $\mathcal H_b\omega_g=\omega_g$ by the cutoff identity and dominated convergence.

Since $B$ is closed, $d(\chi_L B)=d\chi_L\wedge B$ is supported outside $B_g(o,L)$ and has $L^2$ norm at most $C_{n,\mathrm{cut}}L^{n-1}$, where $C_{n,\mathrm{cut}}$ depends only on $n,c_u,C_{\rm cut}$ by volume comparison. Commutation with $d$ on the complete manifold and the preceding off-diagonal estimate show that $d\mathcal H_b B=0$. For a closed $(1,1)$-form, write locally $B=\sq\partial\bpartial\varphi$. The K\"ahler identities give $-\tfrac12\Delta_{\rm H} B=\sq\partial\bpartial\Delta_g^{\C}\varphi$. Apply this formula to the closed heat image and integrate in $b$ using the trace identity. The local distributional initial trace is $B$ by the uniform tail estimate and strong continuity for each fixed cutoff. This proves the last identity in \eqref{eq:cotangent-hodge} in distributions. Taking its trace shows that the scalar potential on the right has smooth complex Laplacian for fixed $b>0$, hence is smooth by local elliptic regularity.

\textbf{Step 2.} Estimates for the heat correction.\par\nopagebreak[3]

(4) For each dyadic scale \(L=2^\ell\), where \(\ell=0,1,\ldots\), define the scalar correction \(H_{L,t}=-\int_0^{L^2}H_b a_t\,db\). The index \(t\) denotes flow time, while \(b\) is the heat time of the operator \(H_b\). Fix \(c_0\geq1\). All heat kernels here refer to the fixed initial metric. We give the dependence of the gradient estimate explicitly. Write $\mathsf p_s(x,y)$ for the heat kernel of $\Delta_G$, so that $H_b(x,y)=\mathsf p_{b/2}(x,y)$. For fixed $y$ use \cite[Theorem~1.1, (1.4)]{SoupletZhang06} on $B_g(x,\sqrt s)\times[s/2,s]$. With $V_x(r)=\operatorname{Vol}_g B_g(x,r)$, the Gaussian upper bound and volume comparison bound $\mathsf p_\tau(z,y)$ there by $\mathsf p^{\rm up}_{x,s}=C_{\rm up}(n)/V_x(\sqrt s)$. Indeed $B_g(x,\sqrt s)\subset B_g(z,2\sqrt s)$ and $\sqrt\tau\ge\sqrt{s/2}$. The lower bound at $(x,s)$ gives
\[
 \log\frac{\mathsf p^{\rm up}_{x,s}}{\mathsf p_s(x,y)}\le C_{\rm rat}(n)\left(1+\frac{d_g(x,y)^2}{s}\right).
\]
The local gradient estimate with nonnegative Ricci curvature therefore gives
\[
 |\nabla_x^G\log\mathsf p_s(x,y)|_G
 \leq C_{\rm grad}(n)s^{-1/2}\left(1+\frac{d_g(x,y)^2}{s}\right).
\]
This is the bound in \cite[Theorem~1.3, (1.6)]{SoupletZhang06}. The local estimate and \eqref{eq:ball-average-gaussian-bounds} in real dimension $2n$ give a constant depending only on $n$. Multiplication by the kernel and substitution of $s=b/2$ yield
\[
 |H_b a_t|+\sqrt b\,|\partial H_b a_t|_g
 \leq A_{T,c_0}\min\{1,(t/L)(L/\sqrt b)^p\}
 \quad\text{on } B_g(o,c_0L),\quad 0<b\leq L^2 ,
\]
where \(p> \max\{2,2n\}\) is fixed. In the gradient bound the extra factor polynomial in \(d_g(x,y)/\sqrt b\) is absorbed by enlarging the Gaussian denominator in the exponent. Integrating the resulting kernel bounds against \(a_t\leq n\) gives the constant bound. For the other bound use \eqref{eq:cotangent-trace-average} first on \(B_g(o,c_1L)\), with \(c_1=2c_0+3\), and then on balls \(B_g(o,2^{j+1}c_1 L)\) containing the successive exterior annuli. The volume at \(x\) and radius \(\sqrt b\) in the kernel denominator is at least a fixed multiple of \((\sqrt b/L)^{2n}\operatorname{Vol}_g B_g(o,L)\) by relative volume comparison. The exterior annuli contribute summable factors bounded by fixed multiples of \(2^{2n(j+1)}\exp(-a\,4^jL^2/b)\) with \(a>0\) depending only on the kernel constants and the chosen radii. Thus \(A_{T,c_0}\) depends only on \(A_{\mathrm{tr},T},n,p,c_0\), independently of \(x,L,b,t\).

(5) Put \(\beta=1/p\). For \(0<t\leq L\) split the heat integral at \(b_*=L^2(t/L)^{2\beta}\). For \(j=0,1\) the two parts of the bound in (4) give
\[
 \int_0^{b_*} b^{-j/2}\,db
 + b_*^{p/2}\int_{b_*}^{L^2} b^{-(p+j)/2}\,db
 \leq \left(\frac{2}{2-j}+\frac{2}{p+j-2}\right)b_*^{1-j/2}.
\]
Here \(j=0\) controls \(|H_{L,t}|\) and \(j=1\) controls \(|\partial H_{L,t}|_g\), both with the additional factor \(A_{T,c_0}\). Since \(b_*\leq L\sqrt{b_*}\) and \(L\sqrt{b_*}=L^{2-\beta}t^\beta\), this gives the first bound below for \(0<t\leq L\). At \(t=0\) we have \(\eta_0=0\). For the form identity and the last bound use \eqref{eq:cotangent-hodge} with \(B=\eta_t\) and bound the largest relative eigenvalue of the semipositive heat image by its trace \(H_{L^2}a_t\), estimated in (4). On \(B_g(o,c_0L)\) we obtain
\begin{align}
 |H_{L,t}|+L|\partial H_{L,t}|_g&\leq A'_{T,c_0}L^{2-\beta}t^\beta,\nonumber\\
 \sq\partial\bpartial H_{L,t}&=\eta_t-\mathcal H_{L^2}\eta_t,\qquad
 0\leq \mathcal H_{L^2}\eta_t\leq A'_{T,c_0}(t/L)\omega_g .
 \label{eq:cotangent-heat-correction}
\end{align}
When \(t/L>1\), the constant kernel bound gives a bound by a fixed multiple of \(L^2\) on the left of the first estimate. This is at most the same multiple of \(L^{2-\beta}t^\beta\).

(6) In addition, the identity \(a_t=tR_{\omega_g}-\Delta_g^{\C}U\) gives
\[
 H_{L,t}=-t\int_0^{L^2}H_bR_{\omega_g}\,db+H_{L^2}U-U .
\]
To justify the identity, fix the flow time \(t\), the scale \(L\), and the point \(x\). For an independent cutoff radius \(R>2d_g(o,x)+1\), put \(\chi_R=\vartheta(u/R)\) as in (1). Apply the scalar heat equation to the compactly supported function \(\chi_R U(\cdot,t)\). Since \(\Delta_g^{\C}=\tfrac12\Delta_G\), integration in heat time gives
\[
 \begin{aligned}
 H_{L^2}(\chi_R U)-\chi_R U
 &=\int_0^{L^2} H_b(\chi_R\Delta_g^{\C} U)\,db\\
 &\quad+\int_0^{L^2}H_b\big(U\Delta_g^{\C}\chi_R
                    +\langle\nabla^G\chi_R,\nabla^G U\rangle_G\big)\,db .
 \end{aligned}
\]
Integrate the last gradient term by parts in \(y\) for \(b>0\). Since \(\Delta_G\chi_R=2\Delta_g^\C\chi_R\), the second integral on the right equals
\[
 -\int_0^{L^2}\!\!\int_X U(y,t)
 \left(H_b(x,y)\Delta_g^{\C}\chi_R(y)
 +\langle\nabla_y^G H_b(x,y),\nabla^G\chi_R(y)\rangle_G\right)dV_g(y)\,db .
\]
The cutoff derivatives are supported where \(d_g(o,y)\geq R\), hence \(d_g(x,y)\geq R/2\). By symmetry of the kernel, the logarithmic gradient estimate in (4) applies also to its \(y\)-gradient. Use \eqref{eq:ball-average-gaussian-bounds} with the volume centered at \(x\) and apply volume comparison between radii \(\sqrt b\) and \(L\). After absorbing the gradient polynomial into the Gaussian, the absolute value of this error is at most
\[
 \frac{C_n'}{\operatorname{Vol}_g B_g(x,L)}
 \int_{B_g(o,c_u R)} |U(y,t)|\,dV_g(y)
 \int_0^{L^2}\left(\frac{L}{\sqrt b}\right)^{2n}
 \left(R^{-2}+R^{-1}b^{-1/2}\right)e^{-c_n'R^2/b}\,db .
\]
Here \(C_n',c_n'>0\) depend only on the dimension and the fixed cutoff bounds. At fixed \(L\) the last integral decays faster than any power of \(R^{-1}\), whereas the spatial integral is \(O_T(R^{2n+1})\) by \eqref{eq:crf-limit-volume-average} and volume comparison. The Gaussian bound also gives \(H_{L^2}(\chi_R U)\to H_{L^2}U\). For the first integral, \(|\Delta_g^\C U|\leq tR_{\omega_g}+n\). On a fixed ball about \(x\) the latter function is bounded, and \(H_b1=1\). On the exterior annuli the Gaussian factor gives a summable majorant integrable down to \(b=0\) by \eqref{eq:ball-average-scalar-curvature} and volume comparison. This proves the identity upon letting \(R\to\infty\) and substituting \(\Delta_g^\C U=tR_{\omega_g}-a_t\).

Applying \eqref{eq:crf-limit-volume-average} on the balls in (4) and summing the Gaussian bounds gives \(H_{L^2}\rho(\cdot,T)\leq A''_{T,c_0}L\) on \(B_g(o,c_0L)\). Since \(0\leq\rho(\cdot,t)\leq\rho(\cdot,T)\), dominated convergence gives \(\partial_t(H_{L^2}U)=H_{L^2}P\). The same Gaussian tail bound is locally uniform in \(x\). For \(t>0\), \(U/t\) is the time average of the nonincreasing function \(P=-\rho\) on \([0,t]\), so \(-\rho\leq P-U/t\leq0\). Consequently
\begin{align}
 \partial_t H_{L,t}-H_{L,t}/t
   =H_{L^2}(P-U/t)-(P-U/t)\geq-A''_{T,c_0}L .
 \label{eq:cotangent-heat-time}
\end{align}
In \eqref{eq:cotangent-heat-correction}, \(A'_{T,c_0}\) depends only on \(A_{T,c_0}\) and \(p\). In \eqref{eq:cotangent-heat-time}, \(A''_{T,c_0}\) depends only on \(n,c_0,C_T\), by the Gaussian bound and volume comparison. Both constants are uniform for dyadic \(L\geq1\) and \(x\in B_g(o,c_0L)\). The spatial estimates hold for \(0\leq t\leq T\) and the time inequality for \(0<t\leq T\).

\textbf{Step 3.} A weight adapted to the evolving metric.\par\nopagebreak[3]

(7) Choose a smooth nonincreasing \(\zeta\colon[0,\infty)\to[0,1]\) equal to one on \([0,1]\) and zero on \([2,\infty)\). Put \(\zeta_1=\zeta\) and \(\zeta_L(s)=\zeta(s/L)-\zeta(2s/L)\) for dyadic \(L\geq2\). These functions sum to one on \([1,\infty)\) by telescoping. Set
\[
 \Theta=\sum_L\zeta_L(u)H_{L,t}.
\]
On each support \(L/2\leq u\leq2L\), so we may take \(c_0=2C_u\) in Step~2. By Lemma~\ref{exhaustion}, the gradient and Levi form of \(\zeta_L(u)\) are bounded in \(g\)-norm by fixed multiples of \(u^{-1}\) and \(u^{-2}\), respectively. In the Levi form of \(\Theta\) the coefficients of \(\eta_t\) sum to one, and all terms involving derivatives of the cutoffs are bounded by a fixed multiple of \(u^{-\beta}t^\beta\). Bounded overlap, \eqref{eq:cotangent-heat-correction}, and \eqref{eq:cotangent-heat-time} give
\[
 \begin{gathered}
 |\Theta|+u|\partial \Theta|_g\leq B_{\Theta,T} u^{2-\beta}t^\beta,\qquad
 \sq\partial\bpartial \Theta=\eta_t+E_t,\\
 |E_t|_{g,\mathrm{op}}\leq B_{\Theta,T}(u^{-\beta}t^\beta+t/u),\qquad
 \partial_t \Theta\geq \Theta/t-B_{\Theta,T}u\quad(t>0).
 \end{gathered}
\]
Here \(B_{\Theta,T}\) depends on \(A'_{T,c_0},A''_{T,c_0},\beta,C_u\), and the fixed profile \(\zeta\). We use the weight construction of \cite[Lemma~3.2]{OpenAI26}. Fix an integer \(k>2n+3\). For \(A>0\) to be chosen below, set \(\chi=u^{-k}\exp(-A \Theta/u^2)\).

(8) Its Levi form satisfies
\[
 \chi^{-1}\sq\partial\bpartial\chi
 \leq u^{-2}[-A(\omega_g-\omega_t)+(B_k+o(1))\omega_g]
\]
uniformly as \(u\to\infty\) on \([0,T]\). In fact, expand \(\sq\partial\bpartial\log\chi+\sq\partial\log\chi\wedge\bpartial\log\chi\). The terms from \(u^{-k}\) alone are bounded above by \(B_k u^{-2}\omega_g\), with \(B_k=kC_u+k(k+1)C_u^2\) by Lemma~\ref{exhaustion}. After multiplying by \(u^2\), all other terms except \(-A\eta_t\) contain \(E_t\), \(\Theta/u^2\), or \(\partial \Theta/u\), which are \(O(u^{-\beta})\) uniformly on \([0,T]\) by (7). Thus the error is bounded by \(C_{\mathrm{err}}u^{-\beta}\), with \(C_{\mathrm{err}}\) depending only on \(A,k,C_u,B_{\Theta,T},\beta,T\). Take \(A=B_k+2\). At large \(u\) the right-hand side is at most \(Au^{-2}\omega_t\), and on the remaining compact set the local metric lower bound converts the upper bound in terms of \(\omega_g\) to an upper bound in terms of \(\omega_t\). In particular, there exists \(M_{\chi,T,k}\) depending only on \(k,C_u,T,\beta,B_{\Theta,T}\) and a positive lower bound for the smallest eigenvalue of \(\omega_t\) relative to \(\omega_g\) on this compact set for \(0\leq t\leq T\), such that
\begin{align}
 M_{\chi,T,k}^{-1}u^{-k}\leq\chi\leq M_{\chi,T,k}u^{-k},\qquad
 |\partial\chi|_g\leq M_{\chi,T,k}\chi/u,\nonumber\\
 \sq\partial\bpartial\chi\leq M_{\chi,T,k}\chi\,\omega_t,\qquad
 \partial_t\chi\leq M_{\chi,T,k}(1+t^{\beta-1})\chi\quad(t>0).
 \label{eq:cotangent-adapted-weight}
\end{align}
Indeed, for \(t>0\) the time estimate follows from
\[
 \partial_t\log\chi=-\frac{A}{u^2}\partial_t \Theta
 \leq \frac{A|\Theta|}{tu^2}+\frac{AB_{\Theta,T}}{u}
 \leq AB_{\Theta,T}(1+t^{\beta-1}).
\]
We used \(u\geq1\). Spatial smoothness follows from (3) and the locally finite sum in (7). The formula in (6) gives local continuity of the time derivative for \(t>0\), and the bound for \(\Theta\) gives \(\chi(\cdot,t)\to u^{-k}\) locally uniformly as \(t\downarrow0\).

\textbf{Step 4.} Minimality and the tail solutions.\par\nopagebreak[3]

(9) Exhaust \(X\) by smoothly bounded domains \(D_m\Subset D_{m+1}\). Choose \(\theta_m\in C^\infty_c(D_m,[0,1])\), equal to one on \(\overline{D_{m-1}}\) for \(m\geq2\). Thus \(\theta_m\uparrow1\). On \(D_m\times[0,T]\) solve
\[
 \mathscr L z_m=\theta_m F_t,\qquad
 z_m|_{t=0}=0,\qquad z_m|_{\partial D_m\times[0,T]}=0.
\]
The equation is uniformly parabolic for each fixed \(m\), and the source vanishes near the lateral boundary, giving compatibility of all orders at the initial corners. Linear Dirichlet theory and comparison give \(0\leq z_m\leq z_{m+1}\leq\rho\) on \(D_m\times[0,T]\). Since the source eventually equals \(F_t\) on each compact set, interior estimates give local smooth convergence for \(t>0\) to a solution \(\rho_{\min}\). The upper bound gives continuity at \(t=0\) with zero initial value. Comparing \(z_m\) on \(D_m\times[0,T]\) with any nonnegative solution in the class of the lemma and then letting \(m\to\infty\) gives minimality.

(10) We prove that any solution of \(\mathscr L z=0\) for \(t>0\) with \(0\leq z\leq\rho\) vanishes. For \(L\geq1\) take \(p_L=\vartheta_0(u/L)\), where \(\vartheta_0\in C^\infty(\R,[0,1])\) is one on \((-\infty,1]\) and zero on \([2,\infty)\). For a real \((1,1)\)-form \(\Gamma\),
\[
 |\operatorname{tr}_{\omega_t}\Gamma|\,dV_t
 \leq n|\Gamma|_{g,\mathrm{op}}\,dV_g.
\]
In a \(g\)-unitary diagonal frame the coefficient of \(\Gamma_{i\bar i}\) after multiplication by \(dV_t/dV_g\) is the product of the relative metric eigenvalues other than the \(i\)-th, hence is at most one. For \(I_L(t)=\int_X z\chi p_L\,dV_t\), compactly supported integration by parts gives, for \(t>0\),
\[
 I_L'(t)=\int_X z\bigl[\Delta_t(\chi p_L)+p_L\partial_t\chi-R_t\chi p_L\bigr]\,dV_t.
\]
Here \(\Delta_t\) is symmetric for \(dV_t\) since \(\omega_t\) is K\"ahler. We discard the nonpositive term involving \(R_t\) and use \(\Delta_t\chi\leq nM_{\chi,T,k}\chi\) and the time bound in \eqref{eq:cotangent-adapted-weight}. By the product rule and Lemma~\ref{exhaustion}, the terms in \(\sq\partial\bpartial(\chi p_L)\) containing derivatives of \(p_L\) have \(g\)-operator norm bounded by a fixed multiple of \(L^{-k-2}\) on \(L\leq u\leq2L\). This shell lies in \(B_g(o,2C_u L)\). The integral of \(\rho\) over the shell with respect to \(dV_g\) is bounded by a fixed multiple of \(L^{2n+1}\) by \eqref{eq:crf-limit-volume-average} and volume comparison. Applying the preceding trace bound to the cutoff errors gives
\begin{align}
 I_L'(t)\leq B_{T,k}(1+t^{\beta-1})I_L(t)+B_{T,k}L^{2n-1-k}
 \label{eq:cotangent-integrated-comparison}
\end{align}
with \(B_{T,k}\) depending on \(n,k,M_{\chi,T,k},C_u,C_T\) and the first two derivative bounds of \(\vartheta_0\), independently of \(L,t\).

(11) For fixed \(L\), \(I_L(t)\to0\) as \(t\downarrow0\) since the integral has compact support and \(0\leq z\leq\rho\). Apply Gronwall's inequality to \eqref{eq:cotangent-integrated-comparison} from a positive time and then let that time decrease to zero. We obtain
\[
 0\leq I_L(t)\leq T B_{T,k}
 \exp\!\left(B_{T,k}(T+T^\beta/\beta)\right)L^{2n-1-k}
 \qquad (0\leq t\leq T).
\]
For any compact set \(D\subset X\), \(p_L=1\) on \(D\) for all sufficiently large \(L\). Hence \(\int_D z\chi\,dV_t=0\) by letting \(L\to\infty\), since \(2n-1-k<0\). Applying this to compact neighborhoods and using \(\chi>0\) and continuity gives \(z=0\). Taking \(z=\rho-\rho_{\min}\) proves \(\rho=\rho_{\min}\).

(12) For fixed \(j\) repeat (9) with source \(\theta_m(1-\theta_j)F_t\), and denote the solutions and their limit by \(z_{m,j}\) and \(\rho_j\), respectively. By comparison,
\[
 0\leq z_m-z_{m,j}\leq t\sup_{X\times[0,T]}(\theta_j F_t)
\]
since the difference has zero data and source \(\theta_m\theta_j F_t\). Thus \(0\leq\rho_j\leq\rho\) and \(\rho_j\geq\rho-M_{j,T}\) with \(M_{j,T}=T\sup_{X\times[0,T]}(\theta_j F_t)<\infty\). Moreover \(\mathscr L\rho_j=(1-\theta_j)F_t\geq0\) and \(\rho_j\) decreases in \(j\). On each compact set the source eventually vanishes. Interior estimates therefore give a limit solving the homogeneous equation for \(t>0\). This limit lies between \(0\) and \(\rho\), so (10)--(11) show that it is zero.

(13) On each \(D\Subset X\) we have \(0\leq\rho_j\leq\rho=\int_0^t R_s\,ds\leq t\sup_{(x,s)\in D\times[0,T]}R_s(x)\). To verify smoothness up to the initial face, subtract a smooth local Cauchy solution with the same source and zero initial value. One can obtain it by extending the coefficients and source from a smaller coordinate ball to a uniformly parabolic equation with smooth coefficients on Euclidean space. Extend the difference by zero to negative times and extend the equation coefficients smoothly with the same local ellipticity. For a smooth test function compactly supported in the extended cylinder, integrate the homogeneous equation over \(t>\delta\), moving the operator onto the test function by integration by parts. The initial term at \(t=\delta\) is \(O(\delta)\) by the local bound on the compact support of the test. Letting \(\delta\downarrow0\) gives the homogeneous equation in distributions across zero. Interior regularity gives a smooth difference and hence smoothness up to \(t=0\). Dini's theorem gives the locally uniform convergence in \eqref{eq:cotangent-tail-solutions}.

\textbf{Step 5.} Viscosity comparison.\par\nopagebreak[3]

(14) We construct a majorant \(v_0\leq w\leq\rho\) which is smooth for \(t>0\) and solves the equation obtained from \eqref{eq:cotangent-viscosity-scalar} by taking equality and replacing both \(\phi\) and \(v_0\) by \(w\). Fix a smooth relatively compact domain \(\Omega\Subset X\), \(0<T'<T\) and \(\alpha>0\). On \(\Omega\times[0,T']\) we solve
\[
 \partial_t w_{\Omega,\alpha}
   = e^{-w_{\Omega,\alpha}}\Delta_t w_{\Omega,\alpha}
     +(1-e^{-w_{\Omega,\alpha}})R_t
\]
with the constant initial value \(\alpha\) and the lateral value
\[
 g_{\Omega,\alpha}(x,t)=\rho(x,t)+\alpha
       -e^{-\alpha}R_{\omega_g}(x)t\,\kappa(t/\delta).
\]
Here \(\kappa\) is a smooth cutoff with \(0\leq\kappa\leq1\), equal to one near zero and vanishing on \([1,\infty)\). Choose \(\delta>0\) so that \(\delta\sup_{\partial\Omega} R_{\omega_g}\leq\alpha/2\). Then
\[
 \rho+\alpha/2\leq g_{\Omega,\alpha}\leq\rho+\alpha,\qquad
 g_{\Omega,\alpha}(x,0)=\alpha .
\]
Since \(\partial_t\rho(\cdot,0)=R_{\omega_g}\), the first compatibility condition at each boundary point is
\[
 \partial_t g_{\Omega,\alpha}(x,0)
   =(1-e^{-\alpha})R_{\omega_g}(x)
   =e^{-\alpha}\Delta_0\alpha+(1-e^{-\alpha})R_{\omega_g}(x).
\]
The coefficients are smooth on the closed cylinder and the equation is uniformly parabolic for the unknown in a bounded neighborhood of its initial value. Fix \(0<\gamma<1\). The quasilinear Dirichlet construction in the proof of \cite[Lemma~3.4]{OpenAI26} gives a short-time solution in \(C^{2+\gamma,1+\gamma/2}\) on the closed cylinder. To spell out the compatibility used there, extend the lateral datum to \(\overline\Omega\) by the displayed formula for \(g_{\Omega,\alpha}\). Its residual in the equation vanishes on the entire initial face. Subtract this extension and solve for a correction with zero initial and lateral data. For a \(C^{\gamma,\gamma/2}\) source vanishing at \(t=0\), the linearized Dirichlet problem has a unique \(C^{2+\gamma,1+\gamma/2}\) solution by Schauder theory. Its time derivative also vanishes initially by the equation. The solution operator is bounded uniformly for \(0<s\leq T'\) on \([0,s]\), since one may extend the source constantly in time from \(s\) to \(T'\) and restrict the resulting solution. The smooth residual is \(O(s^{1-\gamma/2})\) in \(C^{\gamma,\gamma/2}\) on \([0,s]\), since it vanishes initially. The nonlinear remainder has Lipschitz constant at most \(C_{\Omega,\alpha,\delta,T',\gamma}r\) on a sufficiently small ball of radius \(r\) in the correction space, by the product inequality applied to the smooth scalar function \(e^{-w}\) and the linear term \(\Delta_t w\). Here the constant may also depend on the parabolic H\"older bounds for the coefficients of \(\Delta_t\), the curvature term \(R_t\) and the chosen extension of \(g_{\Omega,\alpha}\) through the orders used in the equation. It is uniform in the length \(s\leq T'\) of the short interval and in sufficiently small \(r\). The remainder vanishes at \(t=0\) for every correction in this space because the correction and its spatial derivatives vanish there. Choosing \(r\) small and then \(s\) small makes the resulting map a contraction of the closed ball of radius \(r\) into itself. On every closed strip at positive times the solution is smooth up to the lateral boundary.

(15) The zero function solves the equation. Substitution of \(\rho+2\alpha\) into the left side minus the right side of the equation in (14) gives \(e^{-(\rho+2\alpha)}F_t\geq0\) by \eqref{eq:cotangent-rho-equation}. The parabolic boundary values are ordered. On each closed interval of existence the difference equation has bounded zeroth-order coefficient by the mean value theorem and the bounded second spatial derivatives in (14). Parabolic comparison yields
\[
 0\leq w_{\Omega,\alpha}\leq\rho+2\alpha .
\]
For continuation put \(q=e^{w_{\Omega,\alpha}}\). In local real coordinates write \(\Delta_t=a^{ij}D_iD_j+b^jD_j\), where \(D_i\) denotes real differentiation and \(1\leq i,j\leq2n\). Since \(D_i w_{\Omega,\alpha}=q^{-1}D_i q\), the equation becomes
\[
 \partial_t q-D_i(q^{-1}a^{ij}D_j q)
  =q^{-1}(b^j-D_i a^{ij})D_j q+(q-1)R_t .
\]
Throughout the interval of existence up to \(T'\), the bounds \(1\leq q\leq\exp(\sup_{\overline\Omega\times[0,T']}\rho+2\alpha)\) give uniform ellipticity of \(q^{-1}a^{ij}\) and uniform bounds on the drift and source. The divergence-form parabolic H\"older estimates, including the estimates at the smooth lateral boundary, give a H\"older bound for \(q\) on strips separated from \(t=0\). The same bound holds for \(\log q\). We treat \(q^{-1}\) as a coefficient in the equation for \(w_{\Omega,\alpha}\) and apply the linear Schauder estimates to obtain a \(C^{2+\gamma',1+\gamma'/2}\) bound for some \(\gamma'>0\) on a smaller strip. Iteration gives higher bounds. At any fixed order these constants depend on the domain, the coefficient and boundary data, \(\alpha,\delta,T'\) and the distance of the strip from zero. They are uniform as its upper endpoint approaches a positive continuation time. The smooth limit at such an endpoint satisfies the compatibility condition by the equation, so the solution extends to \(T'\). Combining this with (14) gives
\[
 \sup_{\overline\Omega\times[0,T']}|\Delta_t w_{\Omega,\alpha}|<\infty .
\]
Here the estimate near the initial corners uses only the second spatial derivatives supplied by (14).

(16) Choose \(B>0\) exceeding the supremum of
\[
 e^{-v}(R_t-\Delta_t w_{\Omega,\alpha})
 \quad\text{for }(x,t)\in\overline\Omega\times[0,T'],\qquad
 0\leq v\leq\sup_{\overline\Omega\times[0,T']}\rho+2\alpha .
\]
This is possible by (15). Write \(w_*=w_{\Omega,\alpha}\). If
\(e^{-Bt}(v_0-w_*)-\epsilon/(T'-t)\) has a positive maximum \(m\), the strict boundary inequality in (14), the initial data and the pole at \(T'\) place the maximum in \(\Omega\times(0,T')\). Thus \(w_*+e^{Bt}(m+\epsilon/(T'-t))\) is a smooth upper test there. Its time derivative exceeds \(\partial_t w_*+B(v_0-w_*)\), and its spatial Hessian is that of \(w_*\). At the contact point the derivative of \(v\mapsto e^{-v}\Delta_t w_*+(1-e^{-v})R_t\) is \(e^{-v}(R_t-\Delta_t w_*)\). The mean value theorem and the equation for \(w_*\) now contradict the upper test inequality. Sending \(\epsilon\downarrow0\) gives \(v_0\leq w_*\) for \(t<T'\).

(17) Take a smooth exhaustion \(\Omega_m\nearrow X\), \(T'_m\uparrow T\) and \(\alpha_m\downarrow0\), choosing the corresponding \(\delta_m\) by (14). On each compact positive-time cylinder, (15) on a slightly larger interior cylinder gives estimates of every order depending only on the local coefficient bounds, the cylinder sizes and the bound for \(\rho+2\alpha_1\). The lateral boundary data do not enter these interior estimates. A diagonal subsequence converges smoothly there to a solution \(w\) with \(v_0\leq w\leq\rho\). Since \(\rho\) tends to zero locally uniformly at the initial face, \(w\) extends continuously there by zero.

(18) The equation for \(w\) and the volume evolution give
\[
 \partial_t[(e^w-1)dV_t]=(\Delta_t w)dV_t,\qquad
 0\leq(e^w-1)dV_t\leq dV_g .
\]
Multiplying by \(\chi p_L\) and integrating yields \eqref{eq:cotangent-integrated-comparison} for \(I_L=\int_X(e^w-1)\chi p_L\,dV_t\). Indeed, integration by parts replaces \(\int_X\chi p_L\Delta_t w\,dV_t\) by \(\int_X w\Delta_t(\chi p_L)\,dV_t\). The term from differentiating the weight is bounded above by \(M_{\chi,T,k}(1+t^{\beta-1})I_L\) by (8). In the Laplacian term, \(w\leq e^w-1\) controls the main term and \(w\leq\rho\) gives the same annular error. At fixed \(L\) the initial trace is zero by local uniform convergence of \(w\) to zero. Applying (11) on any \([0,T']\) with \(T'<T\) gives \(e^w-1=0\) there. Since \(T'\) is arbitrary, \(w=0\) and hence \(v_0=0\) on \(X\times[0,T)\). This proves the scalar comparisons by the weighted method of \cite[Proposition~3.3]{OpenAI26}.
\eproof

\bproof[Proof of Proposition~\ref{cotangent-comparison}]

\kh

We adapt the argument of \cite[Sections~4--6]{OpenAI26} to the hypotheses of Theorem~\ref{flow}. In Steps~1--6 we obtain the lower test inequality \eqref{eq:cotangent-lower-test} for a disc envelope \(v\) on the cotangent bundle. In Step~7 we maximize the determinant of a Hermitian form bounded above by \(v\) on each fiber. The resulting scalar inequality on \(X\) allows us to apply Lemma~\ref{cotangent-scalar-comparison} in Step~8 and recover the original squared norm from the envelope.

\textit{(a) The initial geometry.} In Step~1 we use the determinant twist to obtain Nakano semipositivity. The Levi form of $\psi$ has a positive lower bound on the compact supports of the interpolation data. The compactness argument of \cite[Proposition~4.2]{OpenAI26} uses completeness of $\omega_g$, an injective holomorphic immersion and the plurisubharmonic functions constructed in that step. We give the argument at the punctures explicitly.

\textit{(b) The boundary estimates.} In Steps~3--5 the pullback bundle is trivialized over a slightly larger disc. The boundary Gram matrix is smooth and positive definite, as required for \cite[Lemmas~4.5--4.6]{OpenAI26}. For the deformation in \cite[Lemma~5.2]{OpenAI26} we use the immersion and spanning fields on $Y$, the interior margin for the centers and the spatial compactness and energy bounds of Step~3. The estimates for the mixed second derivatives use only boundary data and closedness of the area forms.

\textit{(c) The flow estimates.} Localization, time variation and determinant comparison use the supersolutions $Q,\rho_j$ from Proposition~\ref{crf-local-limit}(4) and Lemma~\ref{cotangent-scalar-comparison}(1), the inequalities $0<\omega_t\leq\omega_g$ and $\partial_t\rho=R_t\geq0$, and the smooth flow equation. Only $\omega_g$ is assumed complete here. Step~8 gives $\Ric(\omega_t)\geq0$ for $t>0$.

\textbf{Step 1.} Holomorphic interpolation and compactness of discs.\par\nopagebreak[3]

(1) We specify the analytic disc data on the initial manifold. We construct an injective holomorphic immersion \(F_X:X\to\C^q\) and holomorphic vector fields \(Z_1,\ldots,Z_{m_X}\) spanning \(T^{1,0}X\) pointwise. For these assertions, the \(L^2\) construction of Lemma~\ref{canonical-sections} gives finite-point jet interpolation for functions and vector fields. The coefficient bundles for the corresponding top-degree forms are \(K_X^{-1}\) and \(T^{1,0}X\otimes K_X^{-1}\). The first is semipositive since its curvature is \(\Ric(\omega_g)\). For the second, let \(R^g_{i\bar j\alpha\bar\beta}\) be the Chern curvature components of $(T^{1,0}X,g)$ in unitary frames for the base and fiber. This curvature is Griffiths semipositive by \(\HBSC(\omega_g)\geq0\). The determinant twist adds \(\bigl(\sum_\gamma R^g_{i\bar j\gamma\bar\gamma}\bigr)\delta_{\alpha\beta}\) to these coefficients. To verify its Nakano semipositivity, fix fiber columns \(W_i\) and let \(\mathsf Z\) be a standard complex Gaussian column with \(\mathbb E[\mathsf Z\mathsf Z^*]=I\). Average the Griffiths inequality with fiber vector \(\mathsf Z\) and base components \(V^i=\sum_\alpha W_i^\alpha\overline{\mathsf Z^\alpha}\). The fourth moment formula gives
\begin{align*}
 \mathbb E[V^i\overline{V^j}\mathsf Z^\alpha\overline{\mathsf Z^\beta}]
   =W_i^\alpha\overline{W_j^\beta}
      +\delta_{\alpha\beta}\sum_\gamma W_i^\gamma\overline{W_j^\gamma}.
\end{align*}
Thus the average is precisely the Nakano quadratic form of the twist. This gives the semipositive version of the Demailly--Skoda inequality \cite[Theorem~2.6, (2.1)]{Demailly82}.

(2) For interpolation to an integer order \(b\geq0\) at finitely many distinct points, choose disjoint coordinate balls centered at these points with \(|z_j|<1/2\). Multiply the prescribed Taylor polynomials in local holomorphic frames by cutoffs \(0\leq\vartheta_j\leq1\) supported in the balls and equal to one near their centers. Use the weight
\[
 a\psi+\sum_j c_j\vartheta_j\log(|z_j|^2+\delta^2),
 \qquad c_j>n+b,\quad 0<\delta<1/2 .
\]
Choose \(a>0\) independently of \(\delta\) so that the Levi form of this weight dominates \(\omega_g\) on the compact transition annuli. This is possible by strict plurisubharmonicity of \(\psi\) and the uniform bounds on the logarithmic terms there. Elsewhere the logarithmic terms have semipositive Levi form. By (1) the weighted curvature operator on bundle-valued \((n,1)\)-forms is therefore positive everywhere and bounded below by the identity on the annuli. The \(\bpartial\) data are closed and supported on those annuli. Both their weighted squared norms and their inverse-curvature integrals are bounded independently of \(\delta\) by the annular lower bounds and the smooth data there. Apply \cite[Theorem~4.1]{Demailly82} on the complete initial metric. As in Step~3 of Lemma~\ref{canonical-sections}, first extract a weak limit with weight \(e^{-a\psi}\). For any fixed regularization scale the tail is bounded in the corresponding stronger norm by the same estimate. Weak lower semicontinuity at that fixed scale and then monotone convergence give the estimate with the poles. Near each prescribed point the limiting correction is holomorphic. Its Taylor coefficients through degree \(b\) vanish there, since a leading term of degree \(\ell\leq b\) would contribute a divergent radial integral of \(r^{2\ell+2n-1-2c_j}\). Subtracting this correction from the cutoff sections gives global holomorphic sections with the prescribed jets.

Jet interpolation gives surjectivity for the derivative of a map, the value of a vector field, and the difference of the values of a map at two distinct points. In each case, finitely many perturbations spanning the target at one point or pair continue to span nearby. A finite cover gives a single finite-dimensional perturbation space for each compact family. For \(q\geq2n+1\) the complex codimensions of the rank-deficient derivative strata and the zero difference are at least \(q-n+1>n\) and \(q>2n\), respectively. For \(m_X\geq2n\) vector fields the rank-deficient evaluation strata have codimensions at least \(m_X-n+1>n\). The preimages of the excluded strata under these evaluations, which are submersions in the perturbation parameters, project to measure-zero subsets of the perturbation parameters, by dimension. Avoidance on compact families is open for the compact-open topology by Cauchy estimates and is dense by these perturbations. Baire's theorem applied to countable compact exhaustions of \(X\) and \(X^2\setminus\mathrm{diag}\) gives \(F_X\) and the \(Z_i\).

(3) We use the compactness-of-discs proposition of \cite[Proposition~4.2]{OpenAI26} in the following form. A family of holomorphic discs smooth on the closed disc with boundary in a compact subset of \(X\) and uniformly bounded \(\omega_g\)-area has images in a common compact set. The ingredients of the cited proof apply here as follows. The functions \(|dF_X|_g^2\) and
\[
 b_X=\log\sum_{|I|=n}|d(F_X)_I|_g^2
\]
are plurisubharmonic by the initial cotangent curvature formula and the canonical bundle curvature formula. Here \(|dF_X|_g^2=\sum_j|d(F_X)_j|_g^2\), and \(d(F_X)_I\) are the exterior products of \(n\) component differentials, with no common zero. Indeed, the squared norm of each holomorphic one-form \(d(F_X)_j\) has nonnegative Levi form because the cotangent bundle is Griffiths seminegative. In a chart, writing \(d(F_X)_I=f_I\,dz^1\wedge\cdots\wedge dz^n\), we have
\[
 b_X=\log\sum_{|I|=n}|f_I|^2-\log\det(g_{i\bar j}).
\]
The first term is smooth and plurisubharmonic by the absence of common zeros and Cauchy--Schwarz, and the Levi form of the second term is \(\Ric(\omega_g)\geq0\). Let \(K_\partial\subset X\) be the boundary compact set and let \(A_0\) bound \(\int_\Delta f^*\omega_g\) for the family. The maximum principle bounds \(|F_X\circ f|\), \(|dF_X|_g^2\circ f\), and \(b_X\circ f\) above by their respective boundary bounds. Put
\[
 e_f(\theta)=\int_{1/2}^1|\partial_r f(re^{\sq\theta})|_{G}^2 r\,dr,
\]
where \(G\) is the real metric associated with \(\omega_g\). Holomorphicity gives \(f^*\omega_g=|\partial_r f|_{G}^2 r\,dr\wedge d\theta\) in polar coordinates, so \(\int_0^{2\pi} e_f(\theta)\,d\theta\leq A_0\). The angles satisfying \(e_f(\theta)\leq(A_0+1)/\pi\) have measure at least \(\pi\). For these angles and \(r\in[1/2,3/4]\), radial Cauchy--Schwarz gives
\[
 d_g(f(re^{\sq\theta}),K_\partial)
 \leq\sqrt{(A_0+1)\log 2/\pi}.
\]

(4) For any sequence \(f_j\) in the family, (3) gives subsets \(E_j\) of the fixed annulus, each of Euclidean area at least \(5\pi/32\). By completeness, the sets \(f_j(E_j)\) lie in a common compact set. Thus \(b_X\circ f_j\) has a uniform lower bound on \(E_j\), excluding locally uniform convergence to \(-\infty\). The compactness theorem for subharmonic functions locally uniformly bounded above gives a subsequence converging in \(L^1_{\mathrm{loc}}\) to a subharmonic function. Normalize the Riesz measures of the limit and of the approximating functions by \((2\pi)^{-1}\Delta_{\R^2}\). If \(Z\) is the set of points at which the limiting Riesz measure has an atom of mass at least one, then \(Z\) is locally finite. About each point off \(Z\) choose a relatively compact disc having zero limiting boundary mass and Riesz mass strictly less than some \(b<4/3\). By weak convergence of the Riesz measures, the approximating masses satisfy \(b_j\leq b\) there for all large \(j\). In the Riesz decomposition the harmonic parts are uniformly bounded on smaller discs by the \(L^1\) bound and local integrability of the logarithmic kernel. Jensen's inequality for a Riesz measure of mass \(b_j>0\), after dividing it by \(b_j\), bounds the \(3/2\)-power of the exponential of its negative potential by the average of \(|\zeta-\eta|^{-3b_j/2}\). The uniform local integrability of this kernel gives local \(L^{3/2}\) bounds for \(e^{-b_X\circ f_j}\) off \(Z\). Zero Riesz mass contributes the constant one.

(5) Cauchy--Binet gives
\[
 |f'|_g^2\leq A\,e^{-b_X\circ f}|(F_X\circ f)'|^2
\]
where one may take \(A=\max\{1,\sup_{K_\partial}|dF_X|_g^2\}^{n-1}\). Indeed, the product of the squared singular values of \(dF_X\) is \(e^{b_X}\), and each of the other \(n-1\) squared singular values is bounded by \(\sup_{K_\partial}|dF_X|_g^2\) along the disc. Here \(f'=df(\partial/\partial\zeta)\), so \(f^*\omega_g=2|f'|_g^2dA\) and \(\|df\|_{\mathrm{op}}=\sqrt{2}\,|f'|_g\) for the real differential from the disc with metric \(|d\zeta|^2\) to \((X,G)\). By Cauchy estimates, \((F_X\circ f_j)'\) is locally uniformly bounded. Raising the displayed inequality to the power \(3/2\) and using (4) gives local \(L^3\) bounds for \(df_j\) off \(Z\). Morrey's inequality applied to the function \(\zeta\mapsto d_g(f_j(\zeta),p)\), whose weak gradient is bounded by the real operator norm of \(df_j\) for every fixed \(p\in X\), gives local oscillation bounds. The initial anchor sets have uniformly positive area and admit points outside small neighborhoods of the finitely many atoms meeting the anchor annulus. After removing those neighborhoods, the possible anchor points lie in a fixed compact subset of \(\Delta\setminus Z\). Since this complement is connected, a finite connected chain of overlapping discs relatively compact in it covers both that subset and any prescribed compact subset of \(\Delta\setminus Z\). Summing the oscillation bounds along the chain and using completeness places their images in a common compact subset of \(X\). The same Morrey estimate applied to the distance to arbitrary image points gives equicontinuity. Arzel\`a--Ascoli and Cauchy estimates in local charts give a subsequence converging smoothly on compact subsets of \(\Delta\setminus Z\) to a holomorphic map \(f\) of area at most \(A_0\).

(6) We give the puncture argument of \cite[Lemma~4.3 and proof of Proposition~4.2]{OpenAI26} for the limit map. Fix a point of \(Z\) and rescale a disc about it containing no other point of \(Z\) to the unit disc, with the puncture at \(\zeta=0\). On the punctured disc write \(E=f^*T^{1,0}X\), \(a=f'\) and \(D=f^*(dF_X)\). The bundle is Nakano semipositive there since Griffiths and Nakano semipositivity coincide on a curve. The section \(a\) is square integrable by the area bound. The holomorphic bundle map \(D\) into the trivial bundle of rank \(q\) is pointwise injective, and its operator norm is bounded by (3) and local convergence. To see the extra integrability in this case, take a smooth cutoff \(\chi\) which is zero on \((-\infty,-2]\) and one on \([-1,\infty)\), and set \(\chi_m=\chi(m^{-1}\log|\zeta|)\). Use \cite[Theorem~4.1 and Remark~4.5]{Demailly82} with a complete auxiliary K\"ahler metric on the punctured disc and weight \(\phi_m=(2/m)\log|\zeta|+|\zeta|^{1/m}\) to solve
\[
 \bpartial(v_m\,d\zeta)=a\,\bpartial\chi_m\wedge d\zeta .
\]
The source has compact support there. If the auxiliary coefficient is \(h\), the top form contributes \(h^{-1}\) and the volume contributes \(h\). On the source side the remaining factor \(h^{-1}\) from the antiholomorphic index cancels against \(h\) from the inverse of the lower curvature bound \(h^{-1}(\phi_m)_{\zeta\bar\zeta}\). Since \((\phi_m)_{\zeta\bar\zeta}=(4m^2)^{-1}|\zeta|^{1/m-2}\) and \(|\partial_{\bar\zeta}\chi_m|\) is bounded by a fixed multiple of \((m|\zeta|)^{-1}\), we obtain
\[
 \int_{\Delta^*}|v_m|_g^2|\zeta|^{-2/m}\,dA
 \leq C_\chi'\int_{e^{-2m}<|\zeta|<e^{-m}}|a|_g^2\,dA\longrightarrow0 .
\]
Indeed \(|\zeta|^{-3/m}\leq e^6\) on this annulus and \(e^{-|\zeta|^{1/m}}\geq e^{-1}\) on \(\Delta^*=\Delta\setminus\{0\}\), so \(C_\chi'\) depends only on the cutoff.

(7) The holomorphic sections \(a_m=\chi_m a-v_m\) converge to \(a\) in \(L^2\) and are square integrable near zero with weight \(|\zeta|^{-2/m}\), since \(\chi_m=0\) there. As \(D\) is bounded, \(Da_m\to Da\) in \(L^2\). These \(\C^q\)-valued holomorphic functions extend across zero by square integrability. Interior estimates then give convergence of every jet at zero.

Let \(\mathcal S\subset\mathcal O_{\C,0}^q\) consist of the extended germs \(D\tilde a\), where \(\tilde a\) is a holomorphic section of \(E\) on some punctured disc \(0<|\zeta|<r\) satisfying
\[
 \int_{0<|\zeta|<r}|\tilde a|_g^2|\zeta|^{-\varepsilon}\,dA<\infty
 \qquad\text{for some }\varepsilon>0 .
\]
This is an \(\mathcal O_{\C,0}\)-submodule, since holomorphic germs are locally bounded and sums can use the smaller exponent. Write \(\mathfrak m\) for the maximal ideal of \(\mathcal O_{\C,0}\). For each \(k\geq1\) the image of \(\mathcal S\) modulo \(\mathfrak m^k\) is a closed subspace of the finite-dimensional jet space. Since \(Da_m\in\mathcal S\), jet convergence gives \(Da\in\mathcal S+\mathfrak m^k\mathcal O_{\C,0}^q\) for all \(k\). Krull's intersection theorem applied to the finitely generated module \(\mathcal O_{\C,0}^q/\mathcal S\) gives \(Da\in\mathcal S\). Thus \(Da=D\tilde a\) as germs. Injectivity of \(D\) on the punctured disc gives \(a=\tilde a\) near zero, proving the weighted estimate above for \(a=f'\).

(8) By Fubini, choose an angle for which \(\int_0^{r_*}|f'(re^{\sq\theta})|_g^2r^{1-\varepsilon}\,dr\) is finite on a small radial interval \((0,r_*]\). Since \(\int_0^{r_*}r^{\varepsilon-1}\,dr<\infty\), Cauchy--Schwarz bounds the \(G\)-length of this radial image. Completeness gives its limit \(x_*\). The bounded holomorphic map \(F_X\circ f\) extends across the puncture and has value \(F_X(x_*)\) there. Injectivity of \(F_X\) separates \(F_X(x_*)\) from the image under \(F_X\) of the compact boundary of a small coordinate neighborhood of \(x_*\). Continuity of \(F_X\circ f\) makes its image near the puncture avoid that boundary image. The punctured disc is connected and the radial image enters the neighborhood. The whole sufficiently small punctured disc therefore maps into that neighborhood. Its bounded holomorphic coordinate functions extend across the puncture, with value \(x_*\) in the chart. Off the puncture the limiting subharmonic function equals \(b_X\circ f\) almost everywhere by local convergence of the maps. The extension of \(f\) makes \(b_X\circ f\) smooth at the puncture as well. Equality almost everywhere gives equality as distributions across it, so the limiting Riesz measure has no atom there. Thus \(Z\) is empty and local compactness applies at the center. Precomposing \(f_j\) with a disc automorphism sending \(0\) to any \(\zeta_j\in\Delta\) preserves the boundary condition and the \(\omega_g\)-area. Hence no sequence \(f_j(\zeta_j)\) can escape every compact set. The resulting common compact set can be chosen in terms of the initial metric, \(K_\partial,A_0\), and the fixed immersion \(F_X\).

(9) In \(Y\) the corresponding assertion holds with the area of \(\pi\circ f\). The base images stay in a compact set. Write \(f(\zeta)=(x(\zeta),\xi(\zeta))\). Each holomorphic function \(\zeta\mapsto\xi(\zeta)(Z_i(x(\zeta)))\) is bounded in modulus by its boundary supremum. The smallest singular value of the injective map \(\xi\mapsto(\xi(Z_i(x)))_i\) has a uniform positive lower bound on this compact base. The common compact set in \(Y\) therefore depends additionally on the chosen spanning fields and the boundary compact set in \(Y\). The map
\[
 F_Y(x,\xi)=\bigl(F_X(x),\xi(Z_1(x)),\ldots,\xi(Z_{m_X}(x))\bigr)
\]
is a holomorphic injective immersion. The cotangent lifts of the \(Z_i\) and the vertical translations by the \(d(F_X)_j\) are finitely many holomorphic fields spanning \(T^{1,0}Y\). The former project onto \(T^{1,0}X\) and the latter span the vertical directions because \(F_X\) is immersive.

\textbf{Step 2.} The disc envelope and its curvature identity.\par\nopagebreak[3]

(10) Write \(\langle a\rangle=(2\pi)^{-1}\int_0^{2\pi}a(e^{\sq\theta})\,d\theta\). For a fixed finite \(T>0\) and \(0<s<T\), define
\[
 v^{\rm raw}(y,s)=\inf_{f,w}\langle N(f,s e^{w+\bar w})\rangle .
\]
Here \((f,w):\overline\Delta\to Y\times\C\) is holomorphic on \(\Delta\) and smooth on \(\overline\Delta\). We require \(f(0)=y\), \(w(0)=0\), and \(s e^{w+\bar w}<T\) on the closed disc. For this fixed \(T\), take the lower semicontinuous regularization in all the center variables,
\[
 v(y,s)=\liminf_{(y',s')\to(y,s)}v^{\rm raw}(y',s'),
\]
where the neighborhoods used in the infimum include \((y,s)\). The squared initial cotangent norm \(N(\cdot,0)\) is plurisubharmonic because the initial tangent bundle is Griffiths semipositive. The upper bound by the initial form, \(\omega_t\leq\omega_g\), gives \(N(\cdot,0)\leq N(\cdot,t)\). The submean inequality for \(N(\cdot,0)\), constant discs, and complex rescaling in the fibers give
\begin{align}
 N(y,0)\leq v(y,s)\leq v^{\rm raw}(y,s)\leq N(y,s),\qquad
 v(x,c\xi,s)=|c|^2v(x,\xi,s).
 \label{eq:cotangent-envelope-bounds}
\end{align}

(11) We use the symplectic evolution formula of \cite[Lemma~4.1]{OpenAI26}. Let \(\mathsf H_t=\bigl((h_t)_{i\bar j}\bigr)_{i,j}\) be the coefficient matrix of \(\omega_t\) in the holomorphic base coordinates \((x^i)\). For tangent columns \(V,W\in\C^n\), the Hermitian pairing is \(h_t(V,W)=V^{\mathsf T}\mathsf H_t\overline W\). Thus \(|V|_{h_t}^2=V^*\mathsf H_t^{\mathsf T}V\). For a cotangent column \(\xi\) acting by \(\xi^{\mathsf T}V\), the dual norm satisfies \(N(x,\xi,t)=\xi^*b_t\xi\), where \(b_t=(\mathsf H_t^{\mathsf T})^{-\mathsf T}=\mathsf H_t^{-1}\) and \((b_t)_{ji}=(h_t)^{i\bar j}\). For a real function \(d\), write \(L_Y(d)\) for its spatial Levi matrix with the time variables fixed. In coordinates \(y=(x^1,\ldots,x^n,\xi_1,\ldots,\xi_n)\) we use the following convention for \(Z\in\C^{2n}\)
\[
 L_Y(d)_{\alpha\beta}=\partial_{y^\beta}\partial_{\bar y^\alpha}d,\qquad
 Z^*L_Y(d)Z=\sum_{\alpha,\beta}\partial_{y^\alpha}\partial_{\bar y^\beta}d\,
 Z^\alpha\overline{Z^\beta}.
\]
For a Hermitian matrix \(\mathsf L\) in this convention and a bivector \(\mathcal J\), put \(\mathscr P(\mathsf L,\mathcal J)=\mathcal J^*(\bigwedge^2\mathsf L)\mathcal J\), using the column of coefficients in the basis \(e_\alpha\wedge e_\beta\), \(\alpha<\beta\). Take \(\mathcal J=\sum_i\partial_{x^i}\wedge\partial_{\xi_i}\) in cotangent coordinates. Write \(\mathscr P(\mathsf L)=\mathscr P(\mathsf L,\mathcal J)\). In particular,
\[
 \mathsf L=\begin{pmatrix}A&B\\B^*&C\end{pmatrix}
 \quad\Longrightarrow\quad
 \mathscr P(\mathsf L)=\operatorname{tr}(AC^{\mathsf T})-\sum_{i,j}B_{ij}\overline{B_{ji}}.
\]

(12) Take spatial holomorphic normal coordinates for \(h_t\) at the point and keep the coordinates fixed for the time derivative. At this point \(\mathsf H_t=I\) and its first spatial derivatives vanish, so the vertical block of \(L_Y(N)\) is \(I\) and the mixed block vanishes. Differentiating \(b_t=\mathsf H_t^{-1}\) gives \(\partial_i\partial_{\bar j}b_t=-\partial_i\partial_{\bar j}\mathsf H_t\) at the point. Hence the horizontal Levi form has coefficients \(\sum_{k,\ell}\bar\xi_k R^{h_t}_{i\bar j k\bar\ell}\xi_\ell\). The corresponding horizontal block of \(L_Y(N)\) is the transpose of this coefficient matrix. Its trace is \(\xi^*\mathsf A_t\xi\), where \(\mathsf A_t=(R^{h_t}_{k\bar\ell})\) is the coefficient matrix of \(\Ric(\omega_t)\). The flow gives \(\partial_t b_t=b_t \mathsf A_t b_t\), so the trace equals \(\partial_t N\). Thus for \(d\) depending only on the base and time,
\begin{align}
 \mathscr P(L_Y(N+d))=\partial_tN+\Delta_t d.
 \label{eq:cotangent-symplectic-evolution}
\end{align}
The identity is coordinate-invariant because \(\mathcal J\) is the canonical holomorphic bivector.

\textbf{Step 3.} Localization of a lower test for the envelope.\par\nopagebreak[3]

(13) We prove the lower test inequality for \(v\), following \cite[Proposition~5.1]{OpenAI26}. If a smooth \(\varphi\) touches \(v\) from below at \((y_*,s_*)\), \(0<s_*<T\), and its spatial Levi matrix in cotangent coordinates has blocks \(A,B,B^*,C\) as in (11), with vertical block \(C>0\), then there is a Hermitian matrix \(K\) with
\begin{align}
 K\geq0,\qquad K\geq A-BC^{-1}B^*,\qquad
 \partial_s\varphi(y_*,s_*)\geq\operatorname{tr}(C^{\mathsf T}K).
 \label{eq:cotangent-lower-test}
\end{align}

(14) In a cotangent chart replace \(\varphi\) by \(\varphi-(|y-y_*|^2+|s-s_*|^2)^2\). This preserves its time derivative and spatial Levi matrix at the contact point. On a sufficiently small closed coordinate cylinder centered there and contained in \(Y\times(0,T)\), \(v-\varphi\) now vanishes only at the center and has a strictly positive boundary minimum. For \(Q,\rho_j\) as in (c) above, set \(d_{0,j}=Q/j+\rho_j\). The nonnegative supersolutions \(d_{0,j}\) converge locally uniformly to zero on \(X\times[0,T]\) and satisfy \(d_{0,j}\geq\rho+j\) on \(\{u>A_j/3\}\) for some \(A_j\uparrow\infty\). Indeed, \(u^2\leq 2C_u^2(1+r^2)\), so \eqref{eq:crf-limit-smooth-barrier} gives \(Q/j\geq c_Tu^2/(2jC_u^2)\). Choose \(A_j\geq1\) increasing to infinity with \(c_T A_j^2/(18jC_u^2)\geq M_{j,T}+j\) and use \(\rho_j\geq\rho-M_{j,T}\).

(15) Pull functions on \(X\) back by \(\pi\) without changing notation. Take smooth scalar cutoffs \(\delta_1,\delta_2\in[0,1]\) as functions of \(u/A_j,N(y,0)/B_j^2\), respectively. They are one when their arguments are at most \(2/3,1/2\), respectively, and positive exactly when the corresponding argument is less than one. On the region where both are positive define \(k_i=\delta_i^{-1}-1\) and
\[
 d(y,t,s)=d_{0,j}(\pi(y),t)+(1+s)\big(k_1(y)+k_2(y)\big).
\]
Here \(s\) is the center time and \(t\) is the physical time, which varies along a disc. In particular, \(\partial_s d=k_1+k_2\) at fixed \(y,t\), whereas \(\partial_t d=\partial_t d_{0,j}\) at fixed \(y,s\). Require \(f(\partial\Delta)\) to lie in this region. Its closure \(K_j\) is compact since \(u\) is proper and \(N(y,0)\leq B_j^2\) bounds the fiber norm there. At fixed \(j\) we keep the fiber radius \(B_j\) fixed during the disc comparison, with the choice specified in (31). That choice uses only the fixed profiles, the base data and \(j\), and satisfies \(B_j\geq j\).

(16) Write \(t=s e^{w+\bar w}\) on a disc and define the energy by
\begin{align*}
 \mathcal E(f,w)={}&
  \int_\Delta\bigl[(\pi\circ f)^*\omega_g+(F_Y\circ f)^*\omega_{\mathrm{Euc}}
                +(\mathfrak g\circ f)^*\omega_{\mathrm{Gr}}+w^*\omega_{\mathrm{Euc}}\bigr]
       +D(\log(\delta_1\delta_2)\circ f)^2 .
\end{align*}

(17) The map \(\mathfrak g(y)=dF_Y(T_y^{1,0}Y)\) is the Gauss map. We normalize the Pl\"ucker form by \(\omega_{\mathrm{Gr}}=\sq\partial\bpartial\log\det(V^*V)\) for any local holomorphic frame \(V\) of the tautological plane. For boundary functions set
\[
 D(a)^2=\sum_{\ell\in\mathbb Z}|\ell|\,|a_\ell|^2,\qquad
 a_\ell=\langle a(e^{\sq\theta})e^{-\sq\ell\theta}\rangle .
\]
All boundary \(L^p\) norms use \(d\sigma=d\theta/(2\pi)\), and matrix norms are Frobenius norms unless otherwise indicated. The last term in (16) uses only the boundary trace, where both cutoffs are positive. For \(\epsilon\geq0\) let \(\mu_{j,\epsilon}\) be the infimum of
\[
 \langle N(f,t)+d(f,t,s)\rangle+\epsilon\mathcal E(f,w)-\varphi(f(0),s)
\]
over these discs with centers in the cylinder. We first show that \(\mu_{j,0}\to0\). The cost is nonnegative since \(v^{\rm raw}\geq v\geq\varphi\) on the cylinder and \(d\geq0\). Given \(\eta>0\), lower semicontinuous regularization and continuity of \(\varphi\) give a center in the cylinder with \(v^{\rm raw}-\varphi<\eta\). Choose a disc in (10) at this center with boundary average of \(N\) less than \(v^{\rm raw}+\eta\). Keep this disc fixed while increasing \(j\). Its compact boundary image eventually lies where both cutoffs equal one and \(d_{0,j}<\eta\). Thus \(\mu_{j,0}\leq3\eta\) for all sufficiently large \(j\).

Fix such a \(j\). Each admissible disc has finite energy by smoothness and strict positivity of both cutoffs on its boundary. Testing with discs of cost arbitrarily close to \(\mu_{j,0}\) gives \(\mu_{j,\epsilon}\downarrow\mu_{j,0}\) as \(\epsilon\downarrow0\). We may take the infimum using discs holomorphic on a neighborhood of the closed disc. Indeed, replacing \((f,w)(\zeta)\) by \((f,w)(r\zeta)\) for \(r<1\) leaves the center fixed and preserves the strict boundary and time restrictions for \(r\) close to one. The rescalings converge smoothly on the closed disc as \(r\uparrow1\), and their costs converge, including the logarithmic seminorm because both cutoffs have positive minimum on the boundary of each fixed admissible disc. On a minimizing sequence for \(\mu_{j,\epsilon}\), indexed by \(\nu\), the cost without the energy term is at least \(\mu_{j,0}\). It follows that
\begin{align}
 \limsup_{\nu\to\infty}\epsilon\mathcal E_\nu
 \leq\mu_{j,\epsilon}-\mu_{j,0}.
 \label{eq:cotangent-penalty}
\end{align}

(18) Write \((f_\nu,w_\nu,s_\nu)\) for a minimizing sequence chosen as in (17), with \(t_\nu=s_\nu e^{w_\nu+\bar w_\nu}\). The excess
\[
 \langle N(f_\nu,t_\nu)\rangle-\varphi(f_\nu(0),s_\nu)
 \ge (v-\varphi)(f_\nu(0),s_\nu)\ge0
\]
and the two penalties \(\langle d\rangle\) and \(\epsilon\mathcal E_\nu\) are nonnegative. Choose a smaller open cylinder about the contact point with closure in the interior. On its complement in the original cylinder, lower semicontinuity and strict contact give \(c_*=\min(v-\varphi)>0\). First take \(j\) large enough that \(\mu_{j,0}<c_*/4\), then \(\epsilon>0\) small enough that \(\mu_{j,\epsilon}<c_*/2\), and finally discard an initial segment of the sequence so that the cost is less than \(c_*\). All remaining centers have a common positive distance from the boundary of the original cylinder. Applying the same argument to arbitrarily small neighborhoods and bounding \(\langle d\rangle\) by the cost gives, in the fixed chart,
\[
 \lim_{j\to\infty}\limsup_{\epsilon\downarrow0}\limsup_{\nu\to\infty}
 \bigl(|f_\nu(0)-y_*|+|s_\nu-s_*|+\langle d(f_\nu,t_\nu,s_\nu)\rangle\bigr)=0 .
\]
We use this order of limits below. The centers need not converge at fixed \(j,\epsilon\). Moreover \(\langle N(f_\nu,t_\nu)\rangle\) is bounded by the cost plus \(\sup|\varphi|\) on the cylinder.

For fixed \(j,\epsilon\), \eqref{eq:cotangent-penalty} bounds \(\mathcal E_\nu\) on a tail. Since \(f_\nu(\partial\Delta)\subset K_j\) and the area of \(\pi\circ f_\nu\) is bounded by \(\mathcal E_\nu\), Step~1 (9) gives a compact set \(K^{\rm int}_{j,\epsilon}\Subset Y\) containing all \(f_\nu(\overline\Delta)\) on this tail. The time variables satisfy
\[
 w_\nu(0)=0,\qquad 0<t_\nu=s_\nu e^{2\operatorname{Re}w_\nu}<T,\qquad
 D(t_\nu)\leq 2T D(w_\nu).
\]
Indeed the function \(x\mapsto s_\nu e^{2x}\) is \(2T\)-Lipschitz on the range in question. The Fourier expansion for the holomorphic function \(w_\nu\) gives \(\int_\Delta w_\nu^*\omega_{\rm Euc}=2\pi D(w_\nu)^2\). These estimates and one-sided smoothness of the coefficients at physical time zero suffice for the time variable. The energy estimate used when removing the penalty is precisely
\[
 \lim_{\epsilon\downarrow0}\limsup_{\nu\to\infty}
       \epsilon\mathcal E_\nu=0\qquad\text{for each fixed sufficiently large }j .
\]

\textbf{Step 4.} Boundary frames and spatial deformations.\par\nopagebreak[3]

(19) We record the holomorphic disc deformation and its estimates. Take the boundary-normalized frame \(E_f\) of \(f^*T^{1,0}Y\) and write \(U_f=dF_Y E_f\). By (17) the map \(f\) extends holomorphically to a slightly larger disc. Trivialize \(f^*T^{1,0}Y\) there in a holomorphic frame \(E^0\), using triviality of holomorphic vector bundles on a disc. The Gram matrix \(L=(dF_Y E^0)^*(dF_Y E^0)\) is smooth and positive definite on \(\partial\Delta\) by injectivity of the differential. The boundary factorization in \cite[Lemmas~4.5--4.6]{OpenAI26} gives \(L=M^*M\), with \(M,M^{-1}\) holomorphic on the disc and smooth up to the circle. Take \(E_f=E^0M^{-1}\). Then \(U_f^*U_f=I\) on the circle and \(\|U_f\|_{\infty,\mathrm{op}}\leq1\) by the maximum principle. The normal derivatives of \(\operatorname{tr}(U_f^*U_f)\) and \(\log\det(U_f^*U_f)\) agree on the circle since \(U_f^*U_f=I\) there. If \(U_{f,\ell}\) are the holomorphic Taylor coefficients, the integral of \(\partial_r\operatorname{tr}(U_f^*U_f)\) against \(d\theta\) at \(r=1\) is \(4\pi\sum_{\ell\geq1}\ell\|U_{f,\ell}\|_F^2\). Green's formula with \(\sq\partial\bpartial h=\tfrac12\Delta_{\R^2}h\,dA\) gives \(D(U_f)^2=(2\pi)^{-1}\int_\Delta(\mathfrak g\circ f)^*\omega_{\mathrm{Gr}}\). The component bivector \(\mathcal J_f\) in the frame \(E_f\) is holomorphic and bounded by its boundary values, which are controlled by \(K_j\) and \(F_Y\). Indeed, on the circle the frame is unitary for the metric induced by \(F_Y\), so the component norm equals the norm of \(\mathcal J\) in that metric. For the following change of frame only, represent a bivector by its skew matrix, so that \(V\wedge W\) corresponds to \(VW^{\mathsf T}-WV^{\mathsf T}\). If \(S\) is the coordinate matrix of \(E_f(0)\), then
\[
 \mathcal J=S\mathcal J_f(0)S^{\mathsf T},\qquad
 S^{-1}=\mathcal J_f(0)S^{\mathsf T}\mathcal J^{-1}.
\]
The bound for \(U_f(0)=dF_Y(f(0))S\) and the uniform positive lower bound for the smallest singular value of \(dF_Y\) on the center cylinder bound \(S\). The second identity then bounds \(S^{-1}\). These bounds are independent of the disc interior compact set.

(20) Fix an integer \(a\geq4\) and set \(\delta=\delta_1\delta_2\), \(m=\delta^a\) on \(Y\). On the circle we suppress composition with \(f\) and evaluate time-dependent quantities at \(t=s e^{w+\bar w}\). Let \(H_f\) be the scalar outer function with boundary modulus \(m\) and \(H_f(0)>0\). Its center value is \(\exp\langle\log m\rangle\). Here and below such an outer function is obtained by exponentiating the holomorphic function whose real part is the harmonic extension of the log modulus and whose imaginary part vanishes at zero. Smooth positive boundary moduli give smooth nonvanishing functions on the closed disc. Define
\[
 \mathsf L_{\partial}=L_Y(N+d),\qquad T_{\partial}=m^2E_f^*\mathsf L_{\partial}E_f,\qquad
 \mathsf L_{\mathrm c}=E_f(0)^*L_Y(\varphi)(f(0),s)E_f(0).
\]
In \(\mathsf L_{\partial}\) we differentiate in \(y\) with \(s,t\) fixed before evaluating at the boundary points. On the circle, \(m^2\) cancels the inverse cutoff powers in \(L_Y(k_i)\), since differentiating \(\delta_i^{-1}\) twice costs at most \(\delta_i^{-3}\). The resulting smooth coefficient bounds on a neighborhood of \(K_j\), together with the chain and product inequalities for the boundary seminorm, give
\[
 \|T_{\partial}\|_\infty\leq M_{\partial,j},\qquad D(T_{\partial})^2\leq M_{\partial,j}(1+\mathcal E).
\]
Indeed, the Fourier definition is equivalent to the identity
\[
 D(h)^2=\int_{\partial\Delta}\int_{\partial\Delta}
 \frac{|h(\zeta)-h(\eta)|^2}{|\zeta-\eta|^2}\,d\sigma(\zeta)d\sigma(\eta),
 \qquad d\sigma(e^{\sq\theta})=\frac{d\theta}{2\pi}.
\]
Testing monomials and using rotation invariance proves the identity. In particular,
\[
 D(hk)\leq\|h\|_\infty D(k)+\|k\|_\infty D(h),\qquad
 D(\Phi\circ h)\leq\operatorname{Lip}(\Phi)D(h)
\]
for bounded boundary functions \(h,k\) and a Lipschitz map \(\Phi\) on the range of \(h\). This also proves the bound for \(D(t)\) in (18).

On a neighborhood of \(K_j\), let \(D_Y=dF_Y\) and write \(D_Y^\dagger=(D_Y^*D_Y)^{-1}D_Y^*\) in local frames. Then \(E_f=D_Y^\dagger U_f\) along the boundary. Under a change of frame \(D_Y\mapsto D_Y P\) we have \((D_Y P)^\dagger=P^{-1}D_Y^\dagger\) and \(\mathsf L_{\partial}\mapsto P^*\mathsf L_{\partial}P\). Thus the ambient matrix \(m^2(D_Y^\dagger)^*\mathsf L_{\partial}D_Y^\dagger\) is independent of the frame. Its coefficients extend smoothly across the cutoff zero sets by the cancellation above. To estimate their boundary seminorms, restrict \(F_Y\) to a relatively compact neighborhood of \(K_j\) on whose closure it is a homeomorphism onto its image. Local embedded charts, a partition of unity and an ambient cutoff give smooth extensions with bounded derivatives. Apply the preceding Lipschitz and product bounds, using \(D(F_Y\circ f)^2\leq\mathcal E/(2\pi)\) by the area formula and the bound for \(D(U_f)\) in (19). We may thus choose \(M_{\partial,j}\geq1\) in terms of \(n,a,T,A_j,B_j\), the cutoff profiles and the smooth bounds for \(u,N,d_{0,j},F_Y,D_Y^\dagger\) and the extended coefficients on the chosen neighborhoods. It is independent of the disc, its energy and the penalty parameter \(\epsilon\). The outer function satisfies \(D(H_f)+D(H_f/m)\leq A_a D(\log\delta)\) because its phase is the Hilbert transform of \(a\log\delta\). Here \(A_a\) depends only on \(a\), since the Hilbert transform preserves \(D\) and \(m\leq1\).

(21) We use the deformation estimate of \cite[Lemma~5.2, (5.15)--(5.21)]{OpenAI26}. Fix \(j,\epsilon\) as in (18), let \(\nu\) index the tail of the minimizing sequence, and suppress \(\nu\) on \(f,w,s\). Take holomorphic columns \(l=l_\nu\colon\Delta\to\C^{2n}\), smooth on \(\overline\Delta\), with \(\|l\|_\infty\leq b\) and \(\sup_\nu D(l_\nu)<\infty\) at these fixed parameters. We claim that
\begin{align}
 \limsup_{\nu\to\infty}
 \left[H_f(0)^2 l(0)^*\mathsf L_{\mathrm c} l(0)-\langle l^*T_{\partial} l\rangle
         -M_j(b)\epsilon(1+\mathcal E+D(l)^2)\right]\leq0 .
 \label{eq:cotangent-deformation}
\end{align}
Here \(M_j(b)\) depends on the dimension, \(a,b\), the center cylinder, the time interval, the fixed immersion and smooth coefficient bounds near \(K_j\). It is independent of \(\nu,\epsilon\), the energy bound on the tail, \(K^{\rm int}_{j,\epsilon}\), the bound for \(D(l_\nu)\) and the auxiliary outer-function parameter used below. We check the two different kinds of uniformity involved in this assertion.

(22) \textit{A common radius for the variations.} Write \(r_Y=2n\). Let \(\mathcal A(y)\) have as columns the images under \(dF_Y\) of the spanning fields of Step~1 (9), and set \(A_f=\mathcal A\circ f\). The matrix \(\mathcal A\) has rank \(r_Y\) everywhere. Denote its minors of order \(r_Y\) by \(a_i\). On \(K^{\rm int}_{j,\epsilon}\) the sum \(\sum_i|a_i|^2\) has a positive lower bound. Put \(\sigma_i=\bar a_i/\sum_k|a_k|^2\) and, suppressing composition of \(a_i,\sigma_i\) with \(f\), solve on the disc
\[
 \bpartial \mathsf Q_{ik}=\sigma_i\bpartial\sigma_k-\sigma_k\bpartial\sigma_i,
 \qquad \mathsf Q_{ik}=-\mathsf Q_{ki}.
\]
The coefficients on the right have uniformly bounded \(L^2(\Delta)\) norms at fixed \(j,\epsilon\). Indeed the derivatives of the \(\sigma_i\) as functions on the spatial compact set are bounded in the metric induced by the immersion, and the Dirichlet integral of \(F_Y\circ f\) is controlled by \(\mathcal E\). For a coefficient \(h\) of \(d\bar\zeta\), solve \(\Delta_{\R^2}v_h=h\) with zero boundary values and take \(4\partial_\zeta v_h\). The \(W^{2,2}\) estimate and the trace theorem give
\[
 \|\mathsf Q\|_{L^2(\partial\Delta)}+D(\mathsf Q)\leq C_{j,\epsilon}^{\rm tr}.
\]
Here and in the common-radius argument \(C_{j,\epsilon}^{\rm tr}\) may depend on the compact set in (18), the energy bound and the fixed generating fields. The solutions are smooth up to the boundary for each disc. Since \(\sum_k a_k\sigma_k=1\) and \(\sum_k a_k\bpartial\sigma_k=0\), the functions \(g_i=\sigma_i+\sum_k \mathsf Q_{ik}a_k\) are holomorphic and \(\sum_i g_i a_i=1\).

Let \(P_0\geq1\) and choose a scalar holomorphic outer function \(\alpha\) with \(\alpha(0)>0\) and modulus \((1+|\mathsf Q|^2/P_0)^{-1}\) on the circle. Here \(|\mathsf Q|\) is the Frobenius norm. On \(\partial\Delta\) we have
\[
 |\alpha \mathsf Q_{ik}|\leq\frac{|\mathsf Q|}{1+|\mathsf Q|^2/P_0}\leq\frac{\sqrt{P_0}}2,\qquad
 0\leq-\log\alpha(0)\leq P_0^{-1}\langle|\mathsf Q|^2\rangle .
\]
Also \(1-\langle|\alpha|^2\rangle\leq2P_0^{-1}\langle|\mathsf Q|^2\rangle\). The function \(\mathsf Q\mapsto\log(1+|\mathsf Q|^2/P_0)\) has Lipschitz constant at most \(P_0^{-1/2}\). The Hilbert transform preserves \(D\), and the exponential is Lipschitz with constant one on the closed left half-plane. Hence \(D(\alpha)\leq 2P_0^{-1/2}D(\mathsf Q)\leq1\) once \(P_0\) is sufficiently large at fixed \(j,\epsilon\). The same reasoning applied to \(\mathsf Q_{ik}/(1+|\mathsf Q|^2/P_0)\) and the phase of \(\alpha\) controls the seminorm of the boundary trace of \(\alpha \mathsf Q_{ik}\).

By the maximum principle the boundary bounds for \(\alpha g_i\) hold on the full disc. For the minor \(a_i\) with row set \(I_i\) and column set \(J_i\), denote the row projection by \(R_{I_i}\) and the coordinate inclusion by \(S_{J_i}\). Set
\[
 C_i=S_{J_i}\operatorname{adj}\big(R_{I_i}A_f S_{J_i}\big)R_{I_i}.
\]
For any column \(V\) in the image of \(A_f\), \(A_f C_i V=a_i V\). On the selected rows this is the adjugate identity, and on each other row the difference is, up to sign, an augmented minor of order \(r_Y+1\), which vanishes by the rank condition. Consequently the holomorphic field coefficients
\[
 c=H_f\sum_i(\alpha g_i)C_i U_f l
\]
realize the vector \(\alpha H_f E_f l\) along \(f\). They are bounded throughout the disc at fixed \(j,\epsilon,P_0,b\), and \(c/m\) has bounded supremum and \(D\) on the boundary there. Indeed, on the circle,
\[
 \frac{c}{m}=\frac{H_f}{m}
 \sum_i\Big(\alpha\sigma_i+\sum_k(\alpha \mathsf Q_{ik})a_k\Big)C_i U_f l .
\]
The minors and their adjugates have bounded supremum and seminorm by the immersion estimate in (20). The same holds for \(\sigma_i\), since the sum of the squared minors is bounded away from zero on \(K_j\). Apply the product inequality to the displayed formula, using (19)--(20) and the boundary estimates for \(\alpha,\alpha \mathsf Q_{ik}\). The resulting bound may depend on \(\sup_\nu D(l_\nu)\) and on the fixed parameters above. Only the holomorphic functions \(\alpha g_i\) are estimated by the maximum principle in the interior.

Compose the local holomorphic flows of the spanning fields for complex times \(zc_i(\zeta)\), where \(\zeta\) is the disc variable, in a fixed order to obtain \(f_z\), with \(f_0=f\) and \(\partial_z f_z|_{z=0}=\alpha H_f E_f l\). The coefficients are holomorphic in \(\zeta\), so the variation is jointly holomorphic in \((z,\zeta)\). The uniform bound for \(c\) and spatial compactness in (18) give a common radius for \(z\) at the fixed parameters. The displacement on the boundary is \(O(|z|m)\). Since \(m\leq\delta_i\) there, shrinking the radius makes both ratios \(\delta_i(f_z)/\delta_i(f)\) lie in \([1/2,2]\). The margin in (18) keeps the center in the cylinder, and \(w,s\) stay fixed. These variations are admissible in (17), which requires only smoothness up to the circle and holomorphicity in the open disc.

(23) \textit{The estimate at \(z=0\).} The mixed derivative of the boundary cost is \(\langle|\alpha|^2 l^*T_{\partial} l\rangle\), and that of the subtracted test is \(-|\alpha(0)|^2H_f(0)^2l(0)^*\mathsf L_{\mathrm c}l(0)\). We show that
\[
 \left|\partial_z\partial_{\bar z}\mathcal E(f_z,w)\big|_{z=0}\right|
 \le M_j(b)\bigl(1+\mathcal E+D(l)^2\bigr).
\]
For each of the three spatial area forms \(\Omega\) in (16), apply Cartan's formula using \(d\Omega=0\) on \(Y\). This gives
\[
 \partial_z\int_\Delta f_z^*\Omega
   =\int_{\partial\Delta}f_z^*(\iota_{\partial_z f_z}\Omega).
\]
Put \(X_z=F_Y\circ f_z\). On the boundary, express the integrand in the ambient coordinates of the immersion and extend the coefficients smoothly as in (20). Write these coefficients as \(\sq b_{p\bar q}\), \(X_0=F_Y\circ f\) and \(\widehat V=\partial_z X_z|_0=\alpha H_f U_f l\). The mixed derivative is the integral on the circle of
\[
 \sq\sum_{p,q}\left(
 \sum_r(\partial_{\bar r} b_{p\bar q})(X_0)\,
 \overline{\widehat V^r}\widehat V^p\,d\overline{X_0^q}
 +b_{p\bar q}(X_0)\widehat V^p\,d\overline{\widehat V^q}\right).
\]
Here \(\partial_{\bar z}\partial_z X_z=0\) by holomorphicity. The boundary coefficients and their first derivatives have seminorm bounded by a fixed multiple of \(D(X_0)\), using smooth extensions with bounded derivatives. Moreover
\[
 \|\widehat V\|_\infty\le b,\qquad
 D(X_0)+D(\widehat V)\leq C_j(b)(1+\sqrt{\mathcal E}+D(l)).
\]
These follow from (19)--(20), the area formula for \(X_0\), and \(\|\alpha\|_\infty\le1,\ D(\alpha)\le1\). In particular \(C_j(b)\) can be chosen in terms of \(n,b,A_a\) and the area normalizations in (16)--(19). The Fourier estimate \(|\langle h\,\partial_\theta k\rangle|\leq D(h)D(k)\) now bounds each integral as asserted. The \(w\)-area is constant in this variation.

For the logarithmic term put \(q(z)=\log\delta\circ f_z\) on the boundary and use the pairing \(B_D(h,k)=\sum_{\ell\in\mathbb Z}|\ell|h_\ell\overline{k_\ell}\). Since \(q\) is real valued, \(\partial_{\bar z}q=\overline{\partial_z q}\) and \(D(\partial_{\bar z}q)=D(\partial_z q)\). Differentiating gives
\[
 \partial_z\partial_{\bar z}D(q(z))^2\big|_{z=0}
  =2D(\partial_z q(0))^2+2\operatorname{Re}B_D(\partial_z\partial_{\bar z}q(0),q(0)).
\]
Use \(m\,\partial\log\delta\) for the first derivative and \(m^2 L_Y(\log\delta)\) for the mixed derivative. Express these tensors in immersion coordinates as in (20) before evaluating them on \(\widehat V/m\). The weighted coefficients extend smoothly across the two cutoff zero sets. The normalized vector is \(\alpha(H_f/m)U_f l\) on the circle, so (20) gives the same bounds as for \(\widehat V\), up to a constant depending on the fixed power \(a\). The product inequality and \(D(q(0))\leq\sqrt{\mathcal E}\) complete the estimate. In particular the coefficients \(c_i\) and their interior bounds have disappeared from the mixed derivative estimate.

(24) \textit{Taking the second variation.} Denote the full cost along the variation by \(\mathscr A_\nu(z)\). At fixed \(j,\epsilon,P_0,b\) the Taylor remainder is uniform on the sequence, with constants now allowed to depend on the interior compact set, the energy bound and \(\sup_\nu D(l_\nu)\). For the unpenalized terms this follows directly from the uniform radius and the bounds on the derivatives of the local flows, the boundary coefficients on \(K_j\times[0,T]\) and the test on its cylinder. Indeed, on the circle write \(\delta_i(f_z)=\delta_i(f)+m R_i^{\mathrm{cut}}(z)\). The functions \(R_i^{\mathrm{cut}}\) and their parameter derivatives through order three have bounded supremum and \(D\) by the smooth flow formulas, (20) and the boundary bounds for \(c/m\). This follows also by integrating the first parameter derivative along the segment from \(0\) to \(z\), factoring out \(m\). Writing \(\delta_i=\delta_i(f)\) on the circle, we have
\[
 \log\frac{\delta_i(f_z)}{\delta_i}
  =\log\bigl(1+(m/\delta_i)R_i^{\mathrm{cut}}(z)\bigr),\qquad
 k_i(f_z)-k_i(f)=-\frac{(m/\delta_i^2)R_i^{\mathrm{cut}}(z)}{1+(m/\delta_i)R_i^{\mathrm{cut}}(z)} .
\]
Both \(m/\delta_i\) and \(m/\delta_i^2\) are smooth bounded functions of the cutoffs, and the ratios in (22) are bounded away from zero. Hence the derivatives of these differences through order three have uniform supremum and seminorm bounds. For the logarithmic energy use also \(D(q(0))\leq\sqrt{\mathcal E}\). The area integrals are holomorphic-parameter variations of maps into a fixed compact set. Their Taylor remainders are controlled by applying the boundary formula of (23) before differentiating and using the same product and Fourier estimates. Thus, for small \(r>0\),
\[
 \mu_{j,\epsilon}\leq\frac1{2\pi}\int_0^{2\pi}\mathscr A_\nu(re^{\sq\theta})\,d\theta
 =\mathscr A_\nu(0)+r^2\partial_z\partial_{\bar z}\mathscr A_\nu(0)+O(r^3).
\]
First take \(\nu\to\infty\) at fixed \(r\), using \(\mathscr A_\nu(0)\to\mu_{j,\epsilon}\), then let \(r\downarrow0\). This gives a nonnegative lower limit of the mixed derivative. In the two non-energy terms the loss from \(\alpha\) is bounded by a constant times \(1-\langle|\alpha|^2\rangle+1-|\alpha(0)|^2\), using the bounds for \(T_{\partial},\mathsf L_{\mathrm c},l\) and \(H_f(0)\leq1\). Let \(P_0\to\infty\) at fixed \(j,\epsilon\) and use (22)--(23) to obtain \eqref{eq:cotangent-deformation}.

\textbf{Step 5.} The positive boundary matrix.\par\nopagebreak[3]

(25) We extract a positive matrix from the boundary Hessian. Let \(S_{\partial}=(T_{\partial})_-=(-T_{\partial})_+\), obtained by replacing each eigenvalue \(\tau\) of \(T_{\partial}\) by \(\max\{-\tau,0\}\). The negative part of a Hermitian matrix is the orthogonal projection of its negative onto the positive semidefinite cone for the Frobenius inner product. This operation is nonexpansive. For an integer \(p\geq1\), let the \(p\)-th Fej\'er mean of \(S_{\partial}\) be \(S_{\partial,p}\). The Fourier coefficients give
\[
 D(S_{\partial})^2\leq M_{\mathrm{F},j}(1+\mathcal E),\qquad
 \|S_{\partial,p}-S_{\partial}\|_2^2\leq M_{\mathrm{F},j}(1+\mathcal E)/p .
\]
One may take \(M_{\mathrm{F},j}=M_{\partial,j}\). Indeed, by (20) the projection does not increase \(D\), and the squared error multiplier of the Fej\'er mean at frequency \(\ell\) is \(\min\{1,|\ell|/(p+1)\}^2\leq|\ell|/p\).

(26) The columns \(l_i(\zeta)=\zeta^{p+1}S_{\partial,p}(\zeta)e_i\) on the circle are traces of holomorphic polynomials vanishing at the center. Their suprema are bounded in terms of \(M_{\partial,j}\) since the Fej\'er kernel is nonnegative of mass one. Their frequencies are between \(1\) and \(2p+1\), so \(D(l_i)^2\leq(2p+1)\|l_i\|_2^2\). For each fixed \(j\) and \(\epsilon>0\), choose
\[
 E_{j,\epsilon}=2+(\mu_{j,\epsilon}-\mu_{j,0})/\epsilon,\qquad
 p=\left\lceil(E_{j,\epsilon}/\epsilon)^{1/2}\right\rceil .
\]
By \eqref{eq:cotangent-penalty}, \(1+\mathcal E_\nu\leq E_{j,\epsilon}\) on a tail and \(\epsilon E_{j,\epsilon}\to0\). Hence \(E_{j,\epsilon}/p\to0\) and \(\epsilon p\to0\). Applying \eqref{eq:cotangent-deformation} and summing over \(i\) bounds the upper limit in \(\nu\) of
\(-\langle\operatorname{tr}(T_{\partial} S_{\partial,p}^2)\rangle\) by \(C_{{\rm pol},j}\epsilon(E_{j,\epsilon}+p+1)\). Replacing \(S_{\partial,p}\) by \(S_{\partial}\) costs at most \(C_{{\rm pol},j}'(E_{j,\epsilon}/p)^{1/2}\) by (25) and the uniform suprema. Both constants may be chosen in terms of \(n,M_{\partial,j},M_{\mathrm{F},j}\) and the deformation constant \(M_j(b)\) with \(b=1+M_{\partial,j}\), independently of \(\nu,\epsilon,p\). Since \(\operatorname{tr}(T_{\partial} S_{\partial}^2)=-\operatorname{tr}(S_{\partial}^3)\), we obtain
\[
 \lim_{\epsilon\downarrow0}\limsup_{\nu\to\infty}
 \langle\operatorname{tr}(S_{\partial}^3)\rangle=0.
\]
H\"older's inequality for the eigenvalues and the normalized circle measure gives \(\|S_{\partial}\|_{L^1}\to0\) in the same order.

(27) For fixed \(0<\lambda\leq1\), apply \(x\mapsto\lambda+(x+\sqrt{x^2+\lambda^2})/2\) to \(T_{\partial}\) to obtain \(L_\lambda\geq\lambda I\), \(L_\lambda\geq T_{\partial}\), with \(\|L_\lambda-(T_{\partial})_+\|_{\mathrm{op}}\leq 3\lambda/2\). Factor \(L_\lambda=M_{\mathrm{fac}}^*M_{\mathrm{fac}}\) by the smooth boundary factorization of \cite[Lemma~4.6]{OpenAI26}. The factor and its inverse are holomorphic in the disc and smooth on the closure. The maximum principle gives \(\|M_{\mathrm{fac}}^{-1}\|_{\infty,\mathrm{op}}\leq\lambda^{-1/2}\), and (28) below yields \(D(M_{\mathrm{fac}}^{-1})^2\leq M_{\mathrm{inv},j,\lambda}(1+\mathcal E)\). In this estimate only the boundary spectral bounds and \(D(L_\lambda)\) enter. The scalar function defining \(L_\lambda\) has derivative in \([0,1]\). Its divided differences bound the differential of the matrix functional calculus in the Frobenius norm, so \(D(L_\lambda)\leq D(T_{\partial})\) by (20).

(28) Write \(L_{\lambda,\theta}(\zeta)=L_\lambda(e^{\sq\theta}\zeta)\) and \(M_{\mathrm{fac},\theta}(\zeta)=M_{\mathrm{fac}}(e^{\sq\theta}\zeta)\). The holomorphic matrix \(M_{\mathrm{fac},\theta}M_{\mathrm{fac}}^{-1}\) has center value \(I\). By the mean value property its mean squared Frobenius distance from \(I\) on the circle is \(\langle\operatorname{tr}(L_{\lambda,\theta}L_\lambda^{-1}-I)\rangle\). Adding the expression for \(-\theta\) and shifting the boundary variable gives
\[
 \big\langle\operatorname{tr}\big((L_{\lambda,\theta}-L_\lambda)
 (L_\lambda^{-1}-L_{\lambda,\theta}^{-1})\big)\big\rangle
 \leq\lambda^{-2}\big\langle\|L_{\lambda,\theta}-L_\lambda\|_F^2\big\rangle .
\]
Indeed \(L_\lambda^{-1}-L_{\lambda,\theta}^{-1}=L_\lambda^{-1}(L_{\lambda,\theta}-L_\lambda)L_{\lambda,\theta}^{-1}\) and both inverse operator norms are at most \(\lambda^{-1}\). Since
\[
 M_{\mathrm{fac},\theta}^{-1}-M_{\mathrm{fac}}^{-1}
 =M_{\mathrm{fac},\theta}^{-1}(I-M_{\mathrm{fac},\theta}M_{\mathrm{fac}}^{-1}),
\]
the bound \(\|M_{\mathrm{fac},\theta}^{-1}\|_{\infty,\mathrm{op}}\leq\lambda^{-1/2}\) and integration against \(d\theta/(2\pi|e^{\sq\theta}-1|^2)\) give \(D(M_{\mathrm{fac}}^{-1})^2\leq\lambda^{-3}D(L_\lambda)^2\) by (20). Thus one can take \(M_{\mathrm{inv},j,\lambda}=\lambda^{-3}M_{\partial,j}\).

(29) For fixed \(j,\epsilon,\lambda\), the columns \(l=M_{\mathrm{fac}}^{-1}e\), \(|e|=1\), are holomorphic and smooth on the closed disc in the sense of (21). Their uniform supremum and seminorm bounds follow from (27)--(28) and (18). Since \(l^*T_{\partial} l\leq l^*L_\lambda l=1\) on the circle, put \(M_0=M_{\mathrm{fac}}(0)\) and apply \eqref{eq:cotangent-deformation} with \(e\) a maximizing unit vector for the Hermitian matrix
\[
 H_f(0)^2(M_0^{-1})^*\mathsf L_{\mathrm c}M_0^{-1}.
\]
Denote its largest eigenvalue by \(\Lambda_{\mathrm c}\) and put \(\eta_{\mathrm c}=\max\{\Lambda_{\mathrm c}-1,0\}\). Multiplying the upper bound by \(M_0^*\) on the left and \(M_0\) on the right gives
\begin{align}
 H_f(0)^2 \mathsf L_{\mathrm c}\leq (1+\eta_{\mathrm c})M_0^*M_0.
 \label{eq:cotangent-center-matrix}
\end{align}
Here \(\eta_{\mathrm c}\) tends to zero in the successive upper limits \(\nu\to\infty\) and \(\epsilon\downarrow0\) for fixed \(j,B_j,\lambda\). Indeed the maximizing vector may vary with the disc by (21). The energy error there is at most
\[
 M_j(\lambda^{-1/2})\bigl(1+M_{\mathrm{inv},j,\lambda}\bigr)
 \epsilon(1+\mathcal E)
\]
by (27)--(28), and the claim follows from \eqref{eq:cotangent-penalty}.

\textbf{Step 6.} The time variation and the lower test inequality.\par\nopagebreak[3]

(30) We control \(\mathscr P(\mathsf L_{\partial})\) by a variation of the center time. Choose smooth cutoffs \(0\leq\chi_i\leq1\) using fixed profiles of \(u/A_j\) and \(N(y,0)/B_j^2\), respectively. Take \(\chi_1=1\) on \(\{u\geq 2A_j/3\}\) with support in \(\{u>A_j/3\}\). Fix \(0<c_2<1/2\) and take \(\chi_2=1\) on \(\{N(y,0)\geq B_j^2/2\}\) with support in \(\{N(y,0)>c_2 B_j^2\}\). Thus \(\chi_i=1\) on the supports of the first and second derivatives of \(\delta_i\). Equation~\eqref{eq:cotangent-symplectic-evolution} gives the identity for \(\mathscr P(\mathsf L_{\partial})\) with the fiber term \((1+s)k_2\) removed. We claim that with \(b_3=6\) there is a constant \(C_{\mathrm{fib},j}\geq1\), independent of \(B_j\geq1\), such that
\begin{align*}
 |\mathscr P(\mathsf L_{\partial})-\partial_tN-\Delta_t(d_{0,j}+(1+s)k_1)|
 &\leq C_{\mathrm{fib},j}(1+B_j)^{b_3}\delta^{-b_3}\mathbf 1_{\{\chi_2=1\}},\\
 |\Delta_t k_1|&\leq M_{\mathrm{base}}e^\rho\delta_1^{-3}\mathbf 1_{\{\chi_1=1\}} .
\end{align*}
For the first bound \(\mathscr P\) is a polynomial of degree two in the Levi entries. Cover \(\{u\leq A_j\}\) by finitely many base charts with compact closure in larger charts. In the induced cotangent coordinates, \(N(y,0)\leq B_j^2\) implies \(|\xi|\leq C_{\xi,j} B_j\), with \(C_{\xi,j}\) depending on \(g\) and the charts. Thus the derivatives through order two of \(N(y,0)/B_j^2\) are bounded independently of \(B_j\), and those of \(N(y,t)\) are bounded by a fixed multiple of \((1+B_j)^2\). Each Levi entry of \(k_i\) costs at most \(\delta_i^{-3}\) times a fixed constant. Hence both quadratic expressions are bounded by a fixed multiple of \((1+B_j)^4\delta^{-6}\), and their difference vanishes where \(k_2\) is locally constant. This gives \(C_{\mathrm{fib},j}\) depending on the charts, \(A_j,u,d_{0,j},g,h_t,T\) and the scalar profiles, independently of \(B_j\). In the second bound the gradient and Levi bounds for \(u\) give a uniform \(g\)-bound for \(\delta_1^3\sq\partial\bpartial k_1\). Every inverse relative metric eigenvalue is at most \(e^\rho\) by \(0<\omega_t\leq\omega_g\), so \(M_{\mathrm{base}}\) depends only on the fixed cutoff and \(C_u,n\).

(31) Since \(a\geq4\) and \(b_3=6\), we have \(4a\geq b_3+3\). Fix \(b_4=10\). In (15) we may now take \(B_j^2=j^2+j\log C_{\mathrm{fib},j}\), since the constant in (30) was chosen independently of \(B_j\). Thus \(B_j\geq j\) and \((\log C_{\mathrm{fib},j}+\log(j+2))/B_j^2\to0\). Define the positive boundary functions
\begin{align*}
 \gamma_0&=m^4\exp[-\chi_1(\rho+b_4\log(j+2))]\\
 &\quad{}\cdot\exp[-\chi_2(\log C_{\mathrm{fib},j}+b_4\log(j+2)+b_4\log(1+B_j))],\\
 \gamma&=\gamma_0/\langle\gamma_0\rangle .
\end{align*}
Along the successive limits of Step~3, \(\langle-\log\gamma_0\rangle\to0\). Indeed, \(-\log\delta_i\leq k_i\), and \(d_{0,j}\geq\rho+j\) on the support of \(\chi_1\), so the first two losses are controlled by \(\langle d\rangle\). Also \(\langle\chi_2\rangle\leq \langle N(f,t)\rangle/(c_2 B_j^2)\) by \(N(f,t)\geq N(f,0)\). The last loss tends to zero by the choice of \(B_j\), the bound in (18) and \(\log(1+B_j)/B_j^2\to0\). Jensen's inequality gives \(\langle\gamma_0\rangle\to1\) and \(\langle\log\gamma\rangle\to0\). On the support of each Levi error, the corresponding cutoff equals one. The factors in \(\gamma_0\) cancel explicitly the inverse powers of the cutoffs, \(e^\rho\), and the factors \(C_{\mathrm{fib},j}(1+B_j)^{b_3}\). More precisely, the absolute error from the two cutoff terms in the weighted average is bounded by
\[
 E^{\mathrm{cut}}_{j,\epsilon,\nu}:=\frac{T\bigl(1+(1+T)M_{\mathrm{base}}\bigr)}
      {s_{\min}\langle\gamma_0\rangle}(j+2)^{-b_4},
\]
where \(s_{\min}>0\) is the minimum center time on the cylinder. Since \(\langle\gamma_0\rangle\to1\) in the order of (18),
\[
 \lim_{j\to\infty}\limsup_{\epsilon\downarrow0}\limsup_{\nu\to\infty}
 E^{\mathrm{cut}}_{j,\epsilon,\nu}=0 .
\]
Using \(\mathscr Ld_{0,j}\geq0\) and \(k_i\geq0\) gives
\begin{align}
 \left\langle (t/s)\gamma(\partial_tN+\partial_t d_{0,j})+k_1+k_2\right\rangle
 \geq \left\langle (t/s)\gamma \mathscr P(\mathsf L_{\partial})\right\rangle-E^{\mathrm{cut}}_{j,\epsilon,\nu}.
 \label{eq:cotangent-clock-comparison}
\end{align}

(32) At fixed \(j,B_j\), keep \(\epsilon\leq1\) and restrict to a tail of the minimizing sequence on which the functional is bounded above by \(\mu_{j,1}+1\). The nonnegative terms and the upper bound for the test on its cylinder bound \(\langle k_1+k_2\rangle\). Since \(-\log\delta_i\leq k_i\) and \(\rho\) is bounded on \(\pi(K_j)\times[0,T]\), the definition of \(\gamma_0\) yields \(\langle-\log\gamma_0\rangle\leq C_{\gamma,j}\) independently of \(\nu,\epsilon\). Jensen gives \(\langle\gamma_0\rangle\geq e^{-C_{\gamma,j}}\). The smooth coefficient and boundary product bounds give \(D(\gamma)^2\leq M_{\gamma,j}(1+\mathcal E)\) with \(M_{\gamma,j}\) depending on \(K_j,T\), the coefficients defining \(\gamma_0\), and the lower bound for \(\langle\gamma_0\rangle\).

(33) For each disc fix \(\gamma\) at the original center time \(s\). Let \(\Gamma\) be holomorphic on \(\Delta\), smooth up to the circle, with boundary real part \(\gamma-1\) and \(\Gamma(0)=0\). This is possible since \(\gamma\) is smooth and \(\langle\gamma-1\rangle=0\). Its positive Fourier coefficients are twice those of \(\gamma\), so \(D(\Gamma)^2=2D(\gamma)^2\). Replace \(s\) by \(s'<s\) and \(w\) by \(w+\tfrac12\log(s'/s)\Gamma\). The new physical time on the boundary is \(t(s'/s)^\gamma\). Inside the disc the exponent is \(1+\operatorname{Re}\Gamma\), the positive harmonic extension of \(\gamma\). Thus the new time is positive and at most the old one throughout the closed disc. Use the same spatial disc and take \(s'=s-h\) with one \(h>0\) small enough for the centers to stay in the cylinder. Write \(\mathscr T_\nu(s')\) for the full penalized cost, including the test term, along this family, and \(e_\nu=\mathscr T_\nu(s)-\mu_{j,\epsilon}\). The infimum gives
\[
 \frac{\mathscr T_\nu(s-h)-\mathscr T_\nu(s)}{-h}\leq \frac{e_\nu}{h}.
\]
For fixed \(j,\epsilon\), Taylor expansion from the left therefore gives
\[
 \mathscr T_\nu'(s)\leq e_\nu/h+C_{\mathrm{time},j,\epsilon}h .
\]
Here \(C_{\mathrm{time},j,\epsilon}\) may depend on \(T\), the center cylinder, the first two time derivative bounds for the test function and boundary coefficients, \(C_{\gamma,j},M_{\gamma,j}\), and the energy bound in (18) at fixed \(j,\epsilon\). It is independent of \(\nu\) on the tail and of all sufficiently small \(h>0\). Indeed, the center times stay in a compact subinterval of \((0,T)\) and \(\|\gamma\|_\infty\leq e^{C_{\gamma,j}}\) by (32). The first two derivatives of \(t(s'/s)^\gamma\) in \(s'\) are therefore uniformly bounded near \(s\), even when \(t\) approaches zero. The smooth boundary coefficients have bounded derivatives on \(K_j\times[0,T]\), and \((1+s')(k_1+k_2)\) has zero second derivative. Only the \(w\)-area varies in the energy. It equals
\[
 2\pi D\!\left(w+\tfrac12\log(s'/s)\Gamma\right)^2 .
\]
Its second derivative is uniformly bounded at fixed \(j,\epsilon\) by (18), (32) and \(D(\Gamma)^2=2D(\gamma)^2\). Its first derivative at \(s\) is bounded in absolute value by \(2\pi D(w)D(\Gamma)/s\leq M_{\gamma,j}'(1+\mathcal E)\), where \(M_{\gamma,j}'\) depends only on \(M_{\gamma,j}\), the area normalization and the positive lower bound for \(s\) on the center cylinder, independently of \(\epsilon,\nu\).

Since \(e_\nu\to0\), first letting \(\nu\to\infty\) at fixed \(h\) and then \(h\downarrow0\) gives \(\limsup_{\nu\to\infty}\mathscr T_\nu'(s_\nu)\leq0\). At \(s'=s\) the derivative of \(t(s'/s)^\gamma\) is \((t/s)\gamma\), whereas the explicit derivative of \((1+s')(k_1+k_2)\) is \(k_1+k_2\). This gives the left-hand side of \eqref{eq:cotangent-clock-comparison} for the boundary term. The test contributes \(-\partial_s\varphi(f(0),s)\). For fixed \(j\) the contribution of the energy derivative vanishes as \(\epsilon\downarrow0\) after the sequence limit by \eqref{eq:cotangent-penalty}. By \eqref{eq:cotangent-clock-comparison} and (18) it follows that
\[
 \limsup_{j\to\infty}\limsup_{\epsilon\downarrow0}\limsup_{\nu\to\infty}
 \left\langle(t/s)\gamma\mathscr P(\mathsf L_{\partial})\right\rangle
 \leq\partial_s\varphi(y_*,s_*).
\]

(34) By the change of frame in (19) and homogeneity, \(\mathscr P(\mathsf L_{\partial})=m^{-4}\mathscr P(T_{\partial},\mathcal J_f)\). For fixed \(j\), \(\gamma m^{-4}\) and \(\mathcal J_f\) are uniformly bounded and \(\mathscr P(\cdot,\mathcal J_f)\) has a uniform Lipschitz bound on the bounded matrices in question. Thus replacing \(T_{\partial}\) by \(L_\lambda\) in the weighted average makes an error bounded by \(C_{\mathrm{rep},j}(\|S_{\partial}\|_{L^1}+\lambda)\) with \(C_{\mathrm{rep},j}\) independent of \(\nu,\epsilon\) and of \(\lambda\in(0,1]\). Indeed, \(\gamma m^{-4}\leq e^{C_{\gamma,j}}\) by (31)--(32), so this constant depends only on \(n,M_{\partial,j}\), the boundary bound for \(\mathcal J_f\), \(e^{C_{\gamma,j}}\), \(T\) and the positive lower bound for \(s\). The spectral upper bound of \(L_\lambda\) on this range follows from \(\|T_{\partial}\|_\infty\leq M_{\partial,j}\). The holomorphic vector \((\bigwedge^2 M_{\mathrm{fac}})\mathcal J_f\) is nonzero everywhere and its squared norm on the circle is \(\mathscr P(L_\lambda,\mathcal J_f)\). Its logarithmic squared norm satisfies the submean inequality, and \(\langle\log(t/s)\rangle=0\). Jensen's inequality gives
\[
 \left\langle (t/s)\gamma m^{-4}\mathscr P(L_\lambda,\mathcal J_f)\right\rangle
 \geq e^{\langle\log\gamma\rangle}H_f(0)^{-4}\mathscr P(M_0^*M_0,\mathcal J_f(0)).
\]

(35) Return to the fixed cotangent chart. With \(S\) as in (19) and \(M_0=M_{\mathrm{fac}}(0)\) as in (29), we have \(\mathsf L_{\mathrm c}=S^*L_Y(\varphi)(f(0),s)S\). Thus \eqref{eq:cotangent-center-matrix} gives the positive definite matrix
\[
 \mathcal B=(1+\eta_{\mathrm c})H_f(0)^{-2}(M_0S^{-1})^*(M_0S^{-1})
 \geq L_Y(\varphi)(f(0),s).
\]
In the column notation of (11), \(\mathcal J_f(0)=(\bigwedge^2 S^{-1})\mathcal J\). Hence, by homogeneity of degree two and (34),
\begin{align*}
 \mathscr P(\mathcal B)
 &= (1+\eta_{\mathrm c})^2H_f(0)^{-4}\mathscr P(M_0^*M_0,\mathcal J_f(0))\\
 &\leq (1+\eta_{\mathrm c})^2 e^{-\langle\log\gamma\rangle}
 \left[\left\langle(t/s)\gamma\mathscr P(\mathsf L_\partial)\right\rangle
       +C_{\mathrm{rep},j}(\|S_{\partial}\|_{L^1}+\lambda)\right].
\end{align*}
At fixed \(j,\lambda\), (29) and (33) apply to the same sequence. In the successive upper limits \(\nu\to\infty\), \(\epsilon\downarrow0\), the error \(\eta_{\mathrm c}\) vanishes and (26) leaves at most \(C_{\mathrm{rep},j}\lambda\) of the replacement error. Choose \(\lambda\) so small that this is at most \(1/j\) before increasing \(j\). Since \(e^{-\langle\log\gamma\rangle}\) tends to one by (31), a diagonal choice in (18) and (33) gives
\[
 (f(0),s)\longrightarrow(y_*,s_*),\qquad
 \limsup\mathscr P(\mathcal B)\leq\partial_s\varphi(y_*,s_*).
\]

(36) In the same chart write
\[
 \mathcal B=\begin{pmatrix}A_0&B_0\\B_0^*&D_0\end{pmatrix},
 \qquad S_0=A_0-B_0D_0^{-1}B_0^*,\qquad T_0=D_0^{-1}B_0^* .
\]
For the vertical block \(C_0\) of the test at the varying center, \(C_0\to C>0\) by (13) and (35). Hence \(D_0\ge C_0\ge cI\) on a tail with \(c=\tfrac12\lambda_{\min}(C)>0\). For a base variation \(V\) and a fiber variation \(W\), completing the square gives
\[
 \mathcal B[(V,W)]=V^*S_0 V+(W+T_0V)^*D_0(W+T_0V).
\]
Minimization over \(W\) for each \(V\) in \(\mathcal B\geq L_Y(\varphi)\) yields \(S_0\geq\operatorname{Schur}(L_Y(\varphi))\) at that center. Under the shear \((V,W)\mapsto(V,W+T_0V)\) the canonical bivector acquires the purely vertical term \(\sum_i(T_0 e_i)\wedge e_i^{\rm vert}\), with \(T_0 e_i\) viewed as vertical. It is orthogonal to the mixed term for the exterior square of \(\operatorname{diag}(S_0,D_0)\). Therefore
\[
 \mathscr P(\mathcal B)\geq\operatorname{tr}(D_0^{\mathsf T}S_0)
 \geq\operatorname{tr}(C_0^{\mathsf T}S_0)\geq c\operatorname{tr}S_0 .
\]
By (35), the positive semidefinite Schur complements \(S_0\) have bounded trace. Pass to a subsequence with \(S_0\to K\). Continuity of the test blocks and of the Schur complement for \(C>0\) gives \(K\geq A-BC^{-1}B^*\). By (35) and the trace inequality above, \(\operatorname{tr}(C^{\mathsf T}K)\leq\partial_s\varphi(y_*,s_*)\), proving \eqref{eq:cotangent-lower-test}.

\textbf{Step 7.} A viscosity inequality for the determinant.\par\nopagebreak[4]

(37) Write \(t\in(0,T)\) for the center time denoted by \(s\) above. At each \((x,t)\) we use the optimization in \cite[Lemma~6.1]{OpenAI26}. We maximize \(\det B\) over positive semidefinite Hermitian matrices satisfying \(\xi^*B\xi\leq v(x,\xi,t)\) for every \(\xi\). By \eqref{eq:cotangent-envelope-bounds} the feasible set is compact and convex, contains \(b_0\), and lies below \(b_t\). The maximizer \(B(x,t)\) is positive definite and unique by strict concavity of \(\log\det\). Write \(\mathcal D(x,t)=\log\det B(x,t)\) in a cotangent chart. For \(0<\varepsilon<1\), the matrix \((1-\varepsilon)B(x,t)\) satisfies the constraint strictly on the unit sphere. By lower semicontinuity of \(v\), compactness of the sphere and homogeneity in \eqref{eq:cotangent-envelope-bounds}, this matrix is feasible at every nearby point. Letting \(\varepsilon\downarrow0\) proves lower semicontinuity of \(\mathcal D\). Under any change of cotangent coordinates the feasible matrices and \(b_t\) transform by the same congruence. Their determinants acquire the same positive factor, so the optimizer defines a Hermitian form and \(f_{\mathrm{det}}=\log\det b_t-\mathcal D\) is coordinate independent and upper semicontinuous. Since \(b_0\) is feasible and \(B\leq b_t\),
\[
 0\leq f_{\mathrm{det}}\leq\log\det b_t-\log\det b_0=\rho .
\]

(38) We show that each smooth lower test \(\lambda_{\mathrm{test}}\) for \(\mathcal D\) at \((x_0,t_0)\) satisfies
\begin{align}
 \partial_t\lambda_{\mathrm{test}}(x_0,t_0)\geq e^{-f_{\mathrm{det}}(x_0,t_0)}\Delta_{t_0}\lambda_{\mathrm{test}}(x_0,t_0).
 \label{eq:cotangent-det-comparison}
\end{align}

(39) Normalize \(B(x_0,t_0)=I\) by a linear holomorphic change of base coordinates and the induced dual change. This changes \(\mathcal D\) by an additive constant, which we also add to \(\lambda_{\mathrm{test}}\). Its time derivative and spatial Levi form transform as required in \eqref{eq:cotangent-det-comparison}. Let \(E\) be the compact set of unit vectors on which \(v(x_0,\xi,t_0)=1\). This set is nonempty, since otherwise lower semicontinuity and compactness would allow a uniform enlargement of \(I\). A Hermitian \(H\) strictly negative on \(E\) gives a feasible perturbation \(I+\varepsilon H\) for small positive \(\varepsilon\), by strict slack off any neighborhood of \(E\). Optimality gives \(\operatorname{tr}H\leq0\). The cone generated by \(\{\xi\xi^*:\xi\in E\}\) is closed since the generators all have trace one and their convex hull is compact. If \(I\) lay outside this cone, separation would give \(\operatorname{tr}H>0\) with \(\xi^*H\xi\leq0\) on \(E\). Subtracting a small positive multiple of \(I\) from \(H\) would contradict optimality. Thus there is a finite list of contact columns satisfying
\[
 \sum_i\alpha_i\widehat\xi^{(i)}(\widehat\xi^{(i)})^*=I,\qquad \alpha_i>0,\quad \widehat\xi^{(i)}\in E,\quad
 \sum_i\alpha_i=n .
\]
Fix \(0<\delta_*<1\). Replace each contact vector by a finite number of copies and divide its weight equally among them so that \(\max_i\alpha_i\leq\delta_*\). Both identities are preserved. Keep the resulting contact columns \(\widehat\xi^{(i)}\), their weights and the list length \(m_{\mathrm c}\) fixed throughout (40)--(45).

(40) Let \(\xi^{(i)}\in\C^n\) vary independently over the same base point and time \((x,t)\). Set
\[
 M_{\mathrm{col}}=\big(\sqrt{\alpha_1}\xi^{(1)},\ldots,
       \sqrt{\alpha_{m_{\mathrm c}}}\xi^{(m_{\mathrm c})}\big),
 \qquad A=M_{\mathrm{col}}M_{\mathrm{col}}^* .
\]
Feasibility and \(a\geq1+\log a\) applied to the eigenvalues of \(B^{1/2}AB^{1/2}\) give
\[
 \sum_i\alpha_i v(x,\xi^{(i)},t)\geq\operatorname{tr}(BA)
 \geq n+\mathcal D(x,t)+\log\det A
\]
whenever \(M_{\mathrm{col}}\) has full row rank. Equality in the second inequality holds precisely when \(B^{1/2}AB^{1/2}=I\). For the Levi form of \(\log\det A\), differentiation along \(M_{\mathrm{col}}+\zeta Z\) gives
\[
 \mathcal L_{\log\det A}(Z)=\operatorname{tr}(A^{-1}Z(I-M_{\mathrm{col}}^*A^{-1}M_{\mathrm{col}})Z^*)\geq0 .
\]
Here \(M_{\mathrm{col}}^*A^{-1}M_{\mathrm{col}}\) is the orthogonal projection onto \(\operatorname{im} M_{\mathrm{col}}^*\). Varying only \(\xi^{(i)}\) in direction \(V\) amounts to taking \(Z=\sqrt{\alpha_i}V e_i^{\mathsf T}\). The corresponding vertical Levi matrix is
\(\alpha_i(1-\alpha_i(\xi^{(i)})^*A^{-1}\xi^{(i)})A^{-1}\). The holomorphic row-space map is
\[
 \Pi(M_{\mathrm{col}})=\operatorname{im} M_{\mathrm{col}}^{\mathsf T}
       \in\operatorname{Gr}(n,\C^{m_{\mathrm c}}).
\]
This plane is the complex conjugate of the range of the projection above. The columns of \(M_{\mathrm{col}}^{\mathsf T}\) form a holomorphic frame with Gram matrix \(A^{\mathsf T}\). Since \(\det A^{\mathsf T}=\det A\), the formula in (17) gives \(\sq\partial\bpartial\log\det A=\Pi^*\omega_{\mathrm{Gr}}\).

(41) Let \(M_{\mathrm{col},0}\) be the matrix in (40) at \(\xi^{(i)}=\widehat\xi^{(i)}\) and choose a smooth nonnegative function \(\eta\) on the Grassmannian which vanishes only at \(\Pi(M_{\mathrm{col},0})\) and whose Levi form is bounded above by the Pl\"ucker form. The squared Frobenius distance between the orthogonal projections onto the variable and fixed planes is smooth. Compactness and positivity of the Pl\"ucker form allow us to scale this function by a small positive constant. Make \(\lambda_{\mathrm{test}}\) a strict lower test by subtracting a fourth power of coordinate distance. For \(0<\theta<1\), the smooth function
\[
 g_\theta=n+\lambda_{\mathrm{test}}+\log\det A-\theta\eta(\Pi(M_{\mathrm{col}}))
\]
is a lower support for the sum. Its contact set is a closed subset of the compact orbit \(U(n)M_{\mathrm{col},0}\) in the fibers over \((x_0,t_0)\). Indeed, equality forces that base point, the original row space, and \(A=I\) by (40). The rows of \(M_{\mathrm{col}}\) and \(M_{\mathrm{col},0}\) are then orthonormal bases of the same subspace, so the two matrices differ by left multiplication by a unitary matrix. Choose a relatively compact open neighborhood \(O\) of the contact set with closure in the full rank region and with base projection inside the neighborhood of strict testing. By lower semicontinuity the gap on \(\partial O\) has a positive minimum.

(42) Use local real coordinates \(q=(x,\xi,t)\) for \(v\) and its infimal convolution \(v^\kappa(q)=\inf_z(v(z)+|q-z|^2/(2\kappa))\), where \(z\) ranges over a compact coordinate region containing all projections of \(\overline O\) to the individual triples in its interior. Subtracting \(|q|^2/(2\kappa)\) leaves an infimum of affine functions of \(q\), so \(v^\kappa\) is semiconcave. If \(z\) is a minimizing source point, then \(|z-q|\leq\sqrt{2\kappa(\sup v-\inf v)}\), by comparison with the competitor \(z=q\) on the fixed compact coordinate region. Thus \(\liminf v^\kappa(q_\kappa)\geq v(q)\) when \(q_\kappa\to q\). With \(\mathbf q=(x,t,\xi^{(1)},\ldots,\xi^{(m_{\mathrm c})})\) in real coordinates, minimize
\[
 F^\kappa(\mathbf q)-p\cdot\mathbf q,\qquad
 F^\kappa(\mathbf q)=\sum_i\alpha_i v^\kappa(x,\xi^{(i)},t)-g_\theta(\mathbf q)
\]
on \(\overline O\) for real slopes \(|p|\leq\kappa\). At the original contact list \(v^\kappa\leq v\) in every summand. This upper bound, the boundary gap and the lower limit property put all minimizers in the interior for sufficiently small \(\kappa\) and force their limit points into the contact set of (41).

(43) At each fixed small \(\kappa\), the minimum points over these slopes form a positive-measure set by the semiconcave contact lemma. Indeed, at a point with lower affine support the gradient exists and equals the supporting slope. On any ball contained in \(O\) we may take \(C_\kappa=n/\kappa+\sup_{\overline O}\|D^2g_\theta\|_{\mathrm{op}}\) as a semiconcavity constant for \(F^\kappa\). Here \(D^2\) is the real Hessian, the coordinate projections have norm one and \(\sum_i\alpha_i=n\). For two minimizers \(x',y'\) in this ball with supporting slopes \(p_{x'},p_{y'}\), compare the affine lower support at \(x'\) with the quadratic upper support at \(y'\) evaluated at \(y'+h\). Using also the quadratic upper support at \(x'\) evaluated at \(y'\) gives
\[
 (p_{x'}-p_{y'})\cdot h
 \leq \tfrac12 C_\kappa\bigl(|x'-y'|^2+|h|^2\bigr).
\]
Take \(h\) of length \(|x'-y'|\) in the direction of \(p_{x'}-p_{y'}\) when this difference is nonzero. For nearby contact points the boundary gap puts all evaluation points in the interior, giving \(|p_{x'}-p_{y'}|\leq C_\kappa|x'-y'|\). Thus the slope map is locally Lipschitz on this set of minimizers. Its image contains the ball \(\{|p|\leq\kappa\}\), so the set has positive measure. By Alexandrov's theorem, each \(v^\kappa\) has a second-order expansion outside a null set in the coordinates \((x,\xi^{(i)},t)\). The inverse image of each such null set under the corresponding linear coordinate projection has measure zero by Fubini. Thus there is a contact point at which all \(v^\kappa(x,\xi^{(i)},t)\) have second-order expansions.

(44) At this point let \(a_i^\kappa\) and \(W_i^\kappa\) denote the time derivative and spatial Levi matrix of \(v^\kappa(x,\xi^{(i)},t)\), respectively. The contact gives \(\sum_i\alpha_i a_i^\kappa=\partial_t\lambda_{\mathrm{test}}+p_t\), with \(p_t\) the time component of the slope. Take a common base variation \(Z_0\in\C^n\) and independent fiber variations \(V_i\in\C^n\). Let \(Z\) have columns \(\sqrt{\alpha_i}V_i\). At the minimum the second-order expansion of \(F^\kappa-p\cdot\mathbf q\) has nonnegative spatial Hessian. The affine perturbation contributes zero, so (40)--(41) give
\[
 \sum_i\alpha_i W_i^\kappa[(Z_0,V_i)]
 \geq Z_0^* L_x(\lambda_{\mathrm{test}})Z_0
       +(1-\theta)\mathcal L_{\log\det A}(Z).
\]
Here we evaluate each Hermitian form as in (36), and \(L_x\) is the base Levi matrix in the convention of (11). Write \(C_i^\kappa\) for the vertical block of \(W_i^\kappa\). With \(\theta\) and the contact list fixed, as \(\kappa\downarrow0\) we have
\[
 C_i^\kappa\geq[(1-\theta)(1-\max_j\alpha_j)-o(1)]I.
\]
Indeed, setting the horizontal variation and all other vertical variations equal to zero in the summed inequality gives
\[
 \alpha_i C_i^\kappa\geq(1-\theta)\alpha_i
       (1-\alpha_i(\xi^{(i)})^*A^{-1}\xi^{(i)})A^{-1}
\]
by (40). Every limit point lies in the orbit in (41), where \(A=I\) and each unweighted column has norm one. After division by \(\alpha_i\), the error thus tends to zero simultaneously for the fixed finite list as \(\kappa\downarrow0\). In particular all the vertical blocks are bounded below by \((1-\theta)(1-\delta_*)I/2\) for sufficiently small \(\kappa\).

(45) Let \(q_i=(x,\xi^{(i)},t)\) be the projected contact point of (43), \(z_i\) a minimizing source point for \(v^\kappa(q_i)\), and \(P_i(h)\) the second-order Taylor polynomial of \(v^\kappa(q_i+h)\) in the real coordinate increment \(h\), using the Euclidean norm of the real and imaginary parts of the complex coordinates and of the time coordinate. For \(\tau>0\) and sufficiently small \(h\),
\[
 P_i(h)-\tau|h|^2\leq v^\kappa(q_i+h)
 \leq v(z_i+h)+\frac{|q_i-z_i|^2}{2\kappa},
\]
with equality throughout at \(h=0\). The points \(z_i\) are interior by the displacement estimate in (42) and the choice of the larger coordinate region. Thus the polynomial on the left, translated to \(z_i\) and reduced by the constant on the right, is a lower test for \(v\). Its time derivative is \(a_i^\kappa\) and its spatial Levi matrix is \(W_i^\kappa-\tau I\) in the fixed complex coordinates.

By (44), for \(0<\tau<(1-\theta)(1-\delta_*)/4\) and sufficiently small \(\kappa\), the vertical block \(C_i^\kappa-\tau I\) is bounded below by \((1-\theta)(1-\delta_*)I/4\). Though the source points \(z_i\) may have different base points and times, translation in this fixed chart preserves the coordinate expression of the canonical bivector. Thus \eqref{eq:cotangent-lower-test} at each \(z_i\) gives a positive semidefinite matrix with trace at most \(4a_i^\kappa/((1-\theta)(1-\delta_*))\). At fixed \(\kappa\) let \(\tau\downarrow0\) along a convergent subsequence of these matrices. Continuity of the Schur complement gives
\[
 K_i^\kappa\geq0,\qquad K_i^\kappa\geq\operatorname{Schur}(W_i^\kappa),\qquad
 a_i^\kappa\geq\operatorname{tr}((C_i^\kappa)^{\mathsf T}K_i^\kappa).
\]
For a common horizontal vector \(Z_0\), choose each \(V_i\) independently to minimize \(W_i^\kappa\) on the corresponding pair. Its minimum is \(Z_0^*\operatorname{Schur}(W_i^\kappa)Z_0\). In the summed Levi inequality of (44) the contribution of \((1-\theta)\mathcal L_{\log\det A}(Z)\) is nonnegative by (40). Hence at the common base point and time of (43), \(\mathcal K_\kappa=\sum_i\alpha_i K_i^\kappa\geq\sum_i\alpha_i\operatorname{Schur}(W_i^\kappa)\geq L_x(\lambda_{\mathrm{test}})\). The time inequality gives
\[
 \partial_t\lambda_{\mathrm{test}}+p_t\geq[(1-\theta)(1-\max_i\alpha_i)-o(1)]\operatorname{tr}\mathcal K_\kappa .
\]

(46) Take \(\kappa\downarrow0\) with the slope radius tending to zero, then \(\theta\downarrow0\), and finally \(\delta_*\downarrow0\). By (45) the trace coefficient is at least \((1-\theta)(1-\delta_*)-o(1)\), and the time derivative of the test remains bounded near \((x_0,t_0)\). Thus at fixed \(\theta,\delta_*\) the traces stay bounded as \(\kappa\downarrow0\). After this limit the coefficient is at least \((1-\theta)(1-\delta_*)\), uniformly positive for \(\theta,\delta_*\leq1/2\). Semipositivity and the fixed matrix size \(n\) give a convergent subsequence at each stage, even when the list length changes. The limit gives a matrix \(K\geq0\), \(K\geq L_x(\lambda_{\mathrm{test}})(x_0,t_0)\), with \(\partial_t\lambda_{\mathrm{test}}\geq\operatorname{tr}K\). In the normalized coordinates \(b_{t_0}\geq I\), so each eigenvalue of \(b_{t_0}\) is at most \(\det b_{t_0}=e^{f_{\mathrm{det}}}\). Hence \(e^{-f_{\mathrm{det}}}b_{t_0}\leq I\). The trace convention of Section~\ref{section1} in the column notation is \(\Delta_{t_0}\lambda_{\mathrm{test}}=\operatorname{tr}(b_{t_0}^{\mathsf T}L_x(\lambda_{\mathrm{test}}))\). Consequently
\[
 \partial_t\lambda_{\mathrm{test}}\geq\operatorname{tr}K
 \geq e^{-f_{\mathrm{det}}}\operatorname{tr}(b_{t_0}^{\mathsf T}K)
 \geq e^{-f_{\mathrm{det}}}\Delta_{t_0}\lambda_{\mathrm{test}} .
\]
This proves \eqref{eq:cotangent-det-comparison}. The use of separate fiber variables with the same base follows the determinant argument of \cite[proof of Proposition~6.2]{OpenAI26}.

\textbf{Step 8.} Joint plurisubharmonicity and preservation of curvature.\par\nopagebreak[3]

(47) In a fixed cotangent chart put \(\ell=\log\det b_t\). By the flow and the definition of \(\Ric(\omega_t)\), \(\partial_t\ell=\Delta_t\ell=R_t\). If \(\phi\) is a smooth upper test for \(f_{\mathrm{det}}=\ell-\mathcal D\), then \(\ell-\phi\) is a lower test for \(\mathcal D\). At the contact point \eqref{eq:cotangent-det-comparison} gives
\[
 R_t-\partial_t\phi\geq e^{-f_{\mathrm{det}}}(R_t-\Delta_t\phi),
\]
which is \eqref{eq:cotangent-viscosity-scalar} with \(v_0=f_{\mathrm{det}}\). Since \(0\leq f_{\mathrm{det}}\leq\rho\), its extension by zero to the initial time is upper semicontinuous. Lemma~\ref{cotangent-scalar-comparison} gives \(f_{\mathrm{det}}=0\).

(48) The matrix \(b_t^{-1/2} B b_t^{-1/2}\) has all eigenvalues at most one and determinant one, so \(B=b_t\). Feasibility and \eqref{eq:cotangent-envelope-bounds} now give \(v=v^{\rm raw}=N\).

(49) For a disc \((f,\varpi)\) in \(Y\times\C\) holomorphic on a neighborhood of \(\overline\Delta\), use \(s=e^{\varpi(0)+\overline{\varpi(0)}}\), \(w=\varpi-\varpi(0)\), and a horizon \(T\) above all times on the closed disc. The equality \(v^{\rm raw}=N\) gives the submean inequality for the squared norm on this disc. Applying it to local discs proves the asserted joint plurisubharmonicity.

(50) To see the curvature implication, put \(E=\operatorname{pr}_X^*T^{1,0}X\) on \(X\times\C\) with the metric \(h_{e^{w+\bar w}}\). At a fixed base point take a local holomorphic frame of \(E\) in which the metric matrix equals \(I\) and its first derivatives vanish. Write \(Z\) for a base direction, \(\xi\) for a dual fiber column and \(\eta\) for its variation in the dual frame. As in (12), the Levi form of the squared dual norm on this tangent vector is
\[
 |\eta|^2+\xi^*\Theta_{Z\bar Z}\xi ,
\]
where \(\Theta_{Z\bar Z}\) is the Chern curvature coefficient matrix of \(E\) in the direction \(Z\), with the convention of Section~\ref{section1}. Indeed the mixed terms vanish in the chosen frame and the second derivative of the inverse metric is the negative of that of the metric. Taking \(\eta=0\) and varying \(\xi\) gives Griffiths semipositivity, since the corresponding primal vector has components \(\bar\xi\). Conversely, Griffiths semipositivity makes the displayed Levi form nonnegative for every \(Z,\xi,\eta\), proving the equivalence in Proposition~\ref{cotangent-comparison}(1).

Restricting \(Z\) to spatial directions gives \(\HBSC(\omega_t)\geq0\) for every \(t>0\), since every such \(t\) equals \(e^{w+\bar w}\) for some \(w\). The initial sign is a hypothesis. Tracing in the fiber gives \(\Ric(\omega_t)\geq0\), and integrating the flow equation proves the monotonicity in (2).
\eproof

\subsubsection{Harnack inequalities}

\kh\par\nopagebreak[4]

Write \(A_t=\Ric(\omega_t)\) for the Ricci form. In fixed holomorphic coordinates let \(\mathsf H_t=\bigl((h_t)_{i\bar j}\bigr)_{i,j}\) and \(\mathsf A_t=(R^{h_t}_{i\bar j})\) be the coefficient matrices of \(\omega_t\) and \(A_t\). Thus
\[
 \partial_t \mathsf H_t=-\mathsf A_t,\qquad
 R_t=\operatorname{tr}(\mathsf H_t^{-1}\mathsf A_t),\qquad
 A_t^{\mathrm H}(V,W):=-\sq A_t(V,\bar W)=V^{\mathsf T}\mathsf A_t\overline W .
\]
Here \(V,W\in T_x^{1,0}X\) are written as columns, and \(\partial_V R_t=(\partial R_t)(V)\) at fixed \(t\).
Write \(d_{h_t}\) and \(B_{h_t}\) for the length distance and open balls of \(G_t\). For real \(v\) we have \(G_t(v,v)=2|v^{1,0}|_{h_t}^2\). We use \(|\mathcal R_{G_t}|_{h_t}\) for the Hilbert--Schmidt norm of the components \(R^{h_t}_{i\bar j k\bar\ell}\) in an \(h_t\)-unitary frame.

\bproposition\label{flow-harnack}
The flow of Proposition~\ref{crf-local-limit} has the following properties.

(1) For \(x\in X\), \(t>0\) and \(V\in T_x^{1,0}X\), the matrix and scalar Harnack inequalities are
\begin{align}
 &\partial_t\mathsf A_t+\mathsf A_t \mathsf H_t^{-1}\mathsf A_t+t^{-1}\mathsf A_t\geq0,\label{eq:flow-harnack-matrix}\\
 &\partial_t R_t+t^{-1}R_t+2\operatorname{Re}\partial_V R_t+
                      A_t^{\mathrm H}(V,V)\geq0.\label{eq:flow-harnack-scalar}
\end{align}
If \(t_0 A_{t_0}\geq a_K\omega_{t_0}\) on a compact set \(K\subset X\) for some \(t_0,a_K>0\), then
\[
 tA_t\geq a_K\omega_t,\qquad \omega_t\leq(t/t_0)^{-a_K}\omega_{t_0}\qquad\text{on }K,\quad t\geq t_0 .
\]

(2) There is \(M_o>0\), depending only on \(C_o\) from Proposition~\ref{crf-local-limit}(3) and \(\sup_{0\leq t\leq1}R_t(o)\), such that \(R_t(o)\leq M_o\) for all \(t\geq0\). For \(0<t<s\) and \(x,y\in X\),
\begin{align}
 R_t(x)\leq \frac{s}{t} R_s(y)\exp\left(\frac{d_{h_t}(x,y)^2}{2(s-t)}\right).
 \label{eq:flow-harnack-integrated}
\end{align}

(3) For each \(T>0\) there is \(M_T>0\), depending only on \(T,M_o\), such that
\begin{align}
 R_t(x)\leq \frac{M_T}{t}(1+d_{h_t}(o,x)^2)
 \qquad (x\in X,\ 0<t\leq T).
 \label{eq:flow-harnack-growth}
\end{align}
For each radius \(r_0>0\), \(|\mathcal R_{G_t}|_{h_t}\) is bounded on \(B_{h_t}(o,r_0)\) uniformly for \(t\geq1\) by a constant depending only on \(n,r_0,M_o\).
\eproposition

\bproof
\textbf{Step 1.} The matrix and scalar Harnack inequalities.\par\nopagebreak[3]

(1) As in \cite[proof of Proposition~7.1]{OpenAI26}, use the Griffiths semipositive metric \(h_t\), \(t=e^{w+\bar w}\), on \(\operatorname{pr}_X^*T^{1,0}X\) from Proposition~\ref{cotangent-comparison}(1). Choose spatial holomorphic normal coordinates for \(h_t\) at \(x\) and keep them fixed for all time derivatives. With \(\alpha,\beta\) ranging over \(z^1,\ldots,z^n,w\), the Chern curvature with lowered fiber index is
\[
 \Theta_{\alpha\bar\beta}=-\partial_{\bar\beta}\partial_\alpha \mathsf H_t+
          (\partial_\alpha \mathsf H_t)\mathsf H_t^{-1}(\partial_{\bar\beta}\mathsf H_t).
\]
Here \(\partial_i \mathsf H_t=\partial_{\bar j}\mathsf H_t=0\) at the point, and \((\Theta_{i\bar j})_{k\bar\ell}=R^{h_t}_{i\bar j k\bar\ell}\). Since \(\partial_w t=\partial_{\bar w}t=t\), we have \(\partial_w \mathsf H_t=\partial_{\bar w}\mathsf H_t=-t\mathsf A_t\). Thus
\begin{align*}
 \Theta_{i\bar w}&=t\partial_i\mathsf A_t,\qquad \Theta_{w\bar j}=t\partial_{\bar j}\mathsf A_t,\\
 \Theta_{w\bar w}&=t\mathsf A_t+t^2(\partial_t\mathsf A_t+\mathsf A_t \mathsf H_t^{-1}\mathsf A_t).
\end{align*}

(2) By Griffiths semipositivity, \(\Theta_{w\bar w}\geq0\). Dividing by \(t^2\) gives \eqref{eq:flow-harnack-matrix}. Under a time-independent change of frame \(e\mapsto eS\), all three terms transform by \(B\mapsto S^{\mathsf T}B\overline S\). For the scalar inequality, take the fiber trace of the curvature in the direction \(V+t^{-1}\partial_w\). The spatial block contributes \(A_t^{\mathrm H}(V,V)\). In the chosen normal coordinates,
\[
 \operatorname{tr}(\mathsf H_t^{-1}\Theta_{i\bar w})
 =t\operatorname{tr}(\mathsf H_t^{-1}\partial_i\mathsf A_t)=t\partial_i R_t ,
\]
so the mixed terms contribute \(2\operatorname{Re}\partial_V R_t\) after contraction with \(V^i/t\) and \(\overline{V^i}/t\). We impose \(\mathsf H_t(x)=I\) only at the chosen time. In the fixed chart \(\partial_t(\mathsf H_t^{-1})=\mathsf H_t^{-1}\mathsf A_t \mathsf H_t^{-1}\), whence
\[
 t^{-2}\operatorname{tr}(\mathsf H_t^{-1}\Theta_{w\bar w})
 =t^{-1}R_t+\partial_t\operatorname{tr}(\mathsf H_t^{-1}\mathsf A_t)=t^{-1}R_t+\partial_t R_t .
\]
The sum of these contributions is nonnegative, proving \eqref{eq:flow-harnack-scalar}.

(3) Fix \(x\in K\) and define the \(h_t\)-self-adjoint endomorphism \(A_t^\#\) by \(h_t(A_t^\# V,W)=A_t^{\mathrm H}(V,W)\). Solve
\[
 E'(t)=\tfrac12 A_t^\# E(t),\qquad E(t_0)\in T_x^{1,0}X
\]
with arbitrary initial vector. By existence and uniqueness for this linear equation on each finite time interval, \(E(t_0)\mapsto E(t)\) is an isomorphism of \(T_x^{1,0}X\) for every \(t\geq t_0\). Writing \(E=E(t)\) and using the flow equation, we obtain
\[
 \frac{d}{dt}|E|_{h_t}^2
 =-A_t^{\mathrm H}(E,E)+\operatorname{Re}h_t(A_t^\# E,E)=0 .
\]
The matrix \([A_t^\#]\) acting on columns satisfies \([A_t^\#]^{\mathsf T}\mathsf H_t=\mathsf A_t\), so
\[
 A_t^{\mathrm H}(A_t^\# E,E)=A_t^{\mathrm H}(E,A_t^\# E)
 =E^{\mathsf T}\mathsf A_t \mathsf H_t^{-1}\mathsf A_t\overline E .
\]
Consequently \eqref{eq:flow-harnack-matrix} gives
\[
 \frac{d}{dt}\bigl[t A_t^{\mathrm H}(E,E)\bigr]
 =t E^{\mathsf T}\bigl(\partial_t\mathsf A_t+\mathsf A_t \mathsf H_t^{-1}\mathsf A_t
                   +t^{-1}\mathsf A_t\bigr)\overline E\geq0 .
\]
It follows that \(tA_t^{\mathrm H}(E,E)\geq a_K|E(t_0)|_{h_{t_0}}^2=a_K|E(t)|_{h_t}^2\). Since \(E(t)\) is arbitrary, \(tA_t\geq a_K\omega_t\) on \(K\). Integrating \(\partial_t(t^{a_K}\omega_t)=t^{a_K-1}(a_K\omega_t-tA_t)\leq0\) proves the metric bound.

\textbf{Step 2.} The base-point bound and the integrated inequality.\par\nopagebreak[3]

(4) Setting \(V=0\) in \eqref{eq:flow-harnack-scalar} gives \(\partial_t(tR_t(x))\geq0\). Thus \(R_\tau(o)\geq tR_t(o)/\tau\) for \(\tau\geq t>0\). By Proposition~\ref{crf-local-limit}(2)--(3), \(\partial_t\rho=R_t\) and \(0\leq\rho(o,t)\leq C_o(1+t)\). For \(t\geq1\) we obtain
\[
 tR_t(o)\log 2\leq\int_t^{2t}R_\tau(o)\,d\tau
       =\rho(o,2t)-\rho(o,t)\leq C_o(1+2t).
\]
Smoothness up to \(t=0\) gives a finite bound on the remaining interval \([0,1]\). We may therefore take
\[
 M_o=1+\max\left\{\frac{3C_o}{\log 2},\ \sup_{0\leq t\leq1}R_t(o)\right\}.
\]

(5) Fix \(0<t<s\) and \(\delta>0\). Choose a piecewise smooth path from \(x\) to \(y\) of \(G_t\)-length at most \(d_{h_t}(x,y)+\delta\). Subdivide its compact parameter interval so that each arc lies in a convex normal neighborhood for \(G_t\). Replacing each arc by the minimizing segment there cannot increase the length. Parametrize the resulting path \(\gamma:[t,s]\to X\) at constant \(G_t\)-speed, taking the constant path if \(x=y\).

Set \(q_\gamma(\tau)=R_\tau(\gamma(\tau))\) for all \(\tau\in[t,s]\). On each smooth segment put \(V_\tau=(\dot\gamma(\tau))^{1,0}\). The chain rule gives
\[
 q_\gamma'(\tau)=(\partial_\tau R_\tau)(\gamma(\tau))
 +2\operatorname{Re}(\partial R_\tau)_{\gamma(\tau)}(V_\tau).
\]
By Proposition~\ref{cotangent-comparison}(2), \(0\leq A_\tau\leq R_\tau\omega_\tau\), since the nonnegative eigenvalues of \(A_\tau\) relative to \(\omega_\tau\) sum to \(R_\tau\). Applying \eqref{eq:flow-harnack-scalar} at \(\gamma(\tau)\) with \(V=V_\tau\) gives
\[
 q_\gamma'(\tau)+\tau^{-1}q_\gamma(\tau)
 \geq -A_\tau^{\mathrm H}(V_\tau,V_\tau)
 \geq -\tfrac12 q_\gamma(\tau)|\dot\gamma(\tau)|_{G_\tau}^2
\]
almost everywhere. Thus the absolutely continuous function
\[
 \frac{\tau}{t}\exp\left(\frac12\int_t^\tau|\dot\gamma(\lambda)|_{G_\lambda}^2\,d\lambda\right) q_\gamma(\tau)
\]
has nonnegative derivative almost everywhere and is nondecreasing on \([t,s]\). The metric bound \(G_\tau\leq G_t\) and the constant \(G_t\)-speed give
\[
 \int_t^s|\dot\gamma(\tau)|_{G_\tau}^2\,d\tau
 \leq\frac{\operatorname{Length}_{G_t}(\gamma)^2}{s-t}
 \leq\frac{(d_{h_t}(x,y)+\delta)^2}{s-t}.
\]
Comparing the endpoint values and letting \(\delta\downarrow0\) proves \eqref{eq:flow-harnack-integrated}. The argument allows \(q_\gamma=0\) and requires no completeness at positive times.

\textbf{Step 3.} Curvature bounds on balls.\par\nopagebreak[3]

(6) For \(0<t\leq T\), set \(d=d_{h_t}(o,x)\). The flow exists for all time by Proposition~\ref{crf-local-limit}(2), so we may take \(y=o\) and \(s=t+1+d^2\) in \eqref{eq:flow-harnack-integrated} even if \(s>T\). Since \(d^2/(s-t)\leq1\) and \(s\leq(1+T)(1+d^2)\), the bound in (4) gives \eqref{eq:flow-harnack-growth} with \(M_T=M_o e^{1/2}(1+T)\).

(7) For \(x\in B_{h_t}(o,r_0)\) and \(t\geq1\), take \(y=o\) and \(s=t+1\) in \eqref{eq:flow-harnack-integrated} to obtain \(R_t(x)\leq2M_o e^{r_0^2/2}\). See also \cite[proof of Lemma~7.2]{OpenAI26}. To bound the curvature tensor, fix an \(h_t\)-unitary frame \((e_i)_{i=1}^n\) at \(x\). For \(W\in T_x^{1,0}X\) put
\[
 B_{i\bar j}(W)=\mathcal R_{G_t}(e_i,\bar e_j,W,\bar W).
\]
By nonnegative bisectional curvature the matrix \((B_{i\bar j}(W))\) is positive semidefinite. Its trace is \(A_t^{\mathrm H}(W,W)\leq R_t(x)|W|_{h_t}^2\), so \(|B_{i\bar j}(W)|^2\leq B_{i\bar i}(W)B_{j\bar j}(W)\leq R_t(x)^2|W|_{h_t}^4\) for all \(i,j\). On the unit circle the \(\bar\zeta\) term in \(B_{i\bar j}(e_k+\zeta e_\ell)\) is \(\bar\zeta R^{h_t}_{i\bar j k\bar\ell}\). Thus
\[
 R^{h_t}_{i\bar j k\bar\ell}
 =\tfrac14\sum_{\zeta^4=1}\zeta B_{i\bar j}(e_k+\zeta e_\ell).
\]
The identity \(\sum_{\zeta^4=1}|e_k+\zeta e_\ell|_{h_t}^2=8\) bounds each component in modulus by \(2R_t(x)\). Taking the Hilbert--Schmidt norm in the chosen frame gives
\[
 |\mathcal R_{G_t}|_{h_t}
 =\left(\sum_{i,j,k,\ell=1}^n |R^{h_t}_{i\bar j k\bar\ell}|^2\right)^{1/2}
 \leq 2n^2 R_t(x)\leq 4n^2 M_o e^{r_0^2/2}.\qedhere
\]
\eproof

\subsubsection{Completeness at positive times}

\bproposition\label{flow-positive-time-completeness}
For the flow of Proposition~\ref{crf-local-limit} and each radius \(R>0\), set
\[
 D_R=B_g(o,R),\qquad
 \ell_R(t)=d_{h_t}(o,X\setminus D_R)
          =\inf_{x\in X\setminus D_R}d_{h_t}(o,x).
\]
For each \(T>0\) there exists \(B_{\mathrm{exit},T}>0\), depending only on \(n\) and the constant \(M_T\) in \eqref{eq:flow-harnack-growth}, such that
\begin{align}
 1+\ell_R(t)\geq (1+R)e^{-2B_{\mathrm{exit},T}\sqrt t}
 \qquad (R>0,\ 0\leq t\leq T).
 \label{eq:flow-exit-radius}
\end{align}
In particular the forms \(\omega_t\) define complete K\"ahler metrics for all \(t\geq0\).
\eproposition

\bproof
\textbf{Step 1.} Minimizing first-exit paths.\par\nopagebreak[3]

(1) Fix \(T>0\) and \(R>0\). The domain \(D_R\) is fixed throughout the flow. By Hopf--Rinow for the complete initial metric \(G\), the closed ball \(\overline{D_R}\) is compact. Since \(X\) is noncompact, choose a point outside \(\overline{D_R}\). A minimizing \(G\)-geodesic from \(o\) to that point first exits \(D_R\) at length \(R\), so \(\ell_R(0)=R\).

Fix \(t\in[0,T]\). The distance \(d_{h_t}\) induces the manifold topology, so \(\overline{D_R}\) remains compact and \(D_R\) contains a \(d_{h_t}\)-ball about \(o\). Together with \(G_t\leq G\) from \eqref{eq:crf-limit-equation}, this gives \(0<\ell_R(t)\leq\ell_R(0)=R\). Truncating a rectifiable path from \(o\) to \(X\setminus D_R\) at its first exit does not increase its \(G_t\)-length. Hence \(\ell_R(t)\) is the infimum of the \(G_t\)-lengths of paths from \(o\) to \(\partial D_R\) which stay in \(D_R\) until their final point. Parametrize each path in a minimizing sequence at constant \(G_t\)-speed on \([0,1]\). The lengths are bounded, so the paths are uniformly Lipschitz for \(d_{h_t}\). By Arzel\`a--Ascoli a subsequence converges uniformly to a path from \(o\) to \(\partial D_R\). Its length is at most \(\ell_R(t)\) by lower semicontinuity, since length is the supremum of the sums of distances over finite partitions. Truncating the limit at its first boundary contact therefore gives a path of length \(\ell_R(t)\).

(2) This path minimizes length between its endpoints in all of \(X\), since any shorter path would contradict the definition of \(\ell_R(t)\). Its \(G_t\)-arclength parametrization \(\gamma:[0,\ell]\to X\), \(\ell=\ell_R(t)\), is a \(G_t\)-geodesic by local minimality in convex normal neighborhoods. Writing \(\dot\gamma=d\gamma/ds\), we have \(|\dot\gamma|_{G_t}=1\) and \(d_{h_t}(o,\gamma(s))=s\) for \(0\leq s\leq\ell\). Since \(\gamma\) has constant speed, Cauchy--Schwarz shows that it also minimizes energy among paths on \([0,\ell]\) with the same endpoints. Its index form is therefore nonnegative for fixed-endpoint variations in \(X\), regardless of the regularity of \(\partial D_R\). We have used completeness only for \(G\).

\textbf{Step 2.} An integral Ricci bound along the minimizing path.\par\nopagebreak[3]

(3) Take \(0<t\leq T\) and let \(\gamma\) be as in (2). Recall that \(A_t=\Ric(\omega_t)\). Let \(e_1,\ldots,e_n\) be an \(h_t\)-unitary frame. The frame dual to \((e_i,\bar e_i)_{i=1}^n\) with respect to the complex bilinear extension of \(G_t\) is \((\bar e_i,e_i)_{i=1}^n\). For a real vector \(v=V+\bar V\) with \(V=v^{1,0}\), we use the K\"ahler symmetries to compute the real Ricci trace
\begin{align*}
 \Ric_{G_t}(v,v)
 &=2\operatorname{Re}\sum_{i=1}^n\mathcal R_{G_t}(e_i,\bar V,V,\bar e_i)\\
 &=2A_t^{\mathrm H}(V,V)=A_t(v,Jv).
\end{align*}
Differentiating \(G_t(v,v)=\omega_t(v,Jv)\) with \(v,J\) fixed and using \(\partial_t\omega_t=-A_t\), we obtain \(\partial_tG_t=-\Ric_{G_t}\) by polarization. The form \(A_t\) is semipositive by Proposition~\ref{cotangent-comparison}(2) and has trace \(R_t\) with respect to \(\omega_t\). Thus \(0\leq A_t\leq R_t\omega_t\) and \(0\leq\Ric_{G_t}\leq R_tG_t\). Using \eqref{eq:flow-harnack-growth} along \(\gamma\) gives
\[
 0\leq \Ric_{G_t}(\dot\gamma,\dot\gamma)
 \leq R_t(\gamma(s))\leq\frac{M_T}{t}(1+s^2)
 \leq\frac{M_T}{t}(1+\ell^2).
\]

(4) Put \(a=\sqrt t/(1+\ell)\). First suppose \(\ell\geq2a\) and set \(\eta(s)=\min\{s/a,1,(\ell-s)/a\}\). Take a parallel \(G_t\)-orthonormal frame \(E_1,\ldots,E_{2n-1}\) of the real normal bundle of \(\gamma\). The second variation of energy for the fields \(\eta E_i\) gives
\[
 0\leq\int_0^\ell\left((\eta')^2-
       \eta^2\mathcal R_{G_t}(E_i,\dot\gamma,\dot\gamma,E_i)\right)\,ds
 \qquad (1\leq i\leq 2n-1).
\]
The piecewise linear cutoff is admissible by approximation in \(H^1_0(0,\ell)\). Since the tangential direction contributes zero to the Ricci trace, summing over \(i\) yields
\[
 \int_0^\ell \eta^2\Ric_{G_t}(\dot\gamma,\dot\gamma)\,ds
 \leq(2n-1)\int_0^\ell(\eta')^2\,ds=\frac{2(2n-1)}{a} .
\]
Since \(0\leq1-\eta^2\leq1\) and its support has length at most \(2a\), (3) bounds the integral with weight \(1-\eta^2\) by \(2aM_T(1+\ell^2)/t\). If \(\ell<2a\), the same bound holds for the entire Ricci integral by (3) alone. Thus in both cases
\begin{align*}
 \int_0^\ell\Ric_{G_t}(\dot\gamma,\dot\gamma)\,ds
 &\leq \frac{2(2n-1)}{a}+\frac{2aM_T(1+\ell^2)}{t}\\
 &\leq \frac{2B_{\mathrm{exit},T}(1+\ell)}{\sqrt t},
 \qquad B_{\mathrm{exit},T}=2n-1+M_T ,
\end{align*}
where we used \(1+\ell^2\leq(1+\ell)^2\). In particular \(B_{\mathrm{exit},T}\) is independent of the radius \(R\).

\textbf{Step 3.} Distance control and completeness.\par\nopagebreak[3]

(5) For fixed \(R,T\), the \(G\)-unit sphere bundle over \(\overline{D_R}\) is compact. By smoothness and positivity of \(G_\tau\) on \(\overline{D_R}\times[0,T]\),
\[
 C_{R,T}:=\tfrac12\max_{\substack{x\in\overline{D_R},\,0\leq\tau\leq T\\v\in T_{\R,x}X,\,|v|_G=1}}
 \frac{|(\partial_\tau G_\tau)(v,v)|}{G_\tau(v,v)}<\infty .
\]
By homogeneity, \(\bigl|\partial_\tau\log |v|_{G_\tau}\bigr|\leq C_{R,T}\) for every fixed nonzero \(v\) based in \(\overline{D_R}\). Integrating in time and exponentiating compares the norms of \(v\) at \(t,\tau\in[0,T]\) by factors \(e^{\pm C_{R,T}|\tau-t|}\). Apply these bounds to the velocities of piecewise smooth first-exit paths. By (1)--(2) we may take the infimum over this same family at both times, obtaining
\[
 e^{-C_{R,T}|\tau-t|}\ell_R(t)\leq\ell_R(\tau)
 \leq e^{C_{R,T}|\tau-t|}\ell_R(t).
\]
Thus \(\log\ell_R\) is \(C_{R,T}\)-Lipschitz on \([0,T]\). As \(0<\ell_R\leq R\) by (1), the mean value theorem for the exponential shows that \(\ell_R\) is Lipschitz with constant \(R C_{R,T}\). We use \(C_{R,T}\) only for this regularity.

(6) Fix \(t\in(0,T)\) at which \(\ell_R\) is differentiable. Choose any minimizing \(G_t\)-geodesic \(\gamma:[0,\ell]\to X\) as in (2), with \(\ell=\ell_R(t)\). Keeping \(\gamma\) and its \(G_t\)-arclength parametrization fixed, put
\[
 L_\gamma(\tau)=\operatorname{Length}_{G_\tau}(\gamma)
 =\int_0^\ell|\dot\gamma(s)|_{G_\tau}\,ds .
\]
Since \(|\dot\gamma|_{G_t}=1\), the integrand is smooth in \((s,\tau)\) for \(\tau\) near \(t\). The endpoint \(\gamma(\ell)\) lies on the fixed boundary \(\partial D_R\), so \(L_\gamma(\tau)\geq\ell_R(\tau)\) with equality at \(\tau=t\). Thus \(L_\gamma-\ell_R\) has a minimum at \(t\) and its derivative there vanishes. Differentiating under the integral and using (3)--(4), we obtain
\begin{align*}
 \ell_R'(t)&=L_\gamma'(t)
 =\tfrac12\int_0^\ell(\partial_tG_t)(\dot\gamma,\dot\gamma)\,ds\\
 &=-\tfrac12\int_0^\ell\Ric_{G_t}(\dot\gamma,\dot\gamma)\,ds
 \geq -B_{\mathrm{exit},T}\frac{1+\ell_R(t)}{\sqrt t}.
\end{align*}
For each fixed \(R\), (5) implies that \(\ell_R\) is differentiable almost everywhere and \(\log(1+\ell_R)\) is absolutely continuous on \([0,T]\). Since \(\tau^{-1/2}\) is integrable at zero, we may divide the differential inequality by \(1+\ell_R\) and integrate from \(0\) to any \(t\in[0,T]\) to obtain
\[
 \log\frac{1+\ell_R(t)}{1+R}
 \geq -B_{\mathrm{exit},T}\int_0^t\frac{d\tau}{\sqrt\tau}
 =-2B_{\mathrm{exit},T}\sqrt t .
\]
This proves \eqref{eq:flow-exit-radius}.

(7) Since \(B_{\mathrm{exit},T}\) is independent of \(R\), \eqref{eq:flow-exit-radius} gives \(\ell_R(t)\to\infty\) uniformly on \([0,T]\) as \(R\to\infty\). For each radius \(b>0\), choose \(R\) so that \(\ell_R(t)>b\) for all \(t\in[0,T]\). Then
\[
 \{x\in X:d_{h_t}(o,x)\leq b\}\subset D_R\qquad (0\leq t\leq T).
\]
For each fixed \(t\in[0,T]\), the ball on the left is compact as a closed subset of \(\overline{D_R}\). Every \(d_{h_t}\)-Cauchy sequence is bounded, hence lies in such a ball and converges. Since \(T>0\) was arbitrary, this proves completeness at all times by the first-exit argument of \cite[proof of Proposition~7.1]{OpenAI26}.
\eproof

We now conclude the proof of Theorem~\ref{flow}. Proposition~\ref{crf-local-limit}(2)--(3) gives the smooth flow, the metric upper bound, the scalar curvature sign and the two estimates for \(\rho\). Proposition~\ref{cotangent-comparison}(2) gives \(\HBSC(\omega_t)\geq0\). The growth estimate of Proposition~\ref{flow-harnack}(3) yields completeness at every positive time by Proposition~\ref{flow-positive-time-completeness}.

\subsection{Uniqueness of the K\"ahler--Ricci flow $h_t$}

\bproposition\label{kahler--Ricci-flow-uniqueness}
Let the initial data $(X,\omega_g,o,\psi)$ satisfy the standing hypotheses of Theorem~\ref{flow}. Let $I\subseteq[0,\infty)$ be an interval containing $0$. For $j=1,2$, let $(\omega_t^{(j)})_{t\in I}$ be a family of K\"ahler forms on the fixed complex manifold $X$, smooth on $X\times I$ up to each included endpoint, satisfying
\begin{align*}
    \partial_t\omega_t^{(j)}=-\Ric(\omega_t^{(j)})\quad(t\in\operatorname{int}_{\R} I),\qquad
    \omega_0^{(j)}=\omega_g .
\end{align*}
Write $G$ for the Riemannian metric associated with $\omega_g$. We use the superscript $(j)$ to label the two flows. For $j=1,2$, define
\begin{align*}
    R_t^{(j)}=R_{\omega_t^{(j)}}=\operatorname{tr}_{\omega_t^{(j)}}\Ric(\omega_t^{(j)}),
    \qquad \rho^{(j)}(x,t)=\log\frac{\omega_g^n(x)}{(\omega_t^{(j)})^n(x)},
    \qquad dV_g=\frac{\omega_g^n}{n!}.
\end{align*}
In \eqref{eq:uniqueness-volume-average}, $L$ denotes the radius of a ball for the initial metric $g$. Both flows use the same center $o$ and the same measure $dV_g$. Assume that each flow has the following properties.

(1) $0<\omega_t^{(j)}\leq\omega_g$ on $X\times I$.

(2) $R_t^{(j)}\geq0$ on $X\times I$.

(3) For every finite $T>0$ with $[0,T]\subseteq I$, there is a constant $C_{j,T}>0$, allowed to depend on the initial data, the $j$-th flow and $T$, but independent of $L$ and $t\in[0,T]$, such that
\begin{align}
    \sup_{0\leq t\leq T}
    \frac{1}{\operatorname{Vol}_g B_g(o,L)}
         \int_{B_g(o,L)}\rho^{(j)}(x,t)\,dV_g
       \leq C_{j,T}L
       \qquad(L\geq1).
    \label{eq:uniqueness-volume-average}
\end{align}

Then $\omega_t^{(1)}=\omega_t^{(2)}$ as forms on $X$ for every $t\in I$. No completeness assumption on the positive-time slices or uniform lower bound for the two flows relative to $\omega_g$ is required.
\eproposition

\bproof
\textbf{Step 1.} A positive-part subsolution and its growth.\par\nopagebreak[3]

(1) The assertion is immediate if $I=\{0\}$. Otherwise fix a finite $T>0$ with $[0,T]\subseteq I$. By smoothness the flow equation extends to both endpoints of $[0,T]$, with one-sided time derivatives there. The metric upper bound in (1) of the proposition gives $(\omega_t^{(j)})^n\leq\omega_g^n$, hence $\rho^{(j)}\geq0$. By logarithmic differentiation and (2) of the proposition,
\begin{align*}
    \partial_t\rho^{(j)}=-\operatorname{tr}_{\omega_t^{(j)}}(\partial_t\omega_t^{(j)})
                      =R_t^{(j)}\geq0 .
\end{align*}
Define the global functions
\begin{align*}
    U^{(j)}(x,t)=-\int_0^t\rho^{(j)}(x,s)\,ds,\qquad
    P^{(j)}=\partial_t U^{(j)}=-\rho^{(j)} .
\end{align*}
The identity $\Ric(\omega_t^{(j)})=\Ric(\omega_g)+\sq\partial\bpartial\rho^{(j)}$ follows from the local formula for the Ricci form. Integrating the flow equation in time gives
\begin{align}
    \omega_t^{(j)}=\omega_g-t\Ric(\omega_g)+\sq\partial\bpartial U^{(j)},
    \qquad U^{(j)}(\cdot,0)=0,\qquad U^{(j)}\leq0.
    \label{eq:uniqueness-normalized-potential}
\end{align}

(2) Put $w=U^{(1)}-U^{(2)}$ and write $\Delta_t^{(j)}\varphi=\operatorname{tr}_{\omega_t^{(j)}}(\sq\partial\bpartial\varphi)$ for $j=1,2$. At fixed $(x,t)$ set
\[
 \omega_{t,\theta}=(1-\theta)\omega_t^{(2)}+\theta\omega_t^{(1)}
 \qquad (0\leq\theta\leq1).
\]
By concavity of $\log\det$, the increment of $\theta\mapsto\log(\omega_{t,\theta}^n/(\omega_t^{(2)})^n)$ from $0$ to $1$ is at most its derivative at $0$. Hence
\begin{align*}
    \partial_t w=\log\frac{(\omega_t^{(1)})^n}{(\omega_t^{(2)})^n}
      \leq\operatorname{tr}_{\omega_t^{(2)}}(\omega_t^{(1)}-\omega_t^{(2)})
      =\Delta_t^{(2)} w.
\end{align*}
Here the last equality uses $\omega_t^{(1)}-\omega_t^{(2)}=\sq\partial\bpartial w$ from \eqref{eq:uniqueness-normalized-potential}.

(3) Write $s_+=\max\{s,0\}$. For $\epsilon>0$ choose a nonnegative $\mu_\epsilon\in C_c^\infty((0,\epsilon))$ of integral one, extended by zero to $\R$. Put
\begin{align*}
    F_\epsilon(s)=\int_{\R}(s-a)_+\mu_\epsilon(a)\,da,\qquad
    z_\epsilon=F_\epsilon(w).
\end{align*}
Then $0\leq F_\epsilon'\leq1$, $F_\epsilon''=\mu_\epsilon\geq0$ and $(s-\epsilon)_+\leq F_\epsilon(s)\leq s_+$. Since $w(\cdot,0)=0$ and $F_\epsilon(0)=0$, the chain rule and Step~1 (2) give
\begin{align*}
    (\partial_t-\Delta_t^{(2)})z_\epsilon
    &=F_\epsilon'(w)(\partial_t-\Delta_t^{(2)})w
      -F_\epsilon''(w)\operatorname{tr}_{\omega_t^{(2)}}
                           (\sq\partial w\wedge\bpartial w)\leq0,
      \qquad z_\epsilon(\cdot,0)=0.
\end{align*}
Since $U^{(1)},U^{(2)}\leq0$, we have $0\leq z_\epsilon\leq w_+\leq -U^{(2)}$. By Tonelli's theorem and \eqref{eq:uniqueness-volume-average}, for $L\geq1$ and $0\leq t\leq T$,
\begin{align*}
    \int_{B_g(o,L)} |U^{(2)}(x,t)|\,dV_g
    &=\int_0^t\int_{B_g(o,L)}\rho^{(2)}(x,s)\,dV_g\,ds\\
    &\leq t C_{2,T} L\,\operatorname{Vol}_g B_g(o,L).
\end{align*}
The initial metric is complete and has nonnegative real Ricci curvature. Bishop--Gromov comparison in real dimension $2n$ now gives
\begin{align}
    \sup_{0\leq t\leq T}\int_{B_g(o,L)}z_\epsilon(x,t)\,dV_g
    &\leq \sup_{0\leq t\leq T}\int_{B_g(o,L)}|U^{(2)}(x,t)|\,dV_g \nonumber\\
    &\leq T C_{2,T}L\,\operatorname{Vol}_g B_g(o,L)
     \leq M_{2,T}L^{2n+1}
     \quad(L\geq1),
    \label{eq:uniqueness-positive-part-integral}
\end{align}
where $M_{2,T}=TC_{2,T}\operatorname{Vol}_g B_g(o,1)$ is independent of $L$ and $\epsilon$.

\textbf{Step 2.} A weight for the second flow.\par\nopagebreak[3]

(4) We adapt Steps~1--3 of the proof of Lemma~\ref{cotangent-scalar-comparison} to the second flow, whose Laplacian occurs in Step~1 (3). We seek a positive weight $\chi$ with $\Delta_t^{(2)}\chi$ bounded above by a constant times $\chi$, even where $\omega_t^{(2)}$ has small eigenvalues relative to $\omega_g$. All heat operators below use the initial metric. For the second flow put
\begin{align*}
    \eta_t=\omega_g-\omega_t^{(2)},\qquad
    a_t=\operatorname{tr}_{\omega_g}\eta_t
        =tR_{\omega_g}-\Delta_g^{\C}U^{(2)} ,
\end{align*}
where the last equality follows from \eqref{eq:uniqueness-normalized-potential}. Since $\omega_g$ and $\omega_t^{(2)}$ are closed, $d\eta_t=0$. The metric bound in the proposition gives $0\leq\eta_t\leq\omega_g$ and $0\leq a_t\leq n$, without any sign assumption on $\Ric(\omega_t^{(2)})$. Here $\Delta_g^{\C}=\tfrac12\Delta_G$ is the complex Laplacian of the initial metric.

Let $u$ be the exhaustion of Lemma~\ref{exhaustion}. Write $\xi_L=\vartheta(u/L)$ for the cutoff in Step~5 of the proof of Lemma~\ref{ball-average-estimates}. For $L\geq1$ we have $0\leq\xi_L\leq1$, $\xi_L=1$ on $B_g(o,L)$, $\operatorname{supp}\xi_L\subset B_g(o,c_uL)$ and $|\Delta_g^{\C}\xi_L|\leq A_{\mathrm{cut}}L^{-2}$, where $c_u=4C_u^2$ and $A_{\mathrm{cut}}=nC_\vartheta$. We also have $|\nabla^G\xi_L|_G\leq\sqrt{2}C_u\|\vartheta'\|_\infty/L$. Compactly supported integration by parts gives
\begin{align*}
    \int_{B_g(o,L)}a_t\,dV_g
    &\leq \int_X\xi_L a_t\,dV_g
     =t\int_X\xi_L R_{\omega_g}\,dV_g
      -\int_X U^{(2)}\Delta_g^{\C}\xi_L\,dV_g\\
     &\leq t\int_{B_g(o,c_uL)}R_{\omega_g}\,dV_g
       +A_{\mathrm{cut}} L^{-2}\int_{B_g(o,c_uL)}|U^{(2)}|\,dV_g .
\end{align*}
Apply \eqref{eq:ball-average-scalar-curvature} and the bound for $|U^{(2)}|$ in Step~1 (3) at radius $c_u L$. The volume ratio is at most $c_u^{2n}$ by Bishop--Gromov comparison. Thus
\begin{align}
    \frac{1}{\operatorname{Vol}_g B_g(o,L)}
          \int_{B_g(o,L)} a_t\,dV_g
       \leq A_{2,T}\frac{t}{L}
       \qquad(L\geq1,\ 0\leq t\leq T),
    \label{eq:uniqueness-trace-average}
\end{align}
where one may take $A_{2,T}=c_u^{2n}(C_{\mathrm{scal}}/c_u+A_{\mathrm{cut}}c_u C_{2,T})$. The constant $C_{\mathrm{scal}}$ is fixed by Lemma~\ref{ball-average-estimates} with a single section nonvanishing at $o$.

(5) We distinguish the heat time $b$ from the flow time $t$. As in \eqref{eq:cotangent-hodge}, $H_b$ and $\mathcal H_b$ are the scalar and Hodge heat operators, with generators $\Delta_g^{\C}$ and $-\tfrac12\Delta_{\mathrm H}$, respectively. Write $H_b(x,y)$ for the scalar heat kernel. For a time-dependent function $\varphi$, set
\[
 (H_b\varphi)(x,t)=\int_X H_b(x,y)\varphi(y,t)\,dV_g(y)
\]
whenever the integral converges absolutely. Thus $H_b$ acts only in the spatial variable. For each dyadic scale $L=2^\ell$, $\ell=0,1,\ldots$, define
\begin{align*}
    \Theta_L(\cdot,t)=-\int_0^{L^2}H_b a_t\,db .
\end{align*}
This is the analogue of $H_{L,t}$ in the proof of Lemma~\ref{cotangent-scalar-comparison}. For fixed $t$, the closed form $\eta_t$ satisfies $0\leq\eta_t\leq\omega_g$. Thus the cutoff construction in Step~1 (2)--(3) of that proof defines $\mathcal H_b\eta_t$ without any square-integrability assumption on $\eta_t$. By \eqref{eq:cotangent-hodge} and the minus sign in the definition of $\Theta_L$, we have, initially in distributions,
\begin{align*}
    \sq\partial\bpartial\Theta_L=\eta_t-\mathcal H_{L^2}\eta_t,\qquad
    \Delta_g^{\C}\Theta_L=a_t-H_{L^2}a_t .
\end{align*}
The second identity follows by taking the trace with respect to $\omega_g$. For fixed $b>0$, $(H_ba_t)(x)$ is jointly continuous in $(x,t)$ by the Gaussian bound and $0\leq a_t\leq n$. Since $H_b1=1$, dominated convergence in $b$ gives joint continuity of $\Theta_L$. At each fixed $t$, the right-hand side of the second identity is smooth in space. Local elliptic regularity therefore gives spatial smoothness of $\Theta_L$, and both identities hold pointwise.

Fix $c_0\geq1$ and $q>\max\{2,2n\}$. The Gaussian bound \eqref{eq:ball-average-gaussian-bounds} and the logarithmic gradient estimate in Step~2 (4) of the proof of Lemma~\ref{cotangent-scalar-comparison} give, for $b>0$,
\[
 H_b(x,y)+\sqrt b\,|\partial_x H_b(x,y)|_g
 \leq \frac{C_{\mathrm{ker},n}}{\operatorname{Vol}_g B_g(x,\sqrt b)}
          \exp\!\left(-c_{\mathrm{ker},n}\frac{d_g(x,y)^2}{b}\right).
\]
Here $C_{\mathrm{ker},n},c_{\mathrm{ker},n}>0$ depend only on $n$, after absorbing the gradient polynomial into the Gaussian. For fixed $b>0$, ball inclusion and volume comparison give an integrable majorant in $y$ for $x$ in each compact set. We can therefore differentiate $H_b a_t$ under the integral sign. For $x\in B_g(o,c_0L)$ and $0<b\leq L^2$ we claim
\begin{align*}
    |(H_b a_t)(x)|+\sqrt b\,|\partial(H_b a_t)|_g(x)
    \leq M_{\mathrm{ker}}\min\{1,(t/L)(L/\sqrt b)^q\}.
\end{align*}
For the constant bound, integrate the kernel estimate against $a_t\leq n$ on the annuli $m\sqrt b\leq d_g(x,y)<(m+1)\sqrt b$. The resulting series is bounded by a dimensional multiple of $\sum_{m\geq0}(m+1)^{2n}e^{-c_{\mathrm{ker},n}m^2}$. For the other bound, Bishop--Gromov comparison and ball inclusion give
\begin{align*}
    \operatorname{Vol}_g B_g(x,\sqrt b)
    \geq \left(\frac{\sqrt b}{(1+c_0)L}\right)^{2n}
          \operatorname{Vol}_g B_g(o,L).
\end{align*}
For $s\geq L$, combine this bound with $\operatorname{Vol}_g B_g(o,s)/\operatorname{Vol}_g B_g(o,L)\leq(s/L)^{2n}$ and \eqref{eq:uniqueness-trace-average} to obtain
\[
 \frac{\int_{B_g(o,s)}a_t\,dV_g}{\operatorname{Vol}_g B_g(x,\sqrt b)}
 \leq \left(\frac{(1+c_0)L}{\sqrt b}\right)^{2n}
       \left(\frac{s}{L}\right)^{2n-1}\frac{A_{2,T}t}{L}.
\]
Take $s=c_1L$ with $c_1=2(c_0+1)$ for the inner ball and $s=2^{m+1}c_1L$ for the annuli $s/2\leq d_g(o,y)<s$, $m\geq0$. On each annulus $d_g(x,y)\geq2^m L$. The Gaussian thus contributes at most $\exp(-c_{\mathrm{ker},n}4^m L^2/b)$. The bound follows by summing $2^{(2n-1)m}\exp(-c_{\mathrm{ker},n}4^m)$ and using $(L/\sqrt b)^{2n}\leq(L/\sqrt b)^q$ for $b\leq L^2$. Thus $M_{\mathrm{ker}}$ depends only on $n,c_0,q,A_{2,T}$.

Put $\beta=1/q$. For $0<t\leq\min\{L,T\}$, split the integral at $b_*=L^2(t/L)^{2/q}$. For $\nu=0,1$ the two pieces satisfy
\begin{align*}
 \int_0^{L^2} b^{-\nu/2}\min\{1,(b_*/b)^{q/2}\}\,db
 \leq\left(\frac{2}{2-\nu}+\frac{2}{q+\nu-2}\right)b_*^{1-\nu/2}.
\end{align*}
The integrable bound $M_{\mathrm{ker}}b^{-1/2}$ justifies spatial differentiation under the heat-time integral. The cases $\nu=0,1$ control the function and its first derivatives, respectively. For $L<t\leq T$ the constant bound gives $|\Theta_L|+L|\partial\Theta_L|_g\leq3M_{\mathrm{ker}} L^2$, and $L^2\leq L^{2-\beta}t^\beta$. At $t=0$ we have $a_0=0$. Since $b_*\leq L\sqrt{b_*}=L^{2-\beta}t^\beta$ when $0<t\leq L$, we obtain on $B_g(o,c_0L)$
\begin{align*}
    |\Theta_L|+L|\partial\Theta_L|_g
       &\leq M_{\mathrm{heat}} L^{2-\beta}t^\beta,\\
    0\leq\mathcal H_{L^2}\eta_t
       &\leq M_{\mathrm{heat}}(t/L)\omega_g .
\end{align*}
For the second line, \eqref{eq:cotangent-hodge} gives $\mathcal H_{L^2}\eta_t\geq0$. Its largest eigenvalue relative to $g$ is bounded by its trace $H_{L^2}a_t$, to which we apply the kernel estimate at $b=L^2$. The constant $M_{\mathrm{heat}}$ depends only on $M_{\mathrm{ker}}$ and $q$. These bounds are uniform in $L$ and $t\in[0,T]$.

(6) To estimate $\partial_t\Theta_L$ we first establish the identity
\begin{align*}
    \Theta_L=-t\int_0^{L^2}H_bR_{\omega_g}\,db+H_{L^2}U^{(2)}-U^{(2)} .
\end{align*}
Fix $x\in X$, a dyadic scale $L$ and $t\in[0,T]$. For an independent cutoff radius $R>2d_g(o,x)+1$, take $\xi_R=\vartheta(u/R)$ as in (4). Since $\xi_R U^{(2)}$ is smooth with compact support,
\[
 \partial_b H_b(\xi_R U^{(2)})=H_b\bigl(\Delta_g^{\C}(\xi_R U^{(2)})\bigr).
\]
Expand the Laplacian and integrate the mixed term $\langle\nabla^G\xi_R,\nabla^G U^{(2)}\rangle_G$ by parts in $y$ against $H_b(x,y)$. Since $\Delta_G\xi_R=2\Delta_g^{\C}\xi_R$, the coefficient of $U^{(2)}\Delta_g^{\C}\xi_R$ becomes $1-2=-1$. Integration in $b$ gives
\begin{align*}
 H_{L^2}(\xi_R U^{(2)})-\xi_R U^{(2)}
 &=\int_0^{L^2} H_b(\xi_R\Delta_g^{\C}U^{(2)})\,db+\mathcal J_{R,L},\\
 \mathcal J_{R,L}(x,t)
 &=-\int_0^{L^2}\!\!\int_X U^{(2)}(y,t)
   \bigl[H_b(x,y)\Delta_g^{\C}\xi_R(y)\\
 &\hspace{37mm}+\langle\nabla_y^G H_b(x,y),\nabla^G\xi_R(y)\rangle_G\bigr]\,dV_g(y)\,db .
\end{align*}
We first integrate over $[\delta,L^2]$ and then use $H_\delta(\xi_R U^{(2)})\to\xi_R U^{(2)}$ as $\delta\downarrow0$. On the support of the cutoff derivatives, $d_g(x,y)\geq R-d_g(o,x)>R/2$. The estimate below thus gives absolute convergence down to $b=0$ without any growth bound on $\partial U^{(2)}$. By symmetry, the kernel gradient bound in (5) also holds in the $y$ variable with the volume centered at $y$, up to the factor $\sqrt{2}$ for the real gradient. The volume factor can be centered at $x$ using ball inclusion and Bishop--Gromov comparison, absorbing the resulting polynomial in $d_g(x,y)/\sqrt b$ into the Gaussian. As in Step~2 (6) of the proof of Lemma~\ref{cotangent-scalar-comparison}, the Gaussian bounds for the kernel and its gradient give
\begin{align*}
 |\mathcal J_{R,L}(x,t)|
 &\leq \frac{M_{\mathrm{tail}}}{\operatorname{Vol}_g B_g(x,L)}
        \int_{B_g(o,c_uR)} |U^{(2)}(y,t)|\,dV_g(y)\\
 &\qquad{}\times\int_0^{L^2}\left(\frac{L}{\sqrt b}\right)^{2n}
         (R^{-2}+R^{-1}b^{-1/2})e^{-c_{\mathrm{tail}}R^2/b}\,db .
\end{align*}
The positive constants $M_{\mathrm{tail}},c_{\mathrm{tail}}$ depend only on $n$ and the fixed cutoff bounds. For fixed $L$, the substitution $s=R^2/b$ shows that the heat-time integral decays faster than any power of $R^{-1}$, whereas \eqref{eq:uniqueness-positive-part-integral} bounds the spatial integral by $M_{2,T}(c_uR)^{2n+1}$. Thus $\mathcal J_{R,L}(x,t)\to0$ as $R\to\infty$. By Step~2 (4) and the monotonicity of $\rho^{(2)}$ in Step~1 (1),
\begin{align*}
    |\Delta_g^{\C}U^{(2)}|\leq T R_{\omega_g}+n,\qquad
    |U^{(2)}|+|P^{(2)}|\leq (T+1)\rho^{(2)}(\cdot,T) .
\end{align*}
Define the time-independent majorant
\[
 m_T=T R_{\omega_g}+n+(T+1)\rho^{(2)}(\cdot,T).
\]
By \eqref{eq:ball-average-scalar-curvature}, \eqref{eq:uniqueness-volume-average} and volume comparison, for every radius $s\geq1$,
\[
 \int_{B_g(o,s)}m_T\,dV_g
 \leq \bigl(T C_{\mathrm{scal}}+n+(T+1)C_{2,T}\bigr)
       s^{2n+1}\operatorname{Vol}_g B_g(o,1).
\]
For $d_g(x,y)\geq L$ and $0<b\leq L^2$, the Gaussian upper bound and volume comparison give
\begin{align*}
 H_b(x,y)\leq \frac{C_{\mathrm{far}}}{\operatorname{Vol}_g B_g(x,L)}
       \exp\!\left(-c_{\mathrm{far}}d_g(x,y)^2/L^2\right).
\end{align*}
Here $C_{\mathrm{far}},c_{\mathrm{far}}>0$ depend only on $n$, since the Gaussian absorbs $(L/\sqrt b)^{2n}$ in this region. Fix $x,L,T$. By $B_g(x,s)\subseteq B_g(o,s+d_g(o,x))$ and the integral bound for $m_T$, summing over dyadic annuli outside $B_g(x,L)$ bounds the exterior contribution to $(H_bm_T)(x)$ uniformly in $b$. The inner ball contributes at most $\sup_{\overline B_g(x,L)}m_T$ since $H_b1=1$. Thus $\sup_{0<b\leq L^2}(H_bm_T)(x)<\infty$. In particular $(H_{L^2}m_T)(x)$ is finite and $H_b(x,y)m_T(y)$ is integrable against $dV_g(y)\,db$ on $X\times(0,L^2]$. Thus $\int_0^{L^2}(H_b R_{\omega_g})(x)\,db$ is finite. Since $0\leq\xi_R\leq1$ and $\xi_R\to1$ pointwise, dominated convergence applies to $H_{L^2}(\xi_R U^{(2)})$ and to the heat-time integral of $H_b(\xi_R\Delta_g^{\C}U^{(2)})$ as $R\to\infty$. Substitution of $\Delta_g^{\C}U^{(2)}=tR_{\omega_g}-a_t$ proves the identity for $\Theta_L$.

By Step~1 (1), the time difference quotients of $U^{(2)}$ on $[0,T]$ are bounded in modulus by $\rho^{(2)}(\cdot,T)\leq m_T$. Dominated convergence at $b=L^2$ gives $\partial_t(H_{L^2}U^{(2)})=H_{L^2}P^{(2)}$. To track the dependence on $L$, we use positivity of $H_{L^2}$, the kernel estimate in (5) and \eqref{eq:uniqueness-volume-average} to obtain
\begin{align*}
    0\leq (H_{L^2}\rho^{(2)})(x,t)\leq (H_{L^2}\rho^{(2)})(x,T)\leq M_{\mathrm{time}} L
           \quad(x\in B_g(o,c_0L)),
\end{align*}
where $M_{\mathrm{time}}$ depends only on $n,c_0,C_{2,T}$. Indeed, the annuli centered at $o$ in (5) now give the summable factors $2^{(2n+1)m}\exp(-c_{\mathrm{ker},n}4^m)$. For fixed $L$ and compact $K\subset X$, take $c_0$ large enough that $K\subset B_g(o,c_0L)$. The same tail estimates show that the spatial truncations of $H_{L^2}P^{(2)}$ and $H_{L^2}U^{(2)}$ converge uniformly on $K\times[0,T]$. Both functions are thus jointly continuous.

For $t>0$, $U^{(2)}(\cdot,t)/t$ is the average of the nonincreasing function $P^{(2)}=-\rho^{(2)}$ over $[0,t]$. In particular,
\[
 P^{(2)}\leq U^{(2)}/t\leq0,\qquad
 -\rho^{(2)}\leq P^{(2)}-U^{(2)}/t\leq0 .
\]
In the formula for $\partial_t\Theta_L-\Theta_L/t$, the terms involving $R_{\omega_g}$ cancel. On $B_g(o,c_0L)$ we obtain
\begin{align*}
    \partial_t\Theta_L-\Theta_L/t
       &=H_{L^2}(P^{(2)}-U^{(2)}/t)-(P^{(2)}-U^{(2)}/t)\\
       &\geq -H_{L^2}\rho^{(2)}\geq -M_{\mathrm{time}} L
                \qquad(0<t\leq T).
\end{align*}
The identity for $\partial_t\Theta_L-\Theta_L/t$ and the joint continuity of $\Theta_L$ in (5) now give continuity of $\partial_t\Theta_L$ on $X\times(0,T]$.

(7) Choose a smooth nonincreasing $\zeta\colon\R\to[0,1]$ equal to one on $(-\infty,1]$ and zero on $[2,\infty)$. For $s\geq1$ put $\zeta_1(s)=\zeta(s)$ and $\zeta_L(s)=\zeta(s/L)-\zeta(2s/L)$ for dyadic $L\geq2$. These functions are nonnegative and sum to one by telescoping. Set
\begin{align*}
    \Theta(x,t)=\sum_{L=1,2,4,\ldots}\zeta_L(u(x))\Theta_L(x,t).
\end{align*}
From now on fix $c_0=2C_u$. On the support of $\zeta_L(u)$ we have $L/2\leq u\leq2L$, hence $r\leq C_u u-1<c_0L$. Thus the sum is locally finite, with at most three supports meeting at each point. Lemma~\ref{exhaustion} bounds $u|\partial(\zeta_L(u))|_g$ and $u^2|\sq\partial\bpartial(\zeta_L(u))|_{g,\mathrm{op}}$ in terms of $C_u$ and $\zeta$. For real $(1,1)$-forms the operator norm here is the largest absolute eigenvalue of the associated Hermitian form relative to $g$. By (5) and (6),
\begin{align*}
    |\Theta|+u|\partial\Theta|_g&\leq M_{\mathrm{sum}}u^{2-\beta}t^\beta,\\
    \sq\partial\bpartial\Theta&=\eta_t+E_t^{\Theta},\qquad
    |E_t^{\Theta}|_{g,\mathrm{op}}\leq M_{\mathrm{sum}}(u^{-\beta}t^\beta+t/u),\\
    \partial_t\Theta&\geq \Theta/t-M_{\mathrm{sum}}u\qquad(t>0).
\end{align*}
Indeed, the coefficient of $\eta_t$ is $\sum_L\zeta_L(u)=1$. For each $L$ the terms in which a derivative falls on the cutoff are bounded in operator norm by $C_\zeta(u^{-2}|\Theta_L|+u^{-1}|\partial\Theta_L|_g)$, where $C_\zeta$ depends only on $C_u$ and $\zeta$. By (5) and $u/2\leq L\leq2u$ these terms give the $u^{-\beta}t^\beta$ bound, while the forms $\mathcal H_{L^2}\eta_t$ give the $t/u$ bound. The cutoffs are independent of $t$, so the lower bound for the time derivative follows by summing the inequalities in (6) with nonnegative weights. Here $M_{\mathrm{sum}}$ depends only on $M_{\mathrm{heat}},M_{\mathrm{time}},\beta,C_u$ and $\zeta$.

(8) Fix an integer $k>2n+3$. For a constant $A>0$ to be chosen, set
\begin{align*}
    f=\Theta/u^2,\qquad \chi=u^{-k}\exp(-Af),\qquad
    \Lambda_\beta(x,t)=\left(\frac{t}{u(x)}\right)^\beta+\frac{t}{u(x)} .
\end{align*}
The estimates in (7) imply
\begin{align*}
    |f|+u|\partial f|_g
     +|u^2\sq\partial\bpartial f-\eta_t|_{g,\mathrm{op}}
        \leq M_f \Lambda_\beta .
\end{align*}
Indeed, the product rule gives
\begin{align*}
 u^2\sq\partial\bpartial f-\eta_t
 &= E_t^{\Theta}+u^2\Theta\sq\partial\bpartial(u^{-2})\\
 &\quad+u^2\sq\bigl(\partial\Theta\wedge\bpartial(u^{-2})
                 +\partial(u^{-2})\wedge\bpartial\Theta\bigr).
\end{align*}
Lemma~\ref{exhaustion} bounds $u^3|\partial(u^{-2})|_g$ and $u^4|\sq\partial\bpartial(u^{-2})|_{g,\mathrm{op}}$ in terms of $C_u$. Thus $M_f$ depends only on $M_{\mathrm{sum}}$ and $C_u$.

Put $v=-k\log u$. Expanding the Levi form of $\exp(v-Af)$ gives
\begin{align*}
    u^2\chi^{-1}\sq\partial\bpartial\chi
       &=-A\eta_t+u^2\bigl(\sq\partial\bpartial v+
                    \sq\partial v\wedge\bpartial v\bigr)+E_t^{\chi},\\
    |E_t^{\chi}|_{g,\mathrm{op}}
       &\leq A M_f(1+2kC_u)\Lambda_\beta+A^2 M_f^2\Lambda_\beta^2 .
\end{align*}
Since $u|\partial v|_g\leq kC_u$, the mixed terms contribute at most $2AkC_uM_f\Lambda_\beta$. For the term involving only $v$, Lemma~\ref{exhaustion} gives
\[
 -ku\sq\partial\bpartial u+k(k+1)\sq\partial u\wedge\bpartial u
 \leq M_k\omega_g,\qquad M_k=kC_u+k(k+1)C_u^2 .
\]
Choose $A=M_k+2$. Since $\Lambda_\beta\to0$ as $u\to\infty$ uniformly on $[0,T]$, there is a threshold $u_*>1$ depending only on $k,C_u,M_f,\beta,T$ such that $|E_t^{\chi}|_{g,\mathrm{op}}\leq1$ for $u\geq u_*$. In this region we obtain
\begin{align*}
    u^2\chi^{-1}\sq\partial\bpartial\chi
       &\leq -A(\omega_g-\omega_t^{(2)})+(M_k+1)\omega_g
        = A\omega_t^{(2)}-\omega_g\leq A\omega_t^{(2)} .
\end{align*}
On $\{u\leq u_*\}\times[0,T]$, smoothness and positivity give $\omega_t^{(2)}\geq\delta_*\omega_g$ for some $\delta_*>0$ by compactness. Since $\Lambda_\beta\leq T^\beta+T$ and $u\geq1$, the same expansion gives $\chi^{-1}\sq\partial\bpartial\chi\leq\delta_*^{-1}(M_k+|E_t^\chi|_{g,\mathrm{op}})\,\omega_t^{(2)}$ there, with the error uniformly bounded as above. For $t>0$, (7) gives
\begin{align*}
    \partial_t\log\chi
       =-A u^{-2}\partial_t\Theta
       \leq \frac{A|\Theta|}{tu^2}+\frac{A M_{\mathrm{sum}}}{u}
       \leq A M_{\mathrm{sum}}\bigl(u^{-\beta}t^{\beta-1}+u^{-1}\bigr).
\end{align*}
Combining these bounds with $u\geq1$ and the estimates for $f$ and $\partial f$, we obtain
\begin{align}
    M_\chi^{-1}u^{-k}\leq\chi\leq M_\chi u^{-k},\qquad
    |\partial\chi|_g\leq M_\chi\chi/u,\nonumber\\
    \sq\partial\bpartial\chi\leq M_\chi\chi\,\omega_t^{(2)},\qquad
    \partial_t\chi\leq M_\chi(1+t^{\beta-1})\chi .
    \label{eq:uniqueness-weight}
\end{align}
Here $M_\chi\geq1$ depends only on $M_{\mathrm{sum}},\beta,C_u,k,T$ and $\delta_*$. It is independent of $\epsilon$ and of the cutoff parameter $N$ used below. The spatial estimates hold for $0\leq t\leq T$ and the time derivative estimate for $0<t\leq T$. The constant $\delta_*$ depends on the second flow, $\omega_g$, $u$, $u_*$ and $T$.

By (5)--(7), the locally finite sum $\Theta$ and hence $\chi$ are smooth in space at each fixed time and jointly continuous on $X\times[0,T]$, with continuous time derivatives on $X\times(0,T]$. The bound for $\Theta$ in (7) gives $\chi(\cdot,t)\to u^{-k}$ locally uniformly as $t\downarrow0$.

\textbf{Step 3.} A cutoff integral inequality.\par\nopagebreak[3]

(9) Take $p_N=p(u/N)$ for an integer $N\geq1$, with a fixed smooth $p\colon\R\to[0,1]$ equal to one on $(-\infty,1]$ and zero on $[2,\infty)$. Write $dV_t^{(2)}=(\omega_t^{(2)})^n/n!$ and define
\begin{align*}
    I_{N,\epsilon}(t)=\int_X z_\epsilon\,\chi\,p_N\,dV_t^{(2)} .
\end{align*}
By (8), the integrand and its time derivative are continuous on $\{u\leq2N\}\times[\tau,T]$ for every $0<\tau<T$. The fixed compact support of $p_N$ thus permits differentiation under the integral for $t>0$. We have
\begin{align*}
 \partial_t dV_t^{(2)}
 =\operatorname{tr}_{\omega_t^{(2)}}(\partial_t\omega_t^{(2)})\,dV_t^{(2)}
 =-R_t^{(2)}\,dV_t^{(2)} .
\end{align*}
As half the real Laplacian, $\Delta_t^{(2)}$ is formally self-adjoint for $dV_t^{(2)}$. We need only the compact support of $\chi p_N$ for integration by parts. Applying Step~1 (3) and transferring the Laplacian to $\chi p_N$, we obtain
\begin{align*}
    I_{N,\epsilon}'(t)
    &\leq\int_X\bigl[(\Delta_t^{(2)}z_\epsilon)\chi p_N
           +z_\epsilon p_N(\partial_t\chi-R_t^{(2)}\chi)\bigr]\,dV_t^{(2)}\\
    &=\int_X z_\epsilon\Bigl[
           \Delta_t^{(2)}(\chi p_N)+p_N(\partial_t\chi-R_t^{(2)}\chi)
                           \Bigr]\,dV_t^{(2)} \qquad(0<t\leq T).
\end{align*}

(10) At time $t$, the cutoff error in the Levi form is
\begin{align*}
    B_{N,t}&=\sq\partial\bpartial(\chi p_N)-p_N\sq\partial\bpartial\chi\\
       &=\chi\sq\partial\bpartial p_N+
        \sq\partial\chi\wedge\bpartial p_N+
        \sq\partial p_N\wedge\bpartial\chi .
\end{align*}
It is supported in $\{N\leq u\leq2N\}$. By Lemma~\ref{exhaustion},
$|\partial p_N|_g\leq C_p/N$ and $|\sq\partial\bpartial p_N|_{g,\mathrm{op}}\leq C_p/N^2$, where $C_p$ depends only on $C_u$ and $p$. On this shell, \eqref{eq:uniqueness-weight} gives $\chi\leq M_\chi N^{-k}$ and $|\partial\chi|_g\leq M_\chi^2N^{-k-1}$. Hence
\begin{align*}
    |B_{N,t}|_{g,\mathrm{op}}\leq M_{\mathrm{cut}}N^{-k-2},
    \qquad M_{\mathrm{cut}}=C_p(M_\chi+2M_\chi^2).
\end{align*}

(11) Choose a $g$-unitary frame $(e_a)_{a=1}^n$ diagonalizing $\omega_t^{(2)}$ at the point in question. The eigenvalues of $\omega_t^{(2)}$ relative to $\omega_g$ satisfy $0<\lambda_a\leq1$ and $dV_t^{(2)}=(\prod_a\lambda_a)dV_g$. For any real $(1,1)$-form $B$, write $B_{a\bar a}=-\sq B(e_a,\bar e_a)$. Then
\begin{align*}
    |\operatorname{tr}_{\omega_t^{(2)}}B|\,dV_t^{(2)}
      =\left|\sum_{a=1}^n B_{a\bar a}\prod_{d\ne a}\lambda_d\right|\,dV_g
      \leq n|B|_{g,\mathrm{op}}\,dV_g .
\end{align*}
For $n=1$ the empty product equals one. Thus the volume factor cancels each reciprocal eigenvalue in the trace, even where the second metric has no uniform lower bound. The shell $N\leq u\leq2N$ is contained in $B_g(o,c_0N)$ with $c_0=2C_u$ by Lemma~\ref{exhaustion}. The preceding inequality and \eqref{eq:uniqueness-positive-part-integral} give
\begin{align*}
    \int_X z_\epsilon\,|\operatorname{tr}_{\omega_t^{(2)}} B_{N,t}|\,dV_t^{(2)}
        &\leq n M_{\mathrm{cut}} N^{-k-2}
                \int_{B_g(o,c_0N)} z_\epsilon\,dV_g\\
        &\leq n M_{\mathrm{cut}} M_{2,T}c_0^{2n+1}N^{2n-1-k}.
\end{align*}
By (10),
\[
 \Delta_t^{(2)}(\chi p_N)
     =p_N\Delta_t^{(2)}\chi+\operatorname{tr}_{\omega_t^{(2)}} B_{N,t} .
\]
Taking the trace in \eqref{eq:uniqueness-weight} gives $\Delta_t^{(2)}\chi\leq n M_\chi\chi$. In (9) we use this and the bound for $\partial_t\chi$ and drop the nonpositive term involving $-R_t^{(2)}$. With
\[
 M_{\mathrm{main}}=(n+1)M_\chi,\qquad
 M_{\mathrm{err}}=n M_{\mathrm{cut}} M_{2,T}c_0^{2n+1},
\]
we obtain, uniformly in $N$ and $\epsilon$,
\begin{align}
    I_{N,\epsilon}'(t)
       \leq M_{\mathrm{main}}(1+t^{\beta-1})I_{N,\epsilon}(t)
                   +M_{\mathrm{err}}N^{2n-1-k}\qquad(0<t\leq T).
    \label{eq:uniqueness-integral-inequality}
\end{align}

\textbf{Step 4.} Gronwall comparison and equality.\par\nopagebreak[3]

(12) Fix $N$ and $\epsilon$. On the compact set $\{u\leq2N\}$, $z_\epsilon\to0$ and $\chi\to u^{-k}$ uniformly as $t\downarrow0$. Thus $I_{N,\epsilon}(t)\to0$ since $dV_t^{(2)}\leq dV_g$. We apply Gronwall's inequality to \eqref{eq:uniqueness-integral-inequality} on $[\tau,t]$ with $0<\tau<t\leq T$, obtaining
\begin{align*}
 I_{N,\epsilon}(t)
 &\leq\bigl(I_{N,\epsilon}(\tau)+(t-\tau)M_{\mathrm{err}}N^{2n-1-k}\bigr)
       \exp\left(M_{\mathrm{main}}\int_\tau^t(1+s^{\beta-1})\,ds\right).
\end{align*}
Since $\beta>0$, the integral is at most $T+T^\beta/\beta$, independently of $\tau$. By continuity of $I_{N,\epsilon}$ at zero, letting $\tau\downarrow0$ for fixed $N,\epsilon$ gives
\begin{align*}
    0\leq I_{N,\epsilon}(t)
      \leq T M_{\mathrm{err}}
            \exp\bigl(M_{\mathrm{main}}(T+T^\beta/\beta)\bigr)
            N^{2n-1-k}
      \qquad(0\leq t\leq T).
\end{align*}

(13) Fix $\epsilon>0$ and $t\in[0,T]$. For any compact set $D\subset X$, one has $p_N=1$ on $D$ for all large $N$. Since $z_\epsilon\chi\geq0$ and $\chi$ is independent of $N$, (12) and $2n-1-k<0$ give
\[
 0\leq\int_D z_\epsilon\chi\,dV_t^{(2)}
       \leq\liminf_{N\to\infty} I_{N,\epsilon}(t)=0 .
\]
Applying this to compact neighborhoods of every point and using the continuity of $z_\epsilon$ and strict positivity of the weight and volume density gives $z_\epsilon(\cdot,t)=0$. This holds for every $t\in[0,T]$. Finally $(w-\epsilon)_+\leq z_\epsilon$ for every $\epsilon>0$, so letting $\epsilon\downarrow0$ yields $U^{(1)}\leq U^{(2)}$.

(14) Interchange the two flows. By Step~1, $\widetilde w=U^{(2)}-U^{(1)}$ satisfies $\partial_t\widetilde w\leq\Delta_t^{(1)}\widetilde w$ and $\widetilde w_+\leq-U^{(1)}$. Construct the weight from $\omega_g-\omega_t^{(1)}$ and apply the same comparison with volume form $(\omega_t^{(1)})^n/n!$ and the constant $C_{1,T}$ in \eqref{eq:uniqueness-volume-average}. This gives $U^{(2)}\leq U^{(1)}$. Hence $U^{(1)}=U^{(2)}$ and \eqref{eq:uniqueness-normalized-potential} gives $\omega_t^{(1)}=\omega_t^{(2)}$ on $[0,T]$. Every positive time in $I$ belongs to such an interval, and equality at $t=0$ holds by hypothesis.
\eproof

\bremark The flow of Theorem~\ref{flow} is unique in the class of Proposition~\ref{kahler--Ricci-flow-uniqueness}. Steps~3 and~4 of the proof of Proposition~\ref{crf-local-limit} apply to every subsequence of the approximating triples converging smoothly on compact subsets of $X\times[0,\infty)$. Each limit satisfies the metric bound in \eqref{eq:crf-limit-equation}, the scalar curvature condition $\partial_t\rho=R_t\geq0$ and the ball estimate \eqref{eq:crf-limit-volume-average}. Thus all such limiting flows agree as forms on the fixed complex manifold $X$.
\eremark

\section{Applications of the K\"ahler--Ricci flow $h_t$}\label{section3}

\subsection{The holomorphic isometric de Rham decomposition at positive times}

\bproposition\label{positive-time-de-rham}
Let $(S,\omega_g,o,\psi)$ satisfy the hypotheses of Theorem~\ref{flow} with $X=S$, and assume that $S$ is simply connected. Let $h_t$ be a flow given by that theorem, with K\"ahler form $\omega_t$. Fix $t_0>0$. The following statements hold.

(1) There exist integers $k,r\geq0$, positive-dimensional K\"ahler manifolds $(S_i,\omega_{g_i})$ for $1\leq i\leq r$, and a biholomorphism
\begin{align}
    F_{t_0}\colon\C^k\times S_1\times\cdots\times S_r\longrightarrow S
\end{align}
such that
\begin{align}
    F_{t_0}^*\omega_{t_0}
    =\pi_0^*\omega_{\mathrm{Euc}}+\sum_{i=1}^r\pi_i^*\omega_{g_i},
    \qquad
    \dim_{\C}S=k+\sum_{i=1}^r\dim_{\C}S_i .
    \label{eq:positive-time-de-rham}
\end{align}
Here $\pi_0,\pi_1,\ldots,\pi_r$ are the factor projections, and
$\omega_{\mathrm{Euc}}=\sq\sum_{a=1}^k dz^a\wedge d\bar z^a$ is the standard flat K\"ahler form. We interpret $\C^0$ and an empty product as a point. All factors and their metrics refer to the chosen time $t_0$.

(2) Each $(S_i,\omega_{g_i})$ is simply connected, complete and noncompact. Its associated Riemannian metric $G_i$ is nonflat, and its real holonomy representation is irreducible. Moreover, $\HBSC(\omega_{g_i})\geq0$.

(3) For any factor inclusion $\jmath$ obtained by fixing a point in each of the other factors, $\iota=F_{t_0}\circ\jmath$ is a totally geodesic holomorphic isometric embedding. On each positive-dimensional factor, $\psi\circ\iota$ is smooth and strictly plurisubharmonic.
\eproposition

\bproof
\textbf{Step 1.} The real de Rham decomposition.\par\nopagebreak[3]

(1) Write $\widehat G=G_{t_0}$ for the ambient metric and $G_i$ for the Riemannian metric on the $i$-th nonflat factor. Since $\widehat G$ is complete by Theorem~\ref{flow}(1) and $S$ is simply connected, the global de Rham decomposition theorem~\cite[Section~7, Th\'eor\`eme~III]{deRham52} gives a Riemannian isometry
\begin{align*}
    F_{\R}\colon
      (\R^m,G_{\mathrm{flat}})\times(S_1,G_1)\times\cdots\times(S_r,G_r)
      \longrightarrow (S,\widehat G) .
\end{align*}
Here $G_{\mathrm{flat}}$ is the standard Euclidean metric on $\R^m$. Each $(S_i,G_i)$ is simply connected, complete and nonflat. Its holonomy group acts irreducibly on the real tangent space at any base point. If $\widehat G$ is irreducible and nonflat, we take $m=0$ and $r=1$. If $\widehat G$ is flat, completeness and simple connectivity give a Euclidean space and we take $r=0$.

(2) Let $J$ be the complex structure of $S$ and put $\widetilde J=F_{\R}^*J$. Since $h_{t_0}$ is K\"ahler, $\widetilde J$ is orthogonal and parallel for the product metric.

\textbf{Step 2.} Preservation of the factors by the complex structure.\par\nopagebreak[3]

(3) At $p=(p_0,\ldots,p_r)$ denote the real tangent spaces to the factor slices by $E_0(p)=T_{p_0}\R^m$ and $E_i(p)=T_{\R,p_i}S_i$ for $1\leq i\leq r$. For each such $i$, extend the action of $H_i=\operatorname{Hol}_{p_i}(G_i)$ by the identity on $E_i(p)^\perp$. By the product connection, this identifies $H_i$ with the subgroup of the product holonomy group realized by loops at $p$ varying only in $S_i$. By irreducibility, a nonzero fixed vector in $E_i(p)$ would force $H_i$ to act trivially on all of $E_i(p)$. Parallel transport of a basis from $p_i$ would then be path independent and give a global parallel frame, contradicting nonflatness. Thus the fixed subspace of $H_i$ in the product tangent space is exactly $E_i(p)^\perp$.

(4) Since $\widetilde J$ is parallel, $\widetilde J_p$ commutes with $H_i$ and preserves $E_i(p)^\perp$. By orthogonality it also preserves $E_i(p)$. This holds for each $i\geq1$, even when some factors are isometric. Thus $\widetilde J_p$ also preserves $E_0(p)=(\bigoplus_{i=1}^r E_i(p))^\perp$. Any vector fixed by the full holonomy group is fixed by each $H_i$, hence belongs to $E_0(p)$. The converse follows from triviality of Euclidean holonomy.

Fix $0\leq i\leq r$ and let $q=(q_0,\ldots,q_r)$ with $q_i=p_i$. The other factors are path connected, so we can join $p$ to $q$ by a piecewise smooth path with constant $i$-th coordinate. Along this path, parallel transport intertwines $\widetilde J_p$ and $\widetilde J_q$ and maps $E_i(p)$ to $E_i(q)$ by the identity under the product identification. Hence $\widetilde J_p|_{E_i(p)}$ depends only on $p_i$. We obtain $\widetilde J=J_{\mathrm{flat}}\oplus J_1\oplus\cdots\oplus J_r$. Restricting $\widetilde J$ to each factor slice gives a smooth orthogonal almost complex structure parallel for the factor connection.

\textbf{Step 3.} K\"ahler structures on the factors.\par\nopagebreak[3]

(5) For $1\leq i\leq r$, let $\nabla^{G_i}$ be the Levi--Civita connection of $G_i$. For real vector fields $a,b$ on $S_i$, the Nijenhuis tensor of $J_i$ is
\begin{align*}
    N_{J_i}(a,b)
    =[J_i a,J_i b]-J_i[J_i a,b]-J_i[a,J_i b]-[a,b].
\end{align*}
Substituting $[a,b]=\nabla^{G_i}_a b-\nabla^{G_i}_b a$ and using $\nabla^{G_i}J_i=0$ and $J_i^2=-\operatorname{id}$ gives $N_{J_i}=0$. Thus $J_i$ is integrable by the Newlander--Nirenberg theorem. Since $J_i$ is orthogonal, the complex bilinear extension of $G_i$ defines the Hermitian metric $g_i(V,W)=G_i(V,\bar W)$ for $V,W\in T_x^{1,0}S_i$. Its fundamental form $\omega_{g_i}=G_i(J_i\,\cdot,\cdot)$ is parallel and hence closed, since $\nabla^{G_i}$ is torsion free. Thus $g_i$ is K\"ahler.

(6) Since $J_{\mathrm{flat}}$ is parallel on $\R^m$, it is constant in Euclidean coordinates. For any unit vector $e$, the pair $(e,J_{\mathrm{flat}}e)$ is orthonormal and the orthogonal complement of its span is $J_{\mathrm{flat}}$-invariant. Iteration gives $m=2k$ and an orthonormal basis $(e_a,J_{\mathrm{flat}}e_a)_{a=1}^k$. Writing $z=(x^a+\sq y^a)_{a=1}^k$, define
\begin{align*}
    F_{\mathrm{flat}}\colon\C^k\longrightarrow(\R^{2k},J_{\mathrm{flat}}),\qquad
    F_{\mathrm{flat}}(z)=\sqrt{2}\sum_{a=1}^k(x^a e_a+y^a J_{\mathrm{flat}}e_a).
\end{align*}
Then $F_{\mathrm{flat}}(\sq z)=J_{\mathrm{flat}} F_{\mathrm{flat}}(z)$ and
\[
    F_{\mathrm{flat}}^*G_{\mathrm{flat}}=2\sum_{a=1}^k\bigl((dx^a)^2+(dy^a)^2\bigr),
\]
the real metric associated with $\omega_{\mathrm{Euc}}$ in our convention. Thus $F_{t_0}=F_{\R}\circ(F_{\mathrm{flat}}\times\operatorname{id})$, with the identity on the nonflat factors, is an isometry. Its differential intertwines the product complex structure with $J$, so $F_{t_0}$ and its inverse are holomorphic. Pulling back $\omega_{t_0}=\widehat G(J\,\cdot,\cdot)$ gives the product form in \eqref{eq:positive-time-de-rham}. The dimension formula follows by additivity.

\textbf{Step 4.} Curvature and strict plurisubharmonicity on the slices.\par\nopagebreak[3]

(7) Each factor inclusion $\jmath$ is holomorphic and isometric. The product connection restricts to the factor connection, so $\iota=F_{t_0}\circ\jmath$ is totally geodesic. For the embedding $\iota_i$ of $S_i$, the differential $d\iota_i$ intertwines parallel transport for $G_i$ along any piecewise smooth path with that for $\widehat G$ along its image. For nonzero $V,W\in T_x^{1,0}S_i$, we have
\begin{align*}
    \mathcal R_{G_i}(V,\bar V,W,\bar W)
    =\mathcal R_{\widehat G}
        (d\iota_i V,\overline{d\iota_i V},d\iota_i W,\overline{d\iota_i W})
    \geq0 .
\end{align*}
The complexified Gauss equation gives the equality because $\iota_i$ has vanishing second fundamental form. The inequality follows from Theorem~\ref{flow}(3) applied to $d\iota_i V$ and $d\iota_i W$. Dividing by $g_i(V,V)g_i(W,W)>0$ gives $\HBSC(\omega_{g_i})\geq0$.

(8) The flow leaves $J$ fixed, so the initial inequality $\sq\partial\bpartial\psi>0$ still holds on $S$. For the slice embedding $\iota$ of any positive-dimensional factor, holomorphicity gives
\begin{align*}
    \sq\partial\bpartial(\psi\circ\iota)
    =\iota^*(\sq\partial\bpartial\psi)>0 ,
\end{align*}
since $d\iota$ is injective. If a factor $S_i$ were compact, $\psi\circ\iota_i$ would attain a maximum. Its Levi form would be seminegative there, a contradiction. Hence each $S_i$ is noncompact.
\eproof

\bremark
Suppose that $(M,\omega)$ is a simply connected complete noncompact K\"ahler manifold with $\HBSC(\omega)\geq0$. Ni--Tam's splitting theorem~\cite[Theorem~4.2(i)]{NiTam03} gives the holomorphic isometry $\Phi\colon M\to K\times S$ in \eqref{eq:nitam-initial-product} for the initial metric. Here $K$ is compact, possibly a point, and $(S,\omega_g)$ is complete and noncompact. Both factors inherit nonnegative holomorphic bisectional curvature by restriction to the factor slices. If $K$ is a point, the curvature condition on $K$ is vacuous. Since $\pi_1(M)\cong\pi_1(K)\times\pi_1(S)$, both are simply connected.

If $\dim_{\C}K>0$, Mok's compact uniformization theorem~\cite[Main Theorem]{Mok88} applies to $K$ itself, since it is simply connected. Compactness rules out any nontrivial Euclidean factor. Thus $K$ is biholomorphic to a product of complex projective spaces and irreducible Hermitian symmetric spaces of compact type. Taking Fubini--Study forms on the projective factors and symmetric K\"ahler forms on the remaining factors gives a symmetric metric on this product. The induced form $\omega_K$ in \eqref{eq:nitam-initial-product} need not be symmetric.

Ni and Tam also give a smooth strictly plurisubharmonic function $\psi$ on $S$ with bounded gradient for the initial metric. Let $G$ be the Riemannian metric associated with $\omega_g$ and fix $o\in S$. Set $A_\psi=\sup_S|d\psi|_G<\infty$ and $C_\psi=\max\{1,|\psi(o)|,A_\psi\}$. For $x\ne o$, integration along a unit-speed minimizing $G$-geodesic from $o$ to $x$ gives
\begin{align}
    \psi(x)\leq \psi(o)+A_\psi d_g(o,x)
       \leq C_\psi(1+d_g(o,x)) .
    \label{eq:nitam-weight-growth}
\end{align}
This also holds at $x=o$. Here $A_\psi$ depends only on $\psi$ and $G$, and $C_\psi$ also depends on $o$. Thus Theorem~\ref{flow} applies on $S$ with initial form $\omega_g$, and Proposition~\ref{positive-time-de-rham} applies at each $t_0>0$. The maximum principle in Step~4(8) uses the strict plurisubharmonicity of $\psi$ and requires no bound on its gradient with respect to $h_{t_0}$.
\eremark

\subsection{Parallel transport of zero bisectional curvature pairs}

\bproposition\label{zero-bisectional-parallel-transport}
Let $X$ be a connected complex manifold of dimension $n\geq1$, and let $h_t$ be a smooth family of K\"ahler metrics on $X$ for $t$ in an open interval $I\subset\R$. Let $G_t$ be the associated Riemannian metrics and let $\mathcal R_{G_t}$ be their $(0,4)$ curvature tensors. Suppose that the K\"ahler forms $\omega_t=\omega_{h_t}$ satisfy
\begin{align*}
    \partial_t\omega_t=-\Ric(\omega_t),\qquad \HBSC(\omega_t)\geq0
    \quad\text{on }X\times I .
\end{align*}
Fix $t_0\in I$. The following statements hold.

(1) Let $\gamma\colon[0,1]\to X$ be a piecewise smooth path. Write $P_s\colon T^{1,0}_{\gamma(0)}X\to T^{1,0}_{\gamma(s)}X$ for parallel transport along $\gamma|_{[0,s]}$ by the Chern connection of $h_{t_0}$, equivalently by the complexified Levi--Civita connection of $G_{t_0}$. For all $V,W\in T^{1,0}_{\gamma(0)}X$ and $s\in[0,1]$,
\begin{align}
 &\mathcal R_{G_{t_0}}(V,\bar V,W,\bar W)=0
 \nonumber\\
 &\quad\Longleftrightarrow\quad
 \mathcal R_{G_{t_0}}
     (P_s V,\overline{P_s V},P_s W,\overline{P_s W})=0 .
 \label{eq:zero-bisectional-parallel-transport}
\end{align}

(2) For each $x\in X$, the holonomy group of $h_{t_0}$ at $x$ preserves the set of ordered pairs $(V,W)$ of vectors in $T^{1,0}_xX$ with $\mathcal R_{G_{t_0}}(V,\bar V,W,\bar W)=0$ under its diagonal action.
\eproposition

For nonzero $V$ and $W$, parallel transport preserves the positive denominator $|V|_{h_{t_0}}^2|W|_{h_{t_0}}^2$ in the definition of holomorphic bisectional curvature. The curvature numerator in \eqref{eq:zero-bisectional-parallel-transport} is defined for all pairs and vanishes if either vector is zero. The proof requires neither completeness nor a global curvature bound.

\subsubsection{Curvature evolution in moving unitary frames}

\kh

Write $A_t=\Ric(\omega_t)$. We suppress the time variable in the components $h_{i\bar j}=(h_t)_{i\bar j}$, $A_{i\bar j}=R^{h_t}_{i\bar j}$ and $R_{i\bar j k\bar\ell}=R^{h_t}_{i\bar j k\bar\ell}$. The last components are those of $\mathcal R_{G_t}$ in the corresponding complex directions. In holomorphic coordinates $R_{i\bar j k}{}^p=-\partial_{\bar j}\Gamma^p_{ik}$, where $\Gamma^p_{ik}$ are the Chern connection coefficients of $h_t$.

Recall the self-adjoint endomorphism $A_t^\#$ from Section~\ref{section2}. In an $h_t$-unitary frame $(e_i)$ we have
\[
 h_t(A_t^\# V,W)=A_t^{\mathrm H}(V,W)=-\sq A_t(V,\bar W),\qquad
 A_t^\#e_i=\sum_p A_{i\bar p}e_p .
\]
For time-dependent $(1,0)$ vectors at a fixed spatial point define
\begin{align*}
    D_t V=\partial_t V-\tfrac12 A_t^\# V .
\end{align*}
Use the conjugate connection on $(0,1)$ vectors and the induced connection, also denoted by $D_t$, on tensors. At fixed $t$ write $\nabla=\nabla^{G_t}$. For a tensor $T$ we use the complex bilinear extension of the spatial Hessian
\[
  (\nabla^2 T)(U,Z)=\nabla_U(\nabla_Z T)-\nabla_{\nabla_U Z}T.
\]
In an $h_t$-unitary frame $(e_a)$ put
\begin{align*}
    L_+T=\sum_a(\nabla^2 T)(e_a,\bar e_a),\qquad
    L_-T=\sum_a(\nabla^2 T)(\bar e_a,e_a).
\end{align*}

\blemma\label{moving-unitary-curvature-evolution}
The time connection $D_t$ preserves $h_t$. The following tensor identity holds, with $Q_{\mathrm{curv}}$ expressed in any $h_t$-unitary frame.
\begin{align}
    D_t \mathcal R_{G_t}&=\tfrac12(L_++L_-)\mathcal R_{G_t}+Q_{\mathrm{curv}},
    \label{eq:moving-unitary-curvature-evolution}\\
    (Q_{\mathrm{curv}})_{i\bar j k\bar\ell}
    &=\sum_{a,b}\bigl(
       R_{i\bar j a\bar b}R_{b\bar a k\bar\ell}
       +R_{i\bar\ell a\bar b}R_{b\bar a k\bar j}
       -R_{i\bar a k\bar b}R_{a\bar j b\bar\ell}
       \bigr).
    \label{eq:bisectional-curvature-reaction-tensor}
\end{align}
Here $L_++L_-=\operatorname{tr}_{G_t}\nabla^2$. The K\"ahler symmetries determine $Q_{\mathrm{curv}}$ from the displayed components. In a $D_t$-parallel frame, $D_t$ acts by ordinary time differentiation of the components.
\elemma

\bproof
\textbf{Step 1.} Evolution in fixed holomorphic coordinates.\par\nopagebreak[3]

(1) In fixed holomorphic coordinates, use $\partial_t h_{a\bar q}=-A_{a\bar q}$ to differentiate the inverse metric identity. We obtain
\[
    \sum_q h^{p\bar q}h_{a\bar q}=\delta^p_a,\qquad \partial_t h^{p\bar q}=\sum_{a,b}h^{p\bar b}A_{a\bar b}h^{a\bar q}.
\]
Thus for $\Gamma^p_{ik}=\sum_q h^{p\bar q}\partial_i h_{k\bar q}$ we obtain
\begin{align*}
    \partial_t\Gamma^p_{ik}
      =\sum_q h^{p\bar q}\Bigl(\sum_a\Gamma^a_{ik}A_{a\bar q}-\partial_i A_{k\bar q}\Bigr)
      =-\sum_q h^{p\bar q}\nabla_i A_{k\bar q}.
\end{align*}

(2) The variation $\partial_t\Gamma$ is a tensor with only holomorphic indices, so its covariant derivative in the $\bar j$ direction is $\partial_{\bar j}$ in these coordinates. Metric compatibility therefore gives
\[
    \partial_t R_{i\bar j k}{}^p
    =-\partial_{\bar j}(\partial_t\Gamma^p_{ik})
    =\sum_q h^{p\bar q}\nabla_{\bar j}\nabla_i A_{k\bar q}.
\]
Differentiating $R_{i\bar j k\bar\ell}=\sum_p h_{p\bar\ell}R_{i\bar j k}{}^p$ and evaluating in a frame unitary at the given point and time yields
\begin{align}
    (\partial_t\mathcal R_{G_t})_{i\bar j k\bar\ell}
      =\nabla_{\bar j}\nabla_i A_{k\bar\ell}
          -\sum_p A_{p\bar\ell}R_{i\bar j k\bar p}.
    \label{eq:bisectional-curvature-fixed-frame}
\end{align}
Here $\partial_t\mathcal R_{G_t}$ is taken in fixed coordinates before evaluation in the frame. The last term comes from differentiating the metric used to lower the index.

\textbf{Step 2.} Commuting spatial derivatives.\par\nopagebreak[3]

(3) Fix a point and time and choose holomorphic normal coordinates there. By the K\"ahler differential Bianchi identities,
\[
    \nabla_i R_{a\bar a k\bar\ell}=\nabla_a R_{i\bar a k\bar\ell},\qquad
    \nabla_{\bar j}R_{i\bar a k\bar\ell}=\nabla_{\bar a}R_{i\bar j k\bar\ell}
\]
for each $a$. Since $\nabla$ commutes with the metric contraction defining $A_{k\bar\ell}$, we obtain
\begin{align*}
    \nabla_{\bar j}\nabla_i A_{k\bar\ell}
    &=\sum_a\nabla_{\bar j}\nabla_a R_{i\bar a k\bar\ell}\\
    &=\sum_a\nabla_a\nabla_{\bar j}R_{i\bar a k\bar\ell}
      +\sum_a[\nabla_{\bar j},\nabla_a]R_{i\bar a k\bar\ell}\\
    &=(L_+\mathcal R_{G_t})_{i\bar j k\bar\ell}
      +\sum_a[\nabla_{\bar j},\nabla_a]R_{i\bar a k\bar\ell}.
\end{align*}

(4) Write $e_a=\partial_a$ in these coordinates. The difference $[\nabla_{\bar j},\nabla_a]$ of the ordered Hessians acts on the four covariant slots as follows.
\begin{align}
 [\nabla_{\bar j},\nabla_a]R_{i\bar b k\bar\ell}
 &=\sum_p\bigl(
 R_{a\bar j i\bar p}R_{p\bar b k\bar\ell}
 +R_{a\bar j k\bar p}R_{i\bar b p\bar\ell}\nonumber\\
 &\hspace{3.7em}
 -R_{a\bar j p\bar b}R_{i\bar p k\bar\ell}
 -R_{a\bar j p\bar\ell}R_{i\bar b k\bar p}\bigr).
 \label{eq:bisectional-curvature-commutator}
\end{align}
Indeed, on $(1,0)$ vectors $[\nabla_a,\nabla_{\bar j}]e_i=\operatorname{Rm}_{G_t}(e_a,\bar e_j)e_i=\sum_p R_{a\bar j i\bar p}e_p$. Reversing the commutator and applying the dual action gives the first two signs in \eqref{eq:bisectional-curvature-commutator}. On $(0,1)$ vectors, $[\nabla_{\bar j},\nabla_a]\bar e_b=\operatorname{Rm}_{G_t}(\bar e_j,e_a)\bar e_b=\sum_p R_{a\bar j p\bar b}\bar e_p$ follows by complex conjugation and the curvature symmetries. Its dual action gives the last two signs.

(5) Set $b=a$ in \eqref{eq:bisectional-curvature-commutator} and sum over $a$. The third term gives $-\sum_p A_{p\bar j}R_{i\bar p k\bar\ell}$ since $\sum_a R_{a\bar j p\bar a}=A_{p\bar j}$. In the first term, exchange the two holomorphic indices of $R_{a\bar j i\bar p}$ to obtain $R_{i\bar j a\bar p}R_{p\bar a k\bar\ell}$. The second term can be written as $R_{i\bar\ell p\bar a}R_{a\bar p k\bar j}$ by exchanging the two antiholomorphic indices in each factor. The last term is $-R_{i\bar a k\bar p}R_{a\bar j p\bar\ell}$. Summing these three terms gives $Q_{\mathrm{curv}}$.

For a covariant $4$-tensor $T$, insert $A_t^\#$ in each holomorphic argument and $\overline{A_t^\#}$ in each antiholomorphic argument. The respective sums in this unitary frame are
\begin{align*}
    (\mathcal A_{\mathrm{hol}}T)_{i\bar j k\bar\ell}
      &=\sum_p\bigl(A_{i\bar p}T_{p\bar j k\bar\ell}
                   +A_{k\bar p}T_{i\bar j p\bar\ell}\bigr),\\
    (\mathcal A_{\mathrm{anti}}T)_{i\bar j k\bar\ell}
      &=\sum_p\bigl(A_{p\bar j}T_{i\bar p k\bar\ell}
                   +A_{p\bar\ell}T_{i\bar j k\bar p}\bigr).
\end{align*}
The contracted third term in \eqref{eq:bisectional-curvature-commutator} and the last term in \eqref{eq:bisectional-curvature-fixed-frame} sum to $-\mathcal A_{\mathrm{anti}}\mathcal R_{G_t}$. Hence on these components
\begin{align*}
    \partial_t\mathcal R_{G_t}=L_+\mathcal R_{G_t}+Q_{\mathrm{curv}}-\mathcal A_{\mathrm{anti}}\mathcal R_{G_t}.
\end{align*}
For the other contraction of \eqref{eq:bisectional-curvature-commutator}, keep all four tensor slots fixed and sum $[\nabla_{\bar a},\nabla_a]$ over $a$. Since $\sum_a R_{a\bar a i\bar p}=A_{i\bar p}$, the first two terms give the holomorphic action and the last two give the negative of the antiholomorphic action. Hence
\begin{align*}
    (L_--L_+)\mathcal R_{G_t}=\mathcal A_{\mathrm{hol}}\mathcal R_{G_t}-\mathcal A_{\mathrm{anti}}\mathcal R_{G_t} .
\end{align*}

\textbf{Step 3.} Evolution in a moving unitary frame.\par\nopagebreak[3]

(6) If $D_t V=D_t W=0$, then
\begin{align*}
    \partial_t[h_t(V,W)]
    =-A_t^{\mathrm H}(V,W)+\tfrac12h_t(A_t^\# V,W)
                         +\tfrac12h_t(V,A_t^\# W)=0 .
\end{align*}
At fixed $x$, solving $\partial_t e_i=\tfrac12 A_t^\#e_i$ from a unitary basis at any time in $I$ gives a $D_t$-parallel unitary frame. Thus
\[
  \frac{d}{dt}\bigl[\mathcal R_{G_t}(e_i,\bar e_j,e_k,\bar e_\ell)\bigr]
    =(D_t\mathcal R_{G_t})(e_i,\bar e_j,e_k,\bar e_\ell).
\]
By the product rule and Step~2,
\begin{align*}
    D_t\mathcal R_{G_t}
      &=\partial_t\mathcal R_{G_t}
        +\tfrac12(\mathcal A_{\mathrm{hol}}+\mathcal A_{\mathrm{anti}})\mathcal R_{G_t}\\
      &=L_+\mathcal R_{G_t}+Q_{\mathrm{curv}}
        +\tfrac12(L_--L_+)\mathcal R_{G_t}.
\end{align*}
This proves \eqref{eq:moving-unitary-curvature-evolution} on the displayed types of arguments. Since both connections preserve type, the K\"ahler symmetries give the full tensor identity.

(7) For a $G_t$-orthonormal frame $(E_a,JE_a)_{a=1}^n$, put $e_a=(E_a-\sq JE_a)/\sqrt{2}$. These vectors form an $h_t$-unitary frame. Complex bilinearity gives
\[
 (\nabla^2T)(e_a,\bar e_a)+(\nabla^2T)(\bar e_a,e_a)
 =(\nabla^2T)(E_a,E_a)+(\nabla^2T)(JE_a,JE_a).
\]
The mixed terms cancel. Summing over $a$ gives $L_++L_-=\operatorname{tr}_{G_t}\nabla^2$, so \eqref{eq:moving-unitary-curvature-evolution} uses half the real trace. For the three quadratic terms on an orthonormal pair, compare \cite[equation~(2.1)]{GuZhang10}. The derivation here uses only the local flow equation.
\eproof

\subsubsection{The curvature reaction on the bundle of tangent-vector pairs}

\kh

Let $\pi\colon\mathcal P\to I\times X$ be the vector bundle whose fiber at $(t,x)$ is $T^{1,0}_xX\oplus T^{1,0}_xX$. Define
\begin{align*}
    f(t,x,V,W)=\mathcal R_{G_t}(V,\bar V,W,\bar W) .
\end{align*}
The smooth function $f$ is nonnegative by hypothesis. At $z=(t,x,V,W)$ let $D^2_{\mathrm{vert}}f(z)$ denote the ordinary Hessian of the restriction of $f$ to the fiber, viewed as a real vector space. Identify the vertical tangent space at $z$ with this fiber by translation. For $\zeta=(\xi,\eta)$ use the norm $\|\zeta\|_t^2=|\xi|_{h_t}^2+|\eta|_{h_t}^2$ and set
\begin{align}
    \delta(z)=\max\left\{0,-\tfrac12
      \min_{\|\zeta\|_t=1}D^2_{\mathrm{vert}}f(z)(\zeta,\zeta)\right\}.
    \label{eq:pair-vertical-hessian-defect}
\end{align}

For a real spatial vector field $E$ let $\widetilde E$ denote its horizontal lift to $\mathcal P$ at fixed time, using simultaneous parallel transport of the two vectors by the Levi--Civita connection of $G_t$. This connection preserves $T^{1,0}X$. Let $\mathcal T$ be the horizontal lift of $\partial_t$ obtained by using $D_t$ to transport the two vectors at fixed $x$. Thus along a time lift $\partial_t V=\tfrac12 A_t^\# V$ and $\partial_t W=\tfrac12 A_t^\# W$. For a local $G_t$-orthonormal real frame $(E_\alpha)_{\alpha=1}^{2n}$, chosen smoothly in $x,t$, define
\begin{align}
    \Delta_{\mathrm{hor}} f
       =\tfrac12\sum_{\alpha=1}^{2n}
        \bigl(\widetilde E_\alpha(\widetilde E_\alpha f)
                 -\widetilde{\nabla_{E_\alpha}E_\alpha}\,f\bigr).
    \label{eq:pair-horizontal-laplacian}
\end{align}

\blemma\label{pair-curvature-reaction-estimate}
In this notation the following statements hold.

(1) The function $f$ satisfies
\begin{align}
    (\mathcal T-\Delta_{\mathrm{hor}})f
        =Q_{\mathrm{curv}}(V,\bar V,W,\bar W).
    \label{eq:pair-horizontal-evolution}
\end{align}

(2) At $z=(t,x,V,W)$ define Hermitian forms $B_1,B_2$ and a complex bilinear form $\mathcal C$ on $T^{1,0}_xX$ by
\begin{align*}
    B_1(\xi,\eta)&=\mathcal R_{G_t}(\xi,\bar\eta,W,\bar W),\qquad
    B_2(\xi,\eta)=\mathcal R_{G_t}(V,\bar V,\xi,\bar\eta),\\
    \mathcal C(\xi,\eta)&=\mathcal R_{G_t}(\xi,\bar V,\eta,\bar W).
\end{align*}
For a Hermitian form $B$, define $B^\#$ by $h_t(B^\#\xi,\eta)=B(\xi,\eta)$ and put $\operatorname{tr}_{h_t}B=\operatorname{tr}(B^\#)$. With $\delta=\delta(z)$ we have
\begin{align}
    Q_{\mathrm{curv}}(V,\bar V,W,\bar W)
       \geq -\delta\,\operatorname{tr}_{h_t}(B_1+B_2)-n\delta^2 .
    \label{eq:pair-reaction-pointwise}
\end{align}
For every compact set $\mathcal K\subset\mathcal P$ there exists $K_{\mathrm{reac},\mathcal K}\geq0$ such that
\begin{align}
    Q_{\mathrm{curv}}(V,\bar V,W,\bar W)\geq-K_{\mathrm{reac},\mathcal K}\delta
        \quad\text{on }\mathcal K .
    \label{eq:pair-reaction-compact}
\end{align}
The constant depends only on $n$, a bound for the Hilbert--Schmidt norm $|\mathcal R_{G_t}|_{h_t}$ of the Chern curvature components over the projection of $\mathcal K$ to $I\times X$, and a bound for $|V|_{h_t}^2+|W|_{h_t}^2$ on $\mathcal K$.
\elemma

\bproof
\textbf{Step 1.} Horizontal differentiation of the bisectional expression.\par\nopagebreak[3]

(1) All four curvature arguments in the definition of $f$ are parallel along the horizontal lift of a spatial curve. Thus $\widetilde E f=(\nabla_E \mathcal R_{G_t})(V,\bar V,W,\bar W)$. A second differentiation and the subtraction of $\widetilde{\nabla_E E}f$ give $(\nabla^2\mathcal R_{G_t})(E,E)$ evaluated on the same arguments. Taking half the real trace as in \eqref{eq:pair-horizontal-laplacian} and using Lemma~\ref{moving-unitary-curvature-evolution} gives
\[
 \Delta_{\mathrm{hor}} f
   =\tfrac12\bigl((L_++L_-)\mathcal R_{G_t}\bigr)(V,\bar V,W,\bar W).
\]

(2) Likewise $\mathcal T f=(D_t \mathcal R_{G_t})(V,\bar V,W,\bar W)$. Equation~\eqref{eq:moving-unitary-curvature-evolution} now gives \eqref{eq:pair-horizontal-evolution}.

\textbf{Step 2.} The three curvature contractions.\par\nopagebreak[3]

(3) The forms $B_1,B_2$ are semipositive by $\HBSC(\omega_t)\geq0$, and $\mathcal C$ is symmetric by the K\"ahler symmetry in the two holomorphic slots. In an $h_t$-unitary frame $(e_a)$, the three terms of \eqref{eq:bisectional-curvature-reaction-tensor} give
\begin{align}
    Q_{\mathrm{curv}}(V,\bar V,W,\bar W)
    =\operatorname{tr}(B_1^\# B_2^\#)
              +\sum_{a,b}|\mathcal R_{G_t}(V,\bar W,e_a,\bar e_b)|^2-\|\mathcal C\|_{\mathrm{HS}}^2 ,
    \label{eq:pair-reaction-decomposition}
\end{align}
where $\|\mathcal C\|_{\mathrm{HS}}^2=\sum_{a,b}|\mathcal C(e_a,e_b)|^2$.

(4) Indeed, the first contraction is $\sum_{a,b}B_2(e_a,e_b)B_1(e_b,e_a)=\operatorname{tr}(B_1^\# B_2^\#)$. For the second and third contractions in \eqref{eq:bisectional-curvature-reaction-tensor} we use the respective identities
\begin{align*}
 \mathcal R_{G_t}(e_b,\bar e_a,W,\bar V)
    &=\overline{\mathcal R_{G_t}(V,\bar W,e_a,\bar e_b)},\\
 \mathcal R_{G_t}(V,\bar e_a,W,\bar e_b)
    &=\overline{\mathcal C(e_a,e_b)},
\end{align*}
by the Hermitian and pair symmetries of the curvature tensor.

\textbf{Step 3.} A lower bound in terms of the vertical Hessian.\par\nopagebreak[3]

(5) For any $\xi,\eta\in T^{1,0}_xX$, the coefficient of $s^2$ in $f(t,x,V+s\xi,W+s\eta)$ for real $s$ is
\begin{align*}
    B_1(\xi,\xi)+B_2(\eta,\eta)
        +2\operatorname{Re}\bigl(\mathcal C(\xi,\eta)+\mathcal R_{G_t}(\xi,\bar V,W,\bar\eta)\bigr).
\end{align*}
This coefficient equals $\tfrac12 D^2_{\mathrm{vert}} f(z)(\zeta,\zeta)$ for $\zeta=(\xi,\eta)$. By \eqref{eq:pair-vertical-hessian-defect} it is bounded below by $-\delta\|\zeta\|_t^2$.

(6) Add $\delta\|\zeta\|_t^2$ and replace $(\xi,\eta)$ by $(e^{\sq\theta}\xi,e^{-\sq\theta}\eta)$. Bilinearity leaves $\mathcal C(\xi,\eta)$ unchanged. The mixed term $\mathcal R_{G_t}(\xi,\bar V,W,\bar\eta)$ acquires the factor $e^{2\sq\theta}$, so its real part has zero average. Averaging with respect to $d\theta/(2\pi)$ over $[0,2\pi]$ gives
\begin{align}
    (B_1+\delta \,h_t)(\xi,\xi)+(B_2+\delta \,h_t)(\eta,\eta)
                       +2\operatorname{Re}\mathcal C(\xi,\eta)\geq0 .
    \label{eq:pair-reaction-phase-average}
\end{align}

(7) For $\ell=1,2$ put $B_{\ell,\varepsilon}=B_\ell+(\delta+\varepsilon)h_t$ with $\varepsilon>0$. This adds $\varepsilon\|(\xi,\eta)\|_t^2$ to the left side of \eqref{eq:pair-reaction-phase-average}. Fix an $h_t$-unitary eigenbasis $(e_i)$ of $B_1^\#$ with eigenvalues $\lambda_i\geq0$. Then $B_{1,\varepsilon}^\# e_i=a_i e_i$ for $a_i=\lambda_i+\delta+\varepsilon>0$. We need no diagonalization of $B_2^\#$. Set $\mathcal C_{ij}=\mathcal C(e_i,e_j)$. For $\eta=e_j$ the terms involving $\xi=\sum_i\xi^i e_i$ are
\[
 \sum_i\left(a_i|\xi^i|^2+2\operatorname{Re}(\mathcal C_{ij}\xi^i)\right)
 =\sum_i a_i\left|\xi^i+\frac{\overline{\mathcal C_{ij}}}{a_i}\right|^2
  -\sum_i\frac{|\mathcal C_{ij}|^2}{a_i}.
\]
Taking $\xi^i=-\overline{\mathcal C_{ij}}/a_i$ for every $i$ gives
\begin{align*}
    B_{2,\varepsilon}(e_j,e_j)\geq\sum_i\frac{|\mathcal C_{ij}|^2}{a_i}.
\end{align*}
Multiply by $a_j$ and sum over $j$. Since $\mathcal C_{ij}=\mathcal C_{ji}$, pairing the two terms for each $i<j$ gives
\begin{align*}
    \operatorname{tr}(B_{1,\varepsilon}^\# B_{2,\varepsilon}^\#)
      &=\sum_j a_jB_{2,\varepsilon}(e_j,e_j)
      \geq\sum_{i,j}\frac{a_j}{a_i}|\mathcal C_{ij}|^2\\
      &=\|\mathcal C\|_{\mathrm{HS}}^2+
        \sum_{i<j}\frac{(a_i-a_j)^2}{a_i a_j}|\mathcal C_{ij}|^2
      \geq\|\mathcal C\|_{\mathrm{HS}}^2.
\end{align*}
Let $\varepsilon\downarrow0$ in the trace inequality. Since $B_{\ell,\varepsilon}^\#=B_\ell^\#+(\delta+\varepsilon)\operatorname{id}$, we get $\|\mathcal C\|_{\mathrm{HS}}^2\leq\operatorname{tr}(B_1^\#B_2^\#)+\delta\operatorname{tr}_{h_t}(B_1+B_2)+n\delta^2$. Now \eqref{eq:pair-reaction-decomposition} gives \eqref{eq:pair-reaction-pointwise}.

\textbf{Step 4.} A linear bound on compact sets.\par\nopagebreak[4]

(8) For nonempty compact $\mathcal K\subset\mathcal P$, put $M_{\mathrm{curv},\mathcal K}=\sup_{\pi(\mathcal K)}|\mathcal R_{G_t}|_{h_t}$ and $M_{\mathrm{pair},\mathcal K}=\sup_{\mathcal K}(|V|_{h_t}^2+|W|_{h_t}^2)$. At each $(t,x,V,W)\in\mathcal K$, Cauchy--Schwarz gives
\[
 |\mathcal R_{G_t}(V_1,\bar W_1,V_2,\bar W_2)|
 \leq M_{\mathrm{curv},\mathcal K}
       |V_1|_{h_t}|W_1|_{h_t}|V_2|_{h_t}|W_2|_{h_t}
\]
for all $V_j,W_j\in T_x^{1,0}X$. Thus $\operatorname{tr}_{h_t}(B_1+B_2)\leq n M_{\mathrm{curv},\mathcal K}M_{\mathrm{pair},\mathcal K}$.

(9) In the expansion of $\tfrac12 D^2_{\mathrm{vert}}f(z)$ in Step~3(5), the two Hermitian terms are nonnegative. For $\|(\xi,\eta)\|_t=1$ the absolute value of the sum of the cross terms is at most
\[
 4M_{\mathrm{curv},\mathcal K}|V|_{h_t}|W|_{h_t}|\xi|_{h_t}|\eta|_{h_t}
 \leq M_{\mathrm{curv},\mathcal K}M_{\mathrm{pair},\mathcal K},
\]
using $2ab\leq a^2+b^2$ for both pairs of norms. Hence $\delta\leq M_{\mathrm{curv},\mathcal K}M_{\mathrm{pair},\mathcal K}$. Factoring out $\delta$ in \eqref{eq:pair-reaction-pointwise} gives \eqref{eq:pair-reaction-compact} with $K_{\mathrm{reac},\mathcal K}=2n M_{\mathrm{curv},\mathcal K}M_{\mathrm{pair},\mathcal K}$.
\eproof

\subsubsection{The local strong maximum principle and invariance of the zero set}

\bproof[Proof of Proposition~\ref{zero-bisectional-parallel-transport}]

\kh

\textbf{Step 1.} Comparison of the coordinate and vertical Hessians.\par\nopagebreak[3]

(1) Use $t$, holomorphic coordinates on $X$ and the components of $V,W$ in the corresponding holomorphic frame. Taking real and imaginary parts gives a real chart in $\R^{1+6n}$. Fix an open set $\mathcal U$ compactly contained in this chart. Orthonormalizing the real coordinate frame for $G_t$ gives the smooth frame in \eqref{eq:pair-horizontal-laplacian} near the projection of $\overline{\mathcal U}$. Write $Df,D^2f$ for the Euclidean differential and Hessian in all variables. For $z\in\mathcal U$ put
\begin{align*}
    \mu(z)=\inf_{|\mathbf v|_{\mathrm{Euc}}\leq1}D^2 f(z)(\mathbf v,\mathbf v)\leq0 .
\end{align*}

(2) Taking $\mathbf v=0$ gives $\mu(z)\leq0$. Since the fiber coordinates are linear, $D^2 f$ restricts to $D^2_{\mathrm{vert}}f$ on vertical vectors. The least eigenvalue of $h_t$ in the holomorphic coordinate frame has a positive lower bound on the compact projection. Hence some $L_{\mathcal U}\geq1$ satisfies $|\zeta|_{\mathrm{Euc}}\leq L_{\mathcal U}\|\zeta\|_t$ for all vertical vectors over $\overline{\mathcal U}$. For $\|\zeta\|_t=1$, testing with $\zeta/L_{\mathcal U}$ gives $D^2_{\mathrm{vert}}f(z)(\zeta,\zeta)\geq L_{\mathcal U}^2\mu(z)$. Taking the minimum over the vertical unit sphere and using $\mu(z)\leq0$ in \eqref{eq:pair-vertical-hessian-defect} gives
\begin{align*}
    \delta(z)\leq -\tfrac12 L_{\mathcal U}^2\mu(z).
\end{align*}

\textbf{Step 2.} The local differential inequality.\par\nopagebreak[3]

(3) Let $\nabla^{\mathrm{Euc}}$ denote the flat connection in these coordinates and put $X_\alpha=\widetilde E_\alpha/\sqrt{2}$. Expanding each second derivative in \eqref{eq:pair-horizontal-laplacian} by $Z(Zf)=D^2 f(Z,Z)+Df(\nabla^{\mathrm{Euc}}_Z Z)$ gives
\begin{align*}
    \Delta_{\mathrm{hor}} f
        =\sum_\alpha D^2f(X_\alpha,X_\alpha)+Yf,\qquad
    Y=\tfrac12\sum_\alpha\bigl(
      \nabla^{\mathrm{Euc}}_{\widetilde E_\alpha}\widetilde E_\alpha
        -\widetilde{\nabla_{E_\alpha}E_\alpha}\bigr).
\end{align*}
Set $M_{\mathcal U}=\sup_{\overline{\mathcal U}}|\mathcal T-Y|_{\mathrm{Euc}}<\infty$. This bound depends only on $n$, the size of the fiber coordinates on $\overline{\mathcal U}$ and the following coefficient bounds on $\pi(\overline{\mathcal U})$. We use the supremum norms of the coefficients of $A_t^\#$, the spatial connection and the frame $(E_\alpha)$, together with those of the first spatial derivatives of the connection and frame coefficients.

(4) Using \eqref{eq:pair-horizontal-evolution} and \eqref{eq:pair-reaction-compact} from Lemma~\ref{pair-curvature-reaction-estimate} together with the bound on $\delta$, we obtain
\begin{align*}
    \sum_\alpha D^2 f(X_\alpha,X_\alpha)
    &=(\mathcal T-Y)f-Q_{\mathrm{curv}}(V,\bar V,W,\bar W)\\
    &\leq M_{\mathcal U}|Df|+K_{\mathrm{reac},\overline{\mathcal U}}\delta\\
    &\leq -\tfrac12K_{\mathrm{reac},\overline{\mathcal U}}L_{\mathcal U}^2
                            \mu+M_{\mathcal U}|Df|\\
    &\leq -K_{\mathcal U}\mu+K_{\mathcal U}|Df|+K_{\mathcal U}f,
\end{align*}
where $K_{\mathcal U}=1+\max\{\tfrac12 K_{\mathrm{reac},\overline{\mathcal U}}L_{\mathcal U}^2,M_{\mathcal U}\}$ is independent of the point of $\mathcal U$. The last inequality uses $\mu\leq0$ and $f\geq0$. The full gradient norm $|Df|$ controls the time derivative. No derivatives of $\delta$ or $\mu$ are used. The openness of $I$ ensures that the inequality holds in a full coordinate neighborhood of every point over $t_0$.

\textbf{Step 3.} Parallel transport of the zero set.\par\nopagebreak[3]

(5) We apply Brendle--Schoen's strong maximum principle~\cite[Proposition~4]{BrendleSchoen08} on $\mathcal U$. The fields $X_\alpha$ are smooth, $f$ is smooth and nonnegative, and Step~2 gives the required inequality with a single constant $K_{\mathcal U}>0$ and the infimum over the closed Euclidean unit ball. Thus $f$ vanishes along any smooth curve in $\mathcal U$ that starts at a zero of $f$ and whose tangent is a linear combination of the $X_\alpha$ with smooth coefficients along the curve.

(6) At $t=t_0$ the lift of $\gamma$ in \eqref{eq:zero-bisectional-parallel-transport} is
\begin{align*}
    s\longmapsto (t_0,\gamma(s),P_s V,P_s W).
\end{align*}
Subdivide at the break points of $\gamma$. By compactness of the lifted path, refine this subdivision so that each lifted segment lies in a single set $\mathcal U$ as above. Write $\dot\gamma(s)=\sum_\alpha a_\alpha(s)E_\alpha(t_0,\gamma(s))$ there. Since $P_sV,P_sW$ are parallel, the lifted tangent is $\sqrt{2}\sum_\alpha a_\alpha(s)X_\alpha$ at the lifted point, with smooth coefficients and zero time component. Applying (5) successively proves the forward implication in \eqref{eq:zero-bisectional-parallel-transport}. Conversely, for $s>0$ traverse $\gamma|_{[0,s]}$ backwards starting with $(P_s V,P_s W)$. The reverse transport is $P_s^{-1}$. Taking $s=1$ and letting $\gamma$ range over all piecewise smooth loops based at $x$ proves assertion (2) of the proposition.
\eproof

In the setting of Proposition~\ref{positive-time-de-rham}, fix $t_0>0$ and a factor embedding $\iota_i\colon S_i\hookrightarrow S$. Apply Proposition~\ref{zero-bisectional-parallel-transport} to the flow on $S\times(0,\infty)$ and the image under $\iota_i$ of a piecewise smooth path in $S_i$. At time $t_0$, $d\iota_i$ intertwines the two parallel transports and $\iota_i^*\mathcal R_{G_{t_0}}=\mathcal R_{G_i}$ by Step~4(7) of the proof of Proposition~\ref{positive-time-de-rham}. Hence \eqref{eq:zero-bisectional-parallel-transport} holds on $S_i$ with its factor metric $g_i$. This uses only the splitting at $t_0$ and requires no flow on the individual factors.

\subsection{Strictly positive bisectional curvature of the irreducible nonflat factors}

On each nonflat factor of Proposition~\ref{positive-time-de-rham}, we average the curvature tensor over the holonomy group to exclude zero bisectional curvature for pairs of nonzero vectors.

\bproposition\label{strictly-positive-bisectional-factors}
In the setting of Proposition~\ref{positive-time-de-rham}, fix $t_0>0$ and an irreducible nonflat factor $(S_i,\omega_{g_i})$ of $(S,\omega_{t_0})$. Write $d=\dim_{\C}S_i\geq1$ and let $G_i$ be the Riemannian metric associated with $g_i$. For $x\in S_i$, write $H_x$ for the holonomy group at $x$ of the Chern connection on $(T^{1,0}S_i,g_i)$. The following statements hold.

(1) For every $x\in S_i$, $H_x=\mathrm{U}(T_x^{1,0}S_i,g_i)$.

(2) The form $\omega_{g_i}$ has strictly positive holomorphic bisectional curvature. That is, for every $x\in S_i$ and all nonzero vectors $V,W\in T_x^{1,0}S_i$,
\begin{align}
    (\mathcal R_{G_i})_x(V,\bar V,W,\bar W)>0 .
    \label{eq:strict-bisectional-factor}
\end{align}
\eproposition

\bproof
\textbf{Step 1.} A point of positive complex scalar curvature.\par\nopagebreak[4]

(1) Write $A_i=\Ric(\omega_{g_i})$ and $s_i=R_{\omega_{g_i}}=\operatorname{tr}_{\omega_{g_i}}A_i=\tfrac12 R_{G_i}$. We show that $s_i(x)=0$ if and only if $(\mathcal R_{G_i})_x=0$. Fix $x\in S_i$. For $V\in T_x^{1,0}S_i$ and a $g_i$-unitary basis $(e_a)_{a=1}^d$ of this space, the Ricci contraction and its trace are
\begin{align*}
    -\sq A_i(V,\bar V)&=\sum_{a=1}^d
        \mathcal R_{G_i}(V,\bar V,e_a,\bar e_a),\\
    s_i(x)&=\sum_{a,b=1}^d \mathcal R_{G_i}(e_a,\bar e_a,e_b,\bar e_b).
\end{align*}
Each summand is nonnegative by Proposition~\ref{positive-time-de-rham}(2). Thus the Hermitian form $A_i^{\mathrm H}(V,W)=-\sq A_i(V,\bar W)$ is semipositive. Its $g_i$-eigenvalues at $x$ sum to $s_i(x)$. If $s_i(x)=0$, they all vanish, so $A_i|_x=0$. In this case every term in the first sum vanishes for every $V$ and every unitary basis. Taking $e_1=W/|W|_{g_i}$ for any nonzero $W$ gives $\mathcal R_{G_i}(V,\bar V,W,\bar W)=0$ by homogeneity.

(2) For an algebraic K\"ahler curvature tensor $T$ on $T_{\R,x}S_i$, use its complexification to define
\[
 P_T(\zeta)=T(\zeta,\bar\zeta,\zeta,\bar\zeta),\qquad
 \zeta=\sum_a\zeta^a e_a\in T_x^{1,0}S_i .
\]
Writing $T_{a\bar b c\bar q}=T(e_a,\bar e_b,e_c,\bar e_q)$, we have
\begin{align}
    T_{a\bar b c\bar q}
      =\frac14\left.
        \frac{\partial^4P_T}
        {\partial\zeta^a\,\partial\bar\zeta^b\,
         \partial\zeta^c\,\partial\bar\zeta^q}\right|_{\zeta=0}.
    \label{eq:kahler-curvature-polarization}
\end{align}
Indeed, the Wirtinger derivatives in the two holomorphic variables give a factor of two by symmetry in the holomorphic slots, and the two antiholomorphic derivatives give the same factor. If $a=c$ or $b=q$, the corresponding factor comes from differentiating a square. Thus $P_T$ determines all these components and hence $T$ by the K\"ahler curvature symmetries.

If $s_i(x)=0$, (1) gives $P_{(\mathcal R_{G_i})_x}\equiv0$, whence $(\mathcal R_{G_i})_x=0$. The converse follows by taking the double trace. Since $G_i$ is nonflat and $s_i\geq0$, we can fix $p\in S_i$ with $s_i(p)>0$.

\textbf{Step 2.} The full unitary holonomy group.\par\nopagebreak[4]

(3) Suppose that $G_i$ is locally symmetric. Then $\nabla^{G_i}\mathcal R_{G_i}=0$, so the real Ricci tensor is parallel. Raising one index with $G_i$ gives a parallel self-adjoint endomorphism. Each eigenspace at $p$ is invariant under the real holonomy group. By Proposition~\ref{positive-time-de-rham}(2) the real representation is irreducible, so there is only one eigenvalue $c_i$ at $p$. Parallel transport then gives $\Ric_{G_i}=c_i G_i$ everywhere. At the point $p$ in Step~1 we have
\[
 2d\,c_i=R_{G_i}(p)=2s_i(p)>0 .
\]
Since $c_i>0$ and $G_i$ is complete, the Bonnet--Myers theorem would make $S_i$ compact, contrary to Proposition~\ref{positive-time-de-rham}(2). Hence $G_i$ is not locally symmetric.

(4) Put $E=T_p^{1,0}S_i$ and $\mathcal U_p=\mathrm U(E,g_i)$. By our metric convention, $\tau_p(v)=\sqrt{2}\,v^{1,0}$ is a real-linear isometry from $(T_{\R,p}S_i,G_i)$ onto $(E,\operatorname{Re}g_i)$ with $\tau_p(J_i v)=\sq\,\tau_p(v)$. Since the complex structure $J_i$ is parallel, $\tau_p$ intertwines the two holonomy representations, giving $H_p=\tau_p\operatorname{Hol}_p(G_i)\tau_p^{-1}$. Simple connectivity of $S_i$ gives equality of full and restricted holonomy, so $H_p$ is connected. For $d\geq2$, real irreducibility and (3) imply that $H_p$ acts transitively on the unit sphere of $E$ by \cite[Theorem~9]{Simons62}.

Consider the determinant line $L_i=\bigwedge^d T^{1,0}S_i$. Each $U\in H_p$ acts on $(L_i)_p=\bigwedge^d E$ by multiplication by $\det_{\C}U$. This defines the character $\det_{\C}\colon H_p\to\mathrm U(1)$. The induced Chern connection has curvature $\Theta_i$. Since the holomorphic coordinate frame $\partial_1\wedge\cdots\wedge\partial_d$ of $L_i$ has squared norm $\det((g_i)_{a\bar b})$, we have
\begin{align*}
    \sq\Theta_i=-\sq\partial\bpartial\log\det((g_i)_{a\bar b})
             =\Ric(\omega_{g_i}).
\end{align*}
If the character were trivial, parallel transport of a nonzero element of $\bigwedge^d E$ would give a well-defined nowhere vanishing parallel section of $L_i$. This would force $\Theta_i=0$, contradicting $s_i(p)>0$.

(5) For $d=1$, $H_p$ is nontrivial and connected by (4), so $H_p=\mathcal U_p\cong\mathrm U(1)$. Suppose $d\geq2$. Let $\mathfrak h_p$ be the real Lie algebra of $H_p$. Its elements are skew-Hermitian, and the differential of $\det_{\C}$ at the identity is $B\mapsto\operatorname{tr}_{\C}B\in\sq\,\R$. If this differential vanished, $\det_{\C}(\exp B)=\exp(\operatorname{tr}_{\C}B)=1$ for all $B\in\mathfrak h_p$. The character would be trivial near the identity and hence on $H_p$ by connectedness, contrary to (4). Since the trace vanishes on commutators, $[\mathfrak h_p,\mathfrak h_p]\ne\mathfrak h_p$. Thus $\mathfrak h_p$ cannot be semisimple, excluding $\mathrm{SU}(d)$ and, for even $d$, the compact group $\mathrm{Sp}(d/2)$.

By (3), Berger's list~\cite[Chapter~III, Section~9, Th\'eor\`eme~3]{Berger55} applies to the irreducible restricted holonomy of $G_i$. In the positive definite case of real dimension $2d\geq4$, the only entry with nonsemisimple Lie algebra is $\mathrm U(1)\cdot\mathrm{SU}(d)$. Its real dimension is $1+(d^2-1)=d^2$ since the scalar circle meets $\mathrm{SU}(d)$ in a finite subgroup. Thus $\dim_{\R}H_p=\dim_{\R}\mathcal U_p$. The inclusion is a local diffeomorphism at the identity, so $H_p$ is open in the connected group $\mathcal U_p$. Hence $H_p=\mathcal U_p$.

For any $x\in S_i$, let $P_\gamma\colon E\to T_x^{1,0}S_i$ be parallel transport along a piecewise smooth path $\gamma$ from $p$ to $x$. Adjoining $\gamma$ and its reverse to based loops gives $H_x=P_\gamma H_p P_\gamma^{-1}$. Since $P_\gamma$ is unitary, this proves assertion (1) of the proposition.

\textbf{Step 3.} Strict positivity from Haar averaging.\par\nopagebreak[4]

(6) For each $U\in\mathcal U_p$, the real isometry $\widehat U=\tau_p^{-1}U\tau_p$ commutes with $J_i$. Its complexification acts by $U$ on $E$ and by $\bar U$ on $\bar E=T_p^{0,1}S_i$. Let $\mu_p$ be the Haar probability measure on $\mathcal U_p$. The average of the pullbacks of $(\mathcal R_{G_i})_p$ by $\widehat U$ is an algebraic K\"ahler curvature tensor $\widetilde{\mathcal R}_p$. For $V_1,W_1,V_2,W_2\in E$ we have
\begin{align*}
    \widetilde{\mathcal R}_p(V_1,\overline{W_1},V_2,\overline{W_2})
    &=\int_{\mathcal U_p}
      (\mathcal R_{G_i})_p(UV_1,\overline{UW_1},UV_2,\overline{UW_2})\,d\mu_p(U).
\end{align*}
Right invariance of $\mu_p$ makes $\widetilde{\mathcal R}_p$ invariant under $\mathcal U_p$. For every $g_i$-unitary basis $(e_a)$ of $E$, $(Ue_a)$ is also unitary, so
\[
 \sum_{a,b=1}^d\widetilde{\mathcal R}_p(e_a,\bar e_a,e_b,\bar e_b)
   =\int_{\mathcal U_p}s_i(p)\,d\mu_p(U)=s_i(p).
\]
Since $\mathcal U_p$ acts transitively on the unit sphere of $E$, $P_{\widetilde{\mathcal R}_p}$ has a constant value $\kappa_p$ there. We use transitivity only on single unit vectors. The diagonal action on pairs preserves their Hermitian inner product.

(7) By homogeneity,
$P_{\widetilde{\mathcal R}_p}(\zeta)=\kappa_p(\sum_{j=1}^d|\zeta^j|^2)^2$ in the unitary basis $(e_a)$. Applying \eqref{eq:kahler-curvature-polarization} to this polynomial gives
\[
 \widetilde{\mathcal R}_p(e_a,\bar e_b,e_c,\bar e_q)
    =\frac{\kappa_p}{2}\bigl(\delta_{ab}\delta_{cq}+\delta_{aq}\delta_{cb}\bigr).
\]
Setting $b=a$ and $q=c$ and summing over $a,c$ gives $s_i(p)=\tfrac{\kappa_p}{2}(d^2+d)$. Thus, using $g_i(W,V)=\overline{g_i(V,W)}$, we obtain
\begin{align}
    \widetilde{\mathcal R}_p(V,\bar V,W,\bar W)
      =\frac{s_i(p)}{d(d+1)}
       \bigl(|V|_{g_i}^2|W|_{g_i}^2+|g_i(V,W)|^2\bigr)>0
    \label{eq:factor-haar-bisectional-average}
\end{align}
for all nonzero $V,W\in E$, including linearly dependent pairs.

(8) Suppose a pair of nonzero vectors at $x\in S_i$ has zero bisectional curvature. Transport both along a piecewise smooth path to $p$, obtaining $V,W\in E\setminus\{0\}$. For the slice embedding $\iota_i$ of Proposition~\ref{positive-time-de-rham}(3), $d\iota_i$ intertwines parallel transport and $\iota_i^*\mathcal R_{G_{t_0}}=\mathcal R_{G_i}$. Proposition~\ref{zero-bisectional-parallel-transport}(1) along the image path in $S$ gives $(\mathcal R_{G_i})_p(V,\bar V,W,\bar W)=0$.

By Step~2 each $U\in\mathcal U_p$ is the holonomy of a piecewise smooth loop at $p$ in $S_i$. The holonomy $U_S$ of the image loop satisfies $U_S\circ(d\iota_i)_p=(d\iota_i)_p\circ U$. Applying Proposition~\ref{zero-bisectional-parallel-transport}(2) to $U_S$ and pulling back gives
\[
  (\mathcal R_{G_i})_p(UV,\overline{UV},UW,\overline{UW})=0
  \qquad (U\in\mathcal U_p).
\]
Integrating over $\mathcal U_p$ gives $\widetilde{\mathcal R}_p(V,\bar V,W,\bar W)=0$, contradicting \eqref{eq:factor-haar-bisectional-average}. Nonnegativity from Proposition~\ref{positive-time-de-rham}(2) now gives \eqref{eq:strict-bisectional-factor}.
\eproof

\section{Proofs of main results}\label{section4}

\subsection{The splitting theorem in the simply connected case}

\kh

We now prove Theorem~\ref{A}.

\btheorem ($=$ Theorem~\ref{A}). Suppose $(M^n,\omega)$ is a simply connected complete noncompact K\"{a}hler manifold such that $\HBSC(\omega)\ge 0$ everywhere on $M$. Then we have
\begin{align}
	(M,\omega)\cong (K,\omega_K)\times(\C^{\ell},\eta)
\end{align}
biholomorphically and isometrically, where \(K\) is either a point or a complex manifold biholomorphic to a simply connected compact Hermitian symmetric space, and $\ell=n-\dim_{\C}K\ge 1$ is some positive integer. The factor metrics $\omega_K$ and $\eta$ are complete K\"ahler metrics with nonnegative holomorphic bisectional curvature, i.e. $\HBSC(\omega_K)\ge 0$ on $K$ and $\HBSC(\eta)\ge 0$ on $\C^{\ell}$.
\etheorem

We first split the initial metric and run the flow on the noncompact factor $S$. We then use a single positive-time slice to construct a biholomorphism $S\to\C^\ell$ and transport the initial metric of $S$ by this map.

\subsubsection{The Ni--Tam splitting and the flow on the noncompact factor}

\kh

\textbf{Step 1.} The initial holomorphic isometric splitting.\par\nopagebreak[4]

(1) Under the hypotheses of Theorem~\ref{A}, choose the biholomorphism $\Phi\colon M\to K\times S$ given by the Ni--Tam splitting in Theorem~\ref{Ni-Tam-simply-connected}~\cite[Theorem~4.2(i) and Remark~4.1(a)]{NiTam03}. By \eqref{eq:nitam-initial-product},
\begin{align*}
    \omega=\Phi^*\bigl(\operatorname{pr}_K^*\omega_K
                       +\operatorname{pr}_S^*\omega_g\bigr).
\end{align*}
Here $\operatorname{pr}_K$ and $\operatorname{pr}_S$ are the factor projections. The induced K\"ahler forms are $\omega_K$ on $K$ and $\omega_g$ on $S$, with $g$ the corresponding Hermitian metric on $S$. Both factors are path connected as continuous images of $M$. Since $K$ is compact, possibly a point, $S$ is noncompact. A connected zero-dimensional manifold is a point, so $\ell:=\dim_{\C}S=n-\dim_{\C}K\geq1$.

(2) Fix $p_0\in M$ and write $\Phi(p_0)=(q_0,o)$. The maps $\operatorname{pr}_K\circ\Phi$ and $\operatorname{pr}_S\circ\Phi$ induce an isomorphism
\begin{align*}
    \pi_1(M,p_0)\cong\pi_1(K,q_0)\times\pi_1(S,o).
\end{align*}
Indeed, a based loop in the product is a pair of based loops, and a based homotopy is exactly a pair of based homotopies in the factors. Since the group on the left is trivial, both factors are simply connected.

(3) The product is complete because $\Phi$ is an isometry. On $K\times\{o\}$, the intrinsic distance agrees with the restriction of the product distance. Indeed, projection to $K$ does not increase the length of a piecewise smooth path, and lifting a path in $K$ to this slice preserves its length. The same holds for $\{q_0\}\times S$. Both slices are closed, so the induced metrics are complete.

(4) Let $G_M,G_K,G$ be the Riemannian metrics associated with $\omega,\omega_K,\omega_g$, respectively. At $p\in M$ with $\Phi(p)=(q,x)$, decompose the images of $V,W\in T^{1,0}_pM$ as $d\Phi_p V=(V_K,V_S)$ and $d\Phi_p W=(W_K,W_S)$. Since $\Phi$ is a holomorphic isometry and the product connection splits,
\[
\begin{aligned}
    (\mathcal R_{G_M})_p(V,\bar V,W,\bar W)
       &=(\mathcal R_{G_K})_q(V_K,\overline{V_K},W_K,\overline{W_K})\\
       &\quad+(\mathcal R_G)_x(V_S,\overline{V_S},W_S,\overline{W_S}).
\end{aligned}
\]
For any two nonzero $(1,0)$ vectors tangent to the same factor, take $V,W$ to be their preimages under $d\Phi_p$. The other summand vanishes, and $d\Phi_p$ preserves the denominator in the definition of bisectional curvature. Thus $\HBSC(\omega)\geq0$ implies $\HBSC(\omega_K)\geq0$ and $\HBSC(\omega_g)\geq0$. The assertion for $K$ is vacuous when $K$ is a point.

(5) If $\dim_{\C}K=0$, then $K$ is a point by connectedness. Otherwise Mok's compact uniformization theorem~\cite[Main Theorem]{Mok88} applies to $(K,\omega_K)$ by (1)--(4). The universal cover is $K$ itself, and compactness excludes any nontrivial Euclidean factor. Thus $K$ is biholomorphic to a product of complex projective spaces and irreducible Hermitian symmetric spaces of compact type. With Fubini--Study metrics on the projective factors and symmetric K\"ahler metrics on the others, this product is a simply connected compact Hermitian symmetric space. The splitting in (1) retains the induced form $\omega_K$, which need not be locally symmetric.

\textbf{Step 2.} The flow on the noncompact factor.\par\nopagebreak[4]

(6) For the same splitting, Ni and Tam also give a smooth strictly plurisubharmonic function $\psi\colon S\to\R$ with bounded gradient for the initial Riemannian metric $G$. Set
\begin{align*}
    A_\psi=\sup_S|d\psi|_{G}<\infty,\qquad
    C_\psi=\max\{1,|\psi(o)|,A_\psi\}.
\end{align*}
For $x\ne o$, Step~1(3) and Hopf--Rinow give a unit-speed minimizing $G$-geodesic $\gamma$ from $o$ to $x$. Integrating $|(\psi\circ\gamma)'|\leq A_\psi$ gives \eqref{eq:nitam-weight-growth}, namely
\begin{align*}
    \psi(x)\leq\psi(o)+A_\psi d_g(o,x)
                   \leq C_\psi(1+d_g(o,x)).
\end{align*}
This holds also at $o$. Here $A_\psi$ depends only on $(G,\psi)$ and $C_\psi$ only on $(G,\psi,o)$.

(7) By Step~1, $(S,\omega_g)$ is complete and noncompact of complex dimension $\ell\geq1$ with $\HBSC(\omega_g)\geq0$. By (6), $\sq\partial\bpartial\psi>0$ and $\psi$ has the required linear upper bound. Theorem~\ref{flow} applied to $(S,\omega_g,o,\psi)$ gives a smooth K\"ahler--Ricci flow $h_t$ on the fixed complex manifold $S$ with
\[
 \omega_0=\omega_g,\qquad \partial_t\omega_t=-\Ric(\omega_t),\qquad
 \HBSC(\omega_t)\geq0\quad(t\geq0).
\]
Here $\omega_t=\omega_{h_t}$, and each $h_t$ is complete.

(8) Fix $t_0>0$. By Step~1(2), $S$ is simply connected. Proposition~\ref{positive-time-de-rham} thus gives an isometric biholomorphism
\begin{align*}
    F_{t_0}\colon (\C^k,\omega_{\mathrm{Euc}})\times
      \prod_{i=1}^r(S_i,\omega_{g_i})\longrightarrow (S,\omega_{t_0})
\end{align*}
with the product form in \eqref{eq:positive-time-de-rham}. At time $t_0$, $k$ is the complex dimension of the flat factor and $r$ is the number of irreducible nonflat factors. We interpret $\C^0$ and an empty product as a point. For $1\leq i\leq r$, $(S_i,\omega_{g_i})$ is simply connected and complete, with $d_i=\dim_{\C}S_i\geq1$ and $\HBSC(\omega_{g_i})\geq0$. Its associated Riemannian metric $G_i$ is nonflat and its real holonomy representation is irreducible.

For each $i$, let $\jmath_i$ be a factor inclusion of $S_i$ obtained by fixing the other coordinates. By Proposition~\ref{positive-time-de-rham}(3), $\iota_i=F_{t_0}\circ\jmath_i$ is a totally geodesic holomorphic embedding with $\iota_i^*\omega_{t_0}=\omega_{g_i}$. Since the complex structure of $S$ is fixed and $d\iota_i$ is injective,
\begin{align*}
    \sq\partial\bpartial(\psi\circ\iota_i)
      =\iota_i^*(\sq\partial\bpartial\psi)>0.
\end{align*}
If $S_i$ were compact, $\psi\circ\iota_i$ would attain a maximum, where its Levi form would be seminegative. Hence each $S_i$ is noncompact.

\subsubsection{Uniformization of the noncompact factor}

\bproof[Completion of the proof of Theorem~\ref{A}]

\kh

\textbf{Step 3.} Uniformization of the irreducible nonflat factors.\par\nopagebreak[4]

(9) If $r\geq1$, Proposition~\ref{strictly-positive-bisectional-factors}(2) applies to every irreducible nonflat factor $(S_i,\omega_{g_i})$ in (8) and gives
\begin{align*}
    (\mathcal R_{G_i})_x(V,\bar V,W,\bar W)>0
    \qquad
    \text{for every }x\in S_i\text{ and }V,W\in T_x^{1,0}S_i\setminus\{0\}.
\end{align*}
Thus $\HBSC(\omega_{g_i})>0$. Proposition~\ref{strictly-positive-bisectional-factors} uses Proposition~\ref{zero-bisectional-parallel-transport} for the flow on $S$ over $(0,\infty)$ and requires the splitting only at $t_0$.

(10) By (8)--(9), each $S_i$ is noncompact of complex dimension $d_i\geq1$ and carries a smooth complete K\"ahler metric $g_i$ with pointwise strictly positive bisectional curvature. Theorem~\ref{positive-uniformization}~\cite[Theorem~1.1]{OpenAI26} gives a biholomorphism $\varphi_i\colon S_i\to\C^{d_i}$.

\textbf{Step 4.} The holomorphic isometry for the initial metric.\par\nopagebreak[4]

(11) By \eqref{eq:positive-time-de-rham}, $\ell=k+\sum_{i=1}^r d_i$. If $r=0$, take $\varphi=F_{t_0}^{-1}\colon S\to\C^\ell$, since $\ell=k$. For $r\geq1$, let $\Lambda\colon\C^k\times\prod_{i=1}^r\C^{d_i}\to\C^\ell$ be the complex-linear isomorphism that concatenates coordinates. Define
\begin{align*}
    \varphi
      =\Lambda\circ\bigl(\operatorname{id}_{\C^k}\times
          \varphi_1\times\cdots\times\varphi_r\bigr)\circ F_{t_0}^{-1}
      \colon S\longrightarrow\C^\ell .
\end{align*}
This map is biholomorphic, with inverse
\[
 \varphi^{-1}
   =F_{t_0}\circ\bigl(\operatorname{id}_{\C^k}\times
             \varphi_1^{-1}\times\cdots\times\varphi_r^{-1}\bigr)
                 \circ\Lambda^{-1}.
\]

(12) Consequently the map
\begin{align}
    F_M=(\operatorname{id}_K\times\varphi)\circ\Phi
        \colon M\longrightarrow K\times\C^\ell
    \label{eq:main-simply-connected-biholomorphism}
\end{align}
is biholomorphic, with inverse $\Phi^{-1}\circ(\operatorname{id}_K\times\varphi^{-1})$.

(13) In (8) the product form is $F_{t_0}^*\omega_{t_0}$. We transport the \emph{initial} form $\omega_g$ by $\varphi$ without assuming that $F_{t_0}^*\omega_g$ splits. Set
\begin{align*}
    \eta=(\varphi^{-1})^*\omega_g,\qquad \varphi^*\eta=\omega_g.
\end{align*}
The form $\eta$ is K\"ahler because $\varphi^{-1}$ is biholomorphic. Thus $\varphi\colon(S,\omega_g)\to(\C^\ell,\eta)$ is a holomorphic isometry. By Step~1(3)--(4), $\eta$ is complete and $\HBSC(\eta)\geq0$.

Denote the projections from $K\times\C^\ell$ by $\operatorname{pr}'_K$ and $\operatorname{pr}_{\C^\ell}$. Since $\operatorname{pr}'_K\circ F_M=\operatorname{pr}_K\circ\Phi$ and $\operatorname{pr}_{\C^\ell}\circ F_M=\varphi\circ\operatorname{pr}_S\circ\Phi$, we obtain
\begin{align*}
    F_M^*\bigl((\operatorname{pr}'_K)^*\omega_K+
               \operatorname{pr}_{\C^\ell}^*\eta\bigr)
       &=\Phi^*\bigl(\operatorname{pr}_K^*\omega_K+
                     \operatorname{pr}_S^*(\varphi^*\eta)\bigr)\\
       &=\Phi^*\bigl(\operatorname{pr}_K^*\omega_K+
                     \operatorname{pr}_S^*\omega_g\bigr)\\
       &=\omega,
\end{align*}
where the last equality is \eqref{eq:nitam-initial-product}. Thus $F_M$ is a holomorphic isometry for $\omega$. Together with Step~1 this proves Theorem~\ref{A}.
\eproof

\bproof[Proof of Remark~\ref{uniqueness}]

Fix $p\in M$. Recall that
\[
 \widehat{\{p\}}=
 \{x\in M\mid v(x)\leq v(p)\ \text{for all }v\in\operatorname{PSH}^{\infty}(M,\R)\}.
\]
Consider any biholomorphism $F\colon M\to K\times\C^\ell$ with $K$ compact and connected, as in \eqref{eq:main-simply-connected-biholomorphism}. Put $f=\operatorname{pr}_{\C^\ell}\circ F$ and $z_p=f(p)$. The slice $K_p:=f^{-1}(\{z_p\})=F^{-1}(K\times\{z_p\})$ is a compact connected complex submanifold of $M$.

(1) For $v\in\operatorname{PSH}^{\infty}(M,\R)$, the restriction $v|_{K_p}$ is plurisubharmonic and hence constant by the maximum principle. Thus $v(x)=v(p)$ for every $x\in K_p$, which gives $K_p\subseteq\widehat{\{p\}}$.

(2) Conversely, write $f=(f^1,\ldots,f^\ell)$. Since each $f^j$ is holomorphic, the smooth function $v_p(x)=\sum_{j=1}^{\ell}|f^j(x)-f^j(p)|^2$ satisfies
\[
 \sq\partial\bpartial v_p
   =\sq\sum_{j=1}^{\ell}df^j\wedge\overline{df^j}\geq0.
\]
Thus $v_p\in\operatorname{PSH}^{\infty}(M,\R)$. For $x\in\widehat{\{p\}}$ we have $0\leq v_p(x)\leq v_p(p)=0$, so $f(x)=z_p$. Hence $\widehat{\{p\}}=K_p$.

The map $q\mapsto F^{-1}(q,z_p)$ is a biholomorphism from $K$ onto $K_p$, with inverse $(\operatorname{pr}'_K\circ F)|_{K_p}$. Since $\widehat{\{p\}}$ depends only on $p$ and the complex structure of $M$, all such splittings give the same slice through $p$. Thus $K$ is unique up to biholomorphism.
\eproof

\subsection{Uniformization in the simply connected quasi-positive case}

\bcorollary (= Corollary~\ref{B}). Let $M^n$ be a simply connected complete noncompact K\"ahler manifold with quasi-positive holomorphic bisectional curvature. Then $M$ is biholomorphic to $\C^{n}$.
\ecorollary

\bproof[Proof of Corollary~\ref{B}]

\kh

\textbf{Step 1.} The holomorphic isometric splitting.\par\nopagebreak[4]

(1) Let $\omega$ be the given K\"ahler form on $M$. By quasi-positivity, $\HBSC(\omega)\geq0$ on $M$ and there exists a point $p\in M$ at which the holomorphic bisectional curvature is strictly positive for every pair of nonzero vectors in $T_p^{1,0}M$.

(2) Since $M$ is simply connected, complete and noncompact, (1) allows us to apply Theorem~\ref{A}. The map $F_M$ in \eqref{eq:main-simply-connected-biholomorphism} is a holomorphic isometry
\begin{align*}
    F_M\colon (M,\omega)\longrightarrow (K,\omega_K)\times(\C^\ell,\eta),
    \qquad \ell=n-\dim_{\C}K\geq1.
\end{align*}
Here $K$ is compact and connected. Write $F_M(p)=(q,z)$.

\textbf{Step 2.} Eliminating the compact factor.\par\nopagebreak[3]

(3) Suppose $\dim_{\C}K>0$. Since $\ell\geq1$, we can choose nonzero vectors $V_K\in T_q^{1,0}K$ and $W_{\C^\ell}\in T_z^{1,0}\C^\ell$. The complex-linear isomorphism $(dF_M)_p$ determines nonzero vectors $V,W\in T_p^{1,0}M$ by
\begin{align*}
    (dF_M)_p V=(V_K,0),\qquad (dF_M)_p W=(0,W_{\C^\ell}).
\end{align*}

(4) Let $G_M,G_K,G_\eta$ be the Riemannian metrics associated with $\omega,\omega_K,\eta$, respectively. Since $F_M$ is a holomorphic isometry and the Levi--Civita connection of the product splits,
\begin{align*}
    (\mathcal R_{G_M})_p(V,\bar V,W,\bar W)
       &=(\mathcal R_{G_K})_q(V_K,\overline{V_K},0,0)\\
       &\quad+(\mathcal R_{G_\eta})_z(0,0,W_{\C^\ell},\overline{W_{\C^\ell}})\\
       &=0.
\end{align*}
Thus the holomorphic bisectional curvature at $p$ in the directions $V,W$ vanishes, contradicting (1). Hence $\dim_{\C}K=0$, so $K$ is a point by connectedness. Thus $\ell=n$ and $\operatorname{pr}_{\C^\ell}\circ F_M$ is a biholomorphism from $M$ onto $\C^n$.
\eproof

\bremark
Step~2 also follows from the maximum principle. Under the hypotheses of Corollary~\ref{B}, Ni and Tam~\cite[Theorem~4.2(ii)]{NiTam03} provide a smooth strictly plurisubharmonic function $\psi_M\colon M\to\R$. Fix $z_0\in\C^\ell$ and let $\iota\colon K\to M$ be the holomorphic embedding $q\mapsto F_M^{-1}(q,z_0)$. If $\dim_{\C}K>0$, the injectivity of $d\iota$ gives
\begin{align*}
    \sq\partial\bpartial(\psi_M\circ\iota)
       =\iota^*(\sq\partial\bpartial\psi_M)>0.
\end{align*}
By the strong maximum principle, every real-valued plurisubharmonic function on a compact connected complex manifold is constant. Thus the Levi form of $\psi_M\circ\iota$ vanishes, a contradiction. Hence $K$ is a point and $\ell=n$.
\eremark

\subsection{The holomorphic fiber bundle theorem}

\kh

We now prove Theorem~\ref{C}.

\btheorem ($=$ Theorem~\ref{C}). Suppose $(M^n,\omega)$ is a complete noncompact K\"{a}hler manifold such that $\HBSC(\omega)\ge 0$ everywhere on $M$. Then there is a holomorphic fiber bundle
\begin{align}
	K\rightarrow M\overset{p}{\rightarrow}B
\end{align}
with the following properties.

(1) $K$ is either a point or a complex manifold biholomorphic to a simply connected compact Hermitian symmetric space.

(2) $B$ is a connected noncompact complex manifold.

(3) The map $p$ is proper and induces an isomorphism $p_*\colon\pi_1(M)\cong\pi_1(B)$.

(4) The universal cover $\widetilde{B}$ of $B$ is biholomorphic to $\C^{\ell}$, where $\ell=n-\dim_{\C}K\ge 1$.

(5) $B$ is a finite-dimensional $K(\pi_1(M),1)$ space of real dimension $2\ell$, and $\pi_1(M)$ is torsion-free.

(6) The manifolds $K$ and $B$ admit complete K\"ahler metrics with respective K\"ahler forms $\omega_K$ and $\omega_B$ satisfying $\HBSC(\omega_K)\geq0$ and $\HBSC(\omega_B)\geq0$.
For these K\"ahler forms, every $b\in B$ has an open neighborhood $U$ admitting a holomorphic local trivialization $\Phi_U\colon K\times U\to p^{-1}(U)$ with
\begin{align}
	p\circ \Phi_U =\operatorname{pr}_U,\quad \Phi_U^{*}(\omega|_{p^{-1}(U)})= \operatorname{pr}_{K}^{*}\omega_K+\operatorname{pr}_{U}^{*}(\omega_{B}|_U).
\end{align}
\etheorem

\kh

We split the universal cover, analyze the deck action on each factor and construct the bundle. We then use the topology of the base to prove torsion-freeness.

\subsubsection{The splitting of the universal cover}

\kh

\textbf{Step 1.} The universal cover and its factors.\par\nopagebreak[3]

(1) Let $(M^n,\omega)$ satisfy the hypotheses of Theorem~\ref{C}. As a connected manifold, $M$ is path connected, locally path connected and semilocally simply connected. Let $\pi\colon\widetilde M\to M$ be its universal cover. The group $\pi_1(M)$ is countable since every loop based at a vertex of a countable triangulation of $M$ is homotopic relative to that vertex to a finite edge loop. Hence each fiber of $\pi$ is countable, and the sheets over a countable basis of connected evenly covered coordinate neighborhoods form a countable basis of $\widetilde M$. Lifting holomorphic charts to these sheets gives $\widetilde M$ a complex structure for which $\pi$ is a local biholomorphism. Thus $\widetilde\omega=\pi^*\omega$ is K\"ahler, $\pi$ is a local holomorphic isometry and $\HBSC(\widetilde\omega)\geq0$.

To see completeness, project a geodesic in $\widetilde M$ to $M$ and extend the projected geodesic for all time. Lift this extension with the original initial point. Since $\pi$ is a local isometry, the lift is a geodesic. It agrees with the given geodesic by uniqueness of path lifting. Hence $\widetilde\omega$ is complete by Hopf--Rinow. Also, $\widetilde M$ is noncompact since it maps continuously onto the noncompact manifold $M$.

(2) The simply connected manifold $(\widetilde M,\widetilde\omega)$ therefore satisfies the hypotheses of Theorem~\ref{Ni-Tam-simply-connected}. Denote the holomorphic isometry in that theorem by $\widetilde\Phi\colon\widetilde M\to K\times S$, the projections from $K\times S$ by $P_K,P_S$ and the induced forms by $\omega_K,\omega_S$. Thus
\begin{align}
    \widetilde\omega
      =\widetilde\Phi^*\bigl(P_K^*\omega_K+P_S^*\omega_S\bigr),
    \label{eq:bundle-cover-product}
\end{align}
where both factors are simply connected and complete with nonnegative holomorphic bisectional curvature. As in Step~1(5) of the proof of Theorem~\ref{A}, $K$ is a point or is biholomorphic to a simply connected compact Hermitian symmetric space. If $K$ is a point, the curvature condition on $K$ is vacuous. The noncompact factor $S$ admits a smooth strictly plurisubharmonic function $\psi$ with bounded gradient for the metric associated with $\omega_S$.

(3) Applying Steps~2--4 of the proof of Theorem~\ref{A} to the splitting \eqref{eq:bundle-cover-product} gives a biholomorphism
\[
    \varphi\colon S\longrightarrow\C^\ell,\qquad
    \ell=\dim_{\C}S=n-\dim_{\C}K\geq1.
\]
We use $\varphi$ only in Step~4 below. The deck action and the local trivializations in Steps~2--3 are constructed directly from \eqref{eq:bundle-cover-product} and the properties in (2).

\subsubsection{The deck action on the factors}

\kh

\textbf{Step 2.} The action on the product factors.\par\nopagebreak[3]

(4) Set $\Pi=\pi\circ\widetilde\Phi^{-1}\colon K\times S\to M$ and $\Gamma=\operatorname{Deck}(\Pi)$. Thus $\Gamma$ acts on $K\times S$. The isomorphism from $\operatorname{Deck}(\pi)$ to $\Gamma$ sends $\widetilde\gamma$ to $\widetilde\Phi\circ\widetilde\gamma\circ\widetilde\Phi^{-1}$. We write $\gamma\delta=\gamma\circ\delta$ for $\gamma,\delta\in\Gamma$.

The fibers of $\Pi$ are precisely the $\Gamma$-orbits. Indeed, given $x,y$ in one fiber, simple connectivity of $K\times S$ gives a lift of $\Pi$ through itself sending $x$ to $y$. The lift sending $y$ to $x$ is its inverse by uniqueness of lifts. A deck transformation fixing a point agrees there with the identity lift and hence everywhere. Thus the action is free. Each $\gamma$ is holomorphic since $\Pi$ is a local biholomorphism. It preserves the product form since $\Pi\circ\gamma=\Pi$ and
\[
    \Pi^*\omega=P_K^*\omega_K+P_S^*\omega_S
\]
by \eqref{eq:bundle-cover-product}.

(5) For every compact $D_0\subset K\times S$, only finitely many $\gamma\in\Gamma$ satisfy $\gamma(D_0)\cap D_0\ne\varnothing$. Otherwise choose distinct $\gamma_j$ and points $x_j,y_j\in D_0$ with $y_j=\gamma_j(x_j)$. Pass to a subsequence with $x_j\to x$ and $y_j\to y$. Then $\Pi(x)=\Pi(y)$. Let $V_x,V_y$ be the sheets through $x,y$ over a connected evenly covered neighborhood of this common image. For all large $j$, we have $x_j\in V_x$ and $y_j\in V_y$. Since deck transformations permute the sheets, $\gamma_j(V_x)=V_y$ and
\[
    \gamma_j|_{V_x}=(\Pi|_{V_y})^{-1}\circ(\Pi|_{V_x}).
\]
Thus all these $\gamma_j$ agree on $V_x$ and hence everywhere by uniqueness of lifts, a contradiction.

(6) Fix $\gamma\in\Gamma$. For each $z\in S$ consider the holomorphic map
\[
 f_{\gamma,z}\colon K\longrightarrow S,\qquad
 k\longmapsto P_S(\gamma(k,z)).
\]
The function $\psi\circ f_{\gamma,z}$ is plurisubharmonic on the compact connected manifold $K$, hence constant by the maximum principle. Consequently
\[
 0=\sq\partial\bpartial(\psi\circ f_{\gamma,z})
   =f_{\gamma,z}^*(\sq\partial\bpartial\psi).
\]
Strict positivity of $\sq\partial\bpartial\psi$ on $S$ forces $df_{\gamma,z}=0$, so $f_{\gamma,z}$ is constant. Define $b_\gamma\colon S\to S$ by $b_\gamma(z)=f_{\gamma,z}(k)$ for any $k\in K$. Fixing $k$ shows that $b_\gamma$ is holomorphic. Since $P_S\circ\gamma=b_\gamma\circ P_S$, composition gives $b_{\gamma\delta}=b_\gamma\circ b_\delta$ and $b_{\gamma^{-1}}=b_\gamma^{-1}$. In particular, $\gamma$ maps $K\times\{z\}$ onto $K\times\{b_\gamma(z)\}$.

(7) By (6), $d\gamma$ maps the tangent spaces of the $K$-slices onto those of their images. Since $\gamma$ is an isometry, $d\gamma$ also preserves their orthogonal complements, which are the tangent spaces of the $S$-slices $\{k\}\times S$. Thus $d(P_K\circ\gamma)$ annihilates every vector tangent to an $S$-slice. Connectedness of $S$ implies that $P_K(\gamma(k,z))$ depends only on $k$. This defines a map $a_\gamma\colon K\to K$ such that
\begin{align}
    \gamma(k,z)=\bigl(a_\gamma(k),b_\gamma(z)\bigr).
    \label{eq:bundle-deck-action}
\end{align}
Restricting $\gamma$ and $\gamma^{-1}$ to the factor slices shows that $a_\gamma$ and $b_\gamma$ are holomorphic isometries for $\omega_K$ and $\omega_S$, respectively. By \eqref{eq:bundle-deck-action}, $a_{\gamma\delta}=a_\gamma\circ a_\delta$ as well. Set $\Gamma_S=\{b_\gamma\mid\gamma\in\Gamma\}$. For comparison, Ni and Tam~\cite[Lemma~5.1]{NiTam03} obtain a related factorization under the additional hypotheses that the Busemann function on $M$ is an exhaustion and that the universal cover has no Euclidean factor. Neither hypothesis is needed in (6)--(7).

(8) We claim that every holomorphic automorphism $a$ of $K$ has a fixed point. This is immediate if $K$ is a point. Suppose $d=\dim_{\C}K>0$. As in Step~1(5) of the proof of Theorem~\ref{A}, pull back the product of the standard symmetric K\"ahler forms on the irreducible factors of compact type to obtain a form $\omega_{\rm sym}$ on $K$.

Each standard metric has nonnegative sectional curvature by the curvature formula for compact symmetric spaces~\cite{Helgason01}. Its Ricci tensor is parallel by local symmetry and hence a constant multiple of the metric by irreducibility. This multiple is positive. Indeed, if it were zero, the sectional curvatures would all vanish since their sums in each unit direction vanish. The complete simply connected factor would then be Euclidean, contradicting compactness in positive dimension. Thus $\Ric(\omega_{\rm sym})>0$. We use $\omega_{\rm sym}$ only to prove vanishing. The deck transformations and local trivializations use the original factor metrics in \eqref{eq:bundle-cover-product}.

Write $\mathcal K_K=\bigwedge^d T^{*(1,0)}K$ for the canonical bundle of $K$. Let $h_{\rm ac}$ be the metric induced by $\omega_{\rm sym}$ on $\mathcal K_K^{-1}=\det T^{1,0}K$. In holomorphic coordinates, $|\partial_1\wedge\cdots\wedge\partial_d|_{h_{\rm ac}}^2=\det(g_{{\rm sym},i\bar j})$, where $g_{\rm sym}$ corresponds to $\omega_{\rm sym}$. Thus the first Chern form is
\[
    c_1(\mathcal K_K^{-1},h_{\rm ac})
       =-\frac{\sq}{2\pi}\partial\bpartial\log\det(g_{{\rm sym},i\bar j})
       =\frac{1}{2\pi}\Ric(\omega_{\rm sym})>0.
\]
Kodaira vanishing~\cite[Theorem~2]{Kodaira53} with this positive line bundle gives
\[
    H^j(K,\mathcal O_K)
    \cong H^j\bigl(K,\mathcal O_K(\mathcal K_K\otimes\mathcal K_K^{-1})\bigr)=0
    \qquad(1\leq j\leq d).
\]
Since $H^0(K,\mathcal O_K)=\C$ and $a^*$ fixes constants, the holomorphic Lefschetz number is
\begin{align*}
    \sum_{j=0}^{d}(-1)^j
        \operatorname{tr}\bigl(a^*|_{H^j(K,\mathcal O_K)}\bigr)=1.
\end{align*}
The pullback by $a$ commutes with $\bpartial$ on $(0,\bullet)$-forms and induces the displayed maps by the Dolbeault isomorphism. If $a$ had no fixed points, the simple fixed point hypothesis of the holomorphic Lefschetz formula~\cite[Theorem~A and Remark~(5)]{AtiyahBott67} would hold vacuously. The sum of the local contributions would be empty, contradicting the value $1$.

(9) If $b_\gamma(z)=z$, choose a fixed point $k$ of $a_\gamma$ by (8). Then $\gamma(k,z)=(k,z)$, so $\gamma=1$ by (4). Thus the action of $\Gamma$ on $S$ is free and $\gamma\mapsto b_\gamma$ identifies $\Gamma$ with $\Gamma_S$. For any compact $D\subset S$, the condition $b_\gamma(D)\cap D\ne\varnothing$ implies
\begin{align*}
    \gamma(K\times D)\cap(K\times D)\ne\varnothing .
\end{align*}
Since $K\times D$ is compact, (5) gives only finitely many such $\gamma$. Thus $\Gamma_S$ acts freely and properly discontinuously on $S$.

\subsubsection{The quotient and holomorphic local trivializations}

\kh

\textbf{Step 3.} The quotient and bundle structure.\par\nopagebreak[3]

(10) Set $B=S/\Gamma_S$ with the quotient topology and let $q\colon S\to B$ be the quotient map. For any open $V\subset S$, its saturation $q^{-1}(q(V))$ is the union of the open sets $b_\gamma(V)$. Hence $q$ is open. Given $z\in S$, take a compact neighborhood $D$ of $z$. There are only finitely many nonidentity transformations with $b_\gamma(D)\cap D\ne\varnothing$. For each of them, freeness gives $b_\gamma(z)\ne z$, so we can shrink an open neighborhood of $z$ in $D$ to make it disjoint from its image under that transformation. Choose a connected open neighborhood $V\subset D$ of $z$ satisfying these finitely many conditions. Then $V\cap b_\gamma(V)=\varnothing$ for every $\gamma\ne1$. In particular, $b_\gamma(V)$ and $b_\delta(V)$ are disjoint for $\gamma\ne\delta$, as is seen by applying $b_{\delta^{-1}}$. Since $q$ is open, $q|_V$ is a homeomorphism onto $q(V)$.

(11) The disjoint translates of $V$ in (10) exhaust $q^{-1}(q(V))$, and $q$ maps each of them homeomorphically onto $q(V)$. Thus $q$ is a topological covering. To verify the Hausdorff property, let $z,z'$ lie in distinct orbits and choose compact neighborhoods $D,D'$ of them. By proper discontinuity applied to $D\cup D'$, only finitely many transformations satisfy $b_\gamma(D)\cap D'\ne\varnothing$. For each of these transformations, $b_\gamma(z)\ne z'$. Shrinking neighborhoods $V\subset D$ and $V'\subset D'$ around the two points therefore gives $b_\gamma(V)\cap V'=\varnothing$ for every $\gamma$. It follows that $q(V)$ and $q(V')$ are disjoint. Since $q$ is open and surjective, the images of a countable basis of $S$ form a countable basis of $B$.

(12) Let $\sigma_i\colon U_i\to S$, $i=1,2$, be local inverse branches of the covering $q$. On any connected component $W$ of $U_1\cap U_2$ we have $\sigma_2=b_\gamma\circ\sigma_1$ for a unique $\gamma\in\Gamma$. Indeed, the orbit description and (9) give a unique such $\gamma$ at one point of $W$. The two maps then agree on $W$ by uniqueness of lifts of the inclusion $W\hookrightarrow B$.

Take the sets $V_i$ in (10) to be coordinate neighborhoods with holomorphic charts $\zeta_i$. For $U_i=q(V_i)$ and $\sigma_i=(q|_{V_i})^{-1}$, use $\zeta_i\circ\sigma_i$ as charts on $B$. The transition map on $(\zeta_1\circ\sigma_1)(W)$ is
\[
    (\zeta_2\circ\sigma_2)\circ(\zeta_1\circ\sigma_1)^{-1}
       =\zeta_2\circ b_\gamma\circ\zeta_1^{-1}
\]
and is holomorphic by (7). Thus $B$ is a complex manifold and $q$ is a holomorphic covering. Also, $B$ is connected as the image of $S$.

For each such branch $\sigma\colon U\to S$, set $\omega_B|_U=\sigma^*\omega_S$. These forms agree on overlaps because $b_\gamma^*\omega_S=\omega_S$. They define a K\"ahler form with $q^*\omega_B=\omega_S$, so $\HBSC(\omega_B)\geq0$. Given initial data for a geodesic in $B$, lift the initial point to $S$ and the initial velocity by the inverse of $dq$ there. The resulting geodesic in $S$ exists for all time. Its projection is a geodesic with the prescribed data since $q$ is a local isometry. Hence $\omega_B$ is complete by Hopf--Rinow.

(13) The covering $\Pi$ is open and surjective, with fibers equal to the $\Gamma$-orbits by (4). It therefore identifies $(K\times S)/\Gamma$ with $M$. Write $[k,z]=\Pi(k,z)$ and define
\begin{align}
    p\colon M\longrightarrow B,\qquad p([k,z])=q(z).
    \label{eq:bundle-projection}
\end{align}
This is well defined by \eqref{eq:bundle-deck-action} and is surjective. The equality $p\circ\Pi=q\circ P_S$ and the fact that $\Pi$ is a local biholomorphism show that $p$ is holomorphic.

(14) Let $U\subset B$ be a connected open set evenly covered by $q$. Choose a sheet $V$ over $U$ and set $\sigma=(q|_V)^{-1}\colon U\to V$. Define
\begin{align}
    \Phi_{U,\sigma}\colon K\times U\longrightarrow p^{-1}(U),\qquad
    \Phi_{U,\sigma}(k,b)=[k,\sigma(b)].
    \label{eq:bundle-local-trivialization}
\end{align}
Write $\Phi_U=\Phi_{U,\sigma}$ for this choice of branch. We claim that every $\Gamma$-orbit in $K\times q^{-1}(U)$ meets $K\times V$ in exactly one point. Indeed, for $(k,z)\in K\times q^{-1}(U)$ we have
\[
    \gamma(k,z)\in K\times V
       \quad\Longleftrightarrow\quad b_\gamma(z)=\sigma(q(z)),
\]
since $\sigma(q(z))$ is the only point of $V$ in the $q$-fiber of $z$. The orbit description and freeness in (9) give exactly one such $\gamma$.

It follows from (4) and \eqref{eq:bundle-projection} that $\Pi$ maps $K\times V$ bijectively onto $p^{-1}(U)$. Since $\Pi$ is a local biholomorphism, this restriction is biholomorphic. Composing it with $j_\sigma=\operatorname{id}_K\times\sigma\colon K\times U\to K\times V$ gives the biholomorphism $\Phi_U$ with inverse
\[
    \Phi_U^{-1}([k,z])=(a_\gamma(k),q(z)),\qquad
    b_\gamma(z)=\sigma(q(z)).
\]
The uniqueness of the representative in $K\times V$ makes this formula independent of the initial choice of $(k,z)$.

Let $\operatorname{pr}_K,\operatorname{pr}_U$ denote the projections from $K\times U$. Writing $p$ also for the restriction $p^{-1}(U)\to U$, we have $p\circ\Phi_U=\operatorname{pr}_U$ since $q\circ\sigma=\operatorname{id}_U$. Using $P_K\circ j_\sigma=\operatorname{pr}_K$ and $P_S\circ j_\sigma=\sigma\circ\operatorname{pr}_U$, we obtain
\begin{align*}
    \Phi_U^*(\omega|_{p^{-1}(U)})
        &=j_\sigma^*(P_K^*\omega_K+P_S^*\omega_S)\\
        &=\operatorname{pr}_K^*\omega_K+\operatorname{pr}_U^*(\omega_B|_U),
\end{align*}
where the last equality uses $\sigma^*\omega_S=\omega_B|_U$.

For $i=1,2$ let $\Phi_i=\Phi_{U_i,\sigma_i}$. On each connected component of $U_1\cap U_2$, take the unique $\gamma\in\Gamma$ with $\sigma_2=b_\gamma\circ\sigma_1$ as in (12). For $b$ in this component,
\[
 \Phi_1(k,b)=[k,\sigma_1(b)]
 =[a_\gamma(k),\sigma_2(b)]=\Phi_2(a_\gamma(k),b).
\]
Thus $\Phi_2^{-1}\circ\Phi_1$ is $(k,b)\mapsto(a_\gamma(k),b)$ there. The same holomorphic isometry $a_\gamma$ of $(K,\omega_K)$ occurs for every $b$ in this component.

(15) Fix $b_0\in B$ and $z_0\in q^{-1}(b_0)$. Choosing a branch $\sigma$ with $\sigma(b_0)=z_0$ in (14) identifies the first arrow of the bundle with the holomorphic embedding
\[
    i_{z_0}\colon K\longrightarrow M,\qquad
    i_{z_0}(k)=\Phi_{U,\sigma}(k,b_0)=[k,z_0].
\]
Its image is $p^{-1}(b_0)$ and $i_{z_0}^*\omega=\omega_K$. Changing the lift gives $i_{b_\gamma(z_0)}=i_{z_0}\circ a_\gamma^{-1}$ by \eqref{eq:bundle-deck-action}.

(16) Let $D_B\subset B$ be compact. Choose finitely many pairs of open sets $U_i'\Subset U_i$ such that the $U_i'$ cover $D_B$ and each $U_i$ admits a trivialization $\Phi_{U_i}$ as in (14). By \eqref{eq:bundle-local-trivialization},
\[
    p^{-1}(D_B)=\bigcup_i\Phi_{U_i}\bigl(K\times(D_B\cap\overline{U_i'})\bigr).
\]
Each set in this finite union is compact, since $K$ is compact and $D_B\cap\overline{U_i'}$ is a compact subset of $U_i$. Hence $p$ is proper. If $B$ were compact, $M=p^{-1}(B)$ would also be compact. Thus $B$ is noncompact. Since $q$ is a local biholomorphism, $\dim_{\C}B=\ell$.

\subsubsection{The fundamental group and torsion-freeness}

\bproof[Completion of the proof of Theorem~\ref{C}]

\kh\par\nopagebreak[4]

\textbf{Step 4.} The fundamental group and its torsion-freeness.\par\nopagebreak[3]

(17) With $b_0,z_0$ as in (15), fix $k_0\in K$ and set $x_0=i_{z_0}(k_0)$. Since $p$ is a locally trivial fiber bundle over the paracompact manifold $B$, its homotopy exact sequence contains
\begin{align*}
    \pi_1(K,k_0)\xrightarrow{(i_{z_0})_*}\pi_1(M,x_0)
    \xrightarrow{p_*}\pi_1(B,b_0)\longrightarrow\pi_0(K).
\end{align*}
The first group is trivial and the last pointed set is a singleton because $K$ is simply connected. Thus exactness gives the claimed isomorphism $p_*$.

(18) By (11)--(12) and the simple connectivity of $S$, $q\colon S\to B$ is the universal covering. The biholomorphism $\varphi\colon S\to\C^\ell$ in (3) makes $S$ contractible. For $j\geq2$, lifting based maps of spheres and their based homotopies gives
\[
    q_*\colon \pi_j(S,z_0)\xrightarrow{\ \cong\ }\pi_j(B,b_0),
    \qquad \pi_j(S,z_0)=0.
\]
By (16), $B$ has real dimension $2\ell$. A locally finite smooth triangulation gives it a CW structure of dimension $2\ell$, with infinitely many cells since $B$ is noncompact. Together with (17) this makes $B$ a finite-dimensional $K(\pi_1(M),1)$.

(19) We have $\operatorname{Deck}(q)=\Gamma_S$. Indeed, $\Gamma_S$ acts transitively on every $q$-fiber, and a deck transformation is determined by its value at $z_0$. For a loop $\beta\colon[0,1]\to B$ based at $b_0$, let $\widetilde\beta$ be its lift from $z_0$. Assign to $[\beta]$ the unique $b_\gamma\in\Gamma_S$ with $\widetilde\beta(1)=b_\gamma(z_0)$. Homotopy lifting and discreteness of the fiber make this assignment well defined.

We represent $[\beta_1][\beta_2]$ by traversing $\beta_1$ first and then $\beta_2$. Suppose the lifts from $z_0$ end at $b_\gamma(z_0)$ and $b_\delta(z_0)$, respectively. The lift of $\beta_2$ from $b_\gamma(z_0)$ is $b_\gamma\circ\widetilde\beta_2$, so the product corresponds to $b_\gamma\circ b_\delta$. The resulting homomorphism $\pi_1(B,b_0)\to\Gamma_S$ is injective since a closed lift contracts in $S$ relative to $z_0$ and this contraction projects to $B$. It is surjective since any path from $z_0$ to $b_\gamma(z_0)$ projects to a loop at $b_0$.

Lifting loops at $x_0$ through the universal covering $\Pi$ from $(k_0,z_0)$ similarly identifies $\pi_1(M,x_0)$ with $\Gamma$. Under these identifications $p_*$ is precisely $\gamma\mapsto b_\gamma$. Indeed, if a loop $\alpha$ at $x_0$ lifts from $(k_0,z_0)$ to a path $\widetilde\alpha$ ending at $\gamma(k_0,z_0)$, then $P_S\circ\widetilde\alpha$ lifts $p\circ\alpha$ by $q\circ P_S=p\circ\Pi$ and ends at $b_\gamma(z_0)$.

(20) Suppose $\pi_1(M,x_0)$ contains an element of finite order $m>1$. Choose a prime $r$ dividing $m$. By (17) and (19), the $(m/r)$-th power of this element corresponds to an element $c\in\Gamma_S$ of order $r$. Put $C_r=\langle c\rangle$ and $A_r=\F_r[C_r]$, where $\F_r$ is the field with $r$ elements.

Orient the cells of $B$ in (18) and lift this CW structure with its orientations to $S$. The action of $C_r$ on the lifted cells is free. Indeed, $q$ is injective on each open cell, so a deck transformation preserving that cell fixes it pointwise and is the identity. Since the action preserves the lifted orientations, the cellular chain groups $C_j^{\rm cell}(S;\F_r)$ are free left $A_r$-modules, with one generator for each $C_r$-orbit of $j$-cells. The ranks need not be finite.

The cellular boundary maps and the augmentation sending every vertex to $1$ are $A_r$-linear, where $C_r$ acts trivially on $\F_r$. Contractibility of $S$ makes the augmented complex exact. It is therefore a free resolution of the trivial $A_r$-module $\F_r$ of length at most $2\ell$. Applying $\operatorname{Hom}_{A_r}(-,\F_r)$ to its free terms gives a cochain complex concentrated in degrees $0$ through $2\ell$. Hence
\begin{align}
    H^j(C_r;\F_r)=\operatorname{Ext}^j_{A_r}(\F_r,\F_r)=0\qquad (j>2\ell).
    \label{eq:bundle-finite-cohomological-dimension}
\end{align}

(21) Put $\tau=c-1$. Then $\tau^r=c^r-1=0$ in characteristic $r$. Since $\tau$ generates $A_r$ as an $\F_r$-algebra and $\dim_{\F_r}A_r=r$, the map $T\mapsto\tau$ gives $\F_r[T]/(T^r)\cong A_r$. The augmentation $\varepsilon\colon A_r\to\F_r$ is reduction modulo $(\tau)$. A second free resolution is
\begin{align*}
    \cdots\xrightarrow{\ \tau\ }A_r
      \xrightarrow{\ \tau^{r-1}\ }A_r
      \xrightarrow{\ \tau\ }A_r
      \xrightarrow{\ \varepsilon\ }\F_r\longrightarrow0 .
\end{align*}
Indeed, the kernels of multiplication by $\tau$ and $\tau^{r-1}$ are $(\tau^{r-1})$ and $(\tau)$, respectively, and $\ker\varepsilon=(\tau)$. This proves exactness also when $r=2$.

The two resolutions compute the same cohomology by the comparison theorem for projective resolutions. Freeness and exactness allow us to lift the identity on $\F_r$ inductively to a chain map in each direction. The same lifting argument applied to the difference of either composite and the identity gives a chain homotopy to zero.

Applying $\operatorname{Hom}_{A_r}(-,\F_r)$ to the free terms of the second resolution gives a copy of $\F_r$ in each degree $j\geq0$. All differentials vanish since $\tau$ acts by zero on $\F_r$. Hence $H^j(C_r;\F_r)\cong\F_r$ for every $j\geq0$, contradicting \eqref{eq:bundle-finite-cohomological-dimension}. Thus $\pi_1(M)$ is torsion-free, completing the proof.
\eproof

\subsection{Uniformization in the general quasi-positive case}

\btheorem ($=$ Theorem~\ref{D}).\newline Let $(M^n,\omega)$ be a complete noncompact K\"ahler manifold with quasi-positive holomorphic bisectional curvature. Then $M$ is biholomorphic to $\C^{n}$.
\etheorem

\bproof[Proof of Theorem~\ref{D}]

\kh

Let $g$ be the Hermitian metric with K\"ahler form $\omega_g=\omega$, and let $G$ be its associated Riemannian metric. By quasi-positivity, $\HBSC(\omega_g)\geq0$ on $M$ and there is a point $p\in M$ such that
\begin{align*}
    (\mathcal R_G)_p(V,\bar V,W,\bar W)>0
    \quad\text{for every }V,W\in T_p^{1,0}M\setminus\{0\}.
\end{align*}

\textbf{Step 1.} The weight and the long-time flow.\par\nopagebreak[3]

(1) The curvature conditions above and the completeness and noncompactness of $(M,\omega_g)$ allow us to apply Theorem~\ref{Ni-Tam-general}~\cite[Theorem~4.2(ii)]{NiTam03}. We obtain a smooth strictly plurisubharmonic function $\psi\colon M\to\R$ with bounded gradient for $G$.

(2) Write $d_g$ for the distance induced by $G$ and set
\begin{align*}
    A_\psi=\sup_M|d\psi|_{G}<\infty,\qquad
    C_\psi=\max\{1,|\psi(p)|,A_\psi\}.
\end{align*}
For $x\ne p$, let $\eta_x\colon[0,d_g(p,x)]\to M$ be a unit-speed minimizing $G$-geodesic from $p$ to $x$, which exists by Hopf--Rinow. Since $|(\psi\circ\eta_x)'|\leq A_\psi$, we have
\begin{align*}
    \psi(x)-\psi(p)
       &=\int_0^{d_g(p,x)}(d\psi)_{\eta_x(s)}(\dot\eta_x(s))\,ds
       \leq A_\psi d_g(p,x).
\end{align*}

(3) Thus $\psi(x)\leq C_\psi(1+d_g(p,x))$ for all $x\in M$, including $x=p$. Here $A_\psi$ depends only on $\psi$ and $G$, and $C_\psi$ also depends on $p$. Since $\sq\partial\bpartial\psi>0$, Theorem~\ref{flow} applies with $X=M$ and $o=p$. It gives a K\"ahler--Ricci flow $h_t$ on the fixed complex manifold $M$ for all $t\geq0$, smooth up to $t=0$. Writing $\omega_t=\omega_{h_t}$, we have
\begin{align*}
    \omega_0=\omega_g,\qquad \partial_t\omega_t=-\Ric(\omega_t),
    \qquad \HBSC(\omega_t)\geq0\quad(t\geq0).
\end{align*}
Each $h_t$ is complete. Denote its associated Riemannian metric by $G_t$, so that $h_0=g$ and $G_0=G$.

\textbf{Step 2.} Persistence of strict positivity at the given point.\par\nopagebreak[3]

(4) Let $\Sigma_p=\{V\in T_p^{1,0}M\mid |V|_g=1\}$ be the unit sphere for the initial metric. For $t\geq0$ and $V,W\in T_p^{1,0}M$, set
\[
    F_p(t,V,W)=(\mathcal R_{G_t})_p(V,\bar V,W,\bar W).
\]
For nonzero $V,W$ this equals $\HBSC_{h_t}(V,W)\,|V|_{h_t}^2|W|_{h_t}^2$. Thus $F_p(0,\cdot,\cdot)$ agrees with $\HBSC_g$ on $\Sigma_p\times\Sigma_p$. By strict positivity at $p$ and compactness,
\begin{align*}
    c_p:=\min_{V,W\in\Sigma_p}F_p(0,V,W)>0.
\end{align*}

(5) Smoothness of $h_t$ up to $t=0$ makes $F_p$ continuous on the compact set $[0,1]\times\Sigma_p\times\Sigma_p$. By uniform continuity we may choose $\varepsilon\in(0,1]$ such that
\[
    \sup_{V,W\in\Sigma_p}|F_p(t,V,W)-F_p(0,V,W)|
       \leq \tfrac12 c_p\qquad(0\leq t\leq\varepsilon).
\]
Here $c_p$ depends only on $g_p$ and $(\mathcal R_G)_p$. We may choose $\varepsilon$ in terms of $c_p$ and the uniform modulus of continuity of $F_p$ in time on this compact set. Since $F_p(t,\lambda V,\mu W)=|\lambda|^2|\mu|^2 F_p(t,V,W)$ for $\lambda,\mu\in\C$, rescaling each nonzero vector to unit $g$-norm gives
\begin{align}
    (\mathcal R_{G_t})_p(V,\bar V,W,\bar W)
       \geq \tfrac12 c_p |V|_g^2|W|_g^2
    \quad
    (V,W\in T_p^{1,0}M,\ 0\leq t\leq\varepsilon).
    \label{eq:quasi-positive-basepoint-persistence}
\end{align}
If either vector is zero, both sides vanish.

\textbf{Step 3.} Propagation of strict positivity on a time slice.\par\nopagebreak[3]

(6) Fix $t_0\in(0,\varepsilon]$. By Step~1 the flow on $M$ satisfies the hypotheses of Proposition~\ref{zero-bisectional-parallel-transport} on the open interval $I=(0,\infty)$ containing $t_0$. Suppose there exist $x\in M$ and nonzero $V_x,W_x\in T_x^{1,0}M$ such that
\begin{align*}
    (\mathcal R_{G_{t_0}})_x(V_x,\overline{V_x},W_x,\overline{W_x})=0.
\end{align*}
By \eqref{eq:quasi-positive-basepoint-persistence}, $x\ne p$. Using the $G$-geodesic $\eta_x$ from (2), define a smooth path $\gamma$ from $x$ to $p$ by $\gamma(s)=\eta_x((1-s)d_g(p,x))$ for $0\leq s\leq1$.

(7) Let $P_{\gamma,t_0}\colon T_x^{1,0}M\to T_p^{1,0}M$ denote parallel transport along $\gamma$ for the Chern connection of $h_{t_0}$. Since $P_{\gamma,t_0}$ is an $h_{t_0}$-isometry, $V_p=P_{\gamma,t_0}V_x$ and $W_p=P_{\gamma,t_0}W_x$ are nonzero. By \eqref{eq:zero-bisectional-parallel-transport} at $s=1$, $F_p(t_0,V_p,W_p)=0$. But \eqref{eq:quasi-positive-basepoint-persistence} gives
\begin{align*}
    F_p(t_0,V_p,W_p)\geq\tfrac12 c_p |V_p|_g^2|W_p|_g^2>0,
\end{align*}
a contradiction. The strict inequality uses only $c_p>0$ and $|V_p|_g,|W_p|_g>0$. Since $\HBSC(\omega_{t_0})\geq0$, we conclude that $\HBSC(\omega_{t_0})>0$ on $M$ for every $0<t_0\leq\varepsilon$.

\textbf{Step 4.} Uniformization of the positive-time slice.\par\nopagebreak[3]

(8) Fix any $t_0\in(0,\varepsilon]$. By Steps~1 and~3, the noncompact complex manifold $M$ of dimension $n\geq1$ carries a smooth complete K\"ahler metric $h_{t_0}$ with pointwise strictly positive holomorphic bisectional curvature. Thus Theorem~\ref{positive-uniformization}~\cite[Theorem~1.1]{OpenAI26} applies directly to $M$. It requires neither simple connectivity nor a uniform positive lower bound for the bisectional curvature.

(9) Since the flow in Step~1 leaves the complex structure of $M$ fixed, the resulting map $M\to\C^n$ is biholomorphic for the original complex structure. This proves Theorem~\ref{D}.
\eproof

\kh


\noindent\textbf{Acknowledgements.} The author would like to thank Shihao Wang for many helpful discussions.

\kh

\noindent\textbf{Declaration of AI use.} The author used ChatGPT to study, understand, and modify the results and techniques in the original preprint \cite{OpenAI26} by OpenAI. While the author was reading the proofs in \cite{OpenAI26}, ChatGPT~6.2 derived the construction of the K\"ahler--Ricci flow presented in Section~\ref{section2} of this note. The author also used ChatGPT to assist in preparing this manuscript. ChatGPT 6.3 was used to improve the exposition of the second version of this note.

\newpage

\end{document}